\documentclass{amsart}
\usepackage{geometry}
\usepackage{enumerate}
\usepackage{xcolor}
\usepackage{amsmath,amscd,amssymb,amsthm}
\usepackage{graphicx,ifthen,refcount,zref-user,zref-abspage}
\usepackage[all]{xy}
\xyoption{2cell}\UseAllTwocells
\usepackage{mathrsfs}
\usepackage{hyperref}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{thm_}[equation]{Theorem}
\newtheorem{lemma_}[equation]{Lemma}
\providecommand{\propositionname}{Proposition}
\newtheorem{prop_}[equation]{\propositionname}
\newtheorem{cor_}[equation]{Corollary}
\newtheorem{conj_}[equation]{Conjecture}
\newtheorem*{conjs_}{Conjecture}

\theoremstyle{definition}
\providecommand{\examplename}{Example}
\newtheorem{eg_}[equation]{\examplename}
\newtheorem{thmu_}[equation]{Theorem}
\newtheorem*{thmus_}{Theorem}
\newtheorem{propu_}[equation]{Proposition}
\newtheorem*{propus_}{Proposition}
\newtheorem{coru_}[equation]{Corollary}
\newtheorem*{corus_}{Corollary}
\newtheorem{lemu_}[equation]{Lemma}
\newtheorem*{lemus_}{Lemma}
\newtheorem{egu_}[equation]{Example}
\newtheorem*{egus_}{Example}
\newtheorem{def_}[equation]{Definition}
\newtheorem*{defs_}{Definition}
\newtheorem{rk_}[equation]{Remark}
\newtheorem*{rks_}{Remark}
\newtheorem{ex_}[equation]{Remark}
\newtheorem*{exs_}{Remark}
\newtheorem{constr_}[equation]{Construction}
\newtheorem*{constrs_}{Construction}
\newtheorem{nota_}[equation]{Notation}
\newtheorem*{notas_}{Notation}

\newcommand{\thm}[1]{\begin{thm_}#1\end{thm_}}

\newcommand{\lemm}[1]{\begin{lemma_}#1\end{lemma_}}

\newcommand{\eg}[1]{\begin{eg_}#1\end{eg_}}

\newcommand{\prop}[1]{\begin{prop_}#1\end{prop_}}

\newcommand{\rk}[1]{\begin{rk_}#1\end{rk_}}
\newcommand{\rks}[1]{\begin{rks_}#1\end{rks_}}

\newcommand{\cor}[1]{\begin{cor_}#1\end{cor_}}

\newcommand{\pf}[1]{\begin{proof}#1\end{proof}}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\sHom}{\sH om}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\Fun}{Fun}

\DeclareMathOperator{\colim}{colim}

\DeclareMathOperator{\Map}{Map}

\newcommand{\bA}{\mathbb A}%
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}

\newcommand{\NN}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\g}{\mathfrak g}

\newcommand{\m}{\mathfrak m}

\newcommand{\sH}{\mathscr H}
\newcommand{\sI}{\mathscr I}

\newcommand{\sQ}{\mathscr Q}
\newcommand{\sO}{\mathscr O}

\newcommand{\cA}{\mathcal A}%
\newcommand{\cB}{\mathcal B}%
\newcommand{\cC}{\mathcal C}%
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}%
\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}

\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}

\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}

\newcommand{\cV}{\mathcal V}

\newcommand{\cY}{\mathcal Y}

\newcommand{\Ql}{\QQ_\ell}

\newcommand{\Qp}{\QQ_p}

\newcommand{\Zp}{\ZZ_p}

\newcommand{\otm}{\otimes}
\newcommand{\ol}{\overline}

\newcommand{\wt}{\widetilde}

\newcommand{\ci}{\circ}
\newcommand{\ra}{\rightarrow}

\newcommand{\lra}{\longrightarrow}

\newcommand{\xra}{\xrightarrow}

\newcommand{\hra}{\hookrightarrow}

\newcommand{\mpt}{\mapsto}

\newcommand{\is}[2]{\xymatrix@-4mm{#1 \ar[r]^-{\sim} & #2 }}
\newcommand{\mis}[2]{\xymatrix@-2mm{#1 \ar[r]^-{\sim} & #2 }}

\newcommand{\dra}[4]{\xymatrix@-4mm{#1 \ar@<.5ex>[r]^-{#3} \ar@<-.5ex>[r]_-{#4}& #2 }}  
\newcommand{\era}[5]{\xymatrix@-4mm{#1 \ar[r] &#2 \ar@<.5ex>[r]^-{#4} \ar@<-.5ex>[r]_-{#5}& #3 }}  

\newcommand{\tc}[1]{{\textcircled{#1}}}

\newcommand{\tu}[1]{\text{\upshape #1}}

\newcommand{\MMod}{\tu{Mod}}

\newcommand{\op}{{op}}

\newcommand{\et}{\tu{\'et}}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{%
   <5>wncyr5%
   <6>wncyr6%
   <7>wncyr7%
   <8>wncyr8%
   <9>wncyr9%
   <10>wncyr10%
   <11>wncyr10%
   <12>wncyr6%
   <14>wncyr7%
   <17>wncyr8%
   <20>wncyr10%
   <25>wncyr10}{}
\DeclareMathAlphabet{\cyrille}{U}{wncy}{m}{n}

\newcommand{\eq}[1]{\begin{equation}#1\end{equation}}
\newcommand{\eqn}[1]{\begin{equation*}#1\end{equation*}}

\newcommand{\al}[1]{\begin{align}#1\end{align}}
\newcommand{\aln}[1]{\begin{align*}#1\end{align*}}

\newcommand{\cs}[1]{\begin{cases}#1\end{cases}}

\newcommand{\enmt}[1]{\begin{enumerate}#1\end{enumerate}}

\newcommand{\aci}[1]{\ar@{^(->}[#1]|-{/}}
\newcommand{\coaci}[1]{\ar@{_(->}[#1]|-{/}}
\newcommand{\aoi}[1]{\ar@{^(->}[#1]|-{\circ}}
\newcommand{\coaoi}[1]{\ar@{_(->}[#1]|-{\circ}}
\makeatletter
\def\citet@url@sp{https://stacks.math.columbia.edu/}
\def\citet@bib@sp{stacks-project}
\def\citet@url@kd{https://kerodon.net/}
\def\citet@bib@kd{kerodon}
\newcommand{\citet@tag}[2]{\href{#2tag/#1}{#1}}
\newcommand{\citet@taglist}[2]{%
 \def\@citet@e{}%
 \def\@citet@tag@n{0}
 \@for\@citet@tag:=#1\do{%
  \edef\@citet@tag@n{\the\numexpr\@citet@tag@n + 1}%
 }%
 \def\@citet@tags{%
  \def\@citet@tag@i{0}%
  \@for\@citet@tag:=#1\do{%
   \edef\@citet@tag@i{\the\numexpr\@citet@tag@i + 1}%
   \ifthenelse{\@citet@tag@i > 1}{
    \ifthenelse{\@citet@tag@i = \@citet@tag@n}{
     \citet@seplast%
    }{%
     \citet@sep%
    }%
   }{}%
   \citet@entry{\@citet@tag}{#2}
  }%
 }%
 \ifthenelse{\@citet@tag@n > 1}{
  \def\@citet@Tag{Tags}%
 }{%
  \def\@citet@Tag{Tag}%
 }%
 \@citet@Tag~\@citet@tags
}
\newcommand{\citet@sep}{, }
\newcommand{\citet@seplast}{ and }
\newcommand{\citet@entry}[2]{\citet@tag{#1}{#2}}
\let\@old@cite\cite
\renewcommand{\cite}[2][]{%
 \def\@citet@detail{\citet@taglist{#1}{\@citet@url}}%
 \ifthenelse{\equal{#2}{sp}}{%
  \def\@citet@url{\citet@url@sp}%
  \def\@citet@bib{\citet@bib@sp}%
 }{\ifthenelse{\equal{#2}{kd}}{%
  \def\@citet@url{\citet@url@kd}%
  \def\@citet@bib{\citet@bib@kd}%
 }{
  \def\@citet@detail{#1}%
  \def\@citet@bib{#2}%
 }}%
 \ifthenelse{\equal{#1}{}}{%
  \@old@cite{\@citet@bib}%
 }{%
  \@old@cite[\@citet@detail]{\@citet@bib}%
 }%
}
\makeatother

\newcommand{\desc}{\tu{desc}}

\newcommand{\hdesc}[2]{{#1\tu{-}\desc{\ifthenelse{\equal{#2}{}}{}{_#2}}}}

\newcounter{arrowcounter}

\makeatletter
\zref@newprop{arrownum}{\thearrowcounter}
\zref@addprops{main}{arrownum}

\newcommand{\arrowlabel}[1]{%
    \refstepcounter{arrowcounter}%
      \zref@labelbyprops{#1}{arrownum}%
    \hypertarget{#1}{\tc{\thearrowcounter}}%
          }

\newcommand{\arrowref}[1]{%
            \hyperlink{#1}{\tc{\zref@extract{#1}{arrownum}}}%
              }
\makeatother

\usepackage[T1,OT1]{fontenc}
\DeclareTextAccentDefault{\k}{T1}
\hypersetup{pdftitle={Lifting diagrams in stable infinity-categories and algebraization of formal motives},
 pdfauthor={Chang Lv},colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,
 urlcolor=blue!55!black}
\newcommand{\HHom}{\operatorname{HH}}
\newcommand{\HCyc}{\operatorname{HC}}
\newcommand{\HNcyc}{\operatorname{HN}}
\newcommand{\HPcyc}{\operatorname{HP}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\altop}{\operatorname{Alt}}
\newcommand{\chern}{\operatorname{ch}}
\newcommand{\Todd}{\operatorname{td}}
\newcommand{\unitobj}{\mathbf{1}}
\newcommand{\dHom}{\operatorname{RHom}}
\newcommand{\Atiyah}{\operatorname{At}}
\title[Lifting diagrams and algebraization of motives]
 {Lifting diagrams in stable $\infty$-categories\\
 and algebraization of formal motives}
\author[C. Lv]{Chang Lv}
\address{School of Mathematics, Renmin University of China,
No. 59, Zhongguancun Street, Haidian District, Beijing 100872, China}
\email{lvchang@amss.ac.cn}
\date{}
\begin{document}
\begin{abstract}
We give sharp bounds for lifting diagrams in stable $\infty$-categories.
For formal extensions of the unit, uniform algebraization with a
prescribed restriction holds precisely when the weight width plus
a relative cohomological dimension is at most two. Over $p$-adic
integer rings the obstruction in continuous $K_2$ detects homological
equivalence after taking the product with one elliptic curve. Natural projection
onto the part from curves for all large primes is equivalent to
the standard conjecture D over $\CC$.
\end{abstract}
\maketitle
\begingroup
\linespread{0.83}\small
\enlargethispage{2pt}
\tableofcontents
\endgroup
\newpage

\section{Introduction}\label{sec:intro}
Let $F:\cC\ra\cD$ be an exact functor between stable
$\infty$-categories and let $u:I\ra J$ be a functor of small
$\infty$-categories, with $J$ nonempty. Given $X:J\ra\cD$,
suppose we have lifted its restriction to $I$. We ask when
this lift extends to $J$. More precisely, in the square
\eqn{\xymatrix@C=36pt{
 I\ar[r]^-B\ar[d]_u&\cC\ar[d]^F\\
 J\ar[r]_-X\ar@{-->}[ur]^-Y&\cD
 }\qquad \lambda:FB\xra{\sim}u^*X}
we seek $Y$ with equivalences $h:B\simeq u^*Y$ and
$\alpha:FY\simeq X$ and a homotopy $(u^*\alpha)Fh\simeq\lambda$.
Even if $X$ and $B$ are constant, the answer can depend on
$\lambda$.

Write $(-)^\simeq$ for the maximal $\infty$-groupoid. The two
spaces of lifts are
\aln{\mathcal L(X)&=\operatorname{fib}_X\bigl(
 \Fun(J,\cC)^\simeq\xra{F^J}\Fun(J,\cD)^\simeq\bigr),\\
 \mathcal L(X;\lambda)&=\operatorname{fib}_{(B,\lambda)}
 \bigl(\mathcal L(X)\xra{u^*}\mathcal L(u^*X)\bigr).}
We often denote the pair $(B,\lambda)$ simply by $\lambda$.
For $I=\varnothing$ the two spaces agree. If $X$ is a square
\eqn{\xymatrix{
 X_{00}\ar[r]^-f\ar[d]_v & X_{10}\ar[d]^z\\
 X_{01}\ar[r]^-g & X_{11}
 }\qquad \gamma:zf\simeq gv,}
we may already have lifted its four edges. It remains to lift
$\gamma$ with the given identifications on the boundary.
For a cube one has to lift also the compatibility of the
homotopies on its faces.

We shall compute the successive obstructions when $F$ admits
a right adjoint. Two questions arise even for completion of
motives. How many steps are needed to lift a diagram with
given weights? Which classes in the higher $K$-groups occurring
in the obstruction groups come from algebraic classes?

For diagrams of extensions of the unit the first question
has a sharp answer in terms of cohomology with finite
dimensional coefficients (Theorem~\ref{thm:intro-systems}).
For the second question the order of completion and
rationalization matters. Over a $p$-adic integer ring we
first complete. We show that the quotient by algebraic
classes in degree two, at fixed reduction, detects
homological correspondences after taking the product with
an elliptic curve (Theorem~\ref{thm:intro-detect}).

\subsection{Algebraization with a prescribed restriction}
In this subsection let $(A,\mathfrak m)$ be a complete
noetherian local ring of positive dimension with residue field $\CC$ and a fixed
coefficient field. Put $A_j=A/\mathfrak m^{j+1}$. Write
$\cG_A$ for the thick tensor subcategory of rational localizing
motives generated by smooth projective $A$-schemes
(\S\ref{sec:rigid}). We consider completion
\eqn{c:\cG_A\lra\widehat{\cG}_A=\lim_j\cG_{A_j}.}
Thus a formal motive consists of motives over the $A_j$ and
coherent equivalences between their successive restrictions.
We write $\unitobj_A$ for the unit and $\unitobj=c\unitobj_A$.

Bloch, Esnault and Kerz \cite[Appendix~B, Proposition~B.5]{bek14deformation}
give compatible classes in $K_0$ of a constant family which
do not algebraize. For a diagram of motives the obstruction
can already occur in an identification between two constant
diagrams of units. Higher $K$-groups enter because
$\Map(\unitobj_A,\unitobj_A)\simeq K(A)_\QQ$ by \eqref{eq:map}.

Take $A=\CC[[t]]$ and $u:S^2\hra D^3$, viewed as a map of
$\infty$-groupoids. On the ball take the constant diagram
$\unitobj^{\oplus2}$ and on the sphere the constant algebraic
lift $\unitobj_A^{\oplus2}$. A based map from $S^2$ to the
space of endomorphisms of $\unitobj$ gives a marking
\eqn{\ell_\theta=\begin{pmatrix}1&0\\\theta&1\end{pmatrix},
       \qquad \theta\in\pi_2\End(\unitobj).}
By Corollary~\ref{cor:boundary-systems} it extends precisely when
\eqn{\theta\in\im\left(K_2(A)_\QQ\lra
                    \pi_2\lim_j K(A_j)_\QQ\right).}
There are $|\CC|$ inequivalent markings which extend at every
fixed order but do not extend over $A$
(Theorem~\ref{thm:relative-systems}). The same classes give
coherent $3$-cubes with the unit at the two opposite endpoints
and zero elsewhere. Every proper face and every finite order
algebraize. The total cofiber detects the failure of
algebraization of the cube (Corollary~\ref{cor:cube-motive}).

Let $\kappa$ be a field. We write $\Map_J$ for the mapping
spectrum of $J$-diagrams. For representations $U,V$ of the
homotopy category $hJ$ in finite dimensional $\kappa$-vector
spaces, placed in degree zero, put
\aln{D_u(U,V)&=\operatorname{fib}\bigl(
 \Map_J(U,V)\lra\Map_I(u^*U,u^*V)\bigr),\\
 c_{\mathrm{fd},\kappa}(u)&=\sup\{r\ge0:
       \pi_{-r}D_u(U,V)\ne0\text{ for some }U,V\}.}
The spectra are taken in diagrams of $H\kappa$-modules.
We set $\sup\varnothing=-\infty$, write $J$ in place of
$\varnothing\ra J$ and omit $\kappa$ for $\QQ$. For an
inclusion of spaces the groups are relative cohomology with
coefficients in the local system $\underline{\Hom}(U,V)$.

For $w\ge0$ we consider diagrams $X:J\ra\widehat{\cG}_A$
whose vertices on the closed fiber are successive extensions
of finite sums of $\unitobj_\CC[i]$ in increasing order,
$0\le i\le w$. We call $[0,w]$ the interval of allowed weights.

To prescribe a lift on $I$, put
\eqn{R=\End(\unitobj_A),\qquad S=\tau_{\ge0}R,\qquad
 T=\End(\unitobj)\simeq\lim_j K(A_j)_\QQ.}
By \eqref{eq:unit-formal} we can view $X$ as a diagram of
perfect $T$-modules. We prescribe $B:I\ra\Perf(S)$ and a
marking $\ell:B\otm_S T\simeq u^*X$. Over $A$ the diagram
to be extended is $B\otm_S R$.

\thm{[Algebraization of diagrams]\label{thm:intro-systems}\label{thm:intro-marked}
\enmt{\item Every $X$ as above comes from a diagram over $A$
if and only if $w+c_{\mathrm{fd}}(J)\le2$. In this range we
may take values in the thick subcategory generated by
$\unitobj_A$.
\item Every $(X,B,\ell)$ algebraizes compatibly in $\cG_A$
if and only if
\eqn{w+c_{\mathrm{fd}}(u)\le2.}}
If the corresponding bound fails, there are $|\CC|$
inequivalent counterexamples, each algebraizable at every
fixed order. In (2) we may keep $B$ fixed.}

Theorems~\ref{thm:local-systems} and~\ref{thm:relative-systems}
allow a different interval at each vertex. For the unit we have
\eqn{\pi_i S\xra{\sim}\pi_i T\quad(i=0,1),\qquad
 \dim_\QQ\operatorname{coker}(\pi_2 S\ra\pi_2 T)=|\CC|}
by Proposition~\ref{prop:degree-one} and
Theorem~\ref{thm:higher-large}.
To prove necessity we detect a relative cohomology class on
a finite pair of simplicial subsets. A pullback of finite weighted limits then gives a single
object whose obstruction
persists even for algebraizations outside the thick subcategory
generated by the unit (Lemma~\ref{lem:marked-detection}).

On a space with nonzero rational cohomology in some degree
at least three, Theorem~\ref{thm:local-systems} gives a local system with fiber
$\unitobj^{\oplus2}$ which does not algebraize. For the
boundary inclusion of a compact connected oriented smooth
$n$-manifold with nonempty boundary the bound is $w+n\le2$.
If it fails, one can keep the underlying diagram constant
and vary only the boundary identification. On a rational
homology ball we can test an individual marking.

Let $F:\cC\ra\cD$ be exact between rational stable
$\infty$-categories and $Z\in\cC$. Suppose
$\pi_0\End(Z)\ra\pi_0\End(FZ)$ reflects units and has
nilpotent kernel. Let $u:(I,i_0)\ra J$ be a map of spaces
with $J$ connected and rationally acyclic. A marking
$\ell:I\ra\operatorname{Aut}(FZ)$ of the constant diagram
$FZ$ by $Z$ extends if and only if we can complete
\eq{\label{thm:intro-acyclic}
 \xymatrix@C=42pt{
 (I,i_0)\ar[r]^-{\ell(i_0)^{-1}\ell}\ar@{-->}[dr]&
 (\operatorname{Aut}(FZ),1)\\
 &(\operatorname{Aut}(Z),1)\ar[u]_-F
 }}
up to pointed homotopy.
Proposition~\ref{thm:acyclic-marked} computes the whole space
of lifts. Corollary~\ref{cor:acyclic-units} gives the criterion
entry by entry for any finite sum of shifts of the unit, also
over a singular base.

We now replace the unit by a geometric generator $P$.
For a summand $P$ of the motive of a
smooth projective variety over $\QQ$ let $h$ be the width
of its nonzero Hochschild homology, i.e., the difference
between its highest and lowest degrees. Already for
extensions of two terms built from $P$, uniform marked
algebraization requires
\eqn{w+c_{\mathrm{fd}}(u)+h\le2}
by Corollary~\ref{cor:hochschild-width}. For a curve of
positive genus $h=2$. We give two sharp results which apply
in particular to curves.

\thm{[Curve motives]\label{thm:intro-curves}
Let $C/\QQ$ be a smooth projective geometrically connected
curve of positive genus and write $M$ for its constant
formal motive.
\enmt{
\item For pointwise perfect rational diagrams $P,Q$ of
homological amplitude in $[0,w]$, consider
\eqn{Q\otm_\QQ M\lra X\lra P\otm_\QQ\unitobj
                  \lra Q\otm_\QQ M[1]}
with a splitting on $I$. All such triangles algebraize
with the given splitting and the constant lifts of the
end terms if and only if $w+c_{\mathrm{fd}}(u)\le1$.
\item Allow as vertices of $X$ constant lifts of summands
of finite sums of smooth projective complex motives, with
Hochschild homology of each summand in $[-1,1]$.
Prescribe on $I$ the constant lift of a closed diagram
with an identification of its completion with $u^*X$.
All such marked diagrams algebraize if and only if
$c_{\mathrm{fd}}(u)\le0$. In this range the constant lift
of the closed diagram $X_0$ suffices.
}}

In (2) the arrows and all their higher compatibilities are
arbitrary. The bound is already necessary for finite sums
of the one motive $M$ at all vertices. Theorems
\ref{thm:curve-extensions} and \ref{thm:constant-curves}
give the two statements. Already a single arrow between
constant curve motives can algebraize at every order
without algebraizing over $A$ (Example~\ref{eg:curve-arrow}).

\subsection{Descent and the dimension of a diagram}
Let $F:\cC\rightleftarrows\cD:G$ be an adjunction of
$\infty$-categories, with $F$ left adjoint.
We do not assume stability. Write $\operatorname{Pro}(\cC)$
for the $\infty$-category of cofiltered systems in $\cC$.
Passing to these systems allows us to describe the coalgebras
of $FG$ without a convergence hypothesis.

\thm{[Descent by inverse systems]\label{thm:intro-pro}
Suppose $\cC,\cD$ admit finite limits and $F$ preserves them.
Let $\cB$ be generated by $G(\cD)$ under finite limits and
existing retracts in $\cC$. Then the category of coherent
$FG$-coalgebras is equivalent to the full subcategory of
$\operatorname{Pro}(\cB)$ consisting of systems whose image
in $\operatorname{Pro}(\cD)$ is equivalent to a constant system.
For stable categories every such system is represented by
a tower.}

We apply the dual Barr--Beck theorem to the induced functor
on pro-objects (Theorem~\ref{thm:pro-descent}).

Suppose now that $\cC$ and $\cD$ are stable. We call such
an adjunction a stable adjunction. For the unit $\eta$ put
$I=\operatorname{fib}(\id_{\cC}\xra{\eta}GF)$. By
Proposition~\ref{prop:adams-pro} the coalgebra on $FY$
corresponds to the tower
\eqn{\cdots\lra A_2Y\lra A_1Y\lra A_0Y=GFY,\qquad
 A_mY=\operatorname{cofib}(I^{m+1}Y\lra Y).}
A prescribed coalgebra
may be realized at every finite stage and fail to come from
any $Y$, even for conservative $F$
(Proposition~\ref{prop:formal-curve}).

Write $e_F(Y)$ for the least $n$ for which $I^nY\ra Y$
is null, or $\infty$ if none exists. For tensoring with
an algebra this is the exponent of
\cite[Definition~2.28]{mathew18nil}. We ask how it changes
when the objects and the null homotopies vary in a diagram.
For an ordinary small category $J$, let $d_k(J)$ denote
the projective dimension of the bimodule
$(i,j)\mpt k[\Hom_J(i,j)]$ over $k$. Thus $d_k(J)=h$ for
an $h$-cube and $d_k(B\Gamma)$ is the cohomological dimension
of the group $\Gamma$ over $k$.

Let $J$ be a nonempty small ordinary category and let
$F\dashv G$ be a stable adjunction. If $e_F(Y_j)\le n$
at every vertex of $Y:J\ra\cC$, where $n\ge1$, then for
the pointwise adjunction we have
\eq{\label{thm:intro-exponent} e_{F^J}(Y)\le n(1+d_\ZZ(J)).}
For rational mapping spectra in $\cC$ we may replace $\ZZ$
by $\QQ$. Each bound is attained for every $J$ and $n$
as the adjunction and the diagram vary.

For a nonempty small $\infty$-category $J$ the optimal factor
$\ell_E(J)$ is computed on its spectral Yoneda diagram,
where $E=\mathbb S$ or $H\QQ$ (Theorem~\ref{thm:diagram-exponent}).
We use the factorization
of maps associated to a projective class
\cite[Theorem~3.5]{christensen98ideals}. To prove sharpness
we realize a composite of maps vanishing at the vertices
as a power of one endomorphism. Proposition~\ref{thm:diagonal-dimension}
computes the factor for ordinary categories.

For the lifting problem we need a second invariant $c_E(J)$.
Write $\Map$ for the mapping spectrum in a stable
$\infty$-category $\cA$. Suppose that
$\Map_{\cA}(X_i,Y_j)$ is $b$-connective for every pair
$i,j$ of vertices of two $J$-diagrams $X,Y$. Then $c_E(J)$
is the least uniform loss $c$ in the estimate
\eqn{\pi_s\Map_{\Fun(J,\cA)}(X,Y)=0\qquad(s<b-c),}
with value $\infty$ if there is no finite bound. We allow
all $\cA$ for $E=\mathbb S$ and require rational mapping
spectra for $E=H\QQ$. By
Theorem~\ref{thm:connectivity-dimension} this loss is computed
by cohomology with discrete bimodule coefficients. We have
\eqn{\ell_E(J)\le 1+c_E(J),\qquad
 \ell_E(J)=1+c_E(J)=1+d_{\pi_0E}(J)
 \quad\text{for ordinary }J.}
For spaces the two invariants can differ arbitrarily. By
Proposition~\ref{prop:space-length},
\eqn{\bigl(\ell_E(S^a),c_E(S^a)\bigr)=(2,a)\quad(a\ge2),\qquad
 \bigl(\ell_E(B),c_E(B)\bigr)=(2,\infty)
 \quad\text{for } B=\bigvee_{a\ge2}S^a.}

\subsection{Lifting along an adjunction}
Write $T=FG$ and let $\varepsilon:T\ra\id_{\cD}$ be the
counit. We put $K=\operatorname{fib}(\varepsilon)$. A lift
$X\simeq FY$ gives a section $s=F\eta_Y$ of $\varepsilon_X$.
With $\Delta=F\eta G$ the diagrams
\eqn{\xymatrix{
 X\ar[r]^-s\ar[dr]_{\id_X}&TX\ar[d]^{\varepsilon_X}\\
 &X
 }\qquad\qquad
 \xymatrix{
 X\ar[r]^-s\ar[d]_s&TX\ar[d]^{\Delta_X}\\
 TX\ar[r]^-{T(s)}&T^2X
 }}
commute with all higher compatibilities.
The dual Barr--Beck theorem \cite[Theorem~4.7.3.5]{ha}
gives conditions under which coherent coalgebras recover
the source of an adjunction. In a different realization
problem, Pstr{\k a}gowski and VanKoughnett
\cite[Theorem~4.9]{pv22abstract} give an Ext obstruction
to extending a potential stage of a periodic module.
For a fixed diagram $X$ the iterates $K^r$ of the fiber
of the counit give the successive obstructions and a bound
on the number of steps.

We write $[1]$ for suspension. In the presence of $t$-structures
we consider connective lifts, that is, lifts with connective
values. An object is $a$-connective if it
belongs to $\mathcal D_{\ge a}$, and $[V,Z]$ denotes maps in
the homotopy category. For instance, if $V$ is built from
finite projective modules over a connective ring spectrum
in degrees $0,\ldots,w$, then $[V,Z]=0$ for every
$(w+1)$-connective $Z$.

\thm{[The space of lifts]\label{thm:intro-lifts}\label{thm:intro-fixed-shape}
Let $F\dashv G$ be an adjunction of stable $\infty$-categories
with left complete $t$-structures. Suppose that both functors
preserve connective objects, that $F$ detects equivalences
between bounded below objects, and that $K$ raises connectivity
by at least $d\ge2$. Let $X$ be a diagram in
$\mathcal D_{\ge0}$ with $[X_v,Z]=0$ for each vertex $v$
and all $Z\in\mathcal D_{\ge w+1}$. Put $b_m=d+m(d-1)$
for $m\ge0$.

The space of connective lifts is the limit of a tower
starting at a point. At step $m$ one chooses a null homotopy
of a map $X\ra K^{m+1}X[1-m]$ determined by the preceding
choices.
\enmt{
\item For diagrams indexed by simplicial sets of dimension
$h<\infty$, every sequence of $m$ choices extends to a lift
if $w+h\le b_m$. The inequality is necessary for this to hold
uniformly for fixed $m,w,h,d$.
\item Fix a nonempty small $\infty$-category $J$. Allow all
such adjunctions for $E=\mathbb S$, and require rational
mapping spectra in $\cD$ for $E=H\QQ$. For all these adjunctions
and all such $J$-diagrams let $\cL_m(X)$ denote stage $m$ and
$\cL_\infty(X)$ the space of connective lifts. Every point of
$\cL_m(X)$ extends uniformly if and only if
\eqn{w+c_E(J)\le b_m.}
For $j\ge0$ the projection
\eqn{\tau_{\le j}\cL_\infty(X)\lra\tau_{\le j}\cL_m(X)}
is an equivalence uniformly if and only if
$w+c_E(J)+j<b_m$.
If the extension inequality fails, we may take an example with
contractible stage $m$ and no lift.
}}

In (1), for $w+h\le2d-1$, a connective lift exists if and
only if $\varepsilon_X$ has a section. For $w+h\le3d-2$
the criterion is a section satisfying coassociativity in
the homotopy category of diagrams.
Theorem~\ref{thm:lift-tower} gives the number of stages
sufficient to compute each truncation of the space of lifts.
Proposition~\ref{thm:normalized} identifies the stages with
finite cochain diagrams of cofree coalgebras and the limit
with the space of coherent coalgebra structures.
Corollaries~\ref{cor:coassociative}
and~\ref{cor:coherent-lifts} give the tests for sections
and diagrams. Necessity in (1) follows from (2) by taking
$J=[1]^h$, for which $c_E(J)=h$.
The scalar extension examples for $m\ge1$ use the
relation $xy=z^{m+1}$. A grading makes the first $m$
obstructions vanish, although the product of the two
attaching maps cannot be made zero before scalar extension
(Proposition~\ref{thm:sharp-stages} and Example~\ref{eg:cube-sharp}).

For a coherent action of a discrete group $\Gamma$, the nerve
$B\Gamma$ can have simplices of arbitrarily high dimension.
If the mapping spectra in $\mathcal D$ are rational, the same
lifting bounds hold with $h$ replaced by the rational
cohomological dimension of $\Gamma$ when this is finite
(Proposition~\ref{prop:group-lifts}). Even an action on a
sum of two free modules in different degrees can fail to lift
one degree beyond the first bound (Example~\ref{eg:torus-lifts}).
More generally one may use $d_\ZZ(J)$ for any ordinary
indexing category of finite Hochschild--Mitchell dimension,
or $d_\QQ(J)$ for rational mapping spectra in $\cD$.

For sufficiency we apply Theorem~\ref{thm:connectivity-dimension}
to the obstructions (Corollary~\ref{cor:coherent-lifts}).
For necessity we realize a nonzero cohomology class of $J$
as the boundary of an extension. In the source of the
adjunction a lift would split the extension. The intermediate
terms of a string of $m+1$ arrows force all earlier obstruction
spaces to vanish (Theorem~\ref{thm:sharp-shape}). A split
extension gives the examples for truncations
(Corollary~\ref{cor:sharp-truncation}).

Without a bound on $w$ or $h$, suppose instead that the groups
$[X,K^{m+1}X[-m]]$ in the diagram category are finite for all
$m\ge0$. Then a lift exists if every finite stage is nonempty,
even if the choices at different stages are made independently
(Corollary~\ref{cor:finite-lifts} and Theorem~\ref{thm:lift-tower}).

Let $u:I\ra J$ be a functor of small $\infty$-categories
with $J$ nonempty. A lift of $u^*X$ may be given in advance.
For example we may prescribe lifts on a skeleton of a space,
including the homotopies on that skeleton. Write $\ell_E(u)$
for the least length at which all composites of maps null
on $I$ vanish, uniformly over the stable targets considered
in Theorem~\ref{thm:diagram-exponent}. Under the pairwise connectivity
hypothesis of Theorem~\ref{thm:connectivity-dimension}, write
$c_E(u)$ for the optimal loss of connectivity for the fiber of
\eqn{\Map_{\Fun(J,\cD)}(X,Y)\lra
      \Map_{\Fun(I,\cD)}(u^*X,u^*Y).}
We allow $c_E(u)=-\infty$ if all these fibers vanish.
Thus $I=\varnothing$ gives $c_E(J)$, whereas restriction
to the vertices gives the original exponent factor $\ell_E(J)$.

\thm{[Restriction and extension]\label{thm:intro-relative}
For stable adjunctions as in Theorem~\ref{thm:diagram-exponent}
and $n\ge1$,
\eqn{\sup_{F\dashv G,Y}\{e_{F^J}(Y):e_{F^I}(u^*Y)\le n\}
 =n\ell_E(u).}
Under the hypotheses of Theorem~\ref{thm:intro-fixed-shape},
prescribe a connective lift on $I$. Every compatible point
of stage $m$ extends over $J$ for all such adjunctions,
diagrams and prescribed lifts if and only if
\eqn{w+c_E(u)\le d+m(d-1).}
The corresponding criterion for equivalence on $j$-truncations
is $w+c_E(u)+j<d+m(d-1)$.}

Both invariants can be computed from the cofiber of a map
of diagonal bimodules (Theorem~\ref{thm:relative-exponent}
and Proposition~\ref{prop:relative-length}). For the inclusion of
the $(a-1)$-skeleton of the $s$-torus, $1\le a\le s$, we get
\eqn{\ell_E(u)=1+\lfloor s/a\rfloor,\qquad c_E(u)=s}
by Corollary~\ref{cor:relative-skeleton}.
Theorem~\ref{thm:relative-lifts} allows different bounds
at the vertices. For fixed $d$ a single extension of scalars
suffices for the sharpness examples for all stages and any
small collection of indexing functors
(Corollary~\ref{cor:one-ring-map} and Remark~\ref{rk:all-stages}).

For families of subgroups of a finite group, Mathew, Naumann
and Noel \cite[arXiv v3, Proposition~2.26]{mnn19derived} express the
exponent of a family-nilpotent genuine equivariant spectrum
by retraction from a skeleton of the classifying space of
the family. Here restriction concerns arbitrary coherent
diagrams, and the exponent measures the increase under
passage from $I$ to $J$. Baues and Blanc
\cite[arXiv v1, Theorems~3.10 and~4.5]{bb11comparing} compare
cohomology theories used in rectification problems. In our
extension problem the diagram on $J$ is already coherent.
More precisely, write $B_m=K^{m+1}X[-m]$.
The relative obstruction at step $m$ lies in
\eqn{\pi_{-1}\operatorname{fib}\bigl(
 \Map_J(X,B_m)\lra\Map_I(u^*X,u^*B_m)\bigr).}
It consists of the boundary $X\ra B_m[1]$ together with
the null homotopy on $I$ supplied by the prescribed lift.
It can be nonzero even when the boundary is null on $J$
(Example~\ref{eg:prescribed-null}).

For sheaves we may also prescribe a lift on an open set,
with an identification of the two lifts on the intersection.
In the derived category of rational sheaves write
\eqn{p=\sup\{q:H^q(X,U;M)\ne0\text{ for some sheaf }M\},}
where $U$ is open in $X$ and the cohomology is that of the
fiber of restriction.

\thm{[Extension of diagrams of modules]\label{thm:intro-two}\label{thm:intro-commutative}
Put $b_m=d+m(d-1)$, $d\ge2$. In each of the following cases
every compatible point of stage $m$ extends for all the
indicated data if and only if $C\le b_m$. Projection to
stage $m$ induces an equivalence on $j$-truncations for
all the data if and only if $C+j<b_m$.
\enmt{\item
Suppose the derived categories on $X$ and $U$ are left
complete. Let $u:I\ra J$ be arbitrary
with $hJ$ a poset of finite height.
Allow all maps $S\ra T$ of connective associative algebras
in rational sheaves with $d$-connective cofiber, $d\ge2$.
Let the vertices of a diagram of right $T$-modules be
extensions of shifted retracts of finite free modules in
degrees $[0,w]$. Prescribe connective lifts on $I$ over $X$ and on $J$
over $U$, with their identification on $I$ over $U$.
Then
\eqn{C=w+p+c_{H\QQ}(u),}
where a sum involving $-\infty$ is $-\infty$.
\item
Fix a field $\kappa$, $u:I\ra J$ and $d\ge2$.
Allow all maps $S\ra T$ of connective commutative
$H\kappa$-algebras inducing the identity on $\pi_0=\kappa$
with $d$-connective cofiber. For a diagram of perfect
$T$-modules of weights in $[0,w]$ prescribe a connective
lift on $I$. Here weights are homology degrees after
reduction to $\kappa$. Then
\eqn{C=w+c_{\mathrm{fd},\kappa}(u).}
For necessity it suffices to take surjections of finite
dimensional commutative differential graded algebras with
augmentation ideals satisfying
$\mathfrak m_S^{m+2}=\mathfrak m_T^2=0$.}}

Theorem~\ref{thm:two-restrictions} treats an arbitrary
$t$-exact change of coefficients as in
\S\ref{sec:two-restrictions}. Its proof uses the total fiber
of a square of mapping spectra. We compute the loss in
Corollary~\ref{cor:two-loss} and apply the results of
Voevodsky and Scholze in Corollary~\ref{cor:site-lifts}
and Example~\ref{eg:condensed-lifts}.
In Example~\ref{eg:both-split} the two lifts separately
come from one global lift. Only their identification on
the intersection prevents extension.

Thus for perfect modules in (2) the finite dimensional
coefficients of Theorem~\ref{thm:intro-marked} suffice.
Theorem~\ref{thm:scalar-optimal} treats associative algebras
and arbitrary vertex intervals. We first construct partial
lifts over free associative algebras and then pass to the
commutative quotients by a map of towers. A lift over a
quotient would give a factorization of a polynomial which
contradicts the codimension of its critical locus
(Corollary~\ref{cor:scalar-commutative}).

For a finite poset $J$, Proposition~\ref{thm:interval} computes
$c_{\mathrm{fd}}(J)=c_{H\QQ}(J)$ from the open intervals of
$J$. In contrast, Example~\ref{eg:fd-gap} gives a connected
space with $c_{\mathrm{fd}}(J)=1$ and $c_{H\QQ}(J)=\infty$.
Thus allowing arbitrary coefficients can lose the finite
bound for perfect modules.

\subsection{The determinant of a quintic surface and approximation}
For a smooth projective scheme over a complete local ring
we consider two lifting problems for rational $K_0$. In the
first we prescribe a class on the closed fiber which lifts
to every infinitesimal neighborhood. In the second we prescribe
the entire compatible system of classes. In each case we
seek a class on the scheme inducing the given data.
Bloch, Esnault and Kerz \cite[Theorem~1.2]{bek14deformation}
relate infinitesimal lifting to the Hodge filtration under
a Chow--K\"unneth hypothesis. For a pencil through the
Fermat quintic we compute the image on the closed fiber
after taking the Betti Chern character. This isolates
a single Hodge line whose algebraicity would suffice on
all powers. For prescribed systems on surfaces the answer
depends on the action on $H^2(\sO)$
(Theorem~\ref{thm:intro-surface}).

Let $S'$ be a smooth quintic surface in $\PP^3_\CC$. Write $h$ for
the hyperplane class and $W=h^\perp\subset H^2(S',\QQ)$. We consider
the line
\eq{\label{eq:orient}
 \bigwedge^{52}W\subset H^{104}((S')^{52},\QQ).
}
The primitive Hodge numbers are $(4,44,4)$, so \eqref{eq:orient}
has type $(52,52)$. We say that the determinant is algebraic if
this line is spanned by the class of a rational algebraic cycle.
When the Hodge group on $W$ is $\SO(W)$, the Hodge conjecture on
all powers reduces to this question by
\cite[Theorem~3.16]{arapura02moduli}. Voisin
\cite[Example~1]{voisin16hodge} considers the determinant of the
whole cohomology in a fixed even degree. Exterior multiplication
by $h$ and contraction against $h/5$ relate the two determinants.

Let $f_0=\sum_{i=0}^3x_i^5$ and let $g$ be a quintic form whose
$56$ coefficients are algebraically independent over $\ol\QQ$.
Put
\eq{\label{eq:pencil}
 R=\CC[[t]],\qquad R_m=R/(t^{m+1}),\qquad
 S=(f_0+tg=0)\subset\PP^3_R,\qquad Y=S^{52}_R ,
}
where the superscript denotes a fiber power. Use a subscript $m$
for base change to $R_m$. In the geometric statements $K(Z)$
denotes the nonconnective $K$-theory spectrum of the
category $\Perf(Z)$ of perfect complexes on $Z$.

Let $H_0=H^*(S_0,\QQ)$ and $W_0=H^2(S_0,\QQ)_{\mathrm{prim}}$.
Let $I_j(r)$ be the image of $K_0(S_j^r)_\QQ$ in $H_0^{\otm r}$
by restriction to the closed fiber followed by the Betti Chern
character, and define $I_R(r)$ similarly using $S^r$.

\thm{[Classes on fiber powers]\label{thm:intro-images}
For the pencil \eqref{eq:pencil} and all $j\ge1$,
\eqn{I_j(r)=I_1(r)=(H_0^{\otm r})^{\SO(W_0)}.}
Each class in this image is represented by a compatible system
of rational $K_0$-classes. We have $I_R(r)=I_1(r)$ for $r<52$.
For all $r$ we have
\eqn{I_R(r)=(H_0^{\otm r})^{\mathrm O(W_0)}}
unless the primitive determinant is algebraic for every smooth
complex quintic surface, in which case $I_R(r)=I_1(r)$ for all $r$.}

Theorem~\ref{thm:all-images} gives a criterion in even dimension.
For the quintic we compute the Lie algebra generated by the variations
at the Fermat point and their complex conjugates
(Lemma~\ref{lem:lie-quintic} and Corollary~\ref{cor:images-quintic}).
The equality with the special orthogonal invariants at first
order fails in every rational direction
(Example~\ref{eg:rational-direction}). For kernels after Betti
realization see Corollary~\ref{cor:rep-images}.

There is also a diagram for which algebraization detects
the determinant. Here we work in the ordinary category
obtained by identifying correspondences with the same
Betti realization. Every summand in tensor degree at most
$26$ descends individually. On two copies of
$\bigwedge^{26}W_0$ the generator of a cyclic group of order
five acts on the multiplicity space over $\QQ(\sqrt5)$ by
\eqn{\begin{pmatrix}0&-1\\1&(\sqrt5-1)/2\end{pmatrix}.}
Its trace precludes a rational form. By
Proposition~\ref{thm:middle-action}, this action descends in
the Betti quotient if and only if the primitive determinant
is algebraic for every smooth complex quintic surface.
Whether the action lifts to coherent kernels is a separate
question.

The determinant is the first invariant which distinguishes
$\SO(W_0)$ from $\mathrm O(W_0)$. It occurs on the $52$nd
power. We test its algebraicity by comparing algebraic and
formal $K$-classes, and also by bounding the degree of a
bundle representing a class at each finite order.

Let $\alpha$ be the cycle on $Y_0$ in \eqref{eq:alpha}, and let
$H$ be the exterior product of the $52$ hyperplane bundles. For
$m\ge0$ let $\mu_m$ be the least $d\ge0$ for which there is a quotient
bundle $F$ of $\sO_{Y_m}^{208}$ of rank $104$ with
\eqn{\det F\simeq H^{\otm d},\qquad
 \deg\bigl(\chern_{52}(F|_{Y_0})\cdot\alpha\bigr)\ne0.}

\thm{[The determinant]\label{thm:intro}\label{thm:intro-higher}\label{thm:introdegree}
On $Y$ there is an idempotent $P$ in rational $K$-correspondences
which on the special fiber cuts out \eqref{eq:orient}. For each $m$
the summand cut out by $P$ in rational localizing motives over $R_m$
is equivalent to the unit. In particular, for any quasi-compact
separated $R_m$-scheme $T$ there is an equivalence of spectra
\eq{\label{eq:introk}
 P K(Y_m\times_{R_m} T)_\QQ\simeq K(T)_\QQ .
}
The equivalences for $T=\Spec R_m$ may be taken compatibly as
an equivalence of towers. Put
\eqn{\rho_i:P K_i(Y)_\QQ\lra \pi_i\lim_m P K(Y_m)_\QQ .}
The following are equivalent.
\enmt{
\item The line \eqref{eq:orient} is algebraic for every smooth
complex quintic surface.
\item The comparison
\eq{\label{eq:continuity}
 \rho_0:P K_0(Y)_\QQ\lra
 \pi_0\left(\lim_m P K(Y_m)_\QQ\right)\simeq\QQ
}
is surjective.
\item $\rho_1$ is surjective.
\item The sequence $(\mu_m)$ is bounded.
}
The integers $\mu_m$ are finite, nondecreasing and at least
three. If the conditions fail, the image of $P K_1(Y)_\QQ$
in $P K_1(Y_m)_\QQ$ is countable for every $m$, and
$\log(m+1)\le C(1+\mu_m)^{104}$ for an absolute constant $C$.
For every $i\ge2$, regardless of these conditions,
the cokernel of $\rho_i$ has dimension $|\CC|$ over $\QQ$,
even after passage to the ordinary inverse limit of groups.}

Proposition~\ref{thm:formal} gives the trivialization over every
local Artin deformation of the Fermat surface as a quintic. Taking account
of $\lim^1$ in degree one, Theorem~\ref{thm:effect} identifies
the first two conditions. Triviality of $P U_R(Y)$ requires
in addition precisely the vanishing of the $53$rd exterior
power of the geometric generic primitive motive
(Corollary~\ref{cor:actual-quintic}). Proposition~\ref{thm:degree}
gives the degree criterion with an explicit estimate.
The quotient bundles need not be compatible. Boundedness of
$(\mu_m)$ remains open.

More generally let $A=\CC[[t_1,\ldots,t_d]]$, $d>0$,
and $L=eU_A(X)$ for $X/A$ smooth projective and $e$ an
idempotent in rational $K$-correspondences. Suppose $L_0$ is a sum of
$h>0$ units and a pairing $L\otm L\ra\unitobj$ is perfect
on its closed Hochschild realization. Surjectivity in degree zero
or one is equivalent to splitting off $h$ units over the base
(Proposition~\ref{thm:degree-one-quintic}). It suffices to test
the single first order $K_1$-class of
Corollary~\ref{cor:first-units}, with coefficients
algebraically independent over a countable field of
definition of $X,e$ (see also Corollary~\ref{cor:one-unit}).
For the converse, pairing two
pullbacks of a class on a curve reduces the calculation of
the boundary to $K_2$ of a field (Lemma~\ref{lem:curve-residue}).

Let $(A,\mathfrak m)$ be an excellent Henselian local ring
with residue field $k$ and put $A_m=A/\mathfrak m^{m+1}$.
For a flat projective $X/A$ with connected closed
fiber of dimension $n\ge1$ fix a very ample bundle $H$ and
write $X_m=X_{A_m}$.
For $0\le h\le m$ consider maps from $X_m$ to
$\operatorname{Gr}(n,2n)^2$ whose Segre--Pl\"ucker bundle
pulls back to $H^{\otm d}$ for $d$ above a fixed threshold.
Pullback of the first universal quotient gives a class on $X_h$.
Write $b(E_0)=\sum_i\dim_k H^i(E_0)$ for a perfect complex
over the residue field $k$.

\thm{[Uniform approximation]\label{thm:introimage}\label{thm:intro-dg}
Fix $h\ge0$.
\enmt{
\item\label{it:approx-classes} Suppose $k$ is infinite.
An element of $K_0(X_h)$ comes from $K_0(X)$ if and only
if, for arbitrarily large $m$, it is an integral combination
of the trivial line and the indicated classes with $d$ bounded
independently of $m$. The maps and coefficients may vary with $m$.
\item\label{it:approx-complexes} For arbitrary $k$, let $\cB$
be a smooth proper dg algebra over $A$. Fix $B\ge0$.
For all sufficiently large $m\ge h$, each
perfect module $E$ over $\cB\otm_A^{\mathbf L} A_m$ with
$b(E_0)\le B$ agrees over
$A_h$ with a perfect $\cB$-module. If the data come from a smooth
curve as in Theorem~\ref{thm:dg-approx}, then
$m+1>(h+1)\exp(C(1+B)^2)$ suffices after finite free local base
change.}}

Theorem~\ref{thm:generaldegree} allows arbitrary images and
coefficients. For finite residue fields use two fixed finite
\'etale extensions of coprime degrees (Corollary~\ref{cor:finitefield}).
For the completion of a polarized family over a smooth curve
one order with
$m+1>(h+1)\exp(C(1+d)^n)$ suffices for the rational image
(Proposition~\ref{thm:rate}). Putting the prescribed coefficients
on the graph of the curve confines $h$ to one factor of the
B\'ezout estimate (Lemma~\ref{lem:finiteflat}).

Both bounds permit strong Artin approximation with finitely
many systems of equations. In the first case the second
Grassmannian absorbs the determinant. In the second we use
\cite[Lemma~3.14]{tv07moduli} even when the cohomological
degrees vary. Theorem~\ref{thm:dg-approx} treats modules
perfect over the base, and Corollary~\ref{cor:det-size} gives
another determinant criterion. For classes one can allow any
number of bounded factors with $\Ext^1(F_i,F_j)=0$ for $i<j$
on the closed fiber (Proposition~\ref{thm:filtered-approx}).

On the Fermat fiber algebraicity in cohomology also follows
from the result on diagonal hypersurfaces in
\cite[Theorem~1.2]{oai26gale}. Our graph formula \eqref{eq:alpha}
uses the Chow identity in Lemma~\ref{lem:fermat}. The following
consequence of Proposition~\ref{thm:pair-support} excludes lifts
by complexes supported on such products of graphs.

\cor{[Obstruction from the support]\label{thm:intro-support}
Let $E$ be a perfect complex on $Y_0=S_0^{52}$ with
$\deg(\chern_{52}(E)\cdot\alpha)\ne0$.
Suppose its support has dimension at most $52$ and each
$52$-dimensional component is, up to permutation, a product of
$26$ integral surfaces in $S_0\times S_0$ dominant over both
factors. Then $E$ does not lift to $Y_1$ for the pencil
\eqref{eq:pencil}.}

The proof in Proposition~\ref{thm:pair-support} separates the
contributions of the different pairings before applying the
infinitesimal variation of Hodge structure. For the shifted
direct sum of graph sheaves in Proposition~\ref{prop:graph-rank},
the obstruction map for simultaneous deformations of the $52$
factors has rank $28$.

\subsection{Nilpotent restriction}
A cohomology class on a fiber power and a pair of mutually
inverse correspondences on that power give different lifting
problems. To lift the correspondences at each finite level we use
the relative localizing motives of Hoyois, Scherotzke and
Sibilla \cite{hss17traces} and the functorial form of rational
nilpotent comparison in \cite{lt19pullbacks}.

Let $A$ be a commutative noetherian $\QQ$-algebra of finite dimension and
$A'=A/I$ for a nilpotent ideal $I$. Consider the thick tensor
subcategory $\cG_A$ of rational localizing motives generated
by smooth projective $A$-schemes. We write $U_A(Z)$ for
the motive of $Z$ and $\unitobj_A=U_A(\Spec A)$ for the
tensor unit. For $M\in\cG_A$ write $M'$
for its restriction to $A'$ and $H_A(M)$ for its Hochschild
homology relative to $A$.

\thm{[Infinitesimal rigidity]\label{thm:introrelative}\label{thm:intro-nil}
For $M,N\in\cG_A$, suppose that
$C=H_A(M)^\vee\otm_A H_A(N)$ is $a$-connective on every
residue field. The fiber $F$ of
\eqn{\Map(M,N)\lra\Map(M',N')}
is $(a+1)$-connective, with
\eqn{\pi_{a+1}F=I\otm_A\pi_a C}
for the ordinary tensor product.
If both realizations are concentrated in degree zero on
every fiber, restriction is fully faithful on these objects
in the homotopy category.

Suppose $I^r=0$ with $r\ge2$. For $n\ge1$ let
$M=M_0\ra\cdots\ra M_n=N$ be a sequence of morphisms in
$\mathrm h\cG_A$ each vanishing over $A'$. The composite
vanishes if
\eqn{\lfloor n/r\rfloor+\lfloor(n-1)/r\rfloor\ge -a.}
In particular for $I^2=0$ and Hochschild fibers in $[l,u]$
the exponent $u-l+1$ suffices and is optimal.}

Theorems~\ref{thm:rigidity} and~\ref{thm:nil-composition}
use the relative character and the filtration of the cyclic
bar construction by total $I$-adic order. For sharpness and
the nonaffine dimension shift see Example~\ref{eg:unbounded-nil}
and Corollary~\ref{cor:global}. Already for the unit $\pi_1F=I$.
For $q:L^{\otm h}\ra\unitobj_A$, $h>0$, restriction induces
an equivalence on the spaces of trivializations
$x:\unitobj_A\simeq L$ equipped with a path $qx^{\otm h}\simeq1$
(Corollary~\ref{cor:orientation}). Proposition~\ref{thm:isometries}
computes the space of lifts of an isometry of nonsingular
symmetric forms.

Over a regular local $\QQ$-algebra $A$ with fraction field $K$,
the functor $\cG_A\ra\cG_{\ol K}$ detects weight intervals,
equivalences and tensor invertibility. If $A$ is excellent,
the objects becoming sums of units over $\ol K$ correspond
in the homotopy category to continuous finite-image rational representations
of $\pi_1^{\et}(\Spec A,\ol K)$ (Theorem~\ref{thm:generic}).

\subsection{The two maps in continuous \texorpdfstring{$K$}{K}-theory}
Let $K/\Qp$ be finite, with ring of integers $R$ and residue
field $k$, and let $X/R$ be smooth projective of relative
dimension $d$. Consider
\eqn{K_j(X)_\QQ\xra{\rho_j}
 \bigl(\pi_j\lim_n K(X\times_R R/p^n)\bigr)_\QQ
 \xra{\sigma_j} K_j(X_k)_\QQ.}
Antieau, Mathew, Morrow and Nikolaus
\cite[Theorems~D and~4.14]{ammn22square} give cohomological
criteria for lifting a closed class to continuous $K$-theory.
For $j=0$ the criterion is that the crystalline Chern
character belong to the corresponding Hodge filtration.
We ask which of the continuous lifts come from $X$.

We write $K^{\mathrm{cts}}_j(X)_\QQ$ for the middle group.
For $j>0$ put
\eqn{D_j=\bigoplus_{r\ge1}
 H^{2r-j-1}_{\mathrm{dR}}(X_K/K)/F^r,}
where $F$ is the Hodge filtration. A matrix cycle on a
finite affine cover is a rational cycle in the total
complex of the reduced bar chains of the general linear
groups on its intersections. In degree $j$ it consists
of bar chains of degree $j+a$ on the intersections of
$a+1$ opens, with bar boundaries and alternating restrictions
as in \eqref{eq:matrix-complex}.

\thm{[The image in continuous $K$-theory]\label{thm:intro-mixed}\label{thm:intro-periods}
\enmt{\item
For $j>0$ there is a natural isomorphism
\eqn{(\sigma_j,\omega_j):K^{\mathrm{cts}}_j(X)_\QQ
 \xra{\sim}K_j(X_k)_\QQ\oplus D_j.}
Fix a cover of $X$ by $d+1$ affine opens. A pair $(s,v)$
belongs to the algebraic image if and only if there is a
matrix cycle of degree $j$ and rank $2(j+d)+1$ on this cover
with reduction $s$ and Frobenius period $v$.
For $j\ge2$ one can take the cover and the matrices over
a fixed countable Henselian discrete valuation ring
$V\subset R$ with completion $R$ and a model of $X$.
\item
For $j\ge2$ the image of $\rho_j$ is countable. Assume
$X$ nonempty. For odd $j\ge3$ every nonempty fiber of
$\sigma_j$ meets $2^{\aleph_0}$ distinct cosets of
$\im\rho_j$. For even $j\ge2$ this holds if and only if
$X_K$ has nonzero odd de Rham cohomology. For $j=0,1$
it holds if $H^{3-j}(X_K,\sO_{X_K})\ne0$.}}

In particular this holds in degree zero for an abelian
threefold with good reduction. In degrees at least two
we show that specialization of an algebraic class along a
smooth parameter is constant in continuous $K$-theory on
each residue class modulo $p$. We reduce to a curve and
use Blanc's comparison with the topological Chern character
to prove a vanishing in negative cyclic homology. In the
two lowest degrees we work modulo the last Hodge layer of
each truncated de Rham complex. See
Proposition~\ref{prop:parameter}, Theorem~\ref{thm:mixed-image}
and Corollary~\ref{cor:mixed-fibers}.
For surfaces Proposition~\ref{thm:integral-surface} gives a finite
test for an integral $K_0$-class at a prescribed order.

Reduction means taking the primitive part of the reduced
cycle on the special fiber. To compute the period we evaluate
a universal filtered Chern character together with a
primitive of its image under $\Phi-q^r$, where $q=|k|$ and
$\Phi$ is crystalline $q$-Frobenius. In degrees $2r-j$
and $2r-j-1$ the Weil bounds make $\Phi-q^r$ invertible.
This separates the two coordinates without assuming
$K_j(X_k)_\QQ=0$. The same cycle must give both coordinates.
See Theorems~\ref{thm:period-coordinates}
and~\ref{thm:algebraic-periods}. For $j=0$ we use a fiber
product and allow the cover to vary
(Corollary~\ref{cor:period-zero}).

The distinction between the image and its closure occurs
already for $X=\Spec R$. If $K/\Qp$ is abelian, a single
cyclotomic number field supplies classes with dense rational
span by transfer for every $j=2n-1\ge3$. We compute the
elementary divisors of the lattice generated by the values
of $\operatorname{Li}_n(z)-p^{-n}\operatorname{Li}_n(z^p)$
at the roots of unity used in the proof
(Theorem~\ref{thm:cyclotomic-periods} and
Corollaries~\ref{cor:cyclotomic-index}
and~\ref{cor:abelian-density}).

For $K_2$ of a curve with geometrically connected fibers
the test reduces to tame symbols of rational functions
and an equality of logarithmic differentials modulo
exact forms. For a surface with geometrically connected
fibers one tests the reduction at the generic point and
applies the curve test twice on a smooth ample section,
after a finite unramified extension if necessary
(Propositions~\ref{thm:curve-symbol-test}
and~\ref{thm:surface-symbol-test}).

Two lifts of the same closed class differ by an element
of $\ker\sigma_j$. In degree two the obstruction to their
difference being algebraic lies in
\eqn{Q(X)=\ker\sigma_2/(\ker\sigma_2\cap\im\rho_2).}
A kernel $X\ra X'$ is a rational $K_0$-class on
$X\times_R X'$, acting by pullback, product and proper
pushforward. Fix an elliptic curve $E/R$. The identity
kernel of $\Spec R$ acts by zero on $Q(\Spec R)$, whereas
its exterior product with the diagonal of $E$ acts
as the identity on $Q(E)\ne0$.

\thm{[Correspondences on the obstruction group]\label{thm:intro-detect}
\label{thm:intro-one-curve}\label{thm:intro-projection}
\enmt{\item
For smooth projective $X,Y$ over $R$ and
$P\in K_0(X\times_R Y)_\QQ$, we have
\eqn{(P\boxtimes[\sO_{\Delta_E}])_*:
 Q(X\times_R E)\lra Q(Y\times_R E)\ \text{is zero}
 \quad\Longleftrightarrow\quad
 \chern(P_K)\sim_{\rm hom}0.}
\item
Suppose $X$ has geometrically connected fibers and $\ell\ne p$.
Then $Q(X)$ is a direct summand of $Q(C)$ by kernels for
some smooth projective curve $C/R$ with geometrically
connected fibers if and only if
\eqn{N^i H^{2i+1}_{\et}(X_{\ol K},\Ql(i))
      =H^{2i+1}_{\et}(X_{\ol K},\Ql(i))
            \qquad(0\le i<d),}
where $N^i$ denotes geometric coniveau at least $i$.
The same two kernels then give a splitting on
$\ker\sigma_2$ before taking the quotient.
\item
The standard conjecture D over $\CC$ is equivalent to the
following assertion for all sufficiently large $p$. With
$R=\ZZ_p$, for all smooth projective $X/R$ with geometrically
connected fibers there are projections on $Q(X)$,
induced by kernels, commuting with every kernel and equal to
the identity on curves, whose images are summands of finite
sums of $Q(C)$ for curves $C/R$ via kernels.}}

By Proposition~\ref{thm:ker-rr}, the relative
comparison of \cite[Proposition~4.10]{ammn22square} respects
the action of kernels, with the Todd factor on the source.
On $Q(X)$ we detect exactly the
action on odd cohomology. The term
$H^{\rm ev}(X_K)\otm H^1(E_K)$ supplies the other parity.
Thus one recovers all homological correspondences, with Tate
twists identified, by taking the indicated maps on $Q$.
See Theorem~\ref{thm:ker-detect} and Corollary~\ref{cor:hom-kernels}.

In (2) we may take a cubic threefold or a cubic fivefold
with good reduction. A quintic threefold fails the coniveau
condition since $H^{3,0}\ne0$. We use the algebraic intermediate
Jacobians
of \cite[Theorem~A]{acmv20distinguished} to construct
the curve. In the converse direction a kernel acting by
zero on the quotient has countable image on $\ker\sigma_2$,
so vanishes there by $\Qp$-linearity. For the proof see
Theorem~\ref{thm:one-curve}. Even when the coniveau condition
fails, Theorem~\ref{thm:largest-curve} computes the rank of
the largest direct summand obtained from curves and gives
a functorial description of it.

Marcolli and Tabuada \cite[Theorems~1.3 and~1.7]{mt14jacobians}
identify the part of periodic homology generated by curves
under a numerical comparison. Vial
\cite[Theorem~2]{vial13projectors} constructs Chow projectors
under a nondegeneracy hypothesis. For (3) put $W(X)=\ker\sigma_2$
and let $V$ be the part of odd de Rham cohomology generated
by curves. For kernels $u:C\ra X$, $v:X\ra C$ with $C$
varying among the curves we obtain by \eqref{eq:trace-ann}
\eqn{\left(\sum_{C,u} u_*W(C)\right)
 \cap\left(\bigcap_{C,v}\ker(v_*|_{W(X)})\right)
 \simeq V\cap V^\perp.}
The required natural projection exists for fixed $R$
precisely when this intersection vanishes for all $X$. Taking the exterior product of a cycle with the
degree-one projector of $E$ then tests numerical against
homological equivalence. See Theorems~\ref{thm:projection}
and~\ref{thm:standard-projection}.

For a single $X$ the projector onto a largest summand from
curves lifts to a convolution idempotent
in $K_0(X\times_R X)_\QQ$, even for a degenerate pairing.
It then splits the entire diagram \eqref{eq:mixed-arrows}
in every degree (Theorem~\ref{thm:kernel-maximal} and
Corollary~\ref{cor:kernel-tower}). Such lifts cannot in
general be chosen naturally, already for an elliptic curve
and the unit (Example~\ref{eg:kernel-natural}).

For the Dwork quintic the curve correspondences and the
arithmetic monodromy of the mirror are due to Pineda Montoya
\cite[Theorem~A]{pm26cylinder},
\cite[Theorem~A]{pm26dwork} and
\cite[Theorem~A and Lemma~8.2]{pm26mirror}. We obtain
the following application to the obstruction group.

\cor{\label{cor:intro-dwork}
Let $t\in\QQ\smallsetminus\{0,1\}$ and let $X/R$ be a smooth
projective model of the threefold $\sum x_i^5=5t\prod x_i$.
The ranks on $\ker\sigma_2$ of the largest summand from curves
and of its complement are $200[K:\Qp]$ and $3[K:\Qp]$.
The endomorphisms of the complement induced by kernels are
the rational scalars.}

See Corollary~\ref{cor:dwork-mirror}. We also give a proof
using point counts at $3$ for the ranks if $t\equiv2\bmod 3$,
and at $3$ and $7$ for the endomorphisms if also
$t\equiv2\bmod 7$ (Propositions~\ref{thm:dwork-mod-three}
and~\ref{thm:dwork-end}).

\subsection{Algebraization of classes and objects over a complex base}
Let $(A,\mathfrak m)$ be a complete noetherian local ring with
residue field $\CC$ and a fixed coefficient field. Put
$A_j=A/\mathfrak m^{j+1}$.
Let $X$ be smooth projective over $A$ with geometrically
connected fibers. Write $X_j=X_{A_j}$. Consider
\eq{\label{eq:intro-complete}
 K_0(X)_\QQ \lra \pi_0\lim_j K(X_j)_\QQ
 \lra \lim_j K_0(X_j)_\QQ .
}
The middle term uses the limit of spectra. The second arrow
is surjective by the Milnor sequence. Here we rationalize each
level before taking the limit. For a surface the image of
the first arrow is dense for the topology defined by the
finite restrictions, even with an idempotent kernel
(Corollary~\ref{cor:dense-surface}).

\thm{[Prescribed classes on surfaces]\label{thm:intro-surface}
Suppose $\dim A>0$ and $X/A$ has relative dimension two.
Let $e$ be a rational idempotent $K$-correspondence on $X$.
On the summand cut out by $e$ the first arrow in
\eqref{eq:intro-complete} is surjective if and only if
$e_0$ acts by zero on $\HHom_{-2}(X_0/\CC)=H^2(X_0,\sO)$.
Otherwise even the cokernel of the composite on this summand
has dimension $|\CC|$ over $\QQ$. For $e=1$ the criterion is
$p_g(X_0)=0$.}

For sufficiency we correct a lift by two line bundles,
including the homotopies (Theorem~\ref{thm:surface}).
For necessity, \cite[Appendix~B]{bek14deformation} treats
constant families of even-dimensional varieties over $\QQ$
with a top form, extended to $\CC[[t]]$. For constant complex
families over this ring and $e=1$,
\cite[Theorem~1]{hex26forms} gives the continuum dimension
for a nonzero form of any degree at least two. For $e=1$,
Theorem~\ref{thm:large-towers} uses any nonzero $p$-form
on $X_0$ with $p\ge2$, even or odd. For a general projector
we require the endomorphism of $H^0(X_0,\Omega^p)$ induced
by the transposed kernel in \eqref{eq:form-test} to be nonzero.
The classes are sums of differences of sections at each
order. The lower bound applies to every perfect representative
of every nonzero integral multiple.

Proposition~\ref{thm:formal-cover} gives a criterion for reducing
the prescribed class to its closed restriction. For targets
with Hochschild homology in degrees $\ge-1$, surjectivity
from surfaces in degree $-1$ suffices
(Corollary~\ref{cor:surface-source}).

For systems of objects we keep the coherent identifications
between successive restrictions. Write
$\widehat{\cG}_A=\lim_j\cG_{A_j}$ and let $\mathcal D_T$ be
the category of circle-equivariant modules over $\HHom(T/\QQ)$
which are perfect after forgetting the action.

\thm{[Reconstruction]\label{thm:intro-reconstruction}\label{thm:intro-elliptic}
Closed restriction and absolute Hochschild homology give a
fully faithful symmetric monoidal functor
\eqn{\widehat{\cG}_A\lra
 \cG_\CC\times_{\mathcal D_\CC}\lim_j\mathcal D_{A_j}.}
It is an equivalence on the full subcategories with closed
motive in $\operatorname{thick}(P)$ whenever $\End(P)$ is
connective and $H_\CC(P)$ is supported in two consecutive
degrees. Every formal system whose closed Hochschild realization
is supported in two consecutive degrees is equivalent to a
constant system.

Fix an elliptic curve $E_\lambda$ over $\CC$ in Legendre form.
In either category each object with a specified identification
of its closed motive with $U_\CC(E_\lambda)$ is represented,
respecting the identification, by $U_A(E_{\lambda+s})$ for
a unique $s\in\mathfrak m$.}

For reconstruction we prove relative Tate vanishing and lift
a filtration (Theorem~\ref{thm:reconstruction}). When the
internal Hochschild complex is $(-2)$-connective, a surjective
tangent map allows us to vary a term of the filtration to
kill the obstruction in degree $-1$ (Proposition~\ref{thm:vary-source}
and Corollary~\ref{cor:vary-filtration}). For an elliptic
curve the obstruction space is a line, and the determinant
of the identity correspondence detects the variation
(Theorem~\ref{thm:elliptic-existence}).

\thm{[Algebraization in a bounded range]\label{thm:intro-effectivity}\label{thm:intro-four}
Let $X\in\widehat{\cG}_A$. Suppose $X_0$ is a successive
extension of sums of $\unitobj_\CC[i]$ for $i=a,a+1,a+2$
in increasing order. The system comes from $\cG_A$.
Suppose $A$ is regular and $X_0$ is a successive extension
of sums of $\unitobj_\CC[i]$ for $i\in\{0,1,q+2,q+3\}$,
$q\ge0$, in increasing order. Then $X$ comes from $\cG_A$
if and only if it comes from the thick subcategory generated
by $\unitobj_A$. In the presentation \eqref{eq:two-pairs}
this holds precisely when, for each entry in degree $p\ge1$,
its projected trace less its constant term is a finite sum
of $df_1\wedge\cdots\wedge df_p$ with $f_i\in A$ in
continuous absolute forms. For $q=0$ it suffices to test
the degree two block $\beta$ of \eqref{eq:block}.

For arbitrary $A$ with $\dim A>0$ there are $|\CC|$ pairwise inequivalent
systems with closed motive $\unitobj_\CC\oplus\unitobj_\CC[3]$
which do not come from $\cG_A$, although each finite order
separately comes from $\cG_A$. If $\dim A>0$ and $E/\QQ$
is an elliptic curve, there are also systems outside the
essential image with closed motive $U_\CC(E_\CC^2)$.}

Theorems~\ref{thm:low-width} and~\ref{thm:noneffective}
give the bound and counterexamples. The latter use contraction
ranks in minimal presentations (Lemma~\ref{lem:matrix-order}).
For four consecutive shifts Proposition~\ref{thm:width-three}
gives the obstruction within the subcategory generated by
the unit. For necessity in the full category we use the
circle action and descend the equations on a finite range
of forms to a smooth algebra (Theorem~\ref{thm:four}).
The same conditions are necessary on each such subquotient
of a longer minimal filtration.

For regular $A$ the equivalence \eqref{eq:unit-formal}
identifies completion on the thick subcategory generated by
the unit with scalar extension along
\eqn{K(A)_\QQ\lra\lim_j K(A_j)_\QQ.}
The cofiber is $2$-connective, so Theorem~\ref{thm:intro-lifts}
applies with $d=2$. The map also induces an isomorphism on
$\pi_1$. For five consecutive shifts Proposition~\ref{prop:one-more}
then shows that the existence of a section suffices for
a lift in the thick subcategory. Proposition~\ref{thm:five}
expresses this condition in terms of the product of two
attaching maps and a null homotopy modulo changes of
presentation. For two pairs of shifts Theorem~\ref{thm:four}
also tests algebraizations in the full category, where the
given algebraic object need not be built from the unit.

Even when the formal object splits, its algebraizations
need not be unique. We distinguish an algebraization $X$
from a pair $(X,\phi)$ with a specified equivalence
$\phi:cX\simeq Y$.
Suppose $\dim A>0$, $m>0$ and put
\eq{\label{thm:intro-many-lifts}
 Y_d=\unitobj^m\oplus\unitobj^m[-d-1].}
We consider algebraizations in $\operatorname{thick}(\unitobj_A)$.
For $d=1$ and regular $A$ there is one algebraization of $Y_d$
up to equivalence, but $|\CC|$ inequivalent pairs $(X,\phi)$.
For $d\ge2$ there are $|\CC|$ inequivalent algebraizations
of $Y_d$, which for $m=1$ may be taken indecomposable.
To each pair of rational $m$ by $m$ matrices we can assign
such an algebraization, with equivalent objects precisely
for simultaneously similar pairs. The assignment preserves
and reflects indecomposability, also for singular $A$.

Proposition~\ref{thm:two-fiber-lifts} computes the lift space
for two weights under an exact linear functor. For a split
target the components with a specified equivalence form an
extension of matrices over the kernel in degree $d$ by
matrices over the cokernel in degree $d+1$. For a nonsplit
target the automorphisms of the two end terms can identify
some of the latter classes. In
\cite[Construction~7.4 and Theorem~15.1]{hex26cofibers}
a symbol vanishing at every finite order prevents the lift
of a closed cycle class. We use independent such symbols
as attaching maps to distinguish lifts of the same object.
The symbols have a common factor of degree one. Killing
this factor by derived scalar extension splits the fibers.
For the resulting ring spectrum $S$ we show that
$\Spec\pi_0 S$ is connected. A single rational point then
detects vanishing of retracts of these fibers even when
$K(A)_\QQ$ has negative homotopy groups
(Lemma~\ref{lem:odd-factor}). We can thus check
indecomposability at the generic point of a single arc
through the closed point of $\Spec A$.
Theorem~\ref{thm:split-algebraizations} and
Corollary~\ref{cor:matrix-pairs} also describe the morphisms
for the matrix pairs modulo a square-zero ideal when $A$
is regular or $d\ge\dim A$.

Finally let a finite group act coherently on a formal object $X$.
In the range of five consecutive shifts, algebraizability
in the thick subcategory generated by the unit implies
equivariant algebraizability there. For two pairs of consecutive
shifts, however far apart, it suffices that the underlying
object come from $\cG_A$ (Corollary~\ref{cor:equivariant-motives}).

In \S\ref{sec:pro-descent} we construct the tower of lifts
and prove the bounds for diagrams. We compute mapping spectra
under nilpotent restriction in \S\ref{sec:rigid}.
We apply this calculation to the quintic determinant in
\S\ref{sec:quintic}, study approximation of classes and
perfect complexes in \S\ref{sec:generaldegree}, and use the
approximation in \S\ref{sec:dg} to study first order obstructions
on fiber powers (\S\ref{sec:obstructions}).
In \S\ref{sec:prescribed} we treat prescribed formal classes
over a complex base, including the higher groups in
\S\ref{sec:higher}. In \S\ref{sec:mixed} we study the
algebraic image in continuous $K$-theory and in
\S\ref{sec:period-kernels} the action of correspondences.
We reconstruct formal motives in \S\ref{sec:existence}.
In \S\ref{sec:noneffective} we first detect the failure of
algebraization for one object and then reduce the problem for
diagrams to this case. The sharp bounds for perfect modules
and the criteria for motives are proved in
\S\S\ref{sec:motivic-diagrams}--\ref{sec:relative-systems}.
We conclude with the bounds for geometric vertices and the
examples with a single arrow in \S\ref{sec:curve-diagrams}.

\section{Descent along an adjunction}\label{sec:pro-descent}

\subsection{Coalgebras and the Adams tower}
Let $F:\cC\rightleftarrows\cD:G$ be an adjunction of
$\infty$-categories with $F$ left adjoint. Write $T=FG$,
$\cE=\operatorname{Coalg}_T(\cD)$ and
$H:\cC\ra\cE$ for the comparison functor. Thus $H(Y)$
has underlying object $FY$ and coaction $F\eta_Y$, where
$\eta$ is the unit. Denote the forgetful functor by $U$.
We enlarge universes so that the categories to which we apply
$\operatorname{Pro}$ are small. Write $c$ for the constant
embedding and $F_*$ for the functor on pro-objects induced by $F$.
For mapping spaces we use $\operatorname{map}$, reserving
$\Map$ for mapping spectra in stable categories.

\thm{[Descent in the pro-category]\label{thm:pro-descent}
Suppose $\cC,\cD$ admit finite limits and $F$ preserves them.
Let $\cB\subset\cC$ be the full subcategory generated by
$G(\cD)$ under finite limits and retracts existing in $\cC$.
Then $F_*:\operatorname{Pro}(\cB)\ra\operatorname{Pro}(\cD)$
is comonadic, and we have a cartesian square
\eq{\label{eq:pro-descent}
 \xymatrix{
 \cE\ar[r]^-{P}\ar[d]_{U}&
 \operatorname{Pro}(\cB)\ar[d]^{F_*}\\
 \cD\ar[r]^-{c}&\operatorname{Pro}(\cD).
 }}
The inclusion $\operatorname{Pro}(\cB)\hra\operatorname{Pro}(\cC)$
has a left adjoint $L$ which inverts precisely the maps
inverted by $F_*$. In particular $PH(Y)\simeq L(cY)$.}

\pf{The pro mapping formula
\eqn{\operatorname{map}(\{A_i\},\{B_j\})\simeq
 \lim_j\colim_i\operatorname{map}(A_i,B_j)}
gives $F_*\dashv G_*$ with $G_*$ taking values in
$\operatorname{Pro}(\cB)$. Let $u:Q\ra Q'$ in
$\operatorname{Pro}(\cB)$ be inverted by $F_*$. For $D\in\cD$
we have a commutative square of spaces
\eqn{\xymatrix{
 \operatorname{map}(Q',cGD)\ar[r]^-{u^*}\ar[d]_{\sim}&
 \operatorname{map}(Q,cGD)\ar[d]^{\sim}\\
 \operatorname{map}(F_*Q',cD)\ar[r]^-{(F_*u)^*}&
 \operatorname{map}(F_*Q,cD).
 }}
The lower arrow is an equivalence. The objects $B$ for which
$\operatorname{map}(u,cB)$ is an equivalence are closed under
finite limits and retracts, since $c$ preserves finite limits.
They therefore include $\cB$. Taking limits over the terms
of any pro-object of $\cB$ gives the conservativity of $F_*$.

For a small finitely complete $\cA$ we have
\eqn{\operatorname{Pro}(\cA)^{\op}\simeq
 \Fun^{\mathrm{lex}}(\cA,\cS),\qquad
 Q\mpt\operatorname{map}(Q,c(-)),}
where $\cS$ denotes spaces and the functors preserve finite
limits \cite[Proposition~5.3.2.9 and Corollary~5.3.5.4]{htt}.
These pro-categories admit small limits by the dual of
\cite[Theorem~5.5.1.1]{htt}. Since $F|_{\cB}$ preserves
finite limits, restriction along it takes left exact functors
to left exact functors. Denote the resulting functor on
pro-objects by $F_!$. For $R\in\operatorname{Pro}(\cD)$,
\aln{\operatorname{map}(F_!R,\{B_j\})
 &\simeq\lim_j\operatorname{map}(F_!R,cB_j)\\
 &\simeq\lim_j\operatorname{map}(R,cFB_j)
 \simeq\operatorname{map}(R,F_*\{B_j\}).}
Thus $F_!\dashv F_*$ and $F_*$ preserves limits. The dual
Barr--Beck theorem \cite[Theorem~4.7.3.5]{ha} gives
\eqn{\operatorname{Pro}(\cB)\simeq
 \operatorname{Coalg}_{T_*}(\operatorname{Pro}(\cD)).}
For every $a\ge0$ we have
\eqn{T_*^a cD\simeq cT^aD,\qquad
 \operatorname{map}(cD',T_*^a cD)
 \simeq\operatorname{map}_{\cD}(D',T^aD).}
For instance, for the comultiplication $\delta$ we obtain
\eqn{\xymatrix{
 cTD\ar[r]^-{c\delta_D}\ar[d]_{\sim}&cT^2D\ar[d]^{\sim}\\
 T_*cD\ar[r]^-{\delta_{*,cD}}&T_*^2cD .
 }}
The same holds for all composites of the counit and
comultiplication, since $(-)_*$ is functorial on functors
and natural transformations. Thus the full subcategory of
constants is stable under $T_*$, with restricted comonad $T$.
Taking coalgebras in this full subcategory gives
\eqref{eq:pro-descent}.
In particular $P$ is fully faithful. Naturality of the unit
identifies $PH(B)$ with $cB$ for $B\in\cB$.

Likewise restriction along $\cB\hra\cC$ gives $L$.
For $Q\in\operatorname{Pro}(\cC)$ the unit induces
\eqn{\operatorname{map}(F_*LQ,cD)\simeq
 \operatorname{map}(LQ,cGD)\xra{\sim}
 \operatorname{map}(Q,cGD)\simeq\operatorname{map}(F_*Q,cD).}
Thus $F_*Q\ra F_*LQ$ is an equivalence. Conservativity on
$\operatorname{Pro}(\cB)$ proves the assertion on maps.

For $Y\in\cC$ and $B\in\cB$ consider the natural map
\aln{\operatorname{map}(L(cY),cB)
 &\simeq\operatorname{map}_{\cC}(Y,B)\\
 &\xra{H}\operatorname{map}_{\cE}(HY,HB)
 \simeq\operatorname{map}(PH(Y),cB).}
For $B=GD$, $HGD$ is cofree. The two adjunctions give
\eqn{\xymatrix@C=36pt{
 \operatorname{map}_{\cC}(Y,GD)\ar[r]^-H\ar[d]_{\sim}&
 \operatorname{map}_{\cE}(HY,HGD)\ar[d]^{\sim}\\
 \operatorname{map}_{\cD}(FY,D)\ar@{=}[r]&
 \operatorname{map}_{\cD}(FY,D) .
 }}
Since $T$ preserves finite limits, $U$ creates them and $H$
preserves them. The arrow is therefore an equivalence for
all $B\in\cB$ by finite limits and retracts. Varying $B$ gives
$PH(Y)\simeq L(cY)$. Together with Proposition~\ref{prop:adams-pro}
this proves Theorem~\ref{thm:intro-pro}.}

\noindent\textbf{The Adams tower.}
Assume henceforth that $\cC,\cD$ are stable. Then $\cB$ is
the thick subcategory generated by $G(\cD)$, since the
generators are closed under shifting. Write
\eqn{I=\operatorname{fib}(\id_{\cC}\xra{\eta}GF),\qquad
 A_mY=\operatorname{cofib}(I^{m+1}Y\lra Y)\quad(m\ge0),}
where the map is the composite of the successive fiber
inclusions $I(I^iY)\ra I^iY$. We call $Y$ complete for
this tower if $\lim_m A_mY$ exists and $Y\ra\lim_m A_mY$
is an equivalence.

\prop{\label{prop:adams-pro}
For $Y\in\cC$ we have $PH(Y)\simeq\{A_mY\}_m$.
Every object $Z$ of $\cE$ admits a sequential presentation
$PZ\simeq\{B_m\}_m$ with $B_m\in\cB$. For any such presentation
\eq{\label{eq:adams-maps}
 \Map_{\cE}(HY,Z)\simeq\lim_m\Map_{\cC}(Y,B_m).
}
The comparison is fully faithful on complete objects.
A coalgebra $Z$ comes from a complete object if and only if
$\lim_m B_m$ exists in $\cC$ and $F$ preserves this limit.}

\pf{For $m\ge1$ we have the commutative diagram of fiber
sequences
\eqn{\xymatrix{
 I^{m+1}Y\ar[r]\ar[d]&Y\ar[r]\ar@{=}[d]&A_mY\ar[d]\\
 I^mY\ar[r]&Y\ar[r]&A_{m-1}Y .
 }}
Hence $\operatorname{fib}(A_mY\ra A_{m-1}Y)\simeq GF I^mY$.
Since $A_0Y=GFY$, induction gives $A_mY\in\cB$.

The identity $\varepsilon_{FV}F\eta_V=\id_{FV}$ makes
$FI V\ra FV$ null. Taking $V=I^mY$, we obtain
\eqn{\Map(\{FI^{m+1}Y\}_m,cD)
 \simeq\colim_m\Map_{\cD}(FI^{m+1}Y,D)\simeq0}
for every $D\in\cD$, since the transition maps are null.
Thus $\{FI^{m+1}Y\}_m=0$ in $\operatorname{Pro}(\cD)$.
The cone $cY\ra\{A_mY\}_m$ is inverted by $F_*$, so
Theorem~\ref{thm:pro-descent} gives $PH(Y)\simeq\{A_mY\}_m$.

Let $R$ denote the cofree right adjoint of $U$. By
\eqref{eq:pro-descent} we have
\eqn{PH|_{\cB}\simeq c,\qquad HG\simeq R,\qquad
 \Map_{\cB}(B,B')\simeq\Map_{\cE}(HB,HB').}
Here $U$ is exact and $\cE$ is stable, since
$U$ creates finite limits and colimits by the duals of
\cite[Corollaries~4.2.3.2, 4.2.3.3
and~4.2.3.5]{ha}. We use the full monoidal subcategory
on the powers of $T$ including the identity. They are all
exact, and this restriction leaves the coaction data unchanged.
Put $I_U=\operatorname{fib}(\id_{\cE}\ra RU)$ and
$Z_m=\operatorname{cofib}(I_U^{m+1}Z\ra Z)$. We have
\eqn{Z_0=RUZ,\qquad
 \operatorname{fib}(Z_m\ra Z_{m-1})\simeq RU I_U^mZ
 \quad(m\ge1).}
The essential image of $H|_{\cB}$ is stable and contains
$R(\cD)$. Induction places each $Z_m$ in that image, so by
full faithfulness the tower lifts to a tower $(B_m)$ in $\cB$.
Applying $P$ to the cone, we obtain
\aln{
 PZ&\lra\lim_m PZ_m\simeq\lim_m cB_m=\{B_m\}_m,\\
 F_*PZ\simeq cUZ&\lra\lim_m cUZ_m=\{UZ_m\}_m.}
The second arrow is the image of the first under $F_*$.
It is an equivalence by the preceding argument for $U\dashv R$.
Now use conservativity of $F_*$.

By the two fully faithful embeddings and the adjunction for
$L$ we obtain
\aln{\Map_{\cE}(HY,Z)
 &\simeq\Map_{\operatorname{Pro}(\cB)}(L(cY),PZ)\\
 &\simeq\Map_{\operatorname{Pro}(\cC)}(cY,PZ)
 \simeq\lim_m\Map_{\cC}(Y,B_m).}
This proves \eqref{eq:adams-maps}. For a complete $Y'$ the
last term with $Z=HY'$ is $\Map_{\cC}(Y,Y')$.

If $Z=HY'$ with $Y'$ complete, the unit $cY'\ra PZ$ induces
\aln{\Map_{\cC}(X,Y')&\simeq\Map(cX,PZ)
                       \simeq\lim_m\Map_{\cC}(X,B_m),\\
 \Map_{\cD}(D,FY')&\simeq\Map(cD,F_*PZ)
                       \simeq\lim_m\Map_{\cD}(D,FB_m).}
Here we used completeness for the first line and
$F_*PZ\simeq cFY'$ for the second. Thus the cone is limiting
and remains so after applying $F$. Conversely, let $B=\lim_m B_m$
and suppose $F$ preserves this limit. The cone factors as
\eqn{cB\lra L(cB)\xra{v}PZ,\qquad
 FB\xra{\sim}\lim_m FB_m\simeq UZ.}
Since $F_*PZ\simeq cUZ$, the second equivalence identifies
the image of the cone under $F_*$ with an equivalence.
The unit is inverted by $F_*$, whence $v$ is an equivalence.
Thus $HB\simeq Z$, and the cone identifies with the unit
$cB\ra\{A_mB\}_m$. Hence $B$ is complete.}

\subsection{Nilpotence on diagrams}\label{sec:nil-diagrams}
Let $e_F(Y)$ be the least $n\ge0$ such that $I^nY\ra Y$
is null, with value $\infty$ if there is no such $n$.
In the case of tensoring with an algebra this is the
nilpotence exponent of \cite[Definition~2.28]{mathew18nil}.
We have
\eq{\label{eq:finite-exponent}
 e_F(Y)<\infty\quad\Longleftrightarrow\quad Y\in\cB .
}
Indeed nullity makes $Y$ a retract of $A_{n-1}Y$ for
$n>0$. Conversely if $Y\in\cB$, the unit
$cY\ra\{A_mY\}$ is an equivalence. Its inverse in the
homotopy category is represented by a map $A_mY\ra Y$
for some $m$, splitting $Y\ra A_mY$.

Let $J$ be a nonempty small $\infty$-category. We work either
with all stable categories or with those having rational
mapping spectra. Write $E=\mathbb S$ or $H\QQ$, respectively,
and $k=\pi_0E$. Put
\eqn{\cP=\Fun(J^{\op},\MMod_E),\qquad
 y:J\lra\cP,\qquad y(j)(i)=E\otm\Sigma^\infty_+
                    \operatorname{map}_J(i,j).}
On diagrams with values in $\cP$ let $V$ denote restriction
to the discrete set of vertices and $L_0$ its left adjoint.
Thus
\eqn{(L_0VX)(j)=\coprod_i
       \operatorname{map}_J(i,j)\otm X(i),}
where the tensor with a space is the colimit of a constant
diagram. Put $W=\operatorname{cofib}(L_0V\ra\id)$.
Define
\eq{\label{eq:yoneda-length}
 \ell_E(J)=\min\{r\ge1:y\lra W^r y\text{ is null}\},
}
using successive maps to the cofiber and taking the empty
minimum to be $\infty$. The number is independent of the
choice of vertices by the next theorem.

\thm{[Nilpotence on diagrams]\label{thm:diagram-exponent}
The number $\ell_E(J)$ is the least $r$ for which every
composite of $r$ maps of $J$-diagrams, each zero at every
vertex in the homotopy category, vanishes in the homotopy
category of diagrams, for every stable target as above.

Let $F^J$ denote the pointwise left adjoint. For $n\ge1$,
\eq{\label{eq:uniform-exponent}
 \sup\{e_{F^J}(Y): e_F(Y_j)\le n\ \text{for all }j\}
       =n\ell_E(J),
}
where we take all stable adjunctions with source as above.
The supremum is attained, also when infinite, by extension
of scalars along $E[t]\ra E$, $t\mpt0$, on presheaves on $J$.
If $\ell_E(J)$ is finite, the thick subcategory generated
by $G^J(\Fun(J,\cD))$ consists precisely of the diagrams with
uniformly bounded vertex exponents.}

\pf{We use the factorization associated to a projective class
as in \cite[Theorem~3.5]{christensen98ideals}, applied to
evaluation at the vertices. In a presentable stable target
write $q_X:X\ra WX$ for the cofiber map. Applying $[-,X']$
to the defining triangle gives an exact sequence
\eqn{[WX,X']\xra{q_X^*}[X,X']\xra{V}
 \prod_{i\in J_0}[X_i,X'_i],}
where $J_0$ is the set of vertices. Thus $Vf=0$ if and
only if $f$ factors through $q_X$ in the homotopy category.
In particular $Vq_X=0$. If $f_a:X_{a-1}\ra X_a$ vanish
at the vertices, we obtain inductively a commutative diagram
in the homotopy category
\eqn{\xymatrix{
 X_0\ar[r]^-{q_{X_0}}\ar@{=}[d]&
 WX_0\ar[r]\ar[d]&\cdots\ar[r]&W^rX_0\ar[d]\\
 X_0\ar[r]^-{f_1}& X_1\ar[r]&\cdots\ar[r]^-{f_r}&X_r .
 }}
Indeed, given $h_a:W^aX_0\ra X_a$, we have $V(f_{a+1}h_a)=0$.
Thus $f_{a+1}h_a=h_{a+1}q_{W^aX_0}$ for some
$h_{a+1}:W^{a+1}X_0\ra X_{a+1}$, starting with $h_0=\id$.

For a general target $\cA$ use the fully faithful exact
embedding $\cA\hra\Ind(\cA)$ after enlarging universes.
By \cite[Theorem~5.1.5.6]{htt} and
\cite[Corollary~1.4.4.5]{ha}, restriction gives
\eqn{y^*:\Fun^L(\cP,\Ind(\cA))\xra{\sim}\Fun(J,\Ind(\cA)),}
where $\Fun^L$ denotes colimit preserving functors.
Indeed stabilization of presheaves is computed objectwise.
In the rational case the extension factors through
rationalization since every positive integer acts invertibly
on $\Ind(\cA)$. For the extension $\overline X$ of $X$, we get
\eqn{\overline X\circ L_0Vy\simeq L_0VX,\qquad
 \overline X\circ W^ry\simeq W^rX,}
compatibly with the maps from $X$. Thus nullity for $y$
implies nullity for $X$. Taking $X=y$ proves minimality.

Write $l=\ell_E(J)$ and $\iota_n:I^n\ra\id$ for the
successive fiber inclusions. If $l$ is finite, the
interchange law for natural transformations gives
\eqn{\iota_{nl,Y}:
 I^{nl}Y\xra{I^{(l-1)n}(\iota_{n,Y})}I^{(l-1)n}Y
 \lra\cdots\lra I^nY\xra{\iota_{n,Y}}Y.}
Indeed both orders compute the same horizontal power of
$I\ra\id$. At vertex $j$ the $l$ factors are
$I^{an}(\iota_{n,Y_j})$ for $a=l-1,\ldots,0$, all null.
This proves the upper bound and, by
\eqref{eq:finite-exponent}, the last assertion, since
evaluation preserves the tower.

For the reverse inequality take $E[t]=E\otm\Sigma^\infty_+\NN$
for the additive monoid $\NN=\{0,1,\ldots\}$. A module is an $E$-module
with an endomorphism $t$, since the associative algebra is
free on one generator in degree zero. The sequence
\eqn{E[t]\xra{t}E[t]\lra E}
is a cofiber sequence of bimodules. Indeed multiplication
shifts the summands indexed by $\NN$, and the augmentation
projects to the constant summand. The null homotopy is
bimodule linear, using the pointed monoid with $t$ acting
by the absorbing element on the quotient. Tensoring with
a module identifies $I\ra\id$ with multiplication by $t$.

In $\Fun(J,\cP)$ put $D_a=W^{a-1}y$ for $1\le a\le l$,
using all positive integers if $l=\infty$. On
$D=\bigoplus_{a=1}^l D_a^{\oplus n}$ denote the inclusion
of copy $b$ of $D_a$ by $j_{a,b}$. Define $t$ by
\eqn{t j_{a,b}=\cs{
 j_{a,b+1}& b<n,\\
 j_{a+1,1}q_{D_a}& b=n,\ a<l,\\
 0& b=n,\ a=l.}}
This gives a diagram of
$E[t]$-modules in presheaves. At each vertex $j$ choose
null homotopies of the $q_{D_a}(j)$. By freeness they give
an equivalence of $E[t]$-modules
\eqn{D(j)\simeq\bigoplus_{a=1}^l
 D_a(j)\otm_E E[t]/(t^n),}
where the quotient is formed from the pointed monoid with
$t^n=0$. Thus $t^n$ is null as a module map at $j$.
On the other hand, for every finite $1\le a\le l$ the
composite
\eqn{y\xra{j_{1,1}} D\xra{t^{an-1}}D
 \xra{\operatorname{pr}_{a,n}}D_a=W^{a-1}y}
is nonzero by the minimality of $l$.
This proves \eqref{eq:uniform-exponent}.}

\subsection{Connectivity of the spectrum of maps}
Write $\cM=\Fun(J^{\op}\times J,\MMod_E)$ and view $y$ as
an object of $\cM$. For a bimodule $M$ on the homotopy
category $hJ$ with values in ordinary $k$-modules put
\eq{\label{eq:connectivity-dimension}
 H^q(J,M)=\pi_{-q}\Map_{\cM}(y,HM),\qquad
 c_E(J)=\sup\{q\ge0:H^q(J,M)\ne0\text{ for some }M\}.
}
Here $HM$ is the corresponding discrete diagram. For instance
$y\ra H\pi_0 y$ gives a nonzero class in degree zero since
$J$ is nonempty.

\thm{[Loss of connectivity]\label{thm:connectivity-dimension}
For $c\ge0$ the inequality $c_E(J)\le c$ is equivalent to
the following assertion for all stable targets $\cA$ as in
Theorem~\ref{thm:diagram-exponent}. If $X,Y:J\ra\cA$ and
$\Map_{\cA}(X_i,Y_j)$ is $b$-connective for all $i,j$, then
$\Map_{\Fun(J,\cA)}(X,Y)$ is $(b-c)$-connective.
Moreover $\ell_E(J)\le 1+c_E(J)$.}

\pf{Let $R_X$ be the right adjoint of the colimit preserving
extension $\cP\ra\Ind(\cA)$ of $X$. It exists by the adjoint
functor theorem \cite[Corollary~5.5.2.9]{htt}. Evaluation on
representables gives
\eqn{(R_XY_j)(i)\simeq\Map_{\cA}(X_i,Y_j),\qquad
 \Map_{\Fun(J,\cA)}(X,Y)\simeq\Map_{\cM}(y,R_XY).}
Conversely every $D\in\cM$ occurs on the right by taking
$\cA=\cP$, $X=y$ and $Y=D$.

Suppose $c_E(J)\le c$. For every objectwise $b$-connective
$D$ we have
\eq{\label{eq:diagonal-postnikov}
 \Map_{\cM}(y,D)\in\mathrm{Sp}_{\ge b-c}.
}
Indeed each $\pi_t D$ is a bimodule on $hJ$. For $HM$ the
claim with $b=0$ follows from \eqref{eq:connectivity-dimension}.
Put $M_t=\Map_{\cM}(y,\tau_{\le t}D)$. For $t\ge b$ we have
\eqn{M_{b-1}=0,\qquad
 \operatorname{fib}(M_t\ra M_{t-1})\simeq
 \Map_{\cM}(y,H\pi_tD)[t]\in\mathrm{Sp}_{\ge t-c}.}
Thus $M_t$ is $(b-c)$-connective and $\pi_sM_t$ stabilizes
for every $s$. By objectwise Postnikov completeness we get
\eqn{0\ra\lim\nolimits_t^1\pi_{s+1}M_t\ra
 \pi_s\Map_{\cM}(y,D)\ra\lim_t\pi_s M_t\ra0.}
The left term vanishes, proving \eqref{eq:diagonal-postnikov}.
For the converse take $D=HM$.

The counit $L_0VD\ra D$ splits at each vertex. Hence
\eqn{(WD)(j)\simeq
 \operatorname{fib}\bigl((L_0VD)(j)\ra D(j)\bigr)[1].}
The fiber is a retract of $(L_0VD)(j)$, which has the same
lower connectivity bound as $D$. Thus $W^{c+1}y$ is objectwise
$(c+1)$-connective. By \eqref{eq:diagonal-postnikov} every
map $y\ra W^{c+1}y$ is null.}

\noindent\textbf{Ordinary indexing categories.}
For a nonempty small ordinary category $J$ let
\eqn{\Delta_k(i,j)=k[\Hom_J(i,j)],\qquad
 d_k(J)=\operatorname{pd}_{\Fun(J^{\op}\times J,\MMod_k^{\mathrm{disc}})}
                  \Delta_k .}
Here the projective dimension is in the abelian category
of bimodules with values in ordinary $k$-modules. This is
the Hochschild--Mitchell dimension over $k$ in the terminology
of rings with several objects \cite{mitchell72rings}.

\prop{[The diagonal bimodule]\label{thm:diagonal-dimension}
For $E=\mathbb S,H\QQ$ and $k=\pi_0 E$ we have
\eq{\label{eq:diagonal-dimension}
                  \ell_E(J)=1+c_E(J)=1+d_k(J).
}
Thus $d_k(J)$ gives the optimal loss in
Theorem~\ref{thm:connectivity-dimension}.}

\pf{Let $P_a=(W^ay)[-a]$, so that
\eq{\label{eq:diagonal-resolution}
 P_{a+1}\lra L_0VP_a\lra P_a
}
is a fiber sequence, split on restriction to the vertices
of the second variable. Write $D_a=\pi_0P_a$.
Then $D_0=\Delta_k$. Each $D_a(-,j)$ is projective, by
induction using the splitting and the formula for $L_0V$.
By adjunction $L_0VD_a$ is projective as a bimodule, since
\eqn{\Hom(L_0VD_a,M)\simeq
         \prod_{j\in J_0}\Hom(D_a(-,j),M(-,j)).}
Thus the short exact sequences
\eqn{0\lra D_{a+1}\lra L_0VD_a\lra D_a\lra0}
give a projective resolution of $\Delta_k$.

Suppose first that $y\ra W^r y$ is null. Extending scalars
to $Hk$ gives $P_a\otm_E Hk\simeq HD_a$ by the splittings.
Our map becomes the composite of the connecting maps
\eqn{\Delta_k=D_0\lra D_1[1]\lra\cdots\lra D_r[r]}
in the derived category of bimodules. Indeed in the homotopy
category of $Hk$-valued bimodules we have
$[HD,HM[s]]=\Ext^s(D,M)$ for $s\ge0$, by evaluation for
a free representable and then by a projective resolution.
Under the dimension shifting isomorphism
\eqn{\Ext^1(D_{r-1},D_r)\xra{\sim}\Ext^r(\Delta_k,D_r)}
the class of the sequence
\eqn{0\lra D_r\lra L_0VD_{r-1}\lra D_{r-1}\lra0}
maps to the class of the composite, i.e., the first $r$
steps of the resolution. Hence this sequence splits,
$D_{r-1}$ is projective and $d_k(J)<r$.

Conversely suppose $d_k(J)=c<\infty$. Then $D_c$ is
projective. For every $a$ the canonical map
\eqn{D_a\otm_k\pi_*E\lra\pi_*P_a}
is an isomorphism, first for $y$ and then by the split
sequences at each vertex. We claim that $P_c$ is a retract
of a sum of free representable $E$-valued bimodules. Choose
such a sum $Q$ and maps $D_c\xra{i}\pi_0Q\xra{p}D_c$ with
$pi=\id$. Evaluation gives
\eqn{[Q,N]\xra{\sim}\Hom(\pi_0Q,\pi_0N).}
Thus $ip$ lifts to an idempotent of $Q$ in the homotopy
category. Split it there, with image $Q'$. A lift of $p$
restricts to a map $Q'\ra P_c$ inducing
\eqn{\pi_*Q'\simeq D_c\otm_k\pi_*E\xra{\sim}\pi_*P_c .}
Hence $Q'\simeq P_c$. Consequently $P_c\ra WP_c$
is null by adjunction, since every free representable is in
the image of $L_0$. The last map in $y\ra W^cy\ra W^{c+1}y$
is $(P_c\ra WP_c)[c]$. This gives $\ell_E(J)=1+d_k(J)$,
including the infinite case. Extending scalars on $y$ gives
\eqn{H^q(J,M)=[H\Delta_k,HM[q]]=\Ext^q(\Delta_k,M).}
Thus $c_E(J)=d_k(J)$. This proves \eqref{eq:diagonal-dimension}
and, by Theorem~\ref{thm:diagram-exponent},
the sharp estimate \eqref{thm:intro-exponent}.

For a direct proof of the connectivity assertion when
$d_k(J)=c<\infty$, apply the colimit preserving extension
$\overline X$ of Theorem~\ref{thm:diagram-exponent} to
\eqref{eq:diagonal-resolution}, viewing bimodules as
$J$-diagrams of presheaves. For the free representable $Q_{ij}^E$
at $(i,j)$ and the inclusion $j:*\ra J$, we have
\eqn{\overline X\circ Q_{ij}^E\simeq j_!X_i,\qquad
 \Map(j_!X_i,Y)\simeq\Map_{\cA}(X_i,Y_j).}
By the column splittings each $L_0VP_a$ is a retract of a sum
of free representables, as is $P_c$. Thus if these spectra are
$b$-connective, the middle term of the fiber sequence
\eqn{\Map(\overline X\circ P_a,Y)\lra
 \Map(\overline X\circ L_0VP_a,Y)\lra
 \Map(\overline X\circ P_{a+1},Y)}
is $b$-connective, as is $\Map(\overline X\circ P_c,Y)$.
Descending induction gives connectivity $b-c+a$ for the
first term, and $P_0=y$.
For sharpness choose a bimodule $M$ with
$\Ext^c(\Delta_k,M)\ne0$. Take $X=H\Delta_k$ and $Y=HM$
as diagrams in presheaves of $Hk$-modules. The cross mapping
spectra are concentrated in degree zero by evaluation and
the spectrum of maps of diagrams has nonzero $\pi_{-c}$.}

\eg{\label{eg:diagonal}
For the one-object category $B\Gamma$ of a discrete group,
$d_k(B\Gamma)=\operatorname{cd}_k\Gamma$. Indeed the
diagonal bimodule is induced from the trivial module on
the diagonal subgroup of $\Gamma\times\Gamma$, and its
restriction contains the trivial module as a summand on
the identity element. Both induction and restriction here
preserve projectives. For the cube $J=[1]^h$ we have
$d_k(J)=h$. For one arrow the diagonal has the resolution
\eqn{0\ra Q_{01}\ra Q_{00}\oplus Q_{11}\ra\Delta_k\ra0,\qquad
 Q_{ab}(i,j)=k[\Hom(i,a)\times\Hom(b,j)],}
with the difference of the two factorizations of the arrow.
Tensor $h$ copies over $k$. This is exact in positive degrees
by the objectwise splittings. Mapping to the bimodule
supported on the pair of opposite endpoints with value $k$
gives a nonzero $\Ext^h$. These examples attain the bound
in \eqref{eq:uniform-exponent} for every $n\ge1$.}

\noindent\textbf{Products and local systems.}
\prop{\label{prop:product-length}
For nonempty small $\infty$-categories $J,J'$ we have
\aln{\ell_E(J\times J')&\le\ell_E(J)+\ell_E(J')-1,\\
 c_E(J\times J')&\le c_E(J)+c_E(J').}}

\pf{The second assertion follows from
Theorem~\ref{thm:connectivity-dimension} applied first to the
$J$-diagrams at each pair of vertices of $J'$ and then to the
$J'$-diagrams in the category of $J$-diagrams.
Suppose $l=\ell_E(J)$ and $l'=\ell_E(J')$ are finite. Put
\eqn{B_a=\operatorname{fib}(y\ra W^ay),\qquad
 \operatorname{cofib}(B_a\ra B_{a+1})\simeq L_0VW^ay.}
Thus $B_0=0$ and $y$ is a retract of $B_l$. Use primes
for the corresponding filtration for $J'$. The Yoneda diagram
of the product is $y\boxtimes y'$, the exterior tensor product
over $E$. It is a retract of $B_l\boxtimes B'_{l'}$.
For $0\le a\le l$, $0\le b\le l'$ put
\eqn{D_{ab}=B_a\boxtimes B'_b,\qquad
 C_s=\colim_{a+b\le s}D_{ab}.}
We have $C_1=0$. For $s\ge2$, summing over $a+b=s$
with $a,b\ge1$, we obtain the pushout
\eqn{\xymatrix{
 \displaystyle\coprod_{a+b=s}
 (D_{a-1,b}\amalg_{D_{a-1,b-1}}D_{a,b-1})
 \ar[r]\ar[d]&C_{s-1}\ar[d]\\
 \displaystyle\coprod_{a+b=s} D_{ab}\ar[r]&C_s .
 }}
Taking cofibers of the vertical arrows gives
\eqn{\operatorname{cofib}(C_{s-1}\ra C_s)\simeq
 \coprod_{a+b=s}L_0VW^{a-1}y\boxtimes L'_0V'W'^{b-1}y',}
since the exterior tensor product is exact in each variable.
Write $G_s=\operatorname{cofib}(C_{s-1}\ra C_s)$.
Each summand is induced from the vertices of $J\times J'$.
If the $f_i:X_{i-1}\ra X_i$ vanish at all vertices, then
$[G_s,f_i]=0$ by adjunction. We claim
\eqn{[C_s,f_{s-1}\cdots f_1]=0\qquad (2\le s\le l+l').}
Indeed for $h:C_s\ra X_0$, by induction $f_{s-2}\cdots f_1h$
vanishes on $C_{s-1}$. It factors through $G_s$ and is
therefore killed by $f_{s-1}$. Take $s=l+l'$ and use the
retract $y\boxtimes y'$ in \eqref{eq:yoneda-length}.}

Let $J$ be the $\infty$-groupoid of a connected pointed
CW complex $B$. For the inclusion $i:*\ra B$ let $i_!$ be
left Kan extension of local systems. Write $E_B$ for the
constant system with value $E$ and put
\eqn{q:E_B\lra Q=\operatorname{cofib}(i_!E\ra E_B).}
Tensor products of local systems are taken pointwise over $E$.

\prop{\label{prop:space-length}
We have
\eqn{\ell_E(B)=\min\{r\ge1:q^{\otimes r}:E_B\ra Q^{\otimes r}
             \text{ is null}\}.}
If $B$ is covered by $r$ open sets whose inclusions in $B$
are null homotopic, then $\ell_E(B)\le r$. If a product of
$s$ positive degree classes in $H^*(B,k)$ is nonzero, then
$\ell_E(B)\ge s+1$. In particular, for $a_j\ge1$,
\eq{\label{eq:product-spheres}
 B=\prod_{j=1}^s S^{a_j}\quad\Longrightarrow\quad
 \ell_E(B)=s+1,\qquad c_E(B)=\sum_{j=1}^s a_j .
}
For $B=\bigvee_{a\ge2}S^a$ we have $\ell_E(B)=2$ and
$c_E(B)=\infty$.}

\pf{Vanishing at the base point is equivalent to vanishing
at every vertex. For an $E$-module local system $D$ we have
the formula
\eqn{(i_!i^*D)_x\simeq\colim_{\gamma:*\ra x}D_*
   \xra[\sim]{\gamma_*}\colim_{\gamma:*\ra x}D_x
   \simeq(i_!E)_x\otm_E D_x.}
The counit is induced by the map from the path space to a point.
The formula holds objectwise for presheaves. Applying
Theorem~\ref{thm:diagram-exponent} with the base point gives
\eqn{W_iD\simeq Q\otm D,\qquad
 y\lra W_i^r y\simeq Q^{\otimes r}\otm y,}
where $W_i=\operatorname{cofib}(i_!i^*\ra\id)$. Every
composite of $r$ such maps out of $y$ factors through
$q^{\otimes r}\otm y$. Conversely $q^{\otimes r}$ itself is
a composite of $r$ maps vanishing at the base point.

For local systems $X,Y$ on a union of two open sets the
homotopy pushout description of the union gives a cartesian
square
\eqn{\xymatrix{
 \Map_{U\cup V}(X,Y)\ar[r]\ar[d]&\Map_U(X,Y)\ar[d]\\
 \Map_V(X,Y)\ar[r]&\Map_{U\cap V}(X,Y).
 }}
Suppose
$f:X\ra Y$ vanishes on $U$ and $g:Y\ra Z$ on $V$. Then
$f$ lifts to the fiber of restriction to $U$, identified with
\eqn{\operatorname{fib}\bigl(\Map_V(X,Y)\lra\Map_{U\cap V}(X,Y)\bigr).}
Postcomposition on this fiber by $g$ is null, using a null
homotopy on $V$ and its restriction. Thus $gf=0$.
On each open set in the statement every map vanishing at
vertices is null, since restriction factors up to homotopy
through a point. Induction on the cover gives the upper bound.

For the lower bound let $\xi_j\in H^{d_j}(B,k)$ with $d_j>0$
and put $a_j=\sum_{i=1}^j d_i$, $a_0=0$. The cup product is represented,
up to sign, by the composite of maps of constant $Hk$-module systems
\eqn{Hk[a_{j-1}]\xra{\xi_j[a_{j-1}]}Hk[a_j]
 \qquad(1\le j\le s).}
Each factor is zero at every point by positivity of its degree.
If the product is nonzero, $\ell_E(B)>s$.

For constant $M$ the group $H^q(J,M)$ is ordinary
$H^q(B,M)$. Indeed the formula for $R_X$ with $X=Hk$, $Y=HM$
constant in $\MMod_{Hk}$ gives
\eqn{\Map_{\cM}(y,HM)\simeq
 \Map_{\Fun(B,\MMod_{Hk})}(Hk,HM)\simeq\lim_B HM.}
If $B$ is simply connected, every discrete bimodule is constant.
Thus $c_E(S^a)=a$ for $a\ge2$, and $c_E(S^1)=1$ by
Example~\ref{eg:diagonal} for $\ZZ$. The spheres and the
indicated wedge are suspensions and hence unions of two
contractible cones up to homotopy. Their reduced cohomology
gives the assertions for these spaces.
Now apply Proposition~\ref{prop:product-length} to the
product and take the cup product of the fundamental classes
for both lower bounds in \eqref{eq:product-spheres}.}

\cor{\label{cor:dimension-pairs}
For each $E$, the possible pairs $(\ell_E(J),c_E(J))$ are
\eqn{(1,0),\qquad (l,c)\quad (2\le l\le c+1),}
where either entry may be infinite subject to the inequality.
All pairs occur for connected spaces.}

\pf{If $\ell_E(J)=1$, then $y$ is a retract of $L_0Vy$.
By adjunction and evaluation,
\eqn{\Map_{\cM}(L_0Vy,HM)\simeq
 \prod_{i\in J_0}\Map_{\cP}(y(i),HM(-,i))
 \simeq\prod_{i\in J_0}H(M(i,i)).}
This spectrum is discrete, so $c_E(J)=0$.
The remaining necessity follows from
Theorem~\ref{thm:connectivity-dimension}. A point and the
products in \eqref{eq:product-spheres} realize all finite
pairs. For finite $l\ge2$ take the product of $l-2$ circles
with $\bigvee_{a\ge2}S^a$. Proposition~\ref{prop:product-length}
and the cup products on the retracts $(S^1)^{l-2}\times S^a$
give $(l,\infty)$. Finally $\bigvee_{a\ge1}(S^1)^a$ has cup
products of arbitrary length.}

\subsection{Restriction along a functor}\label{sec:relative-diagrams}
Let $u:I\ra J$ be a functor of small $\infty$-categories,
with $J$ nonempty. We allow $I=\varnothing$. A family of
functors to $J$ gives one such $u$ by taking the disjoint
union of their sources. Put
\eqn{W_u=\operatorname{cofib}(u_!u^*\ra\id),\qquad
 q_D:D\lra W_uD,\qquad Q_u=W_u y,}
where $u_!$ is left Kan extension. On bimodules we apply
these operations in the second variable. Define
\eqn{\ell_E(u)=\min\{r\ge1:y\ra W_u^r y\text{ is null}\},}
using the successive maps $q$ and taking the empty minimum
to be $\infty$. Restriction to the discrete set of vertices
recovers $\ell_E(J)$.

\thm{[Exponents under restriction]\label{thm:relative-exponent}
The number $\ell_E(u)$ is the least $r\ge1$ for which every
composite of $r$ maps of $J$-diagrams, each null on restriction
to $I$, is null, for all stable targets as in
Theorem~\ref{thm:diagram-exponent}. With the same range of
adjunctions as in \eqref{eq:uniform-exponent}, for $n\ge1$ we have
\eqn{\sup\{e_{F^J}(Y):e_{F^I}(u^*Y)\le n\}=n\ell_E(u).}
The supremum is attained, even if infinite, by the extension
of scalars of Theorem~\ref{thm:diagram-exponent}.
In particular, writing $\cB_S$ for the thick subcategory
generated by the image of $G^S$, we have
\eqn{\cB_J=(u^*)^{-1}\cB_I}
for every such adjunction if and only if $\ell_E(u)<\infty$.
For any $v:H\ra I$ with $I$ nonempty,
\eq{\label{eq:relative-composition}
 \ell_E(uv)\le\ell_E(u)\ell_E(v).}}

\pf{In a presentable stable target the exact sequence
\eqn{[W_uD,D']\xra{q_D^*}[D,D']\xra{u^*}[u^*D,u^*D']}
identifies maps null on $I$ with maps factoring through $q_D$.
In particular $u^*q_D=0$ in the homotopy category of
$I$-diagrams. The colimit preserving extension $\overline X$
along $y$ used in Theorem~\ref{thm:diagram-exponent} commutes
with left Kan extension, which is computed by colimits.
Thus we have a commutative diagram
\eqn{\xymatrix{
 \overline X\circ y\ar[r]\ar[d]_{\sim}&
 \overline X\circ W_u y\ar[r]\ar[d]_{\sim}&\cdots\ar[r]&
 \overline X\circ W_u^r y\ar[d]^{\sim}\\
 X\ar[r]&W_uX\ar[r]&\cdots\ar[r]&W_u^rX .
 }}
The factorization argument of that theorem, applied in
$\Ind(\cA)$, gives the first assertion. Grouping maps null on
$H$ in blocks of $\ell_E(v)$ gives \eqref{eq:relative-composition}
when both factors are finite.

Let $l=\ell_E(u)$. If $l$ is finite and $e_{F^I}(u^*Y)\le n$,
write $\mathcal I$ for the unit fiber functor. By interchange,
\eqn{\mathcal I^{nl}Y\lra\mathcal I^{n(l-1)}Y\lra
 \cdots\lra\mathcal I^nY\lra Y}
is a composite of $l$ maps null on $I$.
For the opposite bound use the same $E[t]$-module $D$, now
with $D_a=W_u^{a-1}y$ for $1\le a\le l$, including all
positive $a$ if $l=\infty$. Since $u^*q_{D_a}$ is null
as a map of $I$-diagrams, the chosen null homotopies give
an equivalence of $I$-diagrams of modules
\eqn{u^*D\simeq\bigoplus_{1\le a\le l}
      u^*D_a\otm_E E[t]/(t^n).}
Thus $t^n$ is null after restriction. Before restriction the
component of $t^{an-1}$ from the first copy of $D_1$ to
the last copy of $D_a$ is the nonzero map $y\ra W_u^{a-1}y$.
This proves the exponent formula of Theorem~\ref{thm:intro-relative}.
Since restriction preserves the tower, \eqref{eq:finite-exponent}
gives the assertion about $\cB_J$, taking $n=1$ for necessity.}

For a bimodule $M$ on $hJ$ with values in ordinary $k$-modules put
\aln{H^q(u;M)&=\pi_{-q}\Map_{\cM}(Q_u,HM),\\
 c_E(u)&=\sup\{q\ge0:H^q(u;M)\ne0\text{ for some }M\},\\
 h_E(u)&=\inf\{a\ge0:\pi_a Q_u\ne0\}.}
We take the empty supremum to be $-\infty$ and the empty
infimum to be $\infty$. Write $y_I$ for the Yoneda diagram
of $I$. Since left Kan extension of a representable along
$u^{\op}$ is representable, we have
\eqn{u_!u^*y\simeq (u^{\op}\times u)_!y_I.}
The map to $y$ is induced by $u$ on mapping spaces.
Thus we obtain an exact sequence
\eqn{\cdots\lra H^{q-1}(I,u^*M)\lra H^q(u;M)
 \lra H^q(J,M)\lra H^q(I,u^*M)\lra\cdots,}
where $u^*M$ denotes restriction in both variables.
In particular $c_E(u)\le\max(c_E(J),1+c_E(I))$ for $I$
nonempty. For $I=\varnothing$ we have $Q_u=y$ and
$c_E(u)=c_E(J)$.

\prop{\label{prop:relative-length}
For $X,Y:J\ra\cA$ as in Theorem~\ref{thm:connectivity-dimension}
write $\Map_J$ for the mapping spectrum of diagrams. Then
\eq{\label{eq:relative-mapping}
 \operatorname{fib}\bigl(\Map_J(X,Y)\lra\Map_I(u^*X,u^*Y)\bigr)
 \simeq\Map_{\cM}(Q_u,R_XY).}
With the same vertex bound $b$ as in that theorem the
optimal uniform lower bound for the connectivity of this
fiber is $b-c_E(u)$.

If $Q_u=0$, restriction is fully faithful for all these targets
and $\ell_E(u)=1$. Otherwise, writing $a=h_E(u)$, we have
\eqn{\ell_E(u)=\infty\quad(a=0),\qquad
 \ell_E(u)\le 1+\left\lfloor
     \frac{\min(c_E(J),c_E(u))}{a}\right\rfloor\quad(a>0),}
where an infinite numerator gives the bound $\infty$.
Here $a>0$ if and only if each object of $hJ$ is a retract
of some $u(x)$.}

\pf{By adjunction, with $\overline X$ as above,
\aln{\Map_{\cM}(u_!u^*y,R_XY)
 &\simeq\Map_{\Fun(I,\cP)}(u^*y,u^*R_XY)\\
 &\simeq\Map_I(u^*X,u^*Y).}
The map from $\Map_{\cM}(y,R_XY)$ is restriction. This
gives \eqref{eq:relative-mapping}. The Postnikov argument
for \eqref{eq:diagonal-postnikov} applies to $Q_u$ in place
of $y$. Conversely take $X=y$ and $Y=HM[b]$. The fiber has
$\pi_{b-q}=H^q(u;M)$. If $Q_u\ne0$, it is connective and the projection
\eqn{Q_u\lra (H\pi_a Q_u)[a]}
is nonzero. In particular $c_E(u)\ge a$. Thus $c_E(u)=-\infty$
precisely for $Q_u=0$.

Since $\pi_0$ commutes with colimits of connective modules
into ordinary modules, the Kan extension gives
\eqn{\pi_0Q_u(i,j)=k[\Hom_{hJ}(i,j)]/
  \langle\beta\alpha:i\xra{\alpha}u(x)\xra{\beta}j\rangle.}
Thus a basis is given by the arrows which do not factor
through any $u(x)$.
All arrows factor in this way if and only if all identities do.
If $a=0$, choose $i$ for which $\id_i$ does not factor.
Then the diagram $H\pi_0Q_u(i,-)$ is nonzero and
restricts to zero. Its identity proves $\ell_E(u)=\infty$.

Suppose $a>0$. For an $E$-module diagram $D$ we have
\eqn{(W_uD)(j)\simeq
 \int^{i\in J}Q_u(i,j)\otm_E D(i).}
Indeed the coend with $D$ takes $y$ to $D$ by Yoneda
and commutes with $u_!u^*$ in the second variable.
Applying this objectwise to presheaves, since tensor products
add lower connectivity bounds and colimits preserve them, gives
\eqn{W_u^r y\in\cM_{\ge ra},\qquad
 y\lra Q_u\lra W_u^r y\quad(r\ge1).}
If $ra>c_E(u)$ the second map is null by the Postnikov
bound. If $ra>c_E(J)$ the composite is null by
\eqref{eq:diagonal-postnikov}. This gives the asserted estimate.}

\cor{\label{cor:relative-skeleton}
Let $J=(S^1)^s$ with its product CW structure with one vertex,
$I=J^{(a-1)}$ for $a\ge1$ and $u:I\hra J$. Regard $I,J$
as $\infty$-groupoids. Then
\eqn{\ell_E(u)=1+\lfloor s/a\rfloor,\qquad
 (h_E(u),c_E(u))=(a,s)\quad\text{if }a\le s.}
In particular equality in \eqref{eq:relative-composition}
occurs for every prescribed pair of finite positive lengths.}

\pf{If $a>s$ then $u$ is the identity and $\ell_E(u)=1$.
Suppose $a\le s$. For $j\in J$ let $T_j$ be the homotopy
fiber of $u$ at $j$ and put $E[T_j]=E\otm\Sigma^\infty_+T_j$.
By transport along paths as in Proposition~\ref{prop:space-length},
\eqn{Q_u(i,j)\simeq y(j)(i)\otm_E
 \operatorname{cofib}(E[T_j]\ra E).}
By cellular approximation $T_j$ is $(a-2)$-connected,
so the cofiber is $a$-connective. Hence $h_E(u)\ge a$.

For local systems $X,Y$ on a CW complex $B$ write
$M(A)=\Map_A(X|_A,Y|_A)$ for $A\ra B$. Attaching the
$p$-cells with centers $x$ gives a cartesian square
\eqn{\xymatrix{
 M(B^{(p)})\ar[r]\ar[d]&\prod_x M(D_x^p)\ar[d]\\
 M(B^{(p-1)})\ar[r]&\prod_x M(S_x^{p-1}).
 }}
Trivializing on the disks, we obtain
\eqn{\operatorname{fib}(M(B^{(p)})\ra M(B^{(p-1)}))
         \simeq\prod_x\Omega^p\Map(X_x,Y_x).}
Thus a bound $b$ on the fibers gives the bound $b-d$ on
$M(B)$ for $\dim B=d$. Hence $c_E(I)\le a-1$ by
Theorem~\ref{thm:connectivity-dimension} and $c_E(u)\le s$.
For the constant bimodule $k$ the identification of constant
coefficient cohomology in Proposition~\ref{prop:space-length}
is natural in the space. Taking the fiber gives
\eqn{H^q(u;k)=H^q(J,I;k)=k^{\binom{s}{q}}\quad(a\le q\le s)}
since the cellular differentials are zero. Taking $q=a,s$
proves $h_E(u)=a$ and $c_E(u)=s$, since $H^q(u;k)=0$ for
$q<h_E(u)$ by connectivity.

Put $v:*\hra I$. By Theorem~\ref{thm:connectivity-dimension},
$\ell_E(v)=\ell_E(I)\le a$. By \eqref{eq:product-spheres},
\eqref{eq:relative-composition} and
Proposition~\ref{prop:relative-length},
\eqn{s+1=\ell_E(uv)\le a\ell_E(u),\qquad
 \ell_E(u)\le 1+\lfloor s/a\rfloor.}
This proves the formula. For $s=ab-1$, $b\ge1$, we get
$\ell_E(v)=a$, $\ell_E(u)=b$ and $\ell_E(uv)=ab$, also
for $b=1$ by the identity case.}

\subsection{The tower of sections}\label{sec:section-tower}
For a stable adjunction let $X\in\cD$ and put
$K=\operatorname{fib}(FG\xra{\varepsilon}\id)$.
We construct the stages of a coalgebra structure on $X$.
Put $\mathcal L_0(X)=*$ and
\eqn{Y_0=GX,\qquad p_0=\varepsilon_X:FY_0\ra X.}
Over a point of $\mathcal L_m(X)$ with map $p_m:FY_m\ra X$,
put $B_m=\operatorname{fib}(p_m)$. Take as fiber of
$\mathcal L_{m+1}(X)\ra\mathcal L_m(X)$ the space of sections
of $p_m$, including the homotopy over $X$. A section identifies
$FY_m$ with $X\oplus B_m$. Write $r_m$ for the projection to
$B_m$ and $r_m^\sharp$ for its adjoint. Put
\eq{\label{eq:lift-step}
 Y_{m+1}=\operatorname{fib}(Y_m\xra{r_m^\sharp}GB_m),\qquad
 p_{m+1}:FY_{m+1}\lra FY_m\xra{p_m}X .
}
These constructions in families of objects define the tower
of spaces. Write $[U,V]=\pi_0\Map(U,V)$.

\lemm{\label{lem:section-fibers}
At each point of $\mathcal L_m(X)$ we have
$B_m\simeq K^{m+1}X[-m]$.
At step $m$ the obstruction is the boundary
\eq{\label{eq:lift-boundary}
 \delta_m:X\lra B_m[1].
}
Its space of null homotopies is the fiber at that step.
If nonempty, this fiber is a torsor under
$\Omega^\infty\Map(X,B_m)$.
The tower $\{FY_m\}$ associated to any point of
$\mathcal L_\infty(X)=\lim_m\mathcal L_m(X)$ is equivalent
over $X$ to $cX$ in $\operatorname{Pro}(\cD)$.}

\pf{Mapping $X$ to the triangle of $p_m$ gives a fiber
sequence of spaces
\eqn{\operatorname{map}(X,FY_m)\xra{(p_m)_*}
 \operatorname{map}(X,X)\xra{(\delta_m)_*}
 \operatorname{map}(X,B_m[1]).}
The fiber of the first arrow over $\id_X$ is the space of
paths from $\delta_m$ to zero. If nonempty it is a torsor
under $\Omega\operatorname{map}(X,B_m[1])\simeq\Omega^\infty\Map(X,B_m)$.

Write $i_m:B_m\ra FY_m$ for the fiber inclusion. By
\eqref{eq:lift-step} we have the commutative diagram with
fiber sequences as rows
\eqn{\xymatrix{
 B_{m+1}\ar[r]\ar[d]&FY_{m+1}\ar[r]^-{p_{m+1}}\ar[d]&X\ar@{=}[d]\\
 B_m\ar[r]^-{i_m}\ar[d]_{s_m}&FY_m\ar[r]^-{p_m}\ar[d]^{F(r_m^\sharp)}&X\ar[d]\\
 FGB_m\ar@{=}[r]&FGB_m\ar[r]&0.
 }}
The middle and right columns are fiber sequences, hence so
is the first. By adjunction
$\varepsilon_{B_m}s_m=r_m i_m=\id_{B_m}$. Thus
\eqn{B_{m+1}\simeq\operatorname{fib}(s_m)
 \simeq K(B_m)[-1]\simeq K^{m+2}X[-m-1],}
by induction from $B_0=KX$. Since $s_m$ is split,
$B_{m+1}\ra B_m$ is null. Hence $\{B_m\}$ is pro-zero
and $\{FY_m\}\ra cX$ is an equivalence.}

\lemm{\label{lem:marked-tower}
Given $Y\in\cC$ and $\alpha:FY\simeq X$, the space of points
of $\mathcal L_\infty(X)$ equipped with a cone $e_m:Y\ra Y_m$
over $\alpha$ is contractible. In this cone $Y_m\simeq A_mY$
under $Y$. The same holds up to any finite stage.}

\pf{Denote the space of maps $e_m$ over $\alpha$ by
\eqn{C_m=\operatorname{fib}_\alpha\bigl(
 \operatorname{map}_{\cC}(Y,Y_m)\xra{p_m F(-)}
 \operatorname{map}_{\cD}(FY,X)\bigr).}
By adjunction $C_0$ is contractible. Fix $e_m\in C_m$.
For a section $s$ of $p_m$ the square
\eqn{\xymatrix{
 C_{m+1}\ar[r]\ar[d]&\operatorname{map}_{\cC}(Y,Y_{m+1})\ar[d]\\
 C_m\ar[r]&\operatorname{map}_{\cC}(Y,Y_m)
 }}
is cartesian, since $p_{m+1}$ is the composite in
\eqref{eq:lift-step}. Thus a lift of $e_m$ amounts to a null
homotopy of $r_m^\sharp e_m$, or equivalently of
$r_m F(e_m)\alpha^{-1}$. In the splitting defined by $s$,
\eqn{F(e_m)\alpha^{-1}=(\id_X,r_mF(e_m)\alpha^{-1}),
 \qquad s=(\id_X,0).}
The null homotopy is therefore a path in the space of
sections from $F(e_m)\alpha^{-1}$ to $s$. Allowing $s$ to
vary gives a contractible space. This proves the assertion
at every finite stage and hence at the limit.

Put $E_m=\operatorname{fib}(e_m)$. We have $E_0=IY$.
The fiber sequence for the composite $Y\ra Y_{m+1}\ra Y_m$
gives
\eqn{E_{m+1}\lra E_m\lra GB_m[-1].}
The adjoint of the last arrow is the loop of the right
vertical map in the following diagram of cofiber sequences,
where the last square uses the chosen null homotopy.
\eqn{\xymatrix{
 FY\ar[r]^-{F e_m}\ar[d]_{\alpha}&FY_m\ar[r]\ar[d]^{(p_m,r_m)}
 &\operatorname{cofib}(F e_m)\ar[d]\\
 X\ar[r]^-{(\id,0)}& X\oplus B_m\ar[r]^-{\operatorname{pr}_2}& B_m .
 }}
Indeed $E_m[1]=\operatorname{cofib}(e_m)$ and its map to
$GB_m$ is induced by $r_m^\sharp$. The first two vertical
arrows are equivalences. Hence $FE_m\simeq B_m[-1]$, and
$E_m\ra GB_m[-1]$ identifies with the unit of $E_m$.
Induction gives $E_m\simeq I^{m+1}Y$ compatibly with the
maps to $Y$. Passing to cofibers gives $Y_m\simeq A_mY$.}

\noindent\textbf{Finite cochain diagrams.}
Put $T=FG$ and $\Delta=F\eta G$. We describe the finite stages in terms of the
comonad $T$. In particular we specify which homotopies are
part of a finite stage. Let $D_j=K^jX$ and let
$i_j:D_{j+1}\ra TD_j$ be the fiber inclusion. Denote by
$N^j$ the cofree coalgebra on $D_j$ in
$\operatorname{Coalg}_T(\mathcal D)$, and by $U$ the
forgetful functor. Thus $UN^j=TD_j$.

We use the tower description of cochain objects in a stable
category, dual to the stable Dold--Kan correspondence
\cite[Theorem~1.2.4.1]{ha}. Explicitly a cochain object
through degree $m$ with specified terms $N^j$ consists of
a tower
\eqn{P_m\lra\cdots\lra P_0\lra P_{-1}=0,\qquad
 \operatorname{fib}(P_j\ra P_{j-1})\simeq N^j[-j],}
including the displayed identifications. Use the convention
that the differential $\partial^j$ shifted by $-j$ is
the composite
\eqn{N^j[-j]\lra P_j\lra N^{j+1}[-j]}
of the fiber inclusion and the next boundary. Define
$\mathcal N_m(X)$ to be the space of these towers in
coalgebras with specified homotopies
\eq{\label{eq:normalization}
 D_{j+1}\xra{i_j}TD_j\xra{U\partial^j}TD_{j+1}
 \xra{\varepsilon}D_{j+1}\ \simeq\ \mathrm{id}_{D_{j+1}}
 \qquad(0\le j<m).
}
Thus the condition is imposed on consecutive differentials,
whereas the tower retains the higher homotopies among them.

\prop{[Finite stages of descent]\label{thm:normalized}
For every stable adjunction and every $X\in\cD$ we have
equivalences, natural under equivalences of $X$,
\eqn{\{\mathcal L_m(X)\}_m\simeq\{\mathcal N_m(X)\}_m,\qquad
 \mathcal L_\infty(X)\simeq
 \operatorname{fib}_X\bigl(\operatorname{Coalg}_T(\mathcal D)^\simeq
 \xra{U}\mathcal D^\simeq\bigr).}
Under Theorem~\ref{thm:pro-descent} the point determined by
a compatible sequence corresponds to the pro-object
$\{Y_m\}$ with the identification $\{FY_m\}\simeq cX$.}

\pf{Let $R$ be the cofree right adjoint of $U$. We have
$UH=F$ and $HG\simeq R$. By the adjunction square in the
proof of Theorem~\ref{thm:pro-descent}, for $r:FY\ra D$ we get
\eqn{H(r^\sharp):HY\lra HGD\simeq RD,\qquad
 \varepsilon_D\,U H(r^\sharp)=r.}
Since $F$ is exact and $U$ creates finite limits, $H$
preserves fibers. It therefore carries \eqref{eq:lift-step}
to the corresponding step for $U\dashv R$, with the same
space of sections. Induction identifies the two towers.

We identify the latter tower with $\mathcal N_m(X)$.
Write $p_j:UP_j\ra UP_0=TX\ra X$ and
$B_j=\operatorname{fib}(p_j)$. We claim that the natural
map
\eq{\label{eq:normalized-fiber}
 D_{j+1}[-j]\xra{i_j[-j]}TD_j[-j]\lra UP_j
}
identifies its source with $B_j$, using the fiber
null homotopy for $j=0$ and the null composite to $UP_{j-1}$
for $j>0$. This holds for $j=0$. Given the identification
at $j$, extending the tower amounts to a boundary
$b_j:P_j\ra N^{j+1}[-j]$. By adjunction and
\eqref{eq:normalization} its adjunct satisfies
\eqn{B_j\simeq D_{j+1}[-j]\lra UP_j
 \xra{\varepsilon U b_j}D_{j+1}[-j]\simeq B_j,\qquad
 (\varepsilon U b_j)|_{B_j}\simeq\id_{B_j}.}
Such retractions and sections of $p_j$ both classify
splittings of $B_j\ra UP_j\ra X$ with the ends fixed.
Thus the next term $\operatorname{fib}(b_j)$ is precisely
the one in \eqref{eq:lift-step}.

Taking fibers over $X$ gives a cartesian square
\eqn{\xymatrix{
 B_{j+1}\ar[r]\ar[d]&UP_{j+1}\ar[d]\\
 B_j\ar[r]&UP_j .
 }}
Since $(Ub_j)|_{B_j}$ is a section of the counit we obtain
\aln{TD_{j+1}[-j]&\simeq B_j\oplus D_{j+2}[-j],\\
 B_{j+1}&\simeq\operatorname{fib}(B_j\xra{Ub_j|_{B_j}}TD_{j+1}[-j])
                 \simeq D_{j+2}[-j-1].}
The inclusion of the loop of the second summand into
$UP_{j+1}$ is \eqref{eq:normalized-fiber} at $j+1$.
The pullbacks and adjunctions commute with passage to
families, giving the assertion on towers.

For the limit, a compatible tower of coalgebras $P_j$
has underlying pro-object $cX$ by Lemma~\ref{lem:section-fibers}
applied to $U$. For $a\ge0$ and $D\in\cD$ we have
\aln{\lim_j\operatorname{map}_{\cD}(D,T^aUP_j)
 &\simeq\operatorname{map}_{\operatorname{Pro}(\cD)}
 (cD,\{T^aUP_j\}_j)\\
 &\simeq\operatorname{map}_{\cD}(D,T^aX),}
since applying any functor termwise preserves pro-equivalences.
Thus $X\simeq\lim_j UP_j$ and each $T^a$ preserves this
limit. Hence $U$ creates the limit,
by the duals of \cite[Corollaries~4.2.3.2 and~4.2.3.5]{ha}.
Here one may restrict the monoidal category of endofunctors
to the full monoidal subcategory on the powers of $T$,
including the identity, without changing the coaction data.

Let $\cT(X)$ be the space of towers with a cone from a
coalgebra $Z$ and an identification $UZ\simeq X$ over which
the cone is taken. Consider the forgetful maps
\eqn{\mathcal N_\infty(X):=\lim_j\mathcal N_j(X)
 \longleftarrow\cT(X)\lra
 \operatorname{fib}_X(\cE^\simeq\xra{U}\cD^\simeq).}
The left map has contractible fibers since the preceding
limit exists and every such cone is limiting by conservativity
of $U$. The fibers of the right map are contractible by
Lemma~\ref{lem:marked-tower} for $U$.
Finally $P_j=H(Y_j)$ with $Y_j\in\cB$. The cone from the
limit coalgebra $Z$ gives a map $PZ\ra\{Y_j\}$ by
$PH(Y_j)=cY_j$. It is an equivalence after $F_*$, hence
an equivalence.}

In particular, writing $r_j=\varepsilon U\partial^j$, the
composite of two differentials corresponds under adjunction
to $r_{j+1}T(r_j)\Delta_{D_j}$. Its null homotopy is part
of the cochain object. The theorem uses the explicit finite
diagrams \eqref{eq:normalization} and does not require a
choice of a truncated operad.

\cor{[Existence from finite stages]\label{cor:finite-lifts}
For a stable adjunction let $X\in\cD$ and put
\eqn{M_m=\Map(X,K^{m+1}X[-m])\qquad(m\ge0).}
If every $\pi_0 M_m$ is finite, then $\mathcal L_\infty(X)$ is
nonempty if and only if every $\mathcal L_m(X)$ is nonempty.
If every $\pi_1 M_m$ is finite, the natural map
\eqn{\pi_0\mathcal L_\infty(X)\lra\lim_m\pi_0\mathcal L_m(X)}
is bijective. Neither assertion requires a bound on the
degrees of maps out of $X$.}

\pf{We apply the argument with path spaces in
\cite[proof of Lemma~8.6]{lv26stackct} to the tower of
Proposition~\ref{thm:normalized}. For a tower
$Z_{m+1}\xra{u_m}Z_m$ of spaces we have
\eqn{\lim_m Z_m\simeq\operatorname{Eq}\biggl(
 \prod_m Z_m\ \substack{\xrightarrow{\ \id\ }\\[-2pt]
 \xrightarrow{\ \sigma\ }}\ \prod_m Z_m\biggr),\qquad
 \sigma((z_m)_m)=(u_m(z_{m+1}))_m,}
where $\operatorname{Eq}$ denotes the homotopy equalizer.
Given compatible components, choose representatives $z_m$
and paths $u_m(z_{m+1})\simeq z_m$. This proves that
$\pi_0\lim_m Z_m\ra\lim_m\pi_0 Z_m$ is surjective.

Each nonempty fiber at step $m$ is a torsor under
$\Omega^\infty M_m$. Thus if the $\pi_0 M_m$ are finite,
\eqn{|\pi_0\mathcal L_m(X)|\le\prod_{i=0}^{m-1}|\pi_0 M_i|,}
by induction from $\mathcal L_0(X)=*$. A tower of nonempty
finite sets has nonempty limit by compactness, since every
finite initial segment admits a compatible choice. This proves
the first assertion.

If the $\pi_1 M_m$ are finite, the exact sequence
\eqn{\pi_1 M_m\lra\pi_1\mathcal L_{m+1}(X)
 \lra\pi_1\mathcal L_m(X)}
gives finiteness of the middle group at every base point
by induction. Let $x,y\in\mathcal L_\infty(X)$ have images
in the same component at every stage, and write
$P_m=\operatorname{Path}_{\mathcal L_m(X)}(x_m,y_m)$.
Then $\pi_0P_m$ is nonempty and finite. By compactness and
the surjectivity just proved,
\eqn{\pi_0\operatorname{Path}_{\mathcal L_\infty(X)}(x,y)
 \simeq\pi_0\lim_m P_m\lra\lim_m\pi_0 P_m}
is a surjection onto a nonempty set. Hence $x$ and $y$
belong to the same component.}

\prop{[A prescribed coalgebra]\label{prop:formal-curve}
Let $k$ be a finite field, $R=k[x,y]_{(x,y)}$, $S=R/(x)$
and $F:\Perf(R)\ra\Perf(S)$ scalar extension.
Then $F$ is conservative and has a right adjoint. For the
object $k=S/(y)$ the components of the tower are
\eqn{\pi_0\mathcal L_m(k)\simeq xk[x]/(x^{m+1}),\qquad
      \pi_0\mathcal L_\infty(k)\simeq xk[[x]],}
with the reduction maps. Every finite stage is attained by
a perfect $R$-complex with marked reduction. A coalgebra
corresponding to $f\in xk[[x]]$ is attained if and only if
there is a $g\in R$ with
\eq{\label{eq:formal-curve}
               (g\bmod x)=(y)\quad\text{in }S,\qquad
               g(x,f(x))=0 .
}
Thus the image on components is countable and dense in
the $x$-adic topology, with uncountable complement.}

\pf{The right adjoint is restriction since $S$ is perfect
over $R$. A perfect complex over the local ring $R$
has a minimal finite free representative, obtained by
splitting off unit entries in the differentials. Its ranks
are detected over $k$, giving conservativity.
The resolution $R\xra{x}R\ra S$ gives
\eqn{(IY\ra Y)=(Y\xra{x}Y),\qquad
 A_mY\simeq Y\otm_R^{\mathbf L}R/(x^{m+1}).}
The counit $k\otm_R^{\mathbf L}S\ra k$ induces the identity
on $\pi_0$. The only other nonzero homotopy group of the
source is $\Tor_1^R(k,S)=k$. Hence $Kk\simeq k[1]$ and
$B_m\simeq K^{m+1}k[-m]\simeq k[1]$. Since $S=k[y]_{(y)}$,
\eqn{[k,B_m[1]]=\Ext^2_S(k,k)=0,\qquad
 [k,B_m]=\Ext^1_S(k,k)=k.}
By Lemma~\ref{lem:section-fibers} each obstruction vanishes
and the components of each fiber form a torsor under $k$.
In particular
$|\pi_0\mathcal L_m(k)|\le |k|^m$.

For each polynomial $f_m$ of degree at most $m$ with zero
constant term take $Y=R/(y-f_m)$ with its natural marking.
The last object of the corresponding tower through stage
$m$ is
\eqn{Y_m\simeq R/(x^{m+1},y-f_m)}
by Lemma~\ref{lem:marked-tower}, since $x$ is regular on $Y$.
Their annihilators distinguish $|k|^m$ components, giving
all of them. The same formula at earlier stages proves
compatibility with reduction. Since $\Hom_S(k,k)$ is finite,
Corollary~\ref{cor:finite-lifts} gives the assertion on the limit.

If $FY\simeq k$, then $Y\otm_R^{\mathbf L}k\simeq k\oplus k[1]$.
Thus its minimal representative is $R\xra{g}R$ in degrees
one and zero, with $(g\bmod x)=(y)$ as ideals. If its
image corresponds to $f$ with truncations $f_m$, then
\eqn{R/(x^{m+1},g)=\pi_0 A_mY\simeq R/(x^{m+1},y-f_m).}
Equality of annihilators gives $g(x,f(x))\equiv0\bmod x^{m+1}$
for all $m$. Conversely take $Y=R/(g)$ for $g$ as in
\eqref{eq:formal-curve}. It reduces to $k$ over $S$.
For the truncation $f_m$ of $f$, evaluation gives
\eqn{R/(x^{m+1},y-f_m)\xra{\sim} k[x]/(x^{m+1}),\qquad
       y\mpt f_m(x).}
Thus $g\equiv h_m(y-f_m)\bmod x^{m+1}$ with $h_m\in R$.
Since $(h_m y\bmod x)=(y)$ and $S$ is a domain, $h_m$ is a
unit. This gives the specified component at every stage.
Finally $R$ is countable and
each such $g$ has only finitely many roots in $k((x))$
after clearing denominators. All polynomials with zero
constant term occur.}

\subsection{Lifts along an adjunction}\label{sec:lift-tower}
We now impose the hypotheses of Theorem~\ref{thm:intro-lifts}
to pass from a coalgebra to a connective lift.
Let $F:\mathcal C\rightleftarrows\mathcal D:G$ be an adjunction
of stable $\infty$-categories with $t$-structures, with $F$ the
left adjoint. Assume both functors preserve connective objects,
$F$ is conservative on bounded below objects, and both
$t$-structures are left complete, so that
$\mathcal C\simeq\lim_n\mathcal C_{\le n}$ and likewise
for $\mathcal D$. Write
\eq{\label{eq:counit-fiber}
 K=\operatorname{fib}(FG\xra{\varepsilon}\mathrm{id}),\qquad
 K(\mathcal D_{\ge0})\subset\mathcal D_{\ge d},\qquad d\ge2 .
}
Let $X\in\mathcal D_{\ge0}$. Denote by $\mathcal L(X)$ the
space of pairs $(Y,\alpha)$ with $Y\in\mathcal C_{\ge0}$
and $\alpha:FY\simeq X$.

\thm{[The space of lifts]\label{thm:lift-tower}
Under \eqref{eq:counit-fiber} there are equivalences
\eqn{\mathcal L(X)\simeq\lim_m\mathcal L_m(X),\qquad
 B_m\simeq K^{m+1}X[-m].}
In particular $H$ identifies the space of connective lifts
with the space of coherent coalgebra structures on $X$.
Suppose $[X,Z]=0$ for $Z\in\mathcal D_{\ge w+1}$.
Put $b_m=d+m(d-1)$. When $b_m\ge w$, every point of
$\mathcal L_m(X)$ extends to a lift. For $j\ge0$ and
$b_m>w+j$ the projection induces an equivalence
\eq{\label{eq:lift-truncation}
 \tau_{\le j}\mathcal L(X)\simeq\tau_{\le j}\mathcal L_m(X).
}
In particular for $w\le 2d-1$ a lift exists if and only if
$\varepsilon_X$ has a section.}

\pf{By Lemma~\ref{lem:section-fibers} and \eqref{eq:counit-fiber},
\aln{B_m&\simeq K^{m+1}X[-m]\in\cD_{\ge (m+1)d-m}
 =\cD_{\ge b_m},\\
 \operatorname{fib}(Y_{m+1}\ra Y_m)&\simeq GB_m[-1]
 \in\cC_{\ge b_m-1}.}
Since $Y_0=GX$ is connective, so is every $Y_m$.
For fixed $n$ the arrows $\tau_{\le n}Y_{m+1}\ra\tau_{\le n}Y_m$
are equivalences once $b_m-1>n$. By left completeness the
eventually constant limits in $m$ give compatible truncations
\eqn{\tau_{\le n}Y_\infty\simeq\lim_m\tau_{\le n}Y_m,\qquad
 Y_\infty\simeq\lim_n\lim_m\tau_{\le n}Y_m\simeq\lim_mY_m.}
In particular $Y_\infty$ is connective and the fibers of
$Y_\infty\ra Y_m$ become arbitrarily connective. The same
holds after applying $F$. The two outer terms in the fiber
sequence
\eqn{F\operatorname{fib}(Y_\infty\ra Y_m)\lra
 \operatorname{fib}(FY_\infty\ra X)\lra B_m}
therefore become arbitrarily connective. The middle term
vanishes by left separatedness.

Let $C$ be the space of towers with a lift $(Y,\alpha)$ and
a compatible cone $e_m:Y\ra Y_m$ over $\alpha$. We have
\eqn{\mathcal L(X)\longleftarrow C\lra\lim_m\mathcal L_m(X),
 \qquad p_m F(e_m)\simeq\alpha.}
The left map has contractible fibers by
Lemma~\ref{lem:marked-tower}. Over a fixed tower every cone
induces $e:Y\ra Y_\infty$ with
\eqn{\xymatrix{
 FY\ar[r]^-{Fe}\ar[d]_{\alpha}^{\sim}&
 FY_\infty\ar[d]^{\sim}\\
 X\ar@{=}[r]&X .
 }}
By conservativity $e$ is an equivalence. Thus the space
of such cones is the contractible space of limit cones,
the marking being induced by the cone. Apply
Proposition~\ref{thm:normalized}.

For $i<b_m-w$ we have
\eqn{\pi_i\Map(X,B_m)=[X,B_m[-i]]=0,\qquad
 B_m[-i]\in\cD_{\ge w+1}.}
If $b_m\ge w$, taking $i=-1$ gives $\delta_m=0$.
The nonempty fibers are then
$(b_m-w-1)$-connected spaces. The bounds increase strictly,
so the homotopy groups in each fixed degree stabilize, with
zero derived limit. This gives \eqref{eq:lift-truncation}
and the existence assertion. For one section use $b_1=2d-1$.}

\cor{[Coassociativity]\label{cor:coassociative}
Write $T=FG$ with comultiplication $\Delta=F\eta G$,
where $\eta$ is the unit of the adjunction. Under the
hypotheses of Theorem~\ref{thm:lift-tower}, for $w\le3d-2$
a lift exists if and only if $X$ admits a coalgebra structure
for $T$ in the homotopy category. More precisely a given
section $s:X\ra TX$ of $\varepsilon_X$ extends to a lift
in this range if and only if
\eq{\label{eq:coassociative}
 \Delta_X s=T(s)s\quad\text{in }[X,T^2X].
}}

\pf{Put $B=KX$ and write $i:B\ra TX$, $r:TX\ra B$ for
the inclusion and projection in the splitting given by $s$.
The map $F(r^\sharp)$ in \eqref{eq:lift-step} is
$a=T(r)\Delta_X:TX\ra TB$, with $\varepsilon_B a=r$.
Thus $ai$ splits $\varepsilon_B$ and $as$ factors through
$KB$. Write $\bar a:X\ra KB$ for this factor. In the
splittings given by $s$ and $ai$ we have
\eqn{\xymatrix@C=36pt{
 TX\ar[r]^-a\ar[d]_{\sim}& TB\ar[d]^{\sim}\\
 X\oplus B\ar[r]^-{\bar a\oplus\id_B}&KB\oplus B .
 }}
Taking fibers gives $FY_1\simeq\operatorname{fib}(\bar a)$
over $X$, whence $\delta_1=\pm\bar a$ in $[X,KB]$.

Put $u=\Delta_Xs-T(s)s$. The counit identities give
\aln{T(\varepsilon_X)u&=s-T(\varepsilon_Xs)s=0,\\
 T(r)u&=as-T(rs)s=as.}
Since $(T(\varepsilon_X),T(r)):T^2X\simeq TX\oplus TB$
and $KB\ra TB$ is split, \eqref{eq:coassociative} is
equivalent to $\delta_1=0$. Apply the theorem with
$b_2=3d-2$.}

\cor{[Coherent diagrams]\label{cor:coherent-lifts}
Let $J$ be a simplicial set of dimension $h<\infty$. Under
the hypotheses of Theorem~\ref{thm:lift-tower}, let
$X:J\ra\mathcal D_{\ge0}$ satisfy $[X_v,Z]=0$ at every
vertex $v$ for all $Z\in\mathcal D_{\ge w+1}$. The theorem
holds for lifts of the diagram with $w$ replaced by $w+h$.
In particular all such diagrams lift for $w+h\le d$, and
a section of the counit in the diagram category suffices
for $w+h\le2d-1$. For $w+h\le3d-2$ the criterion is
\eqref{eq:coassociative} in the homotopy category of diagrams.

For a small $\infty$-category $J$ the same assertions hold
with $h=c_E(J)<\infty$, taking $E=\mathbb S$ in general
and allowing $E=H\QQ$ for rational mapping spectra in $\cD$.
For an ordinary indexing category $J$ the assertions
hold with $h=d_\ZZ(J)$ whenever this dimension is finite,
even for an infinite-dimensional nerve. If $\cD$ has rational
mapping spectra one may instead take $h=d_\QQ(J)$.}

\pf{The adjunction on diagrams satisfies the same hypotheses
with the pointwise $t$-structures. For a diagram $Y$ with
values in $\mathcal D_{\ge b}$ and $S\ra J$ put
\eqn{M(S)=\Map_{\Fun(S,\cD)}(X|_S,Y|_S).}
We claim $M(J)$ is $(b-w-h)$-connective. For vertices
$u,v$ the hypothesis gives $\Map(X_u,Y_v)\in\mathrm{Sp}_{\ge b-w}$
by shifting $Y_v$. For an edge $u\ra v$ with arrows $f$
in $X$ and $g$ in $Y$, the cartesian square
\eqn{\xymatrix{
 M(\Delta^1)\ar[r]\ar[d]&\Map(X_u,Y_u)\ar[d]^{g_*}\\
 \Map(X_v,Y_v)\ar[r]_-{f^*}&\Map(X_u,Y_v)
 }}
gives connectivity $b-w-1$. For $a\ge1$ write $e_i=[i-1,i]$
in $\Delta^a$. Restriction to the spine gives
\eqn{M(\Delta^a)\simeq M(e_1)\times_{M(\{1\})}
 M(e_2)\times\cdots\times_{M(\{a-1\})}M(e_a).}
Each pullback is over a vertex, so the same bound holds.
Here we use the equivalence on restriction to the spine
and the isofibration property for restriction to a simplicial
subset \cite[00JA,01FU]{kd}. Thus gluing gives homotopy
pullbacks of diagram categories and of mapping spectra.
For the $a$-skeleton $J^{(a)}$ we obtain the cartesian square
\eqn{\xymatrix{
 M(J^{(a)})\ar[r]\ar[d]&
 \displaystyle\prod_\sigma M(\Delta^a_\sigma)\ar[d]\\
 M(J^{(a-1)})\ar[r]&\displaystyle\prod_\sigma M(\partial\Delta^a_\sigma),
 }}
where $\sigma$ runs over nondegenerate $a$-simplices and
$a\ge1$. By induction the lower terms are $(b-w-a+1)$-connective.
Products preserve this bound. Since the upper right term is
$(b-w-1)$-connective, we obtain
\eqn{M(J^{(a)})\in\mathrm{Sp}_{\ge b-w-a}\qquad(1\le a\le h).}
This proves the claim. For an
$\infty$-category use Theorem~\ref{thm:connectivity-dimension}
and, in the ordinary case, Proposition~\ref{thm:diagonal-dimension}
with the vertex bound $b-w$. Applying Theorem~\ref{thm:lift-tower} to the
pointwise adjunction proves the assertions. The examples
in Proposition~\ref{thm:sharp-stages} and Example~\ref{eg:cube-sharp}
give sharpness in Theorem~\ref{thm:intro-lifts}(1).}

\noindent\textbf{Sharpness for a fixed indexing category.}
We fix $J$ and allow $c_E(J)=\infty$.

\thm{[Sharpness for a fixed indexing category]\label{thm:sharp-shape}
Let $J$ be a nonempty small $\infty$-category, $m,w\ge0$
and $d\ge2$. Suppose $w+c_E(J)>d+m(d-1)$.
There is an adjunction as in Theorem~\ref{thm:lift-tower}
between $Hk$-linear stable categories, with $F$ conservative
and $K^{m+2}=0$, and a diagram $X:J\ra\cD_{\ge0}$ such that
$[X_j,Z]=0$ for $Z\in\cD_{\ge w+1}$ and
\eqn{\mathcal L_m(X)\simeq *,\qquad
       \mathcal L_{m+1}(X)=\varnothing .}
Here $k=\pi_0 E$ for $E=\mathbb S$ or $H\QQ$. If $c_E(J)>0$,
one can arrange that each vertex separately admits a lift.}

\pf{Put $n=m+1$, $t=d-1$. By \eqref{eq:connectivity-dimension}
we can choose a bimodule $M$ and an integer $q$ with
\eq{\label{eq:sharp-class}
 H^q(J,M)\ne0,\qquad w+q\ge nt+2 .}
We choose $q>0$ if $c_E(J)>0$.
Write $\cA=\Fun(J^{\op},\MMod_{Hk})$ and $V:J\ra\cA$
for the $Hk$-linear Yoneda diagram. By extension of scalars
from $E$ to $Hk$ a nonzero class gives a map of diagrams
\eqn{0\ne\alpha:V[w]\lra HM[w+q].}
Let $L:\cA\ra\cA$ be the colimit preserving $Hk$-linear
extension of $j\mpt HM(-,j)$ along $V$. By co-Yoneda,
\eqn{L(A)=\int^{j\in J} A(j)\otm_{Hk}HM(-,j),\qquad LV=HM.}
Thus $L$ preserves connective objects, by closure under
tensor products and colimits.
Put
\eqn{H_i=[t]\ (1\le i<n),\qquad
 H_n=L[t+w+q-nt-2],\qquad \Phi=H_n\cdots H_1.}
Thus each $H_i$ raises connectivity by at least $t$ and
$\Phi V[2]=HM[w+q]$.

An object of $\cD$ consists of $B_0,\ldots,B_n$ in $\cA$
and a map $u:\Phi B_0[1]\ra B_n$. For $\cC$ take
$A_0,\ldots,A_n$ with maps
$z_i:H_iA_{i-1}\ra A_i$ for $1\le i<n$ and a map
$\lambda:Q(A)\ra A_n$, where
\eq{\label{eq:sharp-prefix}
 \Phi A_0\lra H_nA_{n-1}\lra Q(A)\xra{\partial}\Phi A_0[1]}
is the cofiber sequence of the composite induced by the
$z_i$. For $n=1$ the first arrow is the identity. Thus
$\lambda$ amounts to a last arrow $z_n:H_nA_{n-1}\ra A_n$
and a specified null homotopy of the full composite.

Both categories are obtained by successive pullbacks
\eqn{\xymatrix{
 \cB\times_{\cA}\Fun(\Delta^1,\cA)\ar[r]\ar[d]&
 \Fun(\Delta^1,\cA)\ar[d]^{\operatorname{ev}_0}\\
 \cB\ar[r]^-D&\cA ,
 }}
where $\cB$ parametrizes the preceding entries and $D$ is
exact and preserves connective objects. In the last step
for $\cC$ take $D=Q$ of \eqref{eq:sharp-prefix}.
For triples $(P,R,f:DP\ra R)$ and $(P',R',f':DP'\ra R')$
the mapping spectrum is the fiber of
\eqn{\Map_{\cB}(P,P')\oplus\Map_{\cA}(R,R')
 \xra{(a,b)\mpt f'D(a)-bf}\Map_{\cA}(DP,R').}
This gives orthogonality for the pointwise $t$-structure.
The truncation and limit arrows are respectively
\aln{D(\tau_{\ge0}P)&\lra\tau_{\ge0}DP
                         \xra{\tau_{\ge0}f}\tau_{\ge0}R,\\
 D(\lim P)&\lra\lim DP\xra{\lim f}\lim R.}
For the first arrow we used preservation of connective
objects. Finite colimits are also computed on entries since
$D$ is exact. Thus the categories are stable, and left
completeness follows from that of the entries.

Define $GB$ by retaining the entries, putting $z_i=0$ for
$i<n$ and taking $\lambda=u\partial$. Its left adjoint is
given by $(FA)_0=A_0$, $(FA)_i=\operatorname{cofib}(z_i)$
for $0<i<n$ and the pushout
\eq{\label{eq:sharp-pushout}
 \xymatrix{
 Q(A)\ar[r]^-{\lambda}\ar[d]_{\partial}&A_n\ar[d]\\
 \Phi A_0[1]\ar[r]^-{u_{FA}}&(FA)_n .
 }}
Indeed, since the first $n-1$ arrows of $GB$ are zero,
the space of maps on the first $n$ entries is
\eqn{\operatorname{map}(A_0,B_0)\times
 \prod_{0<i<n}\operatorname{map}(\operatorname{cofib}(z_i),B_i).}
Given such a map with first component $f_0$, the last
component $f_n:A_n\ra B_n$ must fit into a commutative square
\eqn{\xymatrix{
 Q(A)\ar[r]^-{\lambda}\ar[d]_{\partial}& A_n\ar[d]^{f_n}\\
 \Phi A_0[1]\ar[r]_-{u\,\Phi(f_0)[1]}&B_n .
 }}
Indeed $\partial$ is natural and the last map of $GB$ is
$u\partial$. Including the homotopy in this square gives
precisely the mapping property of \eqref{eq:sharp-pushout}.
Moreover $(FA)_n\simeq\operatorname{cofib}(z_n)$ by
\eqref{eq:sharp-prefix}. Hence $F$ is conservative by induction
on the entries, and both functors preserve connective objects.

For $i>0$ the counit $(FGB)_i\ra B_i$ retracts the
canonical map $B_i\ra(FGB)_i$, by the description of the
adjunction on maps. The cofiber of this inclusion is
$H_iB_{i-1}[1]$. Consequently
\eqn{(KB)_0=0,\qquad (KB)_i\simeq H_iB_{i-1}[1]\quad(1\le i\le n).}
This proves the asserted nilpotence and connectivity of $K$.

Take $X_0=V$, $X_i=0$ for $0<i<n$ and define the last entry
and its arrow by the triangle
\eqn{\Phi V[1]\xra{u_X}X_n\lra V[w]\xra{\alpha}\Phi V[2].}
For $i=0,n$ write $P_i$ for the left adjoint to evaluation
at $i$ in $\cD$. Thus $P_n$ inserts at $n$, and $P_0 A$
has arrow $\id_{\Phi A[1]}$ with initial entry $A$ and zero
intermediate entries. For $Z\in\cD_{\ge w+1}$ the triangle
$P_0V\ra X\ra P_n(V[w])$ gives the exact sequence
\eqn{[V_j[w],Z_n]\lra [X_j,Z]\lra[V_j,Z_0].}
The outer terms are $\pi_w(Z_n(j))=0$ and
$\pi_0(Z_0(j))=0$ by evaluation at representables.
For $0<a<n$, $K^a X$ is supported at $a$, so the same
triangle gives $\Map(X,K^aX)=0$ in diagrams.
Hence the first $n-1$ stages are contractible by
Lemma~\ref{lem:section-fibers}.

If $FA\simeq X$ in diagrams, each $z_i$ for $i<n$ is an
equivalence. Then $Q(A)=0$ and \eqref{eq:sharp-pushout} gives
\eqn{(\Phi V[1]\xra{u_X}X_n)\simeq
  (\Phi V[1]\xra{(\id,0)}\Phi V[1]\oplus A_n),}
contrary to $\alpha\ne0$.
Since $K^{n+1}=0$, every stage after $\mathcal L_n(X)$
has contractible fibers. Theorem~\ref{thm:lift-tower}
gives $\mathcal L_n(X)=\varnothing$. Finally for $q>0$
each $\alpha_j$ vanishes by evaluation on the representable
$V_j$. Thus $X_j\simeq P_0V_j\oplus P_n(V_j[w])$, with lift
\eqn{A_0=V_j,\qquad A_i=H_iA_{i-1},\quad z_i=\id\ (0<i<n),
       \qquad A_n=V_j[w].}
This proves the extension criterion
of Theorem~\ref{thm:intro-fixed-shape}(2) together with
Corollary~\ref{cor:coherent-lifts}.}

\cor{\label{cor:sharp-truncation}
For $j\ge0$ suppose $w+c_E(J)+j\ge d+m(d-1)$.
With the same requirements on the adjunction and the vertices
as in Theorem~\ref{thm:sharp-shape}, one can have
$\mathcal L_m(X)\simeq *$ and a lift of $X$ for which
$\pi_j\mathcal L(X)$ is nontrivial.}

\pf{Write again $n=m+1$, $t=d-1$. Choose $q,M$ with
$H^q(J,M)\ne0$ and $a=w+j+q-nt-1\ge0$. Use the same
construction with $H_n=L[t+a]$ and
$X=P_0 V\oplus P_n(V[w])$. This split diagram lifts by
the last construction in the proof of
Theorem~\ref{thm:sharp-shape}. As before the first $m$
stages are contractible and $K^{n+1}=0$. At the remaining
step $K^n X=P_n(\Phi V[n])$. Hence on choosing the lift we have
\aln{\mathcal L(X)&\simeq
 \Omega^\infty\Map(X,K^n X[1-n])\\
 &\simeq\Omega^\infty\Map(V[w],HM[nt+a+1]).}
The homotopy group in degree $j$ is $H^q(J,M)$. This proves
the truncation criterion of Theorem~\ref{thm:intro-fixed-shape}(2)
by \eqref{eq:lift-truncation} and
Corollary~\ref{cor:coherent-lifts}.}

\subsection{Relative bounds depending on the vertices}
\label{sec:relative-connectivity}

Let $u:I\ra J$ be a functor of small $\infty$-categories.
We first allow different bounds on the source and target
of a map of diagrams. For each vertex $i$ of $J$ fix
nonnegative integers $a_i,w_i$. We impose no boundedness or
monotonicity condition. For $s\in\ZZ$ put
\eqn{S_s=\{(i,j):w_i-a_j\ge s\}.}
For a discrete $k$-bimodule $M$ on $hJ$ write
$\operatorname{supp}M=\{(i,j):M(i,j)\ne0\}$. Put
\eq{\label{eq:relative-weight}
 c_E(u;a,w)=\sup\{s+q:\operatorname{supp}M\subset S_s,\
 H^q(u;M)\ne0\text{ for some }M,\ q\ge0\},
}
with $\sup\varnothing=-\infty$. For constant bounds $a,w$
we obtain $w-a+c_E(u)$.

\prop{[Relative connectivity]\label{prop:relative-connectivity}
Write $C=c_E(u;a,w)$. We have
\eq{\label{eq:relative-rectangle}
 C=\sup\{r-h+q:H^q(u;M)\ne0,\
 M(i,j)=0\text{ unless }w_i\ge r,\ a_j\le h\},
}
where $r,h,q\ge0$ are integers and $M$ varies.
Let $b\in\ZZ$. For every $D\in\cM$ we have
\eqn{D(i,j)\in\mathrm{Sp}_{\ge b+a_j-w_i}\text{ for all }i,j
 \quad\Longrightarrow\quad
 \Map_{\cM}(Q_u,D)\in\mathrm{Sp}_{\ge b-C}.}
Here a bound $+\infty$ means vanishing and a bound $-\infty$
imposes no condition.

Let $X,Y:J\ra\cA$ with $\cA$ as in
Theorem~\ref{thm:connectivity-dimension}, endowed with a
$t$-structure. Suppose
\eqn{[X_i,Z]=0\quad(Z\in\cA_{\ge w_i+1}),\qquad
 Y_j\in\cA_{\ge b+a_j}.}
Then
\eqn{\operatorname{fib}\bigl(\Map_{\Fun(J,\cA)}(X,Y)
 \lra\Map_{\Fun(I,\cA)}(u^*X,u^*Y)\bigr)
 \in\mathrm{Sp}_{\ge b-C}.}
In both assertions $C$ is the least possible uniform loss.}

\pf{One inequality in \eqref{eq:relative-rectangle} follows
by taking $s=r-h$. Conversely let $\operatorname{supp}M\subset S_s$.
Filter $M$ by the subbimodules
\eqn{F_hM(i,j)=
 \sum_{\substack{f:l\ra j\text{ in }hJ\\a_l\ge h}}
 \im\bigl(M(i,l)\xra{f_*}M(i,j)\bigr)\qquad(h\ge0).}
We have $F_0M=M$, and $F_hM(i,j)=0$ for $h>w_i-s$.
If $a_j>h$ the identity of $j$ gives $F_{h+1}M(i,j)=M(i,j)$.
Thus
\eqn{\operatorname{supp}(F_hM/F_{h+1}M)
 \subset\{(i,j):w_i\ge\max(0,h+s),\ a_j\le h\}.}

Put $N_h=M/F_hM$. We have $HM\simeq\lim_h HN_h$ since
the tower is eventually constant at each pair of vertices.
Suppose $H^q(u;F_hM/F_{h+1}M)=0$ for all $h$. The long
exact sequence for $N_{h+1}\ra N_h$ gives
\eqn{H^q(u;N_h)=0,\qquad
 H^{q-1}(u;N_{h+1})\twoheadrightarrow H^{q-1}(u;N_h),}
by induction from $N_0=0$. Hence $H^q(u;M)=0$ by the
Milnor sequence. For $q=0$ the negative cohomology vanishes
since $Q_u$ is connective, as follows from the colimit
formula for $u_!$ and the connectivity of $y$.
Thus a nonzero class in degree $q$ forces nonvanishing
in the same degree for some layer. Taking $r=\max(0,h+s)$
gives $r-h\ge s$, proving \eqref{eq:relative-rectangle}.

Suppose $D$ satisfies the stated bounds. For every $t\in\ZZ$
we have
\eqn{\operatorname{supp}\pi_tD\subset S_{b-t},\qquad
 \Map_{\cM}(Q_u,H\pi_tD[t])\in\mathrm{Sp}_{\ge b-C}.}
Indeed a nonzero homotopy group in degree $t-q$ gives
$b-t+q\le C$ by \eqref{eq:relative-weight}.
Fix $l<b-C$. Since $Q_u$ is connective,
\eqn{\pi_l\Map_{\cM}(Q_u,\tau_{\ge l}D)
 \xra{\sim}\pi_l\Map_{\cM}(Q_u,D).}
Put $T_t=\Map_{\cM}(Q_u,\tau_{\le t}\tau_{\ge l}D)$.
By the preceding estimate, starting with $T_{l-1}=0$,
\eqn{\pi_l T_t=0,\qquad
 \pi_{l+1}T_t\twoheadrightarrow\pi_{l+1}T_{t-1}
 \qquad(t\ge l).}
The Milnor sequence now gives $\pi_l\lim_t T_t=0$.
This proves the estimate by objectwise Postnikov completeness.
For the assertion on diagrams apply \eqref{eq:relative-mapping}
with $D(i,j)=\Map_{\cA}(X_i,Y_j)$. Indeed
\eqn{\pi_tD(i,j)=[X_i,Y_j[-t]]=0\qquad(t<b+a_j-w_i).}

To prove optimality, take $r,h,q,M$ as in
\eqref{eq:relative-rectangle}. Let
\eqn{B_r=k[hJ]/(\id_i:w_i<r),\qquad U_i=B_r(-,i),}
where we divide by the two-sided ideal generated by the
indicated identities. In the derived $\infty$-category
$\cA_r$ of right $B_r$-modules take
\eqn{X_i=U_i[r],\qquad Y_j=HM(-,j)[b+h].}
The first action on $M$ factors through $B_r$ by the row
condition. Evaluation gives $\pi_t\Map_{\cA_r}(U_i,Z)=\pi_t Z(i)$.
Since $U_i=0$ for $w_i<r$ and $Y_j=0$ for $a_j>h$, the two
diagrams satisfy the required bounds. Their mapping bimodule
is $D=HM[b+h-r]$. Thus the fiber of restriction has
\eqn{\pi_{b+h-r-q}\Map_{\cM}(Q_u,D)=H^q(u;M)\ne0.}
Taking the supremum proves both assertions.}

\eg{\label{eg:arrow-weights}
Let $J=[1]$ and write $v:\{0,1\}\ra J$ for the inclusion
of the two vertices. Then
\aln{c_E(v;a,w)&=w_0-a_1+1,\\
 c_E(\varnothing\ra J;a,w)&=
 \max\{w_0-a_0,w_1-a_1,w_0-a_1+1\}.}
Indeed the edge pullback gives the cochain complex for
$H^*(J,M)$ in degrees zero and one
\eqn{M(0,0)\oplus M(1,1)\lra M(0,1),\qquad
 (x,y)\mpt f_*x-f^*y,\quad f:0\ra1.}
For $H^*(v;M)$ only the last term remains, in degree one.
Each term can be tested by a bimodule supported at that
pair alone. In particular for $a_0=a_1=w_0=0$ and $w_1=d\ge2$
the absolute loss is $d$, whereas the uniform vertex bound
$w_0=w_1=d$ gives $d+1$.}

For $X:J\ra\cD_{\ge0}$ fix a connective lift $\lambda$ of
$u^*X$ and write $\lambda_m$ for its
image at stage $m$. Define the left terms by the fiber sequences
of spaces over $\lambda$ and $\lambda_m$
\eqn{\xymatrix{
 \mathcal L(X;\lambda)\ar[r]\ar[d]&
 \mathcal L(X)\ar[d]\ar[r]&\mathcal L(u^*X)\ar[d]\\
 \mathcal L_m(X;\lambda)\ar[r]&
 \mathcal L_m(X)\ar[r]&\mathcal L_m(u^*X).
 }}
Thus a lift includes its identification with $\lambda$ on $I$.

\thm{[Extension of a prescribed lift]\label{thm:relative-lifts}
Assume \eqref{eq:counit-fiber} with the hypotheses of
Theorem~\ref{thm:lift-tower}. Take $E=\mathbb S$ in general.
For $E=H\QQ$ assume that the mapping spectra in $\cD$ are
rational. Let $0\le a_i\le w_i$ and suppose
\eq{\label{eq:vertex-window}
 X_i\in\cD_{\ge a_i},\qquad [X_i,Z]=0
             \quad(Z\in\cD_{\ge w_i+1}).}
Put $C=c_E(u;a,w)$ and $b_m=d+m(d-1)$. Then
\enmt{\item if $C\le b_m$, every point of $\mathcal L_m(X;\lambda)$
extends to a lift over $\lambda$,
\item if $C+j<b_m$ for $j\ge0$, then
\eqn{\tau_{\le j}\mathcal L(X;\lambda)
 \xra{\sim}\tau_{\le j}\mathcal L_m(X;\lambda).}}
Both inequalities are necessary for the respective assertions
to hold uniformly if the intervals $[a_i,w_i]$ have a common
point. The same holds without this intersection hypothesis
if the objects of $hJ$ admit a grading by $0,\ldots,N$ strictly
increasing along each morphism between distinct objects.

Under either hypothesis, if the first inequality fails we can take
$\mathcal L_m(X;\lambda)\simeq *$ and
$\mathcal L_{m+1}(X;\lambda)=\varnothing$.
If the second fails we can take $\mathcal L_m(X;\lambda)\simeq *$
and $\mathcal L(X;\lambda)$ pointed with nonzero $\pi_j$.
In both examples $K^{m+2}=0$.}

\pf{Over a point of the relative stage $m$, put
\eqn{D_m=\operatorname{fib}\bigl(\Map_J(X,B_m)
 \lra\Map_I(u^*X,u^*B_m)\bigr),\qquad B_m\simeq K^{m+1}X[-m].}
By Lemma~\ref{lem:section-fibers}, $\lambda_{m+1}$ supplies
a null homotopy of $u^*\delta_m$ after transport along the
specified identification at stage $m$. Thus we obtain a point
\eqn{\widetilde\delta_m\in\Omega^\infty(D_m[1]),\qquad
 [\widetilde\delta_m]\in\pi_{-1}D_m.}
Indeed, in the cartesian square
\eqn{\xymatrix{
 \Omega^\infty(D_m[1])\ar[r]\ar[d]&
 \operatorname{map}_J(X,B_m[1])\ar[d]\\
 {*}\ar[r]^-{0}&\operatorname{map}_I(u^*X,u^*B_m[1])
 }}
a path from $\widetilde\delta_m$ to zero is precisely a null
homotopy of $\delta_m$ together with the required homotopy
on $I$. This is the fiber of the relative step.
By Proposition~\ref{prop:relative-connectivity} we obtain
\eqn{(B_m)_i\in\cD_{\ge b_m+a_i},\qquad
 D_m\in\mathrm{Sp}_{\ge b_m-C}.}
Thus the obstruction
vanishes for $b_m\ge C$, and the nonempty fibers are torsors
under $\Omega^\infty D_m$. The bounds increase with $m$.
The limit of the relative stages is $\mathcal L(X;\lambda)$
since limits commute with fibers. As in
Theorem~\ref{thm:lift-tower} this proves sufficiency.

For any integer $l\le C$ we claim there are $r,h,q\ge0$
and $M$ with
\al{\label{eq:window-witness}
 &r-h+q\ge l,\qquad H^q(u;M)\ne0,\\
 &M(i,j)=0\quad\text{unless }
        a_i\le r\le w_i,\quad a_j\le h\le w_j.\notag}
If $p$ lies in all the intervals, use
\eqref{eq:relative-rectangle} and replace $(r,h)$ by
$(\max(r,p),\min(h,p))$. We may take $p$ integral.
For a grading $g$ as in the statement take a witness in
\eqref{eq:relative-weight} and filter it by the subsets
\eqn{\{(i,j):g(j)-g(i)\ge v\},\qquad -N\le v\le N+1.}
The difference cannot decrease along a morphism in
$hJ^{\op}\times hJ$ and strictly increases if the pair changes.
Thus extension by zero defines subbimodules $F^vM$ and
\eqn{H^q(u;F^vM/F^{v+1}M)=
 \prod_{g(j)-g(i)=v} H^q(u;M_{ij}),}
where $M_{ij}$ is supported at $(i,j)$ with the original
endomorphism actions. Here we used preservation of products
by $H^q(u;-)$. By the long exact sequences for this finite
filtration some factor is nonzero. Take $r=w_i$, $h=a_j$
and use that factor for $M$.

Write $n=m+1$, $t=d-1$, so $b_m=nt+1$. We use the construction
of Theorem~\ref{thm:sharp-shape} with
\eqn{B=k[hJ]/(\id_i:r\notin[a_i,w_i]),\qquad
      B'=k[hJ]/(\id_i:h\notin[a_i,w_i]).}
The bimodule $M$ factors through $B^{\op}\times B'$.
Let $U_i=B(-,i)$, $V_i=B'(-,i)$ in the derived categories of
right modules, and take $\cA$ to be the product of these two
stable $\infty$-categories. Place $U$ in the first factor and
$V$ in the second. Put
\eqn{L(P,P')=(P'\otm_{B'}^{\mathbf L}M,0),\qquad
 LV_j=HM(-,j),\qquad \Map_{\cA}(U_i,LV_j)=HM(i,j).}
The derived tensor product preserves connectivity by projective
resolutions in nonnegative degrees. For $e\ge0$ take
\eqn{H_i=[t]\ (1\le i<n),\qquad H_n=L[t+e],\qquad
 \Phi=L[nt+e].}
Use the same adjunction, with $X_0=V[h]$ and $X_i=0$ for
$0<i<n$ in the notation for its entries. Choose a triangle
of $J$-diagrams
\eq{\label{eq:relative-last}
 \Phi V[h+1]\xra{u_X}X_n\lra U[r]\xra{\alpha}\Phi V[h+2].}
At a vertex $i$ we have a triangle
\eqn{P_0(V_i[h])\lra X(i)\lra P_n(U_i[r]).}
Both outer terms satisfy \eqref{eq:vertex-window} by
evaluation, since the representable is zero if its shift
lies outside the interval. Hence so does $X(i)$. As before,
$K^aX$ for $0<a<n$ is supported at the intermediate entry
$a$. Thus the first $m$ stages on $J$ and on $I$, and hence
also the relative stages, are contractible.

We need the space of lifts, including its restriction map.
For any $v:D\ra J$, a lift of $v^*X$ identifies $A_0$ with
$v^*V[h]$ and makes $z_i$ an equivalence for $i<n$.
These data have contractible space of choices, and $Q(A)=0$
in \eqref{eq:sharp-prefix}. By \eqref{eq:sharp-pushout} it
remains to choose $A_n$ and an equivalence
\eqn{\xymatrix{
 v^*\Phi V[h+1]\ar[r]\ar[dr]_{v^*u_X}&
 v^*\Phi V[h+1]\oplus A_n\ar[d]^{\sim}\\
 &v^*X_n .
 }}
Taking cofibers identifies $A_n$ with $v^*U[r]$. Conversely,
a section of $v^*X_n\ra v^*U[r]$ gives the equivalence by
addition. All entries so obtained are connective. We get,
naturally in $v$,
\eqn{\mathcal L(v^*X)\simeq
 \{\text{null homotopies of }v^*\alpha\}.}
Consequently a lift $\lambda$ on $I$ specifies a relative
class $\widetilde\alpha$, and $\mathcal L(X;\lambda)$ is
its space of null homotopies.

If $C>b_m$, use \eqref{eq:window-witness} for $l=nt+2$
and take $e=r-h+q-nt-2$. By \eqref{eq:relative-mapping}
we may choose
\eqn{0\ne[\widetilde\alpha]\in H^q(u;M)=
 \pi_0\Map_{\cM}(Q_u,HM[h+nt+e+2-r]).}
This choice gives both $\alpha$ and $\lambda$, even if the
absolute class is zero. Thus $\mathcal L(X;\lambda)$ is
empty. Since $K^{n+1}=0$, all steps after stage $n$ are
equivalences.

If $C+j\ge b_m$, take $l=nt+1-j$, $e=r-h+q+j-nt-1$
and the zero relative class with its constant representative.
The pointed space of lifts is now
\eqn{\mathcal L(X;\lambda)\simeq
 \Omega^\infty\Map_{\cM}(Q_u,HM[h+nt+e+1-r]),\qquad
 \pi_j\mathcal L(X;\lambda)=H^q(u;M)\ne0.}
This proves both assertions and Theorem~\ref{thm:intro-relative}
on the extension of lifts.}

The rationality hypothesis in Theorem~\ref{thm:relative-lifts}
is necessary for the bound with $E=H\QQ$. For example,
take $I=\varnothing$, $J=B(\ZZ/p)$ for a prime $p$, and
$a=w=0$. By Example~\ref{eg:diagonal} we have
\eqn{c_{H\QQ}(u)=0,\qquad c_{\mathbb S}(u)=\infty.}
Indeed averaging splits the rational augmentation, whereas
the periodic resolution with differentials $1-\sigma$ and
$1+\cdots+\sigma^{p-1}$ for a generator $\sigma$ gives
$H^r(\ZZ/p,\ZZ/p)=\ZZ/p$ in every degree. Thus by
Theorem~\ref{thm:sharp-shape} no finite stage suffices
uniformly over all stable targets in this example.

\eg{\label{eg:prescribed-null}
Let $J=*$, $u:S^{s-1}\ra *$ and $s=b_m+1$, with $a=w=0$.
In this case
\eqn{Q_u\simeq\operatorname{cofib}(E\otm\Sigma^\infty_+ S^{s-1}\ra E)
 \simeq E[s],\qquad H^s(u;k)=k,\qquad H^s(J;k)=0.}
Take a generator for $\widetilde\alpha$ in the preceding
proof. The diagram on $J$ lifts since $\alpha$ is null.
There is a unique compatible choice through stage $m$ up to
contractible ambiguity, but the specified lift on $S^{s-1}$
does not extend.}

\rk{The extra hypotheses for necessity cannot both be dropped
in general. Take the product of $B\ZZ^3$ with the groupoid on
two uniquely isomorphic objects, and use the empty restriction.
Give these objects intervals $[0,0]$ and $[1,1]$. Their values
must be equivalent, so both are zero by \eqref{eq:vertex-window}.
On the other hand the constant bimodule $k$ has nonzero
cohomology in degree three. Its support lies in $S_{-1}$.
Replacing $\ZZ^3$ by $\ZZ^h$ gives $C\ge h-1$ with only the
zero diagram to lift.}

\cor{[One extension of scalars]\label{cor:one-ring-map}
Fix $E,d,m$. For any small collection of data
$(u,a,w)$ satisfying either hypothesis for necessity in
Theorem~\ref{thm:relative-lifts}, a single map of connective
associative $Hk$-algebras $S\ra T$ suffices for all the
counterexamples of that theorem, including all $j\ge0$.
Extension of scalars is conservative, its counit fiber
raises connectivity by at least $d$ and $K^{m+2}=0$. Each vertex
of the diagram over $T$ is an extension of two shifted
retracts of $T$. In particular the tests may be made with
pointwise perfect diagrams.}

\pf{Choose one witness as in \eqref{eq:window-witness} for
each failed inequality. Index these choices by $\gamma$,
including the excess $e_\gamma$ used in the proof.
Form the disjoint union of all pairs $B_\gamma,B'_\gamma$
with zero morphism modules between distinct components.
Write $B(x,y)$ for its morphism modules. Take the ordinary
unital $k$-algebra
\eqn{D=k\oplus\bigoplus_{x,y} B(x,y)}
obtained by adjoining a unit to the algebra of finite
matrices, with multiplication by composition. For
$f_x=\id_x$ we have
\eqn{f_yDf_x=B(x,y),\qquad
 \Hom_D(f_xD,P)=P f_x.}
Use right $HD$-modules for $\cA$. The diagrams $U,V$ for
each witness are now given by the corresponding $f_xD$.
They factor through $hJ$, and their terms are retracts of $D$.

Make $\bigoplus_{i,j} M_\gamma(i,j)$ a $D$-bimodule by
the left action of $B'_\gamma$ and the right action of
$B_\gamma$, with all other components acting by zero and
the adjoined unit acting by the identity. Denote this
bimodule by $N_\gamma$. Take
\eqn{H_i=[t]\quad(i<n),\qquad
 H_n(P)=P\otm_{HD}\bigoplus_\gamma HN_\gamma[t+e_\gamma].}
For $V_j$ in the $\gamma$-component all other summands
vanish upon tensoring, and
\eqn{\Map_{\cA}(U_i,H_nV_j)\simeq HM_\gamma(i,j)[t+e_\gamma].}
This is the bimodule calculation used in \eqref{eq:relative-last}.
Thus the same adjunction works simultaneously for all the
chosen examples.

In the categories $\cC,\cD$ of the construction
let $P_{\cC},P_{\cD}$ be the sums of the free objects on $HD$
at the $n+1$ entries. In adjoining an arrow $D'P\ra R$ as in
the proof of Theorem~\ref{thm:sharp-shape}, the free objects
on the previous entries and on the new entry are respectively
\eqn{(P,D'P,\id),\qquad(0,R,0).}
Here $D'$ in the triple denotes the attaching functor. These
constructions are $Hk$-linear. The successive pullbacks use
colimit preserving functors between presentable categories,
so are presentable by \cite[Proposition~5.5.3.13]{htt}.
For $\cE=\cC,\cD$ we have
\eqn{P_{\cE}\in\cE_{\ge0},\qquad
 \Map_{\cE}(P_{\cE},Z)\simeq
 \bigoplus_{i=0}^n\Map_{HD}(HD,Z_i)\simeq\bigoplus_{i=0}^n Z_i.}
Since colimits are computed on entries, both sums are compact
generators.

The functor $G$ leaves entries unchanged. Hence
$FP_{\cC}\simeq P_{\cD}$ and $F$ induces
\eqn{S=\End_{\cC}(P_{\cC})\lra T=\End_{\cD}(P_{\cD}).}
Both algebras are connective. By \cite[Theorem~7.1.2.1]{ha}
mapping out of the generators identifies the categories with
right modules, with their usual $t$-structures. Under these
identifications $G$ is restriction of scalars by the adjunction
\eqn{\Map_{\cC}(P_{\cC},GZ)\simeq\Map_{\cD}(FP_{\cC},Z),}
which respects the right action by precomposition. Thus
$F$ is extension of scalars. Finally $P_0(V_i)$ and
$P_n(U_i)$ are retracts of $P_{\cD}$. This proves the assertion
on the vertices and completes the proof of
Theorem~\ref{thm:intro-relative}.}

\rk{\label{rk:all-stages}
One can fix the ring map even as $m$ varies, retaining
$K^{m+2}=0$ on the factor used at stage $m$. Write $S_m\ra T_m$
for the preceding maps. They have $d$-connective cofiber.
Indeed the unit on each entry is the cofiber map of $z_i$,
by \eqref{eq:sharp-pushout}, with the identity at $i=0$.
Thus the unit fiber raises connectivity by $d-1$. Apply this
to the free generator.

Take the map $S\ra T$ of filtered colimits, with
\eqn{S=\colim_{B\subset\NN,\ B\ {\rm finite}}
 \left(Hk\times\prod_{m\in B}S_m\right)}
and similarly for $T$, indexing the stages from zero.
Each new coordinate uses the unit map from $Hk$. The cofiber
is still $d$-connective. For each $m$ the central idempotent
$e_m$ cuts out $S_m\ra T_m$ as a direct factor. The stages
on this factor are unchanged since the adjunction splits
as a product and the stages on the zero object are contractible.
Suppose $Y\otm_S T=0$. By conservativity on each factor
and the projection $T\ra Hk$, we get
\aln{(Ye_m)\otm_{S_m}T_m&\simeq (Y\otm_S T)e_m=0,
                      \qquad Ye_m=0,\\
 Y\otm_S Hk&\simeq(Y\otm_S T)\otm_T Hk=0.}
Tensoring $\bigoplus_m Se_m\ra S\ra Hk$ with $Y$ now gives
$Y=0$. The assertion on the counit fiber's
connectivity follows from the split multiplication sequence
in the proof of Corollary~\ref{cor:ring-tower}.}

\subsection{Simultaneous restriction of diagrams and coefficients}
\label{sec:two-restrictions}

Let $g:\cA\ra\cB$ be a colimit preserving symmetric monoidal
functor between presentable stable symmetric monoidal
$\infty$-categories. Assume the tensor products preserve colimits
separately. We suppose the $t$-structures are left complete,
the units and tensor products of connective objects are
connective, and $g$ is $t$-exact. We allow $\cB=0$. Put
\eq{\label{eq:sections-pair}
 \Gamma_g(Z)=\operatorname{fib}\bigl(
 \Map_{\cA}(\unitobj,Z)\lra\Map_{\cB}(\unitobj,gZ)\bigr).
}
For example, for restriction of sheaves from $X$ to an open
$U$, this is the spectrum of sections with support in $X-U$.

Let $u:I\ra J$ be as in \S\ref{sec:relative-diagrams}.
Use $E=\mathbb S$ in the definition of $Q_u$. For a bimodule
$D:J^{\op}\times J\ra\cA$ put
\aln{\Psi_{g,u}(D)&=\Map_{\cM}(Q_u,\Gamma_g D),\\
 H^q_g(u;M)&=\pi_{-q}\Psi_{g,u}(M)
 \qquad(M:(hJ)^{\op}\times hJ\ra\cA^\heartsuit).}
The functor $\Gamma_g$ is applied entry by entry. For the
second line we regard $M$ as a diagram in $\cA$. With
$S_s$ as in \S\ref{sec:relative-connectivity} define
\eq{\label{eq:two-loss}
 C_g(u;a,w)=\sup\{s+q:\operatorname{supp}M\subset S_s,\
                    H^q_g(u;M)\ne0\},\qquad \sup\varnothing=-\infty .
}
Here $s\in\ZZ$ and $q\ge0$. Negative cohomology vanishes
since the units and $Q_u$ are connective.

Let $S\ra T$ be a map of connective associative algebras
in $\cA$ with $d$-connective cofiber, $d\ge2$. For
$X:J\ra\operatorname{RMod}_T(\cA)_{\ge0}$ we prescribe connective lifts
under extension of scalars on the other three corners of
\eq{\label{eq:two-restrictions}
 \xymatrix@C=45pt{
 X\ar[r]^-{u^*}\ar[d]_g&u^*X\ar[d]^g\\
 gX\ar[r]^-{u^*}&u^*gX .
 }}
Thus the data $\lambda$ include an identification of the
two induced lifts on the lower right over $u^*gX$.
For $l=m$ or $\infty$ put $\mathcal L_\infty=\mathcal L$ and
\eqn{\mathcal L_l(X;\lambda)=\operatorname{fib}_{\lambda_l}
 \left(\mathcal L_l(X)\lra
 \mathcal L_l(u^*X)\times_{\mathcal L_l(u^*gX)}
                       \mathcal L_l(gX)\right).}
We use $S\ra T$ on the top row and $gS\ra gT$ on the
bottom row. Extension of scalars commutes with $g$ by the
bar construction, and restriction commutes with $g$ by definition.
Thus the square induces maps of the towers.

\thm{[Two restrictions]\label{thm:two-restrictions}
Let $0\le a_i\le w_i$. Suppose each $X_i$ has a left
$T$-module dual $X_i^\vee$, so that naturally in $Z$
\eq{\label{eq:internal-window}
 \underline{\Hom}_T(X_i,Z)\simeq Z\otm_T X_i^\vee,\qquad
 X_i\in\cA_{\ge a_i},\quad X_i^\vee\in\cA_{\ge-w_i}.
}
Here the internal Hom is in $\cA$, and the equivalence is
induced by evaluation. Put $C=C_g(u;a,w)$ and $b_m=d+m(d-1)$.
\enmt{\item If $C\le b_m$, every point of $\mathcal L_m(X;\lambda)$
extends to a lift.
\item If $C+j<b_m$ for $j\ge0$, then
$\tau_{\le j}\mathcal L(X;\lambda)\ra
 \tau_{\le j}\mathcal L_m(X;\lambda)$ is an equivalence.}
Fix $g,u,a,w,d,m$. If the intervals have a common point
or $hJ$ admits the finite grading of Theorem~\ref{thm:relative-lifts},
both bounds are necessary for the respective uniform assertions.
For necessity it suffices to take algebras with $K^{m+2}=0$
and vertices which are extensions of two shifted retracts of $T$,
with shifts in the assigned intervals.}

\pf{We first check the hypotheses on the adjunction.
By \cite[Corollary~4.2.3.7]{ha} restriction of scalars preserves
limits and colimits and the module categories are presentable.
Their $t$-structures and Postnikov limits are computed on
underlying objects. Indeed for a right $T$-module $P$ the maps
\eqn{(\tau_{\ge0}P)\otm T^{\otm l}\lra P\qquad(l\ge0)}
factor coherently through $\tau_{\ge0}P$, since all the sources
are connective and the induced maps of mapping spaces are
equivalences. This gives the connective cover, with orthogonality
by the free module resolution. Left completeness follows by
taking limits of truncation towers on underlying objects.

Write $F=-\otm_S T$, let $G$ be restriction and put
$D_0=\operatorname{cofib}(S\ra T)$. The bar construction
\cite[\S4.4.2]{ha} gives
\eqn{\operatorname{cofib}(Y\ra GFY)\simeq Y\otm_S D_0,\qquad
 G K Z\simeq GZ\otm_S D_0 .}
For the second formula use the retraction $G\varepsilon_Z$
of $\eta_{GZ}$. If $Y\in\cA_{\ge b}$ and $FY=0$, the first
formula gives $Y\in\cA_{\ge b+d-1}$. Iteration gives $Y=0$.
The second formula gives \eqref{eq:counit-fiber}. The same
argument applies in $\cB$.

We claim that
\eq{\label{eq:internal-connectivity}
 D(i,j)\in\cA_{\ge b+a_j-w_i}\quad\Longrightarrow\quad
 \Psi_{g,u}(D)\in\mathrm{Sp}_{\ge b-C}.
}
Indeed $\Psi_{g,u}$ sends diagrams in degrees $\le l-1$
to spectra in degrees $\le l-1$, by connectivity of the
units and $Q_u$. It commutes with limits of Postnikov towers,
since $g$ is $t$-exact and both categories are left complete.
For $l<b-C$ it therefore suffices to consider
\eqn{T_v=\Psi_{g,u}(\tau_{\le v}\tau_{\ge l}D),\qquad
 \operatorname{fib}(T_v\ra T_{v-1})=
        \Psi_{g,u}(\pi_vD)[v]\quad(v\ge l).}
We have $\operatorname{supp}\pi_vD\subset S_{b-v}$. A nonzero
group of the fiber in degree $v-q$ gives $b-v+q\le C$.
Thus $\pi_lT_v=0$ and $\pi_{l+1}T_v\ra\pi_{l+1}T_{v-1}$
is surjective. The Milnor sequence proves the claim.

For $Y:J\ra\operatorname{RMod}_T(\cA)$ the total fiber
of the square of mapping spectra is
\eq{\label{eq:two-maps}
 \operatorname{tfib}
 \left(\vcenter{\hbox{$\xymatrix@C=23pt{
 \Map_J(X,Y)\ar[r]\ar[d]&\Map_I(u^*X,u^*Y)\ar[d]\\
 \Map_J(gX,gY)\ar[r]&\Map_I(u^*gX,u^*gY)
 }$}}\right)
 \simeq\Psi_{g,u}\bigl((i,j)\mpt Y_j\otm_T X_i^\vee\bigr).
}
Indeed $g$ preserves the duality maps and relative tensor
products. Take the horizontal fibers by \eqref{eq:relative-mapping},
then the vertical fiber. For $Y=B_m=K^{m+1}X[-m]$ we have
\eqn{(B_m)_j\otm_T X_i^\vee\in\cA_{\ge b_m+a_j-w_i}.}
Write $D_m$ for \eqref{eq:two-maps} with $Y=B_m$.
At a prescribed point $z$ of stage $m$ the two null homotopies
of the restrictions of $\delta_m$, together with their
identification on $I$ in $\cB$, give
\eqn{\widetilde\delta_m\in\Omega^\infty(D_m[1]),\qquad
  [\widetilde\delta_m]\in\pi_{-1}D_m.}
Taking paths to zero commutes with pullbacks. Hence
\eqn{\operatorname{fib}_z(\mathcal L_{m+1}(X;\lambda)\ra
 \mathcal L_m(X;\lambda))\simeq
 \operatorname{Path}_{\Omega^\infty(D_m[1])}(\widetilde\delta_m,0).}
By \eqref{eq:internal-connectivity} we have
$D_m\in\mathrm{Sp}_{\ge b_m-C}$. Apply the argument of
Theorem~\ref{thm:relative-lifts}. In particular all steps
are equivalences for $C=-\infty$.

For necessity we need \eqref{eq:window-witness} for $H^q_g$.
In the common point case form $F_hM$ of
Proposition~\ref{prop:relative-connectivity} in the heart,
taking sums of images there. We have
\eqn{\coprod\nolimits_{\alpha}^{\cA^\heartsuit}M_\alpha
       \simeq\tau_{\le0}\biggl(\coprod\nolimits_{\alpha}^{\cA}
       M_\alpha\biggr).}
The tower $M/F_hM$ is eventually
constant at each pair, also after applying $g$. Consequently
\eqn{\Psi_{g,u}(M)\simeq\lim_h\Psi_{g,u}(M/F_hM).}
If all layers have zero $H_g^q$, the exact sequences give
\eqn{H_g^q(u;M/F_hM)=0,\qquad
 H_g^{q-1}(u;M/F_{h+1}M)\twoheadrightarrow H_g^{q-1}(u;M/F_hM).}
The Milnor sequence gives a rectangle as before, which we
adjust using the common point. In the graded case use the
finite filtration by the difference of the grades. The
decomposition by pairs is preserved by $g$, since at each
pair at most one factor is nonzero. Thus for each integer
$l\le C$ we have
\aln{&H^q_g(u;M)\ne0,\qquad r-h+q\ge l,\\
 &M(i,j)=0\quad\text{unless}\quad
          r\in[a_i,w_i],\quad h\in[a_j,w_j].}

We realize this $M$ by modules in $\cA$. Take two copies
of $hJ$, killing the identities outside the indicated row
and column sets, respectively. In each copy collapse all
maps factoring through a killed identity to zero. Let $D$
be the unital algebra of finite matrices as in
Corollary~\ref{cor:one-ring-map}, now in $\cA$. Explicitly,
\eqn{D=\unitobj\oplus\bigoplus_{f\ne0}\unitobj,\qquad
 N=\bigoplus_{i,j}M(i,j).}
Both sums are in $\cA$. In particular $N$ is connective.
For $D$ take the reduced algebra of the pointed monoid of
arrows, with noncomposable products zero and a unit adjoined.
For arrows $f:i'\ra i$ in the first copy and $f':j\ra j'$
in the second, use the actions
\eqn{\unitobj_{f'}\otm M(i,j)\otm\unitobj_f
 \simeq M(i,j)\xra{f'_* f^*}M(i',j'),}
with zero for unmatched indices and the identity for the unit.
The support condition makes the actions factor through the
quotients. On each word of arrows the coherences are those
of $M$, since maps between heart objects form discrete spaces.
Taking sums gives the bimodule structure on $N$.
With $f_i,f'_j$ the two
identity idempotents, the diagrams $U_i=f_iD$, $V_j=f'_jD$
of right modules satisfy
\eq{\label{eq:corner-internal}
 \underline{\Hom}_D(U_i,V_j\otm_D N)\simeq f'_jNf_i=M(i,j).
}
Indeed $f_iD$ is the sum on arrows with target $i$ in the
first copy, and arrows act by composition. The same description
applies in the second copy. These constructions commute with
$g$.

Put $n=m+1$, $t=d-1$. Use the adjunction of
Theorem~\ref{thm:sharp-shape} on right $D$-modules with
\eqn{H_i=[t]\quad(i<n),\qquad
 H_n=(-\otm_D N)[t+e],\qquad \Phi=H_n\cdots H_1,\quad e\ge0.}
For $\cE=\cC,\cD$ let $P_{\cE}$ be the sum of the free
tuples on $D$ at all entries, as in Corollary~\ref{cor:one-ring-map}.
The attaching and free functors are $\cA$-linear and preserve
colimits, as does evaluation. We have the adjunction
\eqn{\cA\ \substack{\xrightarrow{\quad -\otm P_{\cE}\quad}\\[-2pt]
                     \xleftarrow[\quad R_{\cE}\quad]{}}
 \ \cE,\qquad R_{\cE}(Z)=\bigoplus_{i=0}^n Z_i}
on underlying objects. Since $R_{\cE}$ is conservative
and preserves geometric realizations, the Barr--Beck theorem
\cite[Theorem~4.7.3.5]{ha} identifies $\cE$ with modules
for the monad
\eqn{W\mpt R_{\cE}(W\otm P_{\cE})
 \simeq W\otm R_{\cE}(P_{\cE}).}
Write $A_{\cE}=R_{\cE}(P_{\cE})$. The counit from the free
tuple on $\bigoplus Z_i$ is induced by the projections to $Z_i$.
Tensoring with $W$ preserves these projections and the free
tuples. Thus the unit and multiplication are given by tensoring
with the maps
\eqn{\unitobj\xra{\eta}A_{\cE},\qquad
 A_{\cE}\otm A_{\cE}\simeq R_{\cE}(A_{\cE}\otm P_{\cE})
             \xra{R_{\cE}(\varepsilon_{P_{\cE}})}A_{\cE}.}
These are the unit and composition of the internal endomorphism
algebra of $P_{\cE}$. The finite sum detects the bounds on the
entries, so the equivalence identifies the $t$-structures.
This uses no compactness of $\unitobj$.

Now $G$ leaves the entries unchanged, so $FP_{\cC}\simeq P_{\cD}$.
The map of internal endomorphism algebras is
\eqn{S=R_{\cC}(P_{\cC})\lra R_{\cD}(P_{\cD})=T.}
Adjunction identifies $G$ with restriction along it, by
precomposition on internal Hom. The free tuples are connective.
By \eqref{eq:sharp-pushout} the cofiber of the unit on a
tuple $A$ has entries $0$ and $H_i A_{i-1}[1]$ for $i>0$.
Taking $A=P_{\cC}$ gives
\eqn{\operatorname{cofib}(S\ra T)\simeq
 \bigoplus_{i=1}^n H_i((P_{\cC})_{i-1})[1]\in\cA_{\ge d}.}
Applying $g$ preserves the free tuples, the sums
of entries and the counits defining the actions. Thus over
$gS\ra gT$ we get precisely the same construction with
$gD,gN$. In particular $K^{n+1}=0$ on both rows.

Take $X_0=V[h]$, the intermediate entries zero and the
last entry as in \eqref{eq:relative-last}. At each vertex
we have mutually dual triangles
\aln{P_0(V_i)[h]&\lra X(i)\lra P_n(U_i)[r],\\
 P_n(U_i)^\vee[-r]&\lra X(i)^\vee\lra P_0(V_i)^\vee[-h].}
The outer terms are shifts of retracts of the free module.
A summand whose shift is outside the interval is zero.
Thus \eqref{eq:internal-window} holds. For the diagram $Z$ at
any corner of \eqref{eq:two-restrictions} we get
\eqn{\Map(Z,K^aZ)=0\quad(0<a<n),\qquad \mathcal L_m(Z)\simeq *,}
using the support at the intermediate entry $a$.
The splitting calculation following
\eqref{eq:relative-last} is natural under both restrictions.
By \eqref{eq:corner-internal} the last attaching map together
with the three prescribed data therefore amounts to a point
\eqn{\widetilde\alpha\in\Omega^\infty
           \Psi_{g,u}(M)[h+nt+e+2-r].}
The space of lifts is its space of paths to zero. If $C>b_m$,
use $l=nt+2$, $e=r-h+q-l$ and a nonzero class in $H^q_g(u;M)$.
If $C+j\ge b_m$, take $l=nt+1-j$, $e=r-h+q-l$ and the
constant zero class. The lift space then has
$\pi_j=H^q_g(u;M)\ne0$. This proves necessity.}

\cor{[Addition of cohomological dimensions]\label{cor:two-loss}
Let $\kappa$ be a field. Suppose $\cA,\cB$ are symmetric
monoidal over $\MMod_{H\kappa}$ and $g$ is linear over
$\MMod_{H\kappa}$. Use \eqref{eq:relative-weight} with
$E=H\kappa$ and $k=\kappa$ to define $c_{H\kappa}(u;a,w)$.
Put
\eqn{p_g=\sup\{p\ge0:\pi_{-p}\Gamma_g(M)\ne0
                        \text{ for some }M\in\cA^\heartsuit\}.}
Then
\eq{\label{eq:add-loss}
 C_g(u;a,w)\le p_g+c_{H\kappa}(u;a,w).
}
A sum with $-\infty$ is understood to be $-\infty$.
Equality holds in either of the following cases.
\enmt{\item $hJ$ is a poset of finite height.
\item Coproducts of copies of any heart object $M$ are discrete
in $\cA$ and for every set $B$ we have
$\bigoplus_B\Gamma_g(M)\simeq\Gamma_g(\bigoplus_B M)$
by the natural map.}}

\pf{For a heart bimodule $M$ supported on $S_s$, the diagram
$\Gamma_g M$ is supported there and vanishes for $p_g=-\infty$.
Otherwise it has degrees in $[-p_g,0]$ by definition.
Since $\Gamma_g$ takes values in $H\kappa$-modules and
extension of scalars commutes with left Kan extension,
\eqn{Q_u\otm H\kappa\simeq
   \operatorname{cofib}\bigl(u_!u^*y_{H\kappa}\ra y_{H\kappa}\bigr),}
where $y_{H\kappa}$ denotes the Yoneda diagram over $H\kappa$.
Put $L_p=\pi_{-p}\Gamma_g M$ and $c=c_{H\kappa}(u;a,w)$.
For each Postnikov layer we get
\eqn{\pi_{-p-q}\Map_{\cM}(Q_u,HL_p[-p])=
 H^q(u;L_p)=0\qquad(s+q>c).}
This proves \eqref{eq:add-loss} for finite $p_g$. If
$c=-\infty$ each individual layer gives zero. Even for
$p_g=\infty$, to compute degree $l\le0$ it suffices to use
the finitely many layers in $[l,0]$, since $Q_u$ is connective.

Take $\pi_{-p}\Gamma_g(M_0)\ne0$ and a $\kappa$-linear bimodule
$L$ supported on $S_s$ with $H^q(u;L)\ne0$. In case (2)
use $L\otm_\kappa M_0$ in the heart. Indeed, by the coproduct
hypothesis and naturality,
\eqn{\Gamma_g(L\otm_\kappa M_0)\simeq L\otm_\kappa\Gamma_g(M_0).}
Splitting the complex $\Gamma_g(M_0)$ over $\kappa$ exhibits
$L[-p]$ as a retract. Thus $C_g(u;a,w)\ge s+p+q$.

In case (1), grade $hJ$ by the longest chain ending at each
vertex. Apply the filtration of Theorem~\ref{thm:relative-lifts}.
Since endomorphisms are identities, for some $(i,j)$ and some
vector space $V$ we get
\eqn{H^q(u;V\otm_\kappa\kappa_{ij})\ne0,}
where $\kappa_{ij}$ has value $\kappa$ at this pair and zero
elsewhere. Now $V$ is a retract of a product of copies of
$\kappa$. Since
\eqn{H^q(u;\prod_B\kappa_{ij})=\prod_B H^q(u;\kappa_{ij}),}
we have $H^q(u;\kappa_{ij})\ne0$. Using $M_0$ at this pair
requires no infinite coproducts. Taking suprema proves equality.

For the sheaves of Theorem~\ref{thm:intro-two}(1), restriction is exact and
symmetric monoidal. The dual of a shifted finite free summand
has the opposite shift, and duality reverses extensions.
Thus \eqref{eq:internal-window} holds, and the examples in
Theorem~\ref{thm:two-restrictions} have the required vertices.
This proves Theorem~\ref{thm:intro-two}(1).}

\cor{[Sheaves]\label{cor:site-lifts}
Let $X$ be the terminal object of a small site with topology
defined by a complete regular cd-structure bounded by a density
structure $D$. Suppose $\dim_D V$ is uniformly bounded for
the objects $V$ of the site. Take $\cA$ to be the unbounded
derived category of sheaves of rational vector spaces, and
$g$ restriction to the slice over $U$ or the functor to zero.
Then Theorem~\ref{thm:two-restrictions} applies, with
\eqn{p_g\le\max\{\dim_D X,1+\dim_D U\}}
in the first case and $p_g\le\dim_D X$ in the second.
If $hJ$ is a poset of finite height the exact loss is
$p_g+c_{H\QQ}(u;a,w)$.}

\pf{We use Voevodsky's vanishing theorem
\cite[Theorem~2.27]{voevodsky10cd}, formulated for abelian
sheaves on the slice over any $V$. On further slices the
distinguished squares and their refinements acquire the
map to the base by composition. Regularity is inherited and
$\dim_D(W\ra V)\le\dim_D W$. Thus we get
\eqn{R^i\Gamma(V,M)=0\quad(i>\dim_D V)}
for every rational sheaf $M$ on the slice. Indeed the
forgetful functor to abelian sheaves preserves injectives
by exactness of rationalization. The long exact sequence
for \eqref{eq:sections-pair} gives the stated bounds.
The tensor product of sheaves over the constant field is
exact in each variable, by sheafification of the presheaf
tensor product. Restriction is exact, symmetric monoidal
and preserves colimits.

We check left completeness, since a bound on the cohomology
of the terminal object alone would not suffice for this
argument. Write $D_*$ for a uniform bound. On the site or
a slice, represent $Y\in\cA_{\ge b}$ by a fibrant
complex $I$ of injectives as in
\cite[Propositions~1.3.5.3 and~1.3.5.6]{ha}. For $i<b$
the cycles $Z_i$ fit in exact sequences
\eqn{0\lra Z_{i+1}\lra I_{i+1}\lra Z_i\lra0.}
Consequently for $i+D_*<b$ we have
\eqn{H_i(I(V))=R^1\Gamma(V,Z_{i+1})
 \simeq R^{D_*+1}\Gamma(V,Z_{i+D_*+1})=0.}
Here evaluation is computed on injectives on the ambient
site. Equivalently one may pass to the slice, since restriction
has an exact left adjoint, given by sheafifying the sum over
maps to $V$.

Let $(Y_n)$ be a Postnikov tower, $Y_n\simeq\tau_{\le n}Y_{n+1}$,
and put $Y=\lim_n Y_n$. For every $V$ the transition fibers
after $R\Gamma(V,-)$ are $(n+1-D_*)$-connective. Since
derived sections preserve limits, the Milnor sequence gives
\eqn{H_i R\Gamma(V,Y)\xra{\sim}H_i R\Gamma(V,Y_n)
                    \qquad(n>i+D_*+1).}
Sheafifying in $V$ gives $H_iY\simeq H_iY_n$ in this range,
because the homology sheaf of a complex is the sheafification
of the homology of its sections. Thus $\tau_{\le n}Y\simeq Y_n$
for every $n$, by first comparing in each degree at a larger
index. Applied to the truncations of a given object this also
shows that the object is their limit. Now apply
Corollary~\ref{cor:two-loss}.}

\eg{[Condensed coefficients]\label{eg:condensed-lifts}
Fix a size bound as in \cite[\S2]{scholze19condensed} and
let $\cA$ be the derived category of condensed rational
vector spaces at this bound. Take $g$ to be restriction
to the slice over a nonempty extremally disconnected set
$P$. In this case for every $u$ and all intervals we have
\eqn{C_g(u;a,w)=1+c_{H\QQ}(u;a,w)\quad (|P|\ge2).}
Without the prescribed lift on $P$ the loss is
$c_{H\QQ}(u;a,w)$.

Indeed by Scholze \cite[Proposition~2.8 and the proof of
Theorem~2.2]{scholze19condensed} the sheaves on the site
of extremally disconnected sets are the functors taking
finite disjoint unions to finite products. The same holds
on the slice, since the covers still split after taking
their disjoint union. Limits and colimits of rational sheaves
are therefore computed on these sets. Products are exact,
so the derived categories are left complete by
\cite[Proposition~1.2.1.19]{ha}, since homology detects zero
objects. For a heart object $M$ we get
\eqn{\Gamma_g(M)=\operatorname{fib}(M(*)\lra M(P)).}
This functor commutes with sums. For $|P|\ge2$ a nontrivial
clopen subset gives a locally constant rational function
outside the image of $\QQ\ra\QQ(P)$ for the constant sheaf.
Thus $p_g=1$, whereas evaluation at the point alone gives
$p_g=0$. Apply Corollary~\ref{cor:two-loss}.}

\eg{[An obstruction on the intersection]\label{eg:both-split}
Fix $p,q\ge1$. Let $X$ be the poset of proper subsets of a
set of $p+1$ elements, ordered by inclusion with the topology
of upper sets. Take $U=X-\{\varnothing\}$, $g$ restriction
of derived rational sheaves to $U$, and $u:S^{q-1}\ra *$.
For the interval $[0,w]$ the exact loss is $w+p+q$.
If $w+p+q>b_m$, both prescribed lifts can be restrictions
of the same global lift when their identification is forgotten.
Changing only this identification can prevent extension.

Indeed evaluation on the smallest open neighborhoods
identifies sheaves on $X$ with diagrams on the poset.
Products are exact. For a sheaf $M$ we have
\eqn{R\Gamma(X,M)=M(\varnothing),\qquad
 R\Gamma(U,M)\simeq C^\bullet,\qquad
 C^a=\prod_{x_0<\cdots<x_a\text{ in }U}M(x_a).}
We use the alternating face maps, with transport on the last
face. The resolution of the constant diagram by sums of
representables on the chains splits at each vertex by
adjoining that vertex at the end. The longest strict chains
in $U$ have length $p-1$ and its nerve is the barycentric
subdivision of the boundary of the $p$-simplex. Hence
\eqn{p_g=p,\qquad \Gamma_g(\QQ)\simeq H\QQ[-p],\qquad
 Q_u\simeq\mathbb S[q].}
The last equivalence follows by splitting off a point of
$S^{q-1}$. Apply Corollary~\ref{cor:two-loss}.

In the construction of Theorem~\ref{thm:two-restrictions}
take $r=w$, $h=0$, $M=\QQ$ and $e=w+p+q-b_m-1$. The generator
in degree $p+q$ is the double boundary of a product of
reduced classes
\eqn{\widetilde H^{p-1}(U,\QQ)\otm_\QQ
 \widetilde H^{q-1}(S^{q-1},\QQ)
 \xra{\sim} H^{p+q}_g(u;\QQ).}
Indeed put $A=C^*(U,\QQ)$ and $B=C^*(S^{q-1},\QQ)$, with
reduced cochains $\widetilde A,\widetilde B$. Evaluation at
points splits both inclusions of constants and gives
\eqn{\operatorname{tfib}
 \left(\vcenter{\hbox{$\xymatrix{
  \QQ\ar[r]\ar[d]&B\ar[d]\\
  A\ar[r]&A\otm_\QQ B
 }$}}\right)
 \simeq(\widetilde A\otm_\QQ\widetilde B)[-2].}
We can therefore take the attaching map
and both null homotopies to be zero. The class is represented
entirely by a homotopy between these null homotopies on
the fourth corner. With constant homotopy the split lift
works. With the indicated generator the first $m$ stages are
contractible and no lift exists, so stage $m+1$ is empty by
$K^{m+2}=0$.}

\section{Mapping spectra under nilpotent restriction}\label{sec:rigid}
\subsection{Localizing motives and the relative character}
Let $A$ be a commutative noetherian $\QQ$-algebra of finite
Krull dimension. Write $\cM_A$ for the rationalization of
the stable $\infty$-category of localizing motives relative to
$\Perf(A)$ of \cite[\S5]{hss17traces}. We use the thick tensor
subcategory $\cG_A$ generated by
\eqn{U_A(Z)=U_{\mathrm{loc}}(\Perf(Z))_\QQ,\qquad
 Z\text{ smooth projective over }A.}
Thus we allow finite sums, shifts, cofibers and retracts.
In particular the image of any rational idempotent kernel is
allowed. Write $\unitobj_A=U_A(\Spec A)$ and use homological
indices. All tensor products of complexes and spectra are derived.
Base change to $A'$ is denoted by a prime.

Before rationalization write $E_A\dashv R_A$ for extension
of scalars from finite spectra to $\Perf(A)$ and restriction
of scalars. Both preserve filtered colimits and exact sequences
of linear categories. By \cite[Theorems~5.17 and~5.18]{hss17traces}
they induce colimit preserving functors on localizing motives.
The same universal property gives the unit, the counit and the
triangle identities. Write $\mathbf 1$ for the absolute unit.
For a dualizable $P$ in the relative category we have
\eqn{\Map(P,Q)\simeq\Map(E_A\mathbf 1,P^\vee\otm Q)
       \simeq\Map(\mathbf 1,R_A(P^\vee\otm Q)).}
Since $\mathbf 1$ is compact \cite[Theorem~9.36]{bgt13universal},
the relative unit and every such $P$ are compact. Taking the
filtered colimit inverting all positive integers gives
$\Map(P,Q)_\QQ\simeq\Map(P,Q_\QQ)$.

For smooth projective
$Z,T$ we have
\eq{\label{eq:map}
 \Map_{\cM_A}(U_A(Z),U_A(T))\simeq
 K(\Perf(Z)^{\mathrm{op}}\otm_{\Perf(A)}\Perf(T))_\QQ
 \simeq K(Z\times_A T)_\QQ .
}
Here $\Map$ is the mapping spectrum. For the first equivalence
we use \cite[Theorem~5.25]{hss17traces}. Indeed properness makes
the morphism complexes perfect over $A$, and smoothness makes
the diagonal a perfect kernel. These give the required saturation.
For the second we identify the opposite category by duality.
For relatively ample line bundles $L$ on $Z$ and $M$ on $T$,
the external products include all powers of the relatively
ample line bundle $L\boxtimes M$. Hence they generate the
perfect complexes on the product. For $E_i\in\Perf(Z)$ and
$F_i\in\Perf(T)$ the relative K\"unneth formula gives
\eqn{\dHom_{Z\times_A T}(E_1\boxtimes F_1,E_2\boxtimes F_2)
 \simeq\dHom_Z(E_1,E_2)\otm_A\dHom_T(F_1,F_2).}
The same argument identifies extension of scalars with
geometric base change. The generators
are dualizable and their duals belong to $\cG_A$. Hence this
holds for every object of $\cG_A$.

A perfect kernel $P$ acts by $F\mpt Rp_{2*}(p_1^*F\otm P)$.
Composition on $\pi_0$ in \eqref{eq:map} is convolution
\eqn{Q\circ P=Rp_{13*}(p_{12}^* P\otm p_{23}^*Q)}
by base change and the projection formula. The identity is
$[\sO_\Delta]$. Thus the category of rational $K$-correspondences
with summands embeds fully faithfully in $\mathrm{h}\cG_A$.

For $M\in\cG_A$ put $K_A(M)=\Map_{\cM_A}(\unitobj_A,M)$ and
\eqn{B_A=\HHom(A/\QQ),\quad
 D_A(M)=\HHom(M/\QQ),\quad H_A(M)=D_A(M)\otm_{B_A} A .}
By \cite[Construction~2.6 and Remark~2.7]{mathew20kaledin}
we have symmetric monoidal functors
\eqn{\operatorname{Cat}^{\mathrm{perf}}(\Perf(A))
 \xra{\HHom(-/\QQ)}\MMod_{B_A}(\Fun(BS^1,\mathrm{Sp}))
 \xra{-\otm_{B_A}A}\Fun(BS^1,\MMod_A).}
Their composite is relative Hochschild homology. Here
topological Hochschild homology of a $\QQ$-linear category
agrees with Hochschild homology over $\QQ$ by the cyclic
bar construction. Both realizations preserve exact sequences
and filtered colimits and
therefore factor through localizing motives
\cite[Theorems~5.17 and~5.18]{hss17traces}. In particular
\eq{\label{eq:base}
 D_{A'}(M')\simeq D_A(M)\otm_{B_A}B_{A'},\qquad
 H_{A'}(M')\simeq H_A(M)\otm_A A' .
}
On categories the first formula follows by tensoring over
$\Perf(A)$ with $\Perf(A')$. By the universal property it is
natural also on motives. Both realizations take duals to duals.
In particular $D_A(M)$ is perfect as a $B_A$-module and
$H_A(M)$ is perfect over $A$.

\noindent\textbf{The first relative group.}
Let $I\subset A$ be nilpotent and $A'=A/I$. Put
\eqn{J_A=\operatorname{fib}(B_A\ra B_{A'}),\qquad
 K_A(M,I)=\operatorname{fib}\bigl(K_A(M)\ra K_{A'}(M')\bigr).}

\lemm{\label{lem:relHC}
There is a natural equivalence
\eq{\label{eq:good}
 K_A(M,I)\simeq
 \bigl(D_A(M)\otm_{B_A} J_A\bigr)_{hS^1}[1]
 \qquad(M\in\cG_A).
}}

\pf{We use the Goodwillie--Jones character
$K_\QQ\ra\HNcyc(-/\QQ)$ as in
\cite[\S3, Corollary~3.9]{lt19pullbacks}.
Its adjoint $\operatorname{triv}K_\QQ\ra\HHom(-/\QQ)$ is
equivariant for the circle action, trivial on the source.
Both functors are localizing and preserve filtered colimits.
Thus by \cite[Theorem~5.17]{hss17traces} we obtain on motives
a natural transformation
\eqn{\operatorname{triv}\widetilde K_A(M)\lra D_A(M)}
compatible with extension of scalars. For the resulting
$K$-theory functor $\widetilde K_A$ consider
\eqn{K_A(M)\lra
 \Map\bigl(\widetilde K_A(\unitobj_A),\widetilde K_A(M)\bigr)
 \xra{\operatorname{ev}_{[A]}}\widetilde K_A(M).}
Under $E_A\dashv R_A$ the class of the sphere maps to
$[A]\in K_0(A)_\QQ$. On the generators the composite is the
corepresenting equivalence of
\cite[proof of Theorem~5.25]{hss17traces}, hence an equivalence
on $\cG_A$ by exactness. Since $[A]\mpt[A']$, the adjunction
$\operatorname{triv}\dashv(-)^{hS^1}$ gives a commutative square
\eqn{\xymatrix{
 K_A(M)\ar[r]\ar[d]&D_A(M)^{hS^1}\ar[d]\\
 K_{A'}(M')\ar[r]&D_{A'}(M')^{hS^1}.
 }}

Let $E$ be either the fiber of the character or periodic cyclic
homology. For $Z'=Z_{A'}$ use the nilpotent closed immersion
$Z'\ra Z$ also as the proper modification. The complement is
empty and $Z'\times_Z Z'=Z'$. Thus cdh descent
\cite[Corollary~A.6]{lt19pullbacks} gives the cartesian square
\eqn{\xymatrix{
 E(Z)\ar[r]\ar[d]&E(Z')\ar[d]^{\id}\\
 E(Z')\ar[r]_{\id}&E(Z').
}}
In particular $E(Z)\simeq E(Z')$. Both assertions extend to
$\cG_A$ by finite cofibers and retracts, since products of
generators are generators.

Put $D_I=\operatorname{fib}(D_A(M)\ra D_{A'}(M'))$. By
\eqref{eq:base} we have $D_I\simeq D_A(M)\otm_{B_A}J_A$.
Taking relative fibers and using the circle norm sequence gives
\eqn{K_A(M,I)\simeq D_I^{hS^1},\qquad
 (D_I)_{hS^1}[1]\lra D_I^{hS^1}\lra D_I^{tS^1}\simeq0.}
This proves \eqref{eq:good}.}

\thm{[The first relative group]\label{thm:rigidity}
In Theorem~\ref{thm:introrelative} let $M,N\in\cG_A$ and put
\eqn{C=H_A(M)^\vee\otm_A H_A(N),\qquad
 F=\operatorname{fib}\bigl(\Map_{\cM_A}(M,N)\ra
                     \Map_{\cM_{A'}}(M',N')\bigr).}
Suppose $C\otm_A\kappa(x)$ has no homology below $a$ for every
$x\in\Spec A'$. Then
\eq{\label{eq:bottom}
 \pi_iF=0\quad(i\le a),\qquad
 \pi_{a+1}F\simeq I\otm_A\pi_a C .
}
The tensor product on the right is ordinary. In particular
restriction on the homotopy groups of the mapping spectra is an
isomorphism in degrees $i\le a$ and a surjection in degree $a+1$.}

\pf{Put $P=M^\vee\otm N$. By duality $F=K_A(P,I)$ and
$H_A(P)=C$. The perfect complex $C$ has no homology below $a$.
Indeed if $i<a$ were its least nonzero degree, take $x$ in
the support of $\pi_i C$. Since $I$ is nilpotent,
$x\in\Spec A'$, and Nakayama's lemma gives
\eqn{0\ne\pi_i C\otimes_A^{\mathrm{ord}}\kappa(x)
       \simeq\pi_i(C\otm_A\kappa(x)),}
contrary to the hypothesis.

Write $B=B_A$ and $D=D_A(P)$. The ring $B$ is connective with
$\pi_0 B=A$, and the perfect $B$-module $D$ is bounded below.
For a $b$-connective $B$-module $L$ and a connective $B$-module
$J$, the lowest degree tensor formula gives
\eqn{\pi_b(L\otm_B J)=\pi_b L\otm_A\pi_0 J.}
This follows by truncating the two factors in their lowest
degrees. Taking $J=A$ shows that $D$ is $a$-connective with
$\pi_aD=\pi_a C$.

We have $\pi_0 B\ra\pi_0 B_{A'}$ surjective and also
\eqn{\pi_1 B=\Omega^1_{A/\QQ}\twoheadrightarrow
       \Omega^1_{A'/\QQ}=\pi_1 B_{A'}.}
Indeed the first two Hochschild differentials give
$[x\otm y]\mpt x\,dy$ in degree one without any smoothness
hypothesis. The exact sequence
\eqn{\pi_1 B\lra\pi_1 B_{A'}\lra\pi_0 J_A\lra A\lra A'
         \lra\pi_{-1}J_A\lra0}
shows that $J_A$ is connective with $\pi_0 J_A=I$.
By the same tensor formula $D\otm_B J_A$ is $a$-connective.
Passage to circle orbits preserves connectivity and the lowest
group since the circle is connected. Thus Lemma~\ref{lem:relHC}
gives
\eqn{\pi_{a+1}F\simeq\pi_a\bigl((D\otm_B J_A)_{hS^1}\bigr)
 \simeq\pi_aD\otm_A I\simeq\pi_a C\otm_A I.}
The assertions on restriction follow from the exact sequence
of the fiber.}

\cor{\label{thm:lifting}
Suppose $H_A(M)$ and $H_A(N)$ are concentrated in the same
single degree on every residue field, allowing zero fibers.
Then restriction is an isomorphism
\eq{\label{eq:fullyfaithful}
 \Hom_{\mathrm{h}\cM_A}(M,N)\xra{\ \sim\ }
 \Hom_{\mathrm{h}\cM_{A'}}(M',N').
}
Any specified isomorphism between the restrictions lifts uniquely
in the homotopy category. The same holds for idempotents of $M'$.
If $H_A(M)=0$, restriction on the mapping spectrum from $M$ to
any object of $\cG_A$ is an equivalence, and likewise for maps
into $M$.}

\pf{In the first assertion take $a=0$ in Theorem~\ref{thm:rigidity}.
Lift both inverse maps and use injectivity for the composites.
The same argument applies to the equation for an idempotent.
In the last assertion we can take every $a$.}

\rk{For $M=eU_A(Z)$ with $e$ a rational combination of
automorphisms defining an idempotent, the degree zero condition
is
\eq{\label{eq:diag}
 eH^j(Z_x,\Omega^i_{Z_x/\kappa(x)})=0\quad(i\ne j)
}
at every $x$, by the Hochschild--Kostant--Rosenberg isomorphism.
For a general kernel the condition is on its image in Hochschild
homology. No preservation of the separate Hodge groups is required.}

\subsection{Composites of morphisms vanishing on restriction}
For smooth projective $X_r$ of relative dimension $d$ over
$S_r=\Spec k[t]/(t^r)$ in characteristic zero, Bloch, Esnault
and Kerz \cite[Proposition~4.3(iii)]{bek14deformation} prove
nilpotence of the ideal
\eqn{\ker\bigl(\mathrm{CH}^d(X_r\times_{S_r}X_r)\lra
             \mathrm{CH}^d(X_1\times_k X_1)\bigr),}
where the Chow groups are defined using Milnor $K$-sheaves.
We consider rational localizing motives over $A\ra A/I$.
We bound composites between different objects in terms of
the two endpoint realizations.

Write $F(M,N)$ for the fiber in Theorem~\ref{thm:rigidity}
and $\mathcal J$ for the kernel ideal of
$\mathrm{h}\cG_A\ra\mathrm{h}\cG_{A'}$. For $I^r=0$, $r\ge2$,
put $c_r(n)=\lfloor n/r\rfloor+\lfloor(n-1)/r\rfloor$.

\thm{[Nilpotence under restriction]\label{thm:nil-composition}
Let $M_0,\ldots,M_n\in\cG_A$, $n\ge1$, and suppose that
$H_A(M_0)^\vee\otm_A H_A(M_n)$ is $a$-connective on the residue
fields. For $f_i\in\mathcal J(M_{i-1},M_i)$, $2\le i\le n$,
the map
\eqn{\pi_s F(M_0,M_1)\xra{\ (f_n\cdots f_2)_*\ }
      \pi_s F(M_0,M_n)}
is zero for $s\le a+c_r(n)$. In particular
\eq{\label{eq:nil-composition}
 \mathcal J^n(M_0,M_n)=0\qquad\text{if }\ a+c_r(n)\ge0 .
}
There is no hypothesis on the intermediate objects.}

Filter the cyclic bar construction of $A/\QQ$ by total
$I$-adic order. In simplicial degree $p$ the subspace
of order at least $n$ is the sum of
$I^{i_0}\otm_\QQ\cdots\otm_\QQ I^{i_p}$ with $\sum i_j\ge n$.
Write $B^{\ge n}$ for its realization, $B=B^{\ge0}=B_A$.
Then $B^{\ge1}=J_A$ and the quotient of consecutive terms is
the weight $n$ part of $\HHom(G/\QQ)$ for
$G=\operatorname{gr}_I A$. Here weights refer to powers of $I$.

\lemm{\label{lem:bar-order}
The $B$-module $B^{\ge n}$ is $c_r(n)$-connective.}

\pf{Put $T=G_0$ and $b(p)=r\lfloor p/2\rfloor+(p\bmod 2)$.
We first show that $\operatorname{Tor}^G_p(T,T)$ has weights
at most $b(p)$. Given a graded module $M$ generated in weights
$\le h$, take a graded free surjection $P\ra M$ with generators in
these weights. Put $L=\ker(P\ra M)$. We have an exact sequence
\eqn{0\lra L'\lra G\otm_\QQ L\lra P\lra M\lra0,\qquad
 L^{(j)}=0\quad(j>h+r-1),}
where $L^{(j)}$ is the part of weight $j$. The bound follows
from $G_i=0$ for $i\ge r$. The module $L'$ is generated by
\eqn{x\otm v-1\otm xv,\qquad x\in G_0\cup G_1,\quad v\in L .}
Indeed every product of such $x$ moves to the second factor
and $G_0,G_1$ generate $G$. Thus the second syzygy is
generated in weights at most $h+r$. Iterate, starting with
$T$ in even degrees and $\ker(G\ra T)$ in odd degrees.
The latter is generated in weight one. For the resulting
$p$-th syzygy $L_p$, dimension shifting gives
\eqn{\operatorname{Tor}^G_p(T,T)\hra
      T\otimes_G^{\mathrm{ord}}L_p\quad(p\ge1),\qquad
 b(2j)=jr,\quad b(2j+1)=jr+1.}

Since $T$ kills the positive weights of the acting ring, this
gives the asserted bound.

Filter the diagonal bimodule $G$ by weights. Each quotient
$G_j$ has its two actions through $T$. For $T^e=T\otm_\QQ T$
we have
\aln{\HHom(G/\QQ,G_j)&\simeq
 G_j\otm_{T^e}(T^e\otm_{G\otm_\QQ G}G)\\
 &\simeq G_j\otm_{T^e}(T\otm_G T).}
Since $T^e$ has weight zero, the Tor bound gives weights
$\le j+b(p)$ in homological degree $p$. Thus the weights
in $\HHom_p(G/\QQ)$ are at most $r-1+b(p)$. For $p<c_r(n)$
we have $r-1+b(p)<n$. Consequently
\eqn{\pi_p(B^{\ge v}/B^{\ge v+1})=\HHom_p(G/\QQ)_v=0
       \qquad(v\ge n).}
The filtration of the Hochschild chains is finite in each
degree. Equivalently, in simplicial degree $p$ all terms of
order $>(p+1)(r-1)$ vanish. Descending induction on $v$ gives
$\pi_pB^{\ge n}=0$.}

\pf{[Proof of Theorem~\ref{thm:nil-composition} and the bound in
Theorem~\ref{thm:intro-nil}]
Write $J=J_A$ and $D_i=D_A(M_i)$.
By \eqref{eq:base} the following square of $B$-modules with
circle action commutes for $i\ge2$.
\eqn{\xymatrix{
 D_{i-1}\ar[r]^{D_A(f_i)}\ar[d]&D_i\ar[d]\\
 D_{i-1}\otm_B B_{A'}\ar[r]_{D_{A'}(f_i')}&D_i\otm_B B_{A'} .
}}
The bottom arrow is null. Thus we can choose an equivariant
factorization $D_{i-1}\ra D_i\otm_B J\ra D_i$.
By naturality of \eqref{eq:good}, before taking orbits and suspending, the
composite factors as
\eqn{D_0^\vee\otm_B D_1\otm_B J
 \lra D_0^\vee\otm_B D_n\otm_B J^{\otm_B n}
 \lra D_0^\vee\otm_B D_n\otm_B J .}
The last arrow applies $J\ra B$ to all but the original copy
of $J$. On the $J$ factors it factors equivariantly as
\eqn{J^{\otm_B n}\lra B^{\ge n}\lra J .}
Indeed the cyclic bar construction is a commutative algebra
in filtered cyclic objects, since $I^aI^b\subset I^{a+b}$.
Realization with circle action is symmetric monoidal by the
diagonal formula on underlying simplicial objects. Thus for
$a,b\ge0$ we have a commutative square
\eqn{\xymatrix@C=32pt{
 B^{\ge a}\otm_B B^{\ge b}\ar[r]\ar[d]&B^{\ge a+b}\ar[d]\\
 B\otm_B B^{\ge b}\ar[r]_-{\sim}&B^{\ge b}.
 }}
The upper map is induced on the two-sided bar construction
by multiplying the factors, with the intervening copies of $B$
in order zero. Iteration gives the factorization, including
the required homotopies over $B$.

By the proof of Theorem~\ref{thm:rigidity} the module
$D_0^\vee\otm_B D_n$ is $a$-connective. By
Lemma~\ref{lem:bar-order} the map on fibers therefore factors
through
\eqn{\bigl(D_0^\vee\otm_B D_n\otm_B B^{\ge n}\bigr)_{hS^1}[1]
 \in\mathrm{Sp}_{\ge a+c_r(n)+1}.}
This proves the bound on $\pi_s$. For \eqref{eq:nil-composition}
use the surjection $\pi_0F(M_0,M_1)\twoheadrightarrow
\mathcal J(M_0,M_1)$.}

\cor{\label{cor:conservative}
Restriction $\cG_A\ra\cG_{A'}$ is conservative. If $I^2=0$,
on objects whose Hochschild fibers have degrees in $[l,u]$
we have $\mathcal J^{u-l+1}=0$.}

\pf{If $M'=0$, the identity of $M$ belongs to $\mathcal J$.
It is nilpotent by \eqref{eq:nil-composition} and perfectness
of $H_A(M)$, so $M=0$. Apply this to the cofiber of a morphism.
For the exponent take $a=l-u$ and use $c_2(n)=n-1$.}

\eg{\label{eg:unbounded-nil}
The square-zero bound is optimal. Let $A=\QQ\oplus V$ with
$V^2=0$ and basis $v_1,\ldots,v_n$ of $V$. The maps
$\unitobj_A[i]\ra\unitobj_A[i-1]$ given by
$1+v_i\in K_1(A)$ belong to $\mathcal J$. Their composite
in $K_n(A)_\QQ$ is nonzero. Indeed under the Dennis trace
followed by the normalized map to differentials it has image
\eqn{\pm d\log(1+v_1)\wedge\cdots\wedge d\log(1+v_n).}
The realization $D_A$ induces a ring map on endomorphism spectra
of the unit. It agrees with the underlying Dennis trace by
naturality of the character in Lemma~\ref{lem:relHC}, since
the identity class maps to $1$. On a unit $z$ we get
\eqn{K_1(A)\lra\HHom_1(A/\QQ)\xra{\sim}\Omega^1_{A/\QQ},
 \qquad [z]\mpt[z^{-1}\otm z]\mpt z^{-1}dz.}
Indeed $z$ gives the loop on the free module of rank one
with the inverse closing the cycle. Tensor product gives the
shuffle product. The map in degree $p$,
\eqn{a_0\otm\cdots\otm a_p\mpt
 \frac{a_0}{p!}\,da_1\wedge\cdots\wedge da_p,}
takes shuffles to wedge products. Under reduction to
$\Omega^1_{A/\QQ}\otimes_A^{\mathrm{ord}}\QQ=V$ we have
$d\log(1+v_i)\mpt v_i$, so the image in $\bigwedge^n V$
is a basis vector. The direct sum of the
shifts from $0$ to $n$ gives the same lower bound for an
endomorphism ideal.}

\subsection{Spaces of isometries}
A nonsingular symmetric form $b$ on $M$ is a point of
\eqn{\Omega^\infty\Map(M\otm M,\unitobj_A)^{hC_2}}
inducing an equivalence $M\ra M^\vee$. The action interchanges
the two factors. An isometry $(M,b)\ra(N,c)$ consists of an
equivalence $f$ and a path $f^*c\simeq b$ in this space.
Write $F(M,M)^\pm$ for the two summands under adjunction
with respect to $b$. Symmetric forms, including degenerate
ones, correspond to the plus summand of the endomorphism
spectrum by rational averaging.

\prop{\label{thm:isometries}
A specified isometry over $A'$ lifts if and only if its underlying
morphism lifts in the homotopy category. After choosing one lift,
the space of lifts is equivalent to
\eq{\label{eq:isometry-fiber}
 \Omega^\infty F(M,M)^- .
}
If $H_A(M)$ is a line in degree zero on every residue field,
restriction on isometry spaces is an equivalence.}

\pf{A lift $f$ of the underlying morphism is an equivalence by
Corollary~\ref{cor:conservative}. In the homotopy category write
$f^*c=bT$. Then $T^\dagger=T$ and $(T-1)^r=0$ for some $r$
by \eqref{eq:nil-composition}. Put
\eqn{S=\sum_{i=0}^{r-1}\binom{-1/2}{i}(T-1)^i,\qquad
 (fS)^*c=bS^\dagger TS=b,\qquad S'=1.}
By averaging, the equality of symmetric forms on components
gives a path. Transport its reduction along a path to the
specified underlying equivalence over $A'$. The difference
from the prescribed path of forms is a loop of symmetric forms.

After translation by the given isometry the orbit map
$g\mpt g^*b'$ induces
\eqn{\pi_1\End(M')\lra\pi_1\End(M')^+,\qquad
 z\mpt z+z^\dagger.}
Indeed the quadratic term vanishes on $\pi_1$ since the reduced
diagonal $S^1\ra S^1\wedge S^1$ is null. Division by two on the
plus summand splits this map. We may therefore change the path
of underlying equivalences by a loop to obtain a point of the
required homotopy fiber.

Composition with a lift reduces the fiber calculation to the
identity of $(M',b')$. Put $F=F(M,M)$. On the fiber of
underlying equivalences over $1$ use the Cayley transform
\eqn{x\mpt g=(1+x)(1-x)^{-1},\qquad
      g\mpt x=(g-1)(g+1)^{-1}.}
Here $x\in\Omega^\infty F$ includes a path $x'\simeq0$.
All inverses exist by Corollary~\ref{cor:conservative}. We have
\eqn{g+1=2(1-x)^{-1},\qquad g-1=2x(1-x)^{-1},\qquad
 1-x=2(g+1)^{-1}.}
Thus the formulas are inverse up to homotopy, compatibly
with restriction. Pullback by $1-x$ takes a path $g^*b\simeq b$
to a path $(1+x)^*b\simeq(1-x)^*b$. Under $b$ their difference is
\eqn{(1+x)^\dagger(1+x)-(1-x)^\dagger(1-x)=2(x+x^\dagger).}
This identity holds naturally in the space of forms by
bilinearity, with the cross terms interchanged by transposition.
The operations preserve the constant path at $x=0$. Thus
taking relative fibers gives the homotopy fiber over zero of
\eqn{\Omega^\infty F\lra\Omega^\infty F^+,\qquad
 x\mpt 2(x+x^\dagger).}
This is \eqref{eq:isometry-fiber} since four is invertible.

If there is an isometry below, both realizations have the same
fibers, so Corollary~\ref{thm:lifting} gives the underlying lift
in the line case. Under $b$ the minus summand is the relative
spectrum of maps from $\bigwedge^2 M$ to the unit. Its source
has zero Hochschild realization by perfectness and the fiber
criterion. Apply Corollary~\ref{thm:lifting} again.}

\cor{\label{cor:orientation}
Let $L\in\cG_A$, $q:L^{\otm n}\ra\unitobj_A$, $n>0$. Write
$\operatorname{Or}(L,q)$ for the space of equivalences
$x:\unitobj_A\ra L$ with a path $qx^{\otm n}\simeq1$.
Then
\eqn{\operatorname{Or}(L,q)\xra{\ \sim\ }
     \operatorname{Or}(L',q').}}

\pf{If the target is nonempty, lift an underlying equivalence by
Corollary~\ref{thm:lifting}. This identifies $L$ with the unit,
and $q$ is an equivalence by Corollary~\ref{cor:conservative}.
Write $G_A=\GL_1\End(\unitobj_A)$ and let $u\in G_A$ represent
$q$ in this trivialization. Then
\eqn{\operatorname{Or}(L,q)\simeq\operatorname{fib}_{u^{-1}}
       (G_A\xra{(-)^n}G_A).}
We claim that the square
\eqn{\xymatrix{
 G_A\ar[r]^{(-)^n}\ar[d]&G_A\ar[d]\\
 G_{A'}\ar[r]_{(-)^n}&G_{A'}
}}
is cartesian. Restriction induces a bijection on components.
By translation its fiber over $1$ is
$\Omega^\infty F(\unitobj_A,\unitobj_A)$, connected with
rational higher homotopy groups. The $n$th power acts by
multiplication by $n$ on these groups, hence by an equivalence
on the fiber. Translation gives the same conclusion on all
fibers. Taking horizontal fibers proves the assertion.}

\cor{\label{cor:pic}
Let $P=\operatorname{pic}(\cG_A)$ be the connective Picard
spectrum and let $P'$ be the subspectrum of
$\operatorname{pic}(\cG_{A'})$ on the components of restrictions
of invertible objects. The fiber of $P\ra P'$ is rational and
$2$-connective with $\pi_2=I$. For every torsion abelian group
$T$ we have
\eqn{\Map_{\mathrm{Sp}}(HT,P)\simeq\Map_{\mathrm{Sp}}(HT,P').}}

\pf{If $L'$ is trivial, its trivialization lifts as above.
Thus restriction is bijective on the indicated components.
Put $D=\operatorname{fib}(P\ra P')$. Looping at the unit
gives the map on units of endomorphism spectra just considered.
Thus $\pi_iD=0$ for $i\le1$ and
\eqn{\pi_iD\simeq\pi_{i-1}F(\unitobj_A,\unitobj_A)\quad(i\ge2),
 \qquad \pi_2D\simeq I}
by Theorem~\ref{thm:rigidity}. All these groups are rational
by \eqref{eq:good}. Hence $\Map_{\mathrm{Sp}}(HT,D)=0$ since
$HT$ has zero rationalization.}

\subsection{Relative spectra and descent}
\prop{\label{prop:relativecopies}
Let $M\in\cG_A$ with $H_{A'}(M')\simeq (A')^b[0]$.
Suppose there are
$b$ maps $\unitobj_{A'}\ra M'$ inducing a basis of this module.
Then their lifts give an equivalence
\eq{\label{eq:relativecopies}
 K(A,A')_\QQ^{\oplus b}\xra{\ \sim\ } K_A(M,I),
}
where $K(A,A')$ denotes the fiber of $K(A)\ra K(A')$.}

\pf{Lift the maps by Corollary~\ref{thm:lifting} and complete
the first arrow to a cofiber sequence
\eqn{\unitobj_A^{\oplus b}\lra M\lra P.}
We have $H_{A'}(P')=0$, hence $H_A(P)=0$ by perfectness and
the fiber criterion. The last assertion of
Corollary~\ref{thm:lifting} for maps from the unit to $P$ gives
\eqn{K(A,A')_\QQ^{\oplus b}\lra K_A(M,I)\lra K_A(P,I)\simeq0.}
This proves \eqref{eq:relativecopies}.}

The hypothesis of Proposition~\ref{prop:relativecopies} concerns
a basis on Hochschild homology. If the maps give a splitting in
motives on the closed subscheme, the conclusion also applies
to absolute $K$-theory as follows.

\cor{\label{cor:test}
Let $Z$ be smooth projective over $A$ and let $e$ be any
idempotent in rational $K$-correspondences on $Z$ with
$e'U_{A'}(Z')\simeq\unitobj_{A'}^{\oplus b}$. For any quasi-compact
separated $A$-scheme $T$ we have
\eqn{eK(Z\times_A T)_\QQ\simeq K(T)_\QQ^{\oplus b}.}}

\pf{The hypothesis implies concentration in degree zero on
every fiber. Lift the equivalence by Corollary~\ref{thm:lifting}.
Base change the two kernel classes to $T$. For $P$ perfect
on $Z_T$ and $p:Z_T\ra T$ the transforms are
\eqn{E\mpt p^*E\otm P,\qquad F\mpt Rp_*(F\otm P).}
They preserve perfect complexes since $p$ is smooth proper.
By additivity of $K$-theory the maps of spectra depend in
the homotopy category only on the kernel classes. Extending
by $\QQ$-linearity on rational spectra gives
\eqn{\xymatrix{
 K(T)_\QQ^{\oplus b}\ar@<.6ex>[r]^-{u}&
 K(Z_T)_\QQ\ar@<.6ex>[l]^-{v}
 }\qquad vu=1,\quad uv=e,}
since composition is convolution.}

Let $S$ be a separated noetherian $\QQ$-scheme of finite dimension
$d$, and $S'\subset S$ the closed subscheme defined by a nilpotent
ideal $\cI$. Let $Z,T$ be smooth projective over $S$, with
idempotent rational kernels $e,f$. For affine opens $U=\Spec A$
write $M_U=eU_A(Z_U)$ and $N_U=fU_A(T_U)$. Write $\mathcal C$
for the relative Hochschild complex given on $U$ by
$H_A(M_U)^\vee\otm_A H_A(N_U)$. One may equivalently take the
image of the two projectors on relative Hochschild homology of
$Z\times_S T$, with the first acting by precomposition.
Write $F_S$ for the corresponding summand of
\eqn{\operatorname{fib}\bigl(K(Z\times_S T)_\QQ\ra
             K(Z_{S'}\times_{S'}T_{S'})_\QQ\bigr).}
Indeed, before taking fibers, the kernels act by perfect base
change on the arrow of presheaves of spectra on the open sets
of $S$. Additivity for this diagram gives the idempotent in
the homotopy category of presheaves. Its image is a retract
there. The same construction on relative Hochschild complexes
gives the global summand $\mathcal C$ in quasi-coherent complexes.

\cor{\label{cor:global}
If all the fibers of $\mathcal C$ are $a$-connective, then
\eqn{\pi_iF_S=0\quad(i<1+a-d),\qquad
 \pi_{1+a-d}F_S\simeq H^d(S,\cI\otm_{\sO_S}\pi_a\mathcal C).}
The tensor product of sheaves on the right is ordinary.
The dimension shift is sharp even for the unit.}

\pf{The summand satisfies Zariski descent by descent for
nonconnective $K$-theory and naturality of the two projectors.
By Theorem~\ref{thm:rigidity} we have
\eqn{\pi_q^{\mathrm{sh}}F=0\quad(q<1+a),\qquad
 \pi_{1+a}^{\mathrm{sh}}F\simeq\cI\otm_{\sO_S}\pi_a\mathcal C.}
In the descent spectral sequence
\eqn{E_2^{p,q}=H^p(S,\pi_q^{\mathrm{sh}}F)\Longrightarrow\pi_{q-p}F_S}
we have $p\le d$ by the Zariski cohomological dimension bound.
This bound holds on every open, so the Postnikov tower of
sections converges, with only finitely many terms in each
total degree. Thus only $(d,1+a)$ contributes at the lower edge. Incoming
differentials have source below row $1+a$ and outgoing ones
have target beyond column $d$.

For sharpness let $S'$ be a product of $d$ elliptic curves
over $\CC$ and $S$ its product with the dual numbers. Take
$Z=T=S$ and $e=f=1$. Then $a=0$ and restriction splits, so
\eqn{0\ne H^d(S',\sO_{S'})\simeq H^d(S,\cI)
 \simeq\pi_{1-d}F_S\hra K_{1-d}(S)_\QQ.}}

For the next assertion take the limit of the $\cG_A$ over
the affine opens of $S$ with their restriction functors.
This is a stable idempotent complete symmetric monoidal
category. The smooth projective schemes give compatible
objects, and their mapping spectra are the limits of the
affine mapping spectra. By \eqref{eq:map} and Zariski descent
these are the global rational $K$-theory spectra of the
products. In particular global idempotent kernels split there.

\cor{\label{cor:orientation-scheme}
For a prescribed geometric summand $L$ and map $q$ as in
Corollary~\ref{cor:orientation} over $S$, the space of
orientations restricts equivalently to $S'$.}

\pf{Let $U_\bullet$ be the \v Cech nerve of a finite affine
cover and put $U'_\bullet=U_\bullet\times_S S'$. By descent
as in Corollary~\ref{cor:global}, for a locally invertible
$f:M\ra N$ we have
\eqn{\xymatrix{
 \Map_S(P,M)\ar[r]^-{f_*}\ar[d]_{\sim}&
 \Map_S(P,N)\ar[d]^{\sim}\\
 \lim_\Delta\Map_{U_\bullet}(P,M)\ar[r]^-{\sim}&
 \lim_\Delta\Map_{U_\bullet}(P,N).
 }}
Taking $P=M,N$ shows $f$ is invertible. Thus the spaces of
equivalences and the fibers defining orientations satisfy descent.
We obtain a commutative square
\eqn{\xymatrix{
 \operatorname{Or}_S(L,q)\ar[r]^-{\sim}\ar[d]&
 \lim_\Delta\operatorname{Or}_{U_\bullet}(L,q)\ar[d]^{\sim}\\
 \operatorname{Or}_{S'}(L',q')\ar[r]^-{\sim}&
 \lim_\Delta\operatorname{Or}_{U'_\bullet}(L',q').
}}
The right vertical arrow is an equivalence by
Corollary~\ref{cor:orientation}, since the intersections
are affine.}

\section{The quintic determinant and the geometric generic fiber}\label{sec:quintic}
\subsection{The determinant and its infinitesimal lifts}
\cor{\label{cor:general-det}
Let $A$ be a local Artin $\CC$-algebra with residue field $\CC$,
and $M\in\cG_A$. Suppose $H_\CC(M_0)$ is supported in even degrees
and put $b_i=\dim_\CC\pi_i H_\CC(M_0)$, $b=\sum_i b_i$. If
$\sum_i i b_i=0$, restriction induces an isomorphism on all
morphism groups in the homotopy category between tensor products
of $\bigwedge^b M$, its dual and the unit. In particular, any
trivialization of the determinant of $M_0$ lifts uniquely in the
homotopy category. This applies to $M=U_A(Z)$ whenever the odd
Betti cohomology of $Z_0$ vanishes.}

\pf{Since Hochschild realization is symmetric monoidal and the
degrees are even, the normalized alternator gives
\eqn{H_\CC\bigl(\textstyle\bigwedge^b M_0\bigr)
 \simeq\Bigl(\bigotimes_i\det\pi_i H_\CC(M_0)\Bigr)
       \Bigl[\sum_i i b_i\Bigr].}
This is a line in degree zero, so Corollary~\ref{thm:lifting}
applies also to the stated tensor products. For $U_A(Z)$, the groups
$H^j(Z_0,\Omega^i)$ contribute in degree $i-j$.
Hodge symmetry pairs opposite degrees, and the vanishing of odd
Betti cohomology implies $i-j$ is even whenever the group is
nonzero.}

In this section all Chow groups have rational coefficients.
On a quintic surface put
\eqn{\pi=\Delta-\frac15\sum_{i=0}^2 h^{2-i}\boxtimes h^i .}
On $b$ factors write $\altop_b$ for the normalized alternator
$b!^{-1}\sum_\tau\sgn(\tau)\Gamma_\tau$. In the category of
Chow correspondences put $p=\altop_{52}\pi^{\boxtimes52}$.
On $S_0$ let $\sigma$ multiply $x_0$ by a primitive fifth
root of unity. Define
\eq{\label{eq:alpha}
 \alpha=p_*\bigl((\Gamma_\sigma-\Gamma_{\sigma^{-1}})^{\boxtimes26}\bigr)
 \in\CH^{52}(Y_0),\qquad \delta=\deg(\alpha^2).
}

\lemm{\label{lem:fermat}
We have $\delta\ne0$ and
$p=\delta^{-1}\alpha\boxtimes\alpha$ in $\CH^{104}(Y_0\times Y_0)$.}

\pf{By weak Lefschetz and duality the odd cohomology vanishes.
Adjunction and the tangent sequence give
\eqn{h^{2,0}=4,\qquad
 c(T_{S_0})=(1+h)^4(1+5h)^{-1}=1-h+11h^2,\qquad
 \deg c_2(T_{S_0})=55.}
Thus the primitive middle cohomology $W$ has dimension $55-3=52$.
For the quotient $S_0\ra S_0/\langle\sigma\rangle=\PP^2$ the
invariant part of the direct image of the constant rational
sheaf is constant and the higher direct images vanish. Hence
\eqn{H^2(S_0,\QQ)^{\langle\sigma\rangle}=\QQ h,\qquad
 W^{\langle\sigma\rangle}=0.}
Since $\sigma$ has odd order, $\sigma-\sigma^{-1}$ is invertible
on $W$. It is skew-adjoint for cup product. The corresponding
bivector $\omega\in\bigwedge^2 W$ is therefore nondegenerate.
Under the exterior power identification, $[\alpha]$ is up to a
nonzero scalar $\omega^{\wedge26}\ne0$. The Gram determinant
formula gives a nondegenerate pairing on this line, so
$\delta\ne0$.

The Chow motive of $S_0$ is finite dimensional in the sense of
Kimura. Indeed the Shioda--Katsura construction
\cite[Theorem~1.7 and Remark~1.9]{sk79fermat} gives a generically
finite morphism of degree five to $S_0$ from the blowup of the
product of two Fermat quintic curves at $25$ points. Write $C$
for the curve and $f$ for this morphism. In Chow motives
\eqn{h(S_0)\xra{{}^t\Gamma_f}
 h\bigl(\operatorname{Bl}_{25}(C\times C)\bigr)
 \xra{\Gamma_f/5}h(S_0),\qquad
 \Gamma_f\circ{}^t\Gamma_f=5\Delta_{S_0}.}
By the blowup formula the middle term is the sum of
$h(C)^{\otm2}$ and $25$ Lefschetz motives. Finite dimensionality
for curves and stability under sums, tensor products and summands
\cite{kimura05finite} give the assertion for $S_0$ and $Y_0$.

Put $e=\delta^{-1}\alpha\boxtimes\alpha$. Since
$p$ is self-transpose and $p_*\alpha=\alpha$, we have
\eqn{e^2=e,\qquad pe=ep=e,\qquad (p-e)^2=p-e.}
The idempotent $p-e$ is homologically trivial since $[\alpha]$
spans the image of $p$. By
\cite[Proposition~7.5]{kimura05finite} it is nilpotent,
hence zero.}

Let $B$ be $R$ or a local Artin $\CC$-algebra with residue field $\CC$. Work with
any smooth quintic $\mathcal S/B$ having special fiber $S_0$.
In $K_0(\mathcal S)_\QQ$ put
\eqn{a_0=1,\quad a_1=u-u^2/2,\quad a_2=u^2,\qquad
 u=[\sO(1)]-1 .}
Their Chern characters on the special fiber are $1,h,h^2$.
The symmetric Euler pairing used here is
$(a,b)=q_*(ab)\in K_0(B)_\QQ=\QQ$ for $q:\mathcal S\ra\Spec B$.
By base change and the tangent sequence,
\eqn{\bigl(q_*(a_i a_j)\bigr)_{i,j=0}^2
 =\left(\int_{S_0}h^{i+j}\Todd(T_{S_0})\right)_{i,j=0}^2
 =\begin{pmatrix}5&-5/2&5\\-5/2&5&0\\5&0&0\end{pmatrix}.}
Let $b_i$ be the dual basis in their span, so that
$q_*(b_i a_j)=\delta_{ij}$. Form the symmetric idempotents
\eq{\label{eq:proj}
 \Pi=[\sO_\Delta]-\sum_i b_i\boxtimes a_i,\qquad
 P=\altop_{52}\Pi^{\boxtimes52}.
}
In $K$-correspondences the graphs in the alternator stand for
their structure sheaves. Euler duality gives a splitting
$\mathcal S\simeq\unitobj_B^{\oplus3}\oplus M$ in the category
of rational $K$-correspondences with summands, with $M$ cut
out by $\Pi$.

\lemm{\label{lem:unit0}
On $Y_0$ the summand cut out by $P$ is the unit in rational
$K$-correspondences. We have
\eqn{P K_0(Y_0)_\QQ=\QQ x_0,\qquad x_0=\chern^{-1}(\alpha).}}

\pf{On smooth projective complex varieties the map on kernels
from $V$ to $V'$ given by
\eqn{M\mpt\chern(M)\,p_V^*\Todd(T_V)}
identifies rational $K$-correspondences with Chow correspondences
of all codimensions, by the rational Chern character isomorphism
and Grothendieck--Riemann--Roch. It preserves convolution,
since the relative Todd class of $p_{13}$ comes from the middle
factor. For a morphism $f:V\ra V'$ with graph
$\gamma:V\hra V\times V'$ the image of the graph kernel is
\eqn{\chern(\gamma_*\sO_V)\,p_V^*\Todd(T_V)
 =\gamma_*\left(\frac{\Todd(T_V)}{f^*\Todd(T_{V'})}\right).}
Indeed the normal bundle of $\gamma$ is $f^*T_{V'}$.
For an isomorphism this gives $[\Gamma_f]$. This applies in
particular to the permutations of the factors of $Y_0$.
The hypersurface
tangent sequence shows that $\Todd(T_{S_0})$ is a polynomial
in $h$. In the ambient span we have
\eqn{\int_{S_0}\chern(b_i)\Todd(T_{S_0})\,h^j=\delta_{ij},
 \qquad \chern(b_i)\Todd(T_{S_0})=\frac{h^{2-i}}5.}
Thus $\Pi$ maps to $\pi$ and $P$ to $p$. By
Lemma~\ref{lem:fermat} the two Chow correspondences
\eqn{\xymatrix{
 \Spec\CC\ar@<.6ex>[r]^-{\alpha}&
 (Y_0,p)\ar@<.6ex>[l]^-{\alpha/\delta}
}}
are inverse. The map from the point has no Todd factor.}

\prop{\label{thm:formal}
Suppose $B$ is local Artin as above. The splitting given by
$x_0$ and its inverse in Lemma~\ref{lem:unit0} lifts uniquely in rational
$K$-correspondences over $B$. It induces an equivalence
$P U_B(\mathcal S_B^{52})\simeq\unitobj_B$. For every such $B$
the class $x_0$ lifts uniquely to a class in
$P K_0(\mathcal S_B^{52})_\QQ$. These classes are compatible with
change of the Artin base.}

\pf{Let $M=\Pi U_B(\mathcal S)$. The three ambient units
contribute in Hochschild degree zero. By Hodge symmetry and
the Hodge numbers in the proof of Lemma~\ref{lem:fermat},
\eqn{\dim_\CC\pi_iH_\CC(M_0)=
 \begin{cases}
 4&i=\pm2,\\
 44&i=0,\\
 0&\text{otherwise}.
 \end{cases}}
Put $L=\bigwedge^{52}M=P U_B(\mathcal S_B^{52})$.
The weighted sum of the degrees is zero, so by
Corollary~\ref{cor:general-det} restriction gives
\eqn{\Hom_{\mathrm{h}\cG_B}(C,D)\xra{\sim}
 \Hom_{\mathrm{h}\cG_\CC}(C_0,D_0)
 \qquad(C,D\in\{\unitobj_B,L\}).}
Lift the two maps of Lemma~\ref{lem:unit0}. The composites
lift the identities and hence are identities. Uniqueness gives
compatibility with change of base.}

\cor{\label{cor:oriented-quintic}
Put $L=P U_R(Y)$ and let $q:L^{\otm2}\ra\unitobj_R$ be
the restriction of the Euler pairing divided by $\delta$.
Fix a point representing $x_0$ and a path $q_0 x_0^{\otm2}\simeq1$.
The space of compatible oriented trivializations of all $L_m$
above this datum is contractible.}

\pf{By Riemann--Roch the Euler pairing of $x_0$ with itself is
$\int_{Y_0}\alpha^2\Todd(T_{Y_0})=\delta$, since $\alpha^2$
already has top degree. Hence the specified path exists.
Choose a representative of $q$ over $R$ and use its restrictions.
By Corollary~\ref{cor:orientation} each transition map
$\operatorname{Or}(L_{m+1},q_{m+1})\ra\operatorname{Or}(L_m,q_m)$
is an equivalence. Thus
\eqn{\lim_m\operatorname{Or}(L_m,q_m)\xra{\sim}
 \operatorname{Or}(L_0,q_0).}}

\pf{[Proof of \eqref{eq:introk} and the tower assertion of
Theorem~\ref{thm:intro}]
Apply Corollary~\ref{cor:test} to Lemma~\ref{lem:unit0}.
For the assertion on towers, the correspondence
$P$ over $R$ acts on the tower of rational spectra. Indeed
restriction of kernels followed by the integral transform is exact
in both variables. The induced pairings
\eqn{K(Y\times_R Y)_\QQ\wedge K(Y_m)_\QQ\lra K(Y_m)_\QQ}
are natural in $m$ by perfect base change. Put
$E=\{K(Y_m)_\QQ\}_m$. By adjunction we obtain
\eqn{K(Y\times_R Y)_\QQ\lra\End(E).}
Convolution gives composition. Thus $P$ gives an idempotent
in the homotopy category of towers. It splits since the
underlying stable $\infty$-category admits countable coproducts.
Explicitly its image is the telescope
\eqn{\operatorname*{colim}\bigl(E\xra{P} E\xra{P}\cdots\bigr),}
whose homotopy groups at each level are the images of $P$.

For the classes $x_m$ of Proposition~\ref{thm:formal} take the
point of $\lim_m\Omega^\infty K(Y_m)_\QQ$ given by forgetting
the orientation in Corollary~\ref{cor:oriented-quintic}.
Pullback and multiplication by this point, followed by the
projection, give a map of towers
\eqn{\{K(R_m)_\QQ\}_m\lra\{P K(Y_m)_\QQ\}_m.}
Its component at $m$ is induced by the kernel $x_m$ from the
point. It is an equivalence at every level and hence on towers.
Put $D_m=P K(Y_m)_\QQ$. The Milnor exact sequence gives
\eqn{0\lra\lim\nolimits_m^1\pi_1D_m\lra
 \pi_0\lim_m D_m\lra\lim_m\pi_0D_m\lra0.}
Since $K_0(R_m)=\ZZ$ and the maps
$K_1(R_{m+1})=R_{m+1}^\times\ra R_m^\times=K_1(R_m)$
are surjective, we obtain
\eq{\label{eq:milnor}
 \pi_0\lim_m P K(Y_m)_\QQ
 \xra{\ \sim\ }\lim_m P K_0(Y_m)_\QQ
 \xra{\ \sim\ }P K_0(Y_0)_\QQ=\QQ x_0 .
}
This proves the identification in \eqref{eq:continuity}.}

\subsection{Algebraization}
\thm{[Algebraization of the determinant]\label{thm:effect}
For the pencil \eqref{eq:pencil} the following conditions are
equivalent.
\enmt{
\item The determinant is algebraic for every smooth complex
quintic surface.
\item There exists $x\in K_0(Y)_\QQ$ such that
$\deg(\chern_{52}(x|_{Y_0})\cdot\alpha)\ne0$.
\item The map \eqref{eq:continuity} is surjective.
}
For every $m$ there exists such a class on $Y_m$.}

\pf{The last assertion follows from Proposition~\ref{thm:formal}
and $\delta\ne0$. By Lemma~\ref{lem:unit0},
\eqn{P(x|_{Y_0})=\frac{\deg(\chern_{52}(x|_{Y_0})\cdot\alpha)}
                           {\delta}\,x_0.}
Thus the second and third conditions are equivalent by
\eqref{eq:milnor}.

Let $U$ be the open space of smooth quintic forms over $\ol\QQ$
with coefficient functions $u_I$. Write $f_I,g_I$ for the
coefficients of $f_0,g$. We have an embedding
\eqn{F=\ol\QQ(U)\hra\CC((t)),\qquad u_I\mpt f_I+tg_I.}
Indeed, for a polynomial of degree $l$ with leading homogeneous
part $P_l\ne0$, the coefficient of $t^l$ is $P_l((g_I))\ne0$.
Thus $S_\eta$ is a base change of the generic surface over $F$.

On every smooth fiber the Chow projector $p$ used in
\eqref{eq:alpha} cuts out the primitive determinant in cohomology.
Its formula is relative, and the pairing on its Betti image is
nondegenerate. Thus algebraicity is equivalent to the existence
of a rational cycle $z$ of codimension $52$ with
\eq{\label{eq:numerical}
 \deg\bigl((p_*z)^2\bigr)\ne0 .
}
This intersection condition is unchanged by extension of
algebraically closed fields. For descent spread the cycle over
an integral scheme of finite type over the smaller field,
shrink to a smooth open $T$ and specialize at a closed point.
For the projection $q$ of the family to $T$, we have
\eqn{q_*((p_*z)^2)=c[T],\qquad
 \deg((p_{s*}z_s)^2)=c\quad(s\in T)}
by compatibility of intersection and proper pushforward
with specialization.

Suppose the first condition holds. Take a complex point of $U$
with algebraically independent coefficients. Descend
\eqref{eq:numerical} to $\ol F$ and extend scalars along
$\ol F\hra\overline{\CC((t))}$. Take a finite extension $K'$
of $\CC((t))$ over which $z$ is defined, with valuation
ring $R'$. On $Y_{K'}$ write
\eqn{p_*z=\sum_i a_i[Z_i],\quad Z_i\text{ integral},\quad a_i\in\QQ.}
Each closure $\overline Z_i\subset Y_{R'}$ is
flat over $R'$ since it is integral and dominates the base.
Let $Z_{i,0}$ be its special fiber. By specialization,
\eqn{\beta=\sum_i a_i[Z_{i,0}]=p_*\beta,\qquad
 \deg(\beta^2)=\deg\bigl((p_*z)^2\bigr)\ne0.}
By Lemma~\ref{lem:fermat} we have $\deg(\beta\cdot\alpha)\ne0$.

Write $v:Y_{R'}\ra Y$ for the finite flat projection and $e$
for the ramification index. Since $Y_{R'}$ is regular we may take
\eqn{x=v_*\sum_i a_i[\sO_{\overline Z_i}]\in K_0(Y)_\QQ.}
Let $s$ be a uniformizer of $R'$, so $tR'=s^eR'$.
In the Cartesian square
\eqn{\xymatrix{
 Y_{R'/s^eR'}\ar[r]\ar[d]&Y_{R'}\ar[d]^v\\
 Y_0\ar[r]&Y
 }\qquad
 \frac{s^j\sO_{\overline Z_i}}{s^{j+1}\sO_{\overline Z_i}}
 \simeq\sO_{Z_{i,0}}\quad(0\le j<e)}
the isomorphisms follow from flatness. The residue fields agree.
By base change and the leading term formula \cite[0FEV]{sp},
\eqn{x|_{Y_0}=e\sum_i a_i[\sO_{Z_{i,0}}],\qquad
      \chern_{52}(x|_{Y_0})=e\beta.}
This proves the second condition.

Conversely let $x$ satisfy the second condition, and put
$z_\eta=p_*\chern_{52}(x|_{Y_\eta})$ on the generic fiber.
Its specialization has cohomology class
\eqn{\bigl[\operatorname{sp}(z_\eta)\bigr]=
 \frac{\deg(\chern_{52}(x|_{Y_0})\cdot\alpha)}{\delta}[\alpha]\ne0.}
Thus $z_\eta$ satisfies \eqref{eq:numerical}, and the same
condition holds over $\ol F$ by descent. Spread the cycle over a
finite \'etale cover of a dense open of $U$ with constant nonzero
projected square. Over $\CC$ join a remaining parameter $u$
to a point of this open by a line. Write $C$ for its intersection
with $U_\CC$ and $C'$ for the normalization of $C$ in a component
of the cover over the open part of $C$. For $u'$ above $u$,
\eqn{\CH^{52}(Y_{\eta_{C'}})\xra{\operatorname{sp}_{u'}}
 \CH^{52}(Y_u),\qquad
 \deg((p_*z_{u'})^2)=\deg((p_*z_{\eta_{C'}})^2)\ne0,}
where here $Y$ denotes the family of powers on the parameter
space. This proves the first condition and the equivalence of
the first two conditions in Theorem~\ref{thm:intro}.}

\rk{The equivalence at each Artin level gives compatible
\emph{classes} of kernels. A compatible system of actual bundles
with nonzero pairing would algebraize by Grothendieck existence.
The splitting in Proposition~\ref{thm:formal} supplies no such system.
The next criterion measures what is required of representatives.}
\subsection{Restriction to the geometric generic point}\label{sec:generic}
Let $A$ be a regular local $\QQ$-algebra of dimension $d$ with
fraction field $K$. Write $\mathcal H_A$ for the additive
category of rational $K$-correspondences with summands in
$\mathrm{h}\cG_A$. By \eqref{eq:map}
\eq{\label{eq:negative}
 \Hom(T,U[i])=0\qquad(T,U\in\mathcal H_A,\ i>0),
}
since the products are regular and their negative $K$-groups
vanish. We use the bounded weight structure generated by this
negative category \cite[\S4.3]{bondarko10weights}. Explicitly,
weights in $[a,b]$ mean retracts of successive extensions of
$T_i[i]$ for $a\le i\le b$, $T_i\in\mathcal H_A$.
We give the weight argument since generic restriction need
only be full on $\mathcal H_A$.

\thm{[Restriction to the geometric generic fiber]\label{thm:generic}
Restriction $\cG_A\ra\cG_{\ol K}$ detects weight intervals
and is conservative. It detects tensor invertibility.
If $A$ is excellent, the full subcategory of $\mathrm{h}\cG_A$
of objects which become finite sums of units over $\ol K$
is tensor equivalent to the category of finite dimensional
continuous rational representations of $\pi_1^{\et}(\Spec A,\ol K)$
with finite image. In particular
\eq{\label{eq:pic-artin}
 \ker\bigl(\Pic(\cG_A)\ra\Pic(\cG_{\ol K})\bigr)
 \simeq H^1_{\et}(\Spec A,\ZZ/2).
}}

\lemm{\label{lem:support-ideal}
Restriction $\mathcal H_A\ra\mathcal H_K$ is full and its
kernel ideal $J$ satisfies $J^{d+1}=0$.}

\pf{Let $Z$ be a product of smooth projective $A$-schemes.
Coherent sheaves on $Z_K$ extend to an open neighborhood and
then to $Z$. By regularity we obtain a surjection
\eqn{K_0(Z)=G_0(Z)\lra G_0(Z_K)=K_0(Z_K).}
Applying both projectors gives fullness.

A class in $J$ restricts to zero over every point of $\Spec A$.
Indeed over a discrete valuation ring, let $i$ be the immersion
of the closed fiber of the product. Localization and
self-intersection give
\eqn{u=i_*v,\qquad Li^*u=(1-[N_i^\vee])v=0}
since the conormal line is trivial. At $x\in\Spec A$ choose
regular parameters $t_1,\ldots,t_h$ of $A_x$. For
$B_j=A_x/(t_1,\ldots,t_j)$ we apply this calculation successively
to the discrete valuation rings
\eqn{\operatorname{Frac}(B_j)\supset (B_j)_{(t_{j+1})}
 \twoheadrightarrow\operatorname{Frac}(B_{j+1})
 \qquad(0\le j<h),}
starting with $K$ and ending with $\kappa(x)$.

Filter $G_0$ of each product by images of classes supported
over closed subsets of codimension at least $i$ in the base.
Composition with a kernel in $J$ raises $i$ by at least one.
Indeed by d\'evissage we may start with a pushforward from
the product over an integral closed subset $Z$ of codimension
at least $i$. With $u:Z\hra\Spec A$ and $f$ a perfect
kernel in $J$, we have
\eqn{f\circ u_*v=u_*\bigl((Lu^*f)\circ v\bigr),}
where $u$ also denotes the induced immersions on products.
Indeed flat pullback to the triple product commutes with $u_*$,
and the projection formula gives the equality after proper
pushforward. Over $Z$ we use $G_0$ since $Z$ may be singular.
For the product $T$ supporting the composite, localization gives
\eqn{\bigoplus_{Z'\subsetneq Z} G_0(T_{Z'})
 \lra G_0(T_Z)\lra G_0(T_{\eta_Z})\lra0,}
where $Z'$ runs through proper closed subsets. The class
$(Lu^*f)\circ v$ maps to zero since $f_{\eta_Z}=0$.
Writing $F^i$ for the filtration, we obtain
\eqn{J\circ F^i\subset F^{i+1},\qquad
      J^{d+1}\circ F^0\subset F^{d+1}=0.}
Apply this to the identity, also for summands.}

\pf{[Proof of Theorem~\ref{thm:generic}]
Every object $X$ is a retract, with projector $e$, of a finite
tower $P=P_b$ with triangles
\eqn{P_{i-1}\lra P_i\lra T_i[i]\lra P_{i-1}[1],
 \qquad P_{a-1}=0 .}
Indeed before taking retracts the extension closure of all
shifts is triangulated. Extensions can be reordered by the
octahedral axiom, since a pair of adjacent factors in the
wrong order splits by \eqref{eq:negative}. Equal shifts can
be combined by the same vanishing.

Suppose $X_{\ol K}$ has weights at most $m<b$.
Put $T=T_b[b]$ and write the last triangle as
\eqn{P_{b-1}\xra{i}P\xra{p}T\xra{\delta}P_{b-1}[1].}
Since $\Hom(P_{b-1},T)=0$ by \eqref{eq:negative}, we have
$pe=tp$ for some $t\in\End(T)$. Now $pe$ factors through $X$
and $\Hom(X_{\ol K},T_{\ol K})=0$. Over $\ol K$ we use
the exact sequence
\eqn{\Hom(P_{b-1}[1],T)\xra{\delta^*}\End(T)
 \xra{p^*}\Hom(P,T),\qquad p^*t=0,}
omitting the base change from the notation. Since
$\Hom(P_{b-2}[1],T)=0$, the first group is a quotient
of $\Hom(T_{b-1}[b],T)$. Here $P_j=0$ for $j<a$. Put
\eqn{\partial:T_b[b]\xra{\delta}P_{b-1}[1]\lra T_{b-1}[b],}
taking $T_{b-1}=0$ if $a=b$. We have obtained the commutative
diagram over $\ol K$
\eqn{\xymatrix{
 P_{\ol K}\ar[r]^-{p_{\ol K}}\ar[d]_{e_{\ol K}}&
 {T_{b,\ol K}[b]}\ar[r]^-{\partial_{\ol K}}\ar[d]_{t_{\ol K}}&
 {T_{b-1,\ol K}[b]}\ar[dl]^{v}\\
 P_{\ol K}\ar[r]_-{p_{\ol K}}&{T_{b,\ol K}[b]}.
}}

This equality of kernels holds over a finite extension of $K$
by filtered colimits. Transfer of $v$ divided by the degree
gives the same factorization over $K$ by the projection formula.
More precisely, for a field of definition $E$ we have
\eqn{t_K=v_0\partial_K,\qquad
 v_0=\frac{\operatorname{Tr}_{E/K}(v)}{[E:K]}.}
Lift $v_0$ to $w$ over $A$ by Lemma~\ref{lem:support-ideal}.
Then $t-w\partial$ is nilpotent, and $\partial p=0$ gives
\eqn{pe=pe^{d+1}=(t-w\partial)^{d+1}p=0.}
Write $e=jr$ with $rj=\id_X$. Then $pj=pej=0$, whence
\eqn{j=ij'\quad(j':X\ra P_{b-1}),\qquad (ri)j'=\id_X.}
Iteration removes all shifts above $m$. Duality preserves
the heart and sends $[a,m]$ to $[-m,-a]$. Applying the same
argument to the dual of the shortened tower removes the shifts
below a prescribed lower bound. If $X_{\ol K}=0$, all shifts can be
removed. This proves conservativity. Apply it to the evaluation
$X^\vee\otm X\ra\unitobj_A$ to detect invertibility.

Now assume $A$ excellent and $X_{\ol K}\simeq\unitobj_{\ol K}^{\oplus h}$.
By the interval assertion $X\in\mathcal H_A$. A trivialization
and its inverse are defined over a finite Galois extension $E/K$.
Its columns give a basis of
\eqn{V_X=\Hom(\unitobj_{\ol K},X_{\ol K}),\qquad
 \rho_X:\operatorname{Gal}(E/K)\lra\GL(V_X).}
At a height one point of $\Spec A$ choose a prolongation to $E$
with valuation ring $B$ and residue field $k$. Over $B$ the
trivialization extends to an isomorphism. Indeed lift the two
maps by Lemma~\ref{lem:support-ideal}. Their composites differ
from the identities by nilpotents and hence are invertible.

By the specialization argument of the lemma, reduction factors
through the generic fiber. For the chosen valuation we have
an inertia equivariant triangle
\eqn{\xymatrix@C=28pt{
 \Hom(\unitobj_B,X_B)\ar[r]^-{\mathrm{res}}\ar[dr]_{\mathrm{red}}&
 \Hom(\unitobj_E,X_E)\ar[d]^{\operatorname{sp}}\\
 &\Hom(\unitobj_k,X_k).
 }}
The trivialization identifies the top right group with $V_X$.
The reduced columns are still a basis, so $\operatorname{sp}$
is an isomorphism. Inertia acts trivially on $k$, hence on $V_X$.
Thus $\rho_X$ is unramified at all height one points.
The normalization in the field fixed by its kernel is finite
by excellence and \'etale by purity of the branch locus
\cite[0BMB]{sp}.

Put $\pi_1=\pi_1^{\et}(\Spec A,\ol K)$. For finite \'etale
schemes $Z,T$ the permutation representations give
\aln{K_0(Z\times_A T)_\QQ
 &\simeq\QQ^{\pi_0(Z\times_A T)}\\
 &\simeq\Hom_{\pi_1}\bigl(\QQ[Z(\ol K)],\QQ[T(\ol K)]\bigr).}
Indeed each connected component has $K_0=\ZZ$ by semilocality,
and components correspond to orbits of pairs of geometric
points. Convolution gives matrix multiplication, and products
of schemes give tensor products. Hence $X\mpt V_X$ is fully
faithful on the finite \'etale objects and their summands.

By semisimplicity, every continuous finite-image representation
is a summand of copies of a regular representation. Realize $V_X$
by such a summand $Y$. For a common finite Galois splitting
field $E$ put $G=\operatorname{Gal}(E/K)$. On kernels we have
\eqn{\operatorname{res}\operatorname{Tr}_{E/K}=\sum_{g\in G}g,
 \qquad \operatorname{Tr}_{E/K}\operatorname{res}=|G|.}
Thus the equivariant isomorphism $Y_E\ra X_E$ and its inverse
descend to $K$. They lift to an isomorphism over $A$ by
Lemma~\ref{lem:support-ideal}, as over $B$ above.
This proves the equivalence. The one-dimensional
representations take values in $\{1,-1\}$, proving
\eqref{eq:pic-artin}.}

For $M\in\cG_A$ let $\chi(M)$ be the categorical trace of its
identity in $K_0(A)_\QQ=\QQ$. It can be computed on Hochschild
homology since the realization induces the inclusion
$\QQ\hra A$ on scalars.

\prop{\label{prop:det-invertible}
Suppose $\chi(M)=b$ is a positive integer. Then
\eqn{\bigwedge^b M\text{ is invertible }
 \quad\Longleftrightarrow\quad \bigwedge^{b+1}M_{\ol K}=0 .}}

\pf{By Theorem~\ref{thm:generic} it suffices to argue over
$\ol K$. Omit the field and put $L=\bigwedge^b M$. Tracing
one slot of the normalized alternator of degree $j$ gives
\eqn{\operatorname{Tr}_{M}(\altop_j)
   =\frac{b-j+1}{j}\altop_{j-1}.}
Indeed in the coset decomposition fixing the traced slot the
identity contributes $b$ and the $j-1$ transpositions contribute
$-1$ each. If $L$ is invertible, consider $\altop_{b+1}$ as
an endomorphism of $L\otm M$, using alternation on the first
$b$ slots. By cyclicity and the formula above,
\eqn{\operatorname{Tr}_L(\altop_{b+1})
 =\operatorname{Tr}_{M^{\otm b}}(\altop_{b+1})=0,\qquad
 \chi(L)=\prod_{j=1}^b\frac{b-j+1}{j}=1.}
The composite
\eqn{\End(M)\xra[\sim]{\id_L\otm-}\End(L\otm M)
 \xra{\operatorname{Tr}_L}\End(M)}
is multiplication by $\chi(L)$. Hence the partial trace is
injective and $\bigwedge^{b+1} M=0$.

Conversely, by Schur--Weyl duality the kernel of the action
of $\QQ[\mathfrak S_{2b}]$ on $(\QQ^b)^{\otm 2b}$ is the
two-sided ideal generated by $\altop_{b+1}$. Indeed the missing
partitions have more than $b$ rows, precisely those whose
restriction to $\mathfrak S_{b+1}$ contains the sign representation
by the branching rule. Let $\tau$ exchange the two blocks of
$b$ slots and put $e=\altop_b\otm\altop_b$. Since the determinant
of $\QQ^b$ is a line, $(1-\tau)e$ acts trivially on
$(\QQ^b)^{\otm 2b}$. Hence
\eqn{(1-\tau)e\in\QQ[\mathfrak S_{2b}]\altop_{b+1}\QQ[\mathfrak S_{2b}].}
If $\bigwedge^{b+1}M=0$, this element acts as zero on
$M^{\otm 2b}$, so the symmetry on $L\otm L$ is the identity.
Moving the first input and output across by duality gives
\aln{\End(L\otm L)&\simeq\End(L^\vee\otm L),\\
 \id&\mpt\id,\qquad \tau|_{L\otm L}\mpt
 \operatorname{coev}\circ\operatorname{ev}.}
Thus $\operatorname{coev}\circ\operatorname{ev}=\id$, and the
other composite is $\chi(L)=1$, as required.}

\cor{\label{cor:actual-quintic}
In \eqref{eq:pencil} put $K=\CC((t))$, $M=\Pi U_R(S)$ and
$L=P U_R(Y)$. Then $L\simeq\unitobj_R$ if and only if both
of the following hold.
\enmt{
\item The determinant is algebraic for every smooth complex
quintic surface.
\item $\bigwedge^{53}M_{\ol K}=0$.
}
Equivalently, $L$ is trivial if and only if $L_{\ol K}$ is
trivial.}

\pf{Here $\chi(M)=52$. Triviality gives a class restricting
to a generator on $Y_0$ by Lemma~\ref{lem:unit0}, and hence
the first assertion by Theorem~\ref{thm:effect}. It implies
the second by Proposition~\ref{prop:det-invertible}. Conversely,
the second makes $L$ invertible. By the first we can choose
$x:\unitobj_R\ra L$ restricting to $x_0$. For the pairing of
Corollary~\ref{cor:oriented-quintic} put
\eqn{y:L\xra{x\otm\id}L^{\otm 2}\xra{q}\unitobj_R,\qquad
      yx=qx^{\otm2}=1.}
The equality follows from injectivity of
$K_0(R)_\QQ\ra K_0(\CC)_\QQ$. Thus $xy$ is a nonzero idempotent
in $\End_{\mathrm{h}\cG_R}(L)=\QQ$, so $xy=1$. The last equivalence
follows from Theorem~\ref{thm:generic} since $R$ is strictly
Henselian.}

\section{Approximation of classes and perfect complexes}\label{sec:generaldegree}
\subsection{Approximation by Grassmannian maps}
Let $(A,\mathfrak m)$ be an excellent Henselian local ring with
infinite residue field $k$. Let $X$ be flat and projective over
$A$, with connected special fiber of dimension $n\ge1$. Fix a
relatively very ample line bundle $H$. Put
\eqn{A_m=A/\mathfrak m^{m+1},\qquad X_m=X_{A_m},\qquad
 X_\infty=X,\qquad H_m=H|_{X_m}.}
Fix $h\ge0$ and a homomorphism of abelian groups
$\lambda:K_0(X_h)\ra V$. For $h\le m\le\infty$ write
$V_m$ for the image of $K_0(X_m)$ under restriction followed
by $\lambda$.

Let $G$ be the product of two copies of the Grassmannian of rank $n$
quotients of a free module of rank $2n$, with universal quotients
$\sQ_1,\sQ_2$. Give $G$ the Segre--Pl\"ucker embedding with
$\sO_G(1)=\det\sQ_1\otm\det\sQ_2$. Choose $d_0\ge1$ such that
formation of the sections of $H^{\otm a}$ commutes with base change
and the higher cohomology vanishes for $a\ge d_0$.
Such an integer exists by relative Serre vanishing and flatness.
For $d\ge d_0$ let $V_m(d)$ be the subgroup generated by
$\lambda([\sO_{X_h}])$ and the elements
\eq{\label{eq:general-test}
 \lambda([u_h^*\sQ_1]),\quad
 u:X_m\lra G,\quad
 u^*\sO_G(1)\simeq H_m^{\otm a},\quad d_0\le a\le d,
}
where $u_h$ is the restriction to $X_h$. The second quotient
allows us to prescribe the product of the determinants without
any condition on the values of $\lambda$ on line bundles.
We also use this notation with coefficients in a commutative ring
$\Lambda$, replacing $K_0$ by $K_0\otm_\ZZ\Lambda$, taking
$\lambda$ linear and using the $\Lambda$-span.

\thm{\label{thm:generaldegree}
With the notation of \eqref{eq:general-test}, for every
$h\le m\le\infty$ we have
$V_m=\bigcup_{d\ge d_0}V_m(d)$. For each $d\ge d_0$ there exists
$M(d,h)$ independent of $\lambda$ and of the coefficient ring such
that
\eq{\label{eq:general-inclusion}
 V_m(d)=V_\infty(d)\qquad(m\ge M(d,h)).
}
More precisely, each map in \eqref{eq:general-test} at such a
level has the same restriction to $X_h$ as a map on $X$ of the
same degree. In particular
\eq{\label{eq:general-intersection}
 V_\infty=\bigcup_{d\ge d_0}\bigcap_{m\ge h}V_m(d).
}}

\pf{We first work over $A_m$, allowing $m=\infty$ with
$A_\infty=A$. Write $X'=X_m$.
Vector bundles generate $K_0(X')$ since $X'$ is projective
over a noetherian affine base. The scheme $X'$ is connected by
properness and connectedness of $X_0$. Let $E$ be a vector bundle
of rank $r$. For any sufficiently large integer $b$, both
\eqn{E\otm H^{\otm b},\qquad
 (\det E)^{-1}\otm H^{\otm b}}
are generated by global sections. The product of their determinants
is $H^{\otm (r+1)b}$.

We replace each bundle $E'$ of rank $r'$ by a bundle $Q$ of
rank $n$ with $\det Q=\det E'$. For $r'<n$ add a trivial
summand. For $r'>n$ take $r'-n$ general sections, giving
\eqn{0\lra\sO_{X'}^{r'-n}\lra E'\lra Q\lra0.}
Indeed let $\bA^N_k$ parametrize the coefficients in a finite
generating system and $D\subset X_0\times_k\bA^N_k$ the locus
of dependence. Evaluation at each geometric point $x$ is onto
the space of $r'\times(r'-n)$ matrices, so
\eqn{\operatorname{codim}D_x=r'-(r'-n)+1=n+1,\qquad
 \dim D\le n+N-(n+1)=N-1.}
Since $k$ is infinite, we can choose a $k$-point outside
the image of $D$ and lift the coefficients to $A_m$. The
dependence locus on $X'$ is empty by properness.

For the generation of $Q$ by $2n$ sections the same calculation
uses $n\times 2n$ matrices and codimension $2n-n+1=n+1$.
The two quotients give a map as in
\eqref{eq:general-test} of degree $(r+1)b$ with first class
\eqn{[E\otm H^{\otm b}]+(n-r)[\sO_{X'}].}

On $X_h$ we have $([H_h]-1)^{n+1}=0$ in $K_0$ by the Koszul
complex of $n+1$ sections with no common zero. Such sections
exist by the same dimension argument. Thus for
$u_b=[E|_{X_h}\otm H_h^{\otm b}]$ the forward difference
$\Delta u_b=u_{b+1}-u_b$ satisfies $\Delta^{n+1}u_b=0$.
Consequently
\eqn{u_0=\sum_{i=0}^n\binom{-b}{i}\Delta^i u_b}
for every sufficiently large $b$, by expanding $(1+\Delta)^{-b}$.
All coefficients are integers. This proves the first assertion
also with integral coefficients.

For each $a\ge d_0$ choose bases over $A$ of the sections of
$H^{\otm a}$ and of $H^{\otm ca}$ for the finitely many degrees
$c$ of homogeneous equations defining $G$ scheme-theoretically.
These modules are finite free and commute with arbitrary base
change. After choosing the line bundle isomorphism in
\eqref{eq:general-test}, write the projective coordinates
of $u$ in the basis $(e_j)$ in degree $a$. For each equation
$f$ of degree $c$ use the basis $(e'_\ell)$ in degree $ca$ to write
\eqn{s_i=\sum_j z_{ij}e_j,\qquad
 f(s_0,\ldots,s_N)=\sum_\ell f_\ell(z)e'_\ell,\qquad
 f_\ell\in A[(z_{ij})].}
Thus we have finitely many polynomial equations $f_\ell(z)=0$.
The condition that the $s_i$ have no common zero can be checked
on $X_0$ by properness.

Let $Z_a$ be the affine $A$-scheme cut out by the $f_\ell$.
By strong Artin approximation
\cite[Theorem~3.16 and Remark~3.17]{rond18approx},
there is $M_a\ge h$ such that for $m\ge M_a$ we have
\eqn{\im\bigl(Z_a(A_m)\ra Z_a(A_h)\bigr)
 =\im\bigl(Z_a(A)\ra Z_a(A_h)\bigr).}
The lifted sections still have no common zero, so they define
the required map on $X$. Taking $M(d,h)=\max_{d_0\le a\le d}M_a$
gives \eqref{eq:general-inclusion} by restriction in the reverse
direction. Now
\eqn{\bigcup_{d\ge d_0}\bigcap_{m\ge h}V_m(d)
 =\bigcup_{d\ge d_0}V_\infty(d)=V_\infty.}
For $\lambda=\id$ this gives
Theorem~\ref{thm:introimage}\eqref{it:approx-classes}.}

\eg{Connectedness is needed for the generators in
\eqref{eq:general-test}. Take $X=\PP^1_A\sqcup\PP^1_A$ and let
$\lambda$ be the identity on $K_0(X_h)$. Every element of
$V_m(d)$ has the same rank on the two components. The structure
sheaf of the first component gives an element of $V_\infty$
of ranks $(1,0)$.}

\cor{\label{cor:degree-subspaces}
For any finitely generated submodule $W\subset V$ we have
$W\subset V_\infty$ if and only if there is a fixed $d$ such
that $W\subset V_m(d)$ for arbitrarily large $m$.}

\pf{Use \eqref{eq:general-intersection} on finitely many generators.
The spaces $V_m(d)$ increase with $d$ and decrease with $m$.}

\cor{\label{cor:finitefield}
In Theorem~\ref{thm:introimage}\eqref{it:approx-classes}
allow the residue field $k$ to be finite. An element
$x\in K_0(X_h)$ comes from $K_0(X)$ if
and only if there exist two finite \'etale local $A$-algebras
$B_1,B_2$ of coprime ranks such that, over each $B_i$, the
pullback of $x$ satisfies the bounded degree test of that theorem.
The two extensions are chosen independently of the order $m$.
In the forward direction one may take any two sufficiently large
consecutive residue degrees.}

\pf{For the reverse implication apply the approximation argument
of Theorem~\ref{thm:generaldegree} over each $B_i$. This argument
uses neither infinitude of the residue field nor connectedness
after extension. Write $p_i:X_{B_i}\ra X$ for the projections
and $r_i=\rank_A B_i$. Thus there are $y_i\in K_0(X_{B_i})$
with $y_i|_{X_h\times_A B_i}=p_{i,h}^*x$. Choose integers
$c_1,c_2$ with $c_1r_1+c_2r_2=1$. By finite flat base change
and the projection formula,
\eqn{\left.\sum_{i=1}^2c_i p_{i*}y_i\right|_{X_h}
 =\sum_{i=1}^2c_i p_{i,h*}p_{i,h}^*x=(c_1r_1+c_2r_2)x=x.}

Conversely, choose vector bundles $E_\nu$ on $X$ and write
\eqn{x=\left.\sum_{\nu=1}^t a_\nu[E_\nu]\right|_{X_h},
 \qquad a_\nu\in\ZZ.}
For each bundle choose the $n+1$ consecutive twists in the
difference formula. After adding trivial summands, the ranks
$r'$ in the construction are at least $n$. Choose both sets
of sections in the original generating systems. Writing their
evaluations at $x\in X_0$ as $U_x,V_x$, we require
\eqn{\rank U_x=r'-n,\qquad
 \rank (U_x\ V_x)=r',\qquad V_x\in M_{r',2n}(\kappa(x))}
at every point. These conditions and the condition on the
Koszul sections are open by properness. The dimension counts
above give a nonempty open of simultaneous choices over $\ol k$.

Choose a nonempty principal open $D(f)$ in this open of
$\bA^N_k$, taking $N\ge1$. For a finite extension $k'/k$,
\eqn{\#D(f)(k')\ge |k'|^N-\deg(f)|k'|^{N-1}>0
       \qquad (|k'|>\deg f).}
Thus we can use any two sufficiently large consecutive degrees.
Lift the two residue extensions to finite \'etale local algebras
by lifting separable defining polynomials, and lift the chosen
coefficients. The same construction and
integral difference formula now work over both extensions.}

\subsection{An estimate over a curve}
In this subsection we allow $k$ to be finite.
Let $D$ be the coordinate ring of a smooth integral affine curve
over $k$, let $o\in\Spec D$ be a $k$-rational point and
let $s\in D$ be a uniformizer at $o$. Fix a closed embedding of
the curve in affine space, including $s$ among its coordinates.
Put $A=\widehat{\sO}_{\Spec D,o}=k[[s]]$ and $A_h=A/(s^{h+1})$.

\lemm{\label{lem:finiteflat}
Let $Z\subset\bA_D^r$ be defined by $l$ equations of total
degrees at most $b\ge1$ in the ambient curve coordinates and
the $r$ variables. There is a constant $c\ge1$ depending only on
the embedded curve such that, if
\eq{\label{eq:finiteflat}
 m+1>c(h+1)(1+r)(2b)^l ,
}
then for every $z\in Z(A_m)$ there are a finite free local
$A$-algebra $A'$ of positive rank and a point $z'\in Z(A')$
which agrees with $z$ over $A'/s^{h+1}A'$.}

\pf{Represent the coordinates of $z$ modulo $s^{h+1}$ by
polynomials $w_i(s)\in k[s]$ of degree at most $h$. Embed the
curve by the graph of
\eqn{(w_1(s),\ldots,w_r(s),s^{h+1})=(W_1,\ldots,W_r,v).}
The degree of the new curve is at most $(h+1)$ times the degree
of the original curve. Indeed on the normalization of its
projective closure all the new coordinate functions have poles
bounded by $(h+1)$ times the pullback of the hyperplane at
infinity. The original coordinates are retained, so the map
onto the new curve is birational.

Over this graph substitute $W_i+v y_i$ for the $i$-th variable
in the given equations. If $f_j$ are the equations, put
\eqn{f_j^*(y)=f_j(W_1+vy_1,\ldots,W_r+vy_r),\qquad
 Z^*=V(f_1^*,\ldots,f_l^*)}
in the product of the graph with $\bA^r_k$. This scheme has an
$A_m$-point over $z$ by the choice of the $w_i$.

By faithful flatness we may bound the nilpotence exponent over $\ol k$.
The curve is geometrically integral. Indeed its geometric
components are disjoint by smoothness and transitively permuted
by Galois, and the component through $o$ is fixed.
Let $\mathfrak p$ be the ideal of the product of the graph
with $\bA^r$. It is prime. Since adjoining free variables
does not change degree, we have
\eqn{\operatorname{arithdeg}\mathfrak p
 =\deg(\text{graph})\le(h+1)\deg(\Spec D),\qquad
 \deg f_j^*\le 2b\quad(f_j^*\ne0).}
Apply Koll\'ar's algebraic B\'ezout theorem
\cite[Theorem~6.1]{kollar99effective} to the prime ideal and
the principal ideals of the nonzero substituted equations.
For their sum $\mathfrak a$ we obtain primes
$\mathfrak p_j\supset\mathfrak a$ and positive integers $e_j$
with
\eqn{\prod_j\mathfrak p_j^{e_j}\subset\mathfrak a,\qquad
 E=\sum_j e_j\le N(h+1)\deg(\Spec D)(2b)^l,}
where $N$ is the ambient dimension, at most a constant times
$1+r$, and the degree is for the original embedding.
Thus $(\sqrt{\mathfrak a})^E\subset\mathfrak a$.

Let $x$ be the closed point of the chosen $A_m$-point.
In $\sO_{Z^*,x}$ the element $s$ is not nilpotent. Otherwise
the preceding bound and \eqref{eq:finiteflat} give
\eqn{s^E=0\ \text{in }\sO_{Z^*,x}\ \text{and hence in }A_m,
 \qquad E<m+1,}
contrary to $A_m=k[s]/(s^{m+1})$. Take a local domain quotient
$B$ with $s\ne0$ and extend $s$ to a system of parameters
$s,t_2,\ldots,t_d$. By the height theorem,
\eqn{C=B/(t_2,\ldots,t_d),\qquad
 \dim C=1,\qquad \sqrt{sC}=\mathfrak m_C.}
Choose a minimal prime $\mathfrak q$ with $\dim C/\mathfrak q=1$.
Then $s\notin\mathfrak q$ and $s$ remains a nonzerodivisor
on $A'=\widehat{C/\mathfrak q}$ by flatness of completion.
The residue field is $k$, and $D\ra A'$ extends to $A\ra A'$.

Lift a $k$-basis of $A'/sA'$ to $v_1,\ldots,v_u$. Since the
$s$-adic and maximal ideal topologies agree, successive
approximation gives a surjection
\eqn{A^u\lra A',\qquad (b_i)\mpt \sum_i b_i v_i.}
Thus $A'$ is finite and torsion free over $A$, hence free.
The point of $Z^*$ over $A'$ gives a point of $Z$ with
$z'_i=w_i(s)+s^{h+1}y_i\equiv z_i\pmod{s^{h+1}A'}$.}

\prop{\label{thm:rate}
Suppose $A$ is the completed local ring of a smooth curve over
$k$ at a $k$-rational point, and $(X,H)$ comes from a flat
projective family with a relatively very ample bundle near that
point. Take coefficients in a $\QQ$-algebra. There exists a
constant $C$ depending only on the polarized family such that
for all $h\ge0$ and $d\ge d_0$,
\eq{\label{eq:general-rate}
 V_m(d)\subset V_\infty
 \qquad\text{if}\qquad m+1>(h+1)\exp\bigl(C(1+d)^n\bigr).
}
More precisely, for each map $u$ in \eqref{eq:general-test} of
degree $d_0\le a\le d$ at such a finite level $m$, there is a
finite free local $A$-algebra $A'$ of positive
rank and a map $X_{A'}\ra G$ agreeing with $u$ modulo
$s^{h+1}A'$.}

\pf{Choose a projective embedding given by $H$ over a neighborhood
of the given point of the curve. The tuples of $n+1$
linear forms without a common zero on $X_0$ form a nonempty open
subset of the parameter space, by the dimension count in the proof
of Theorem~\ref{thm:generaldegree}. Fix a finite separable extension
$k'/k$ over which this open has a point. We may take $k'=k$ when
$k$ is infinite. Put $B'=k'[[s]]$ and pull each given map $u$
back to $B'/s^{m+1}B'$.

Take a smooth integral affine neighborhood of the lifted point
on the curve over $k'$, with coordinate ring $D$. Shrink it so
that the uniformizer $s$ has no other zero. Write $X_D,H_D$ for
the family and line bundle there. Lift the chosen linear forms
to sections of $H_D$. They have no common zero after shrinking
by properness. The resulting morphism $X_D\ra\PP^n_D$ is finite
by properness and ampleness on the fibers.

Let $P_D=D[x_0,\ldots,x_n]$. The graded algebra
\eqn{B=\bigoplus_{a\ge0}H^0(X_D,H_D^{\otm a})}
is a finite graded $P_D$-module, by coherence of the direct image
of $\sO_{X_D}$ under the finite morphism and Serre's theorem on
projective space. Fix a finite graded presentation
\eq{\label{eq:degree-presentation}
 F_1\lra F_0\lra B\lra0
}
by sums of shifts of $P_D$. Fix homogeneous equations of positive
degrees for $G$ in the given embedding. For each degree $c$ occurring
in these equations choose lifts in $F_0$ of the products in $B$
of $c$ generators of $F_0$.

Let $\rho:F_1\ra F_0$ be the first arrow in
\eqref{eq:degree-presentation}. For $a\ge d_0$, represent each
projective coordinate by an element $\xi_i\in(F_0)_a$ with
variable coefficients. For an equation $f$ of degree $c$ let
$\widetilde f(\xi)\in(F_0)_{ca}$ be its value computed by the
chosen lifts of products. Define the affine $D$-scheme $Z_a$
by the equations
\eqn{\widetilde f(\xi)=\rho(\eta_f)\ \text{ in }(F_0)_{ca},
 \qquad \eta_f\in(F_1)_{ca},}
equating coefficients of monomials with new variables for
each $\eta_f$. By properness the locus $Z_a^\circ$ where the
sections have no common zero is open. It carries the universal
map to $G$.

Put $B'_m=B'/s^{m+1}B'$. Flatness of $D\ra B'$ by localization
and completion gives base change for sections. For $j=a,ca$,
the choice of $d_0$ and right exactness give
\eqn{(F_1)_j\otimes_D^{\mathrm{ord}} B'_m\lra
 (F_0)_j\otimes_D^{\mathrm{ord}} B'_m\lra
 H^0(X_{B'_m},H_{B'_m}^{\otm j})\lra0.}
Thus after choosing the line bundle isomorphism in
\eqref{eq:general-test}, the pullback of $u$ is represented
by a $B'_m$-point of $Z_a^\circ$.

Use a fixed affine embedding of $\Spec D$ over $k'$.
Write $F_i=\bigoplus_\nu P_D(-d_{i\nu})$ and put
\eqn{t_i(j)=\rank_D(F_i)_j
 =\sum_{\nu:\,d_{i\nu}\le j}\binom{j-d_{i\nu}+n}{n}.}
For $N+1$ projective coordinates and equations $f$ of degrees
$c_f$, the numbers of variables and equations over $D$ satisfy
\aln{r_a&=(N+1)t_0(a)+\sum_f t_1(c_f a)=O((1+a)^n),\\
 l_a&\le\sum_f t_0(c_f a)=O((1+a)^n).}
Choose fixed polynomial representatives for the coefficients of
$\rho$ and the lifted products in \eqref{eq:degree-presentation}.
Equating coefficients introduces no further products of these
representatives. Thus all degrees are bounded by a fixed $b$.

Apply Lemma~\ref{lem:finiteflat} to $Z_a$. For $a\le d$ we have
\eqn{c(h+1)(1+r_a)(2b)^{l_a}
 \le(h+1)\exp(C(1+d)^n).}
The resulting $A'$-point lies in $Z_a^\circ$ since its
closed point does. Here $A'$ is finite free over $B'$ and the
map it defines agrees with $u$ modulo $s^{h+1}A'$.
Write $p:X_{A'}\ra X$ and let $Q$ be the first universal
quotient pulled back by this map. Then $p_*Q$ is a vector
bundle and, by the congruence and projection formula,
\eqn{(p_*Q)|_{X_h}\simeq (u_h^*\sQ_1)^{\oplus e},\qquad
 e=\rank_A A'=[k':k]\rank_{B'} A'.}
Division by $e$ gives \eqref{eq:general-rate}, since the
trivial line already extends.}

\cor{In Theorem~\ref{thm:generaldegree}\label{cor:degree-etale}
suppose $A$ is a complete
discrete valuation ring with algebraically closed residue field,
$X$ is smooth over $A$ and $h=0$. Let $\ell$ be invertible
in $k$, put $K=\operatorname{Frac}(A)$ and use smooth proper base
change to identify
\eqn{
 V=H^{2i}_{\et}(X_0,\Ql(i))
 \simeq H^{2i}_{\et}(X_{\ol K},\Ql(i)).
}
For $\Lambda=\Ql$ and $\lambda=\operatorname{cl}_\ell\circ
\operatorname{ch}_i$, the space $V_\infty$ is exactly the
$\Ql$-span of the classes of algebraic cycles on $X_{\ol K}$.
Thus Corollary~\ref{cor:degree-subspaces} tests simultaneous
algebraicity of any prescribed subspace on the geometric generic
fiber.}

\pf{Chern classes of bundles on $X$ agree under the displayed
identification. Conversely, a cycle on $X_{\ol K}$ is defined over
a finite extension $K'/K$. Write $z$ for the descended cycle
and $p:X_{K'}\ra X_K$ for projection. Smooth proper base change
gives trivial Galois action on $V$, so
\eqn{\operatorname{cl}_\ell((p_*z)_{\ol K})=
 [K':K]\operatorname{cl}_\ell(z_{\ol K}),}
including the purely inseparable multiplicity if present.
Take closures in $X$ of the integral components of
$p_*z/[K':K]$ with their coefficients. Their structure sheaves
are perfect by regularity. On $X_K$ the Chern character in
codimension $i$ of the resulting class is the prescribed cycle,
giving the reverse inclusion.}

\subsection{A degree bound for the quintic determinant}\label{sec:degree}
We return to \eqref{eq:pencil}. Here the degree criterion
admits a single Grassmannian, and the equations of the family
give an explicit version of the estimate in
Proposition~\ref{thm:rate} for this test. Put $H=\boxtimes_{i=1}^{52}\sO_S(1)$ on $Y$, and use the same
notation for its restrictions. Let $G=\operatorname{Gr}(104,208)$
parametrize quotients of rank $104$ of a trivial bundle of rank $208$.
Write $\sQ$ for its universal quotient and $\sO_G(1)=\det\sQ$.
For a vector bundle $E$ on $Y$ or $Y_m$ put
\eqn{\lambda(E)=\deg\bigl(\operatorname{ch}_{52}(E|_{Y_0})\cdot\alpha\bigr).}
Let $\mu_m$ be the least integer $d\ge0$ for which there is a morphism
\eq{\label{eq:degree-map}
 u:Y_m\lra G,\qquad u^*\sO_G(1)\simeq H^{\otm d},
 \qquad \lambda(u^*\sQ)\ne0 .
}
Here and below $G$ is defined over $\CC$.

\prop{\label{thm:degree}
The integers $\mu_m$ of Theorem~\ref{thm:introdegree} exist, are
nondecreasing and satisfy $\mu_m\ge3$. The primitive determinant
is algebraic for every smooth complex quintic surface
if and only if the $\mu_m$ are bounded. If it is not algebraic
for some such surface, then for all $m$ we have
\eq{\label{eq:degree-growth}
 \log(m+1)\le C(1+\mu_m)^{104}
}
with an absolute constant $C$. In particular no compatibility of
the morphisms in \eqref{eq:degree-map} is required.}

\pf{First we construct the morphisms. By Theorem~\ref{thm:effect}
there is a class in $K_0(Y_m)_\QQ$ with nonzero pairing. Since
$Y_m$ is projective over an affine noetherian scheme, classes of
vector bundles generate $K_0(Y_m)$. Choose a vector bundle $E$
with $\lambda(E)\ne0$. The same argument applies on $Y$ when the
determinant is algebraic for every smooth complex quintic surface.

Since the class of $\alpha$ is primitive in each position,
$c_1(H)[\alpha]=0$. Thus twisting preserves $\lambda$, and
$\chern_{52}(E^\vee)=\chern_{52}(E)$ since $52$ is even.
For $b$ sufficiently large, the bundle
$F=(E\oplus E^\vee)\otm H^{\otm b}$ is generated by its
sections and
\eqn{\lambda(F)=2\lambda(E)\ne0,\qquad
 \det F=H^{\otm 2b\rank E}.}
By adding trivial summands we may suppose $r=\rank F\ge104$.

Apply the construction in Theorem~\ref{thm:generaldegree} with
$n=104$. For both choices of sections the bad locus at a point
has codimension $105>\dim Y_0$, and we obtain
\eqn{0\lra\sO^{r-104}\lra F\lra Q\lra0,\qquad
 \sO^{208}\twoheadrightarrow Q.}
Since $\det Q=\det F$ and $\lambda(Q)=\lambda(F)$, the second
map gives the required morphism to $G$. This proves finiteness
of $\mu_m$ and, in the case of
$Y$, boundedness by restriction. Monotonicity follows by
restriction from $Y_{m+1}$ to $Y_m$.

We give a bound for the order to which a morphism of given degree
can exist if the determinant fails to be algebraic. Write
\eqn{
 a(d)=\sum_{j=0}^{\min(4,d)}\binom{d-j+2}{2},\qquad
 B=\binom{208}{104}.
}
Fix $L$ quadratic Pl\"ucker equations defining $G\subset\PP^{B-1}$
scheme-theoretically. We claim that for every morphism
\eqref{eq:degree-map} one has
\eq{\label{eq:degree-explicit}
 m+1\le \bigl(1+B a(d)^{52}\bigr)\,210^{L a(2d)^{52}}
}
unless the determinant is algebraic for every smooth complex quintic
surface.

Work over the open part of the affine $t$-line where the pencil is
smooth and the coefficient $l(t)$ of $x_0^5$ in $f_0+tg$ is nonzero.
Use the same equations to define the family and its $52$-fold
fiber product there. In degree $d$ the monomials with
$x_0$-exponent at most four form a basis of the homogeneous
coordinate ring in that degree, by division by the quintic.
The hypersurface sequence
\eqn{0\lra\sO_{\PP^3}(d-5)\xra{f_0+tg}
 \sO_{\PP^3}(d)\lra\sO_S(d)\lra0}
identifies this part with the sections, also after base change.
The basis has $a(d)$ elements. By K\"unneth their products give
a basis of $a(d)^{52}$ sections of $H^{\otm d}$ on the product,
in particular over $R_m$.

Let $T=(\PP^3)^{52}$ and write $\sO_T(j)$ for the line bundle
of multidegree $(j,\ldots,j)$. If $d\le2$, then
\eqn{H^0(T,\sO_T(j))\xra{\sim}H^0(Y_0,H_0^{\otm j})
       \qquad(j=d,2d).}
Thus the Pl\"ucker coordinates of $u|_{Y_0}$ extend to $T$ and
satisfy the quadrics there. They define a map to $G$ on a
neighborhood $U$ of $Y_0$. Extension of coherent sheaves and
regularity give
\eqn{\xymatrix{
 Y_0\ar[r]\ar[dr]_{u|_{Y_0}} & U\ar[d]\ar[r]&T\\
 &G
 }\qquad
 K_0(T)\twoheadrightarrow K_0(U)\lra K_0(Y_0).}
Thus $[u|_{Y_0}^*\sQ]$ comes from $K_0(T)$. Its Chern character
is a polynomial in the hyperplane classes, hence pairs trivially
with $\alpha$. This proves $\mu_m\ge3$.

After choosing the isomorphism in \eqref{eq:degree-map}, the
Pl\"ucker coordinates are $B$ sections of $H^{\otm d}$ without a
common zero. With their coefficients and $t$ as variables,
substitution into the quadrics gives
\eqn{N=1+B a(d)^{52}\ \text{ variables},\qquad
 \text{at most }L a(2d)^{52}\ \text{ equations}.}
Each product of two basis monomials has $x_0$-exponent at most
eight in each position. In each such position use the relation
\eqn{x_0^5=-\sum_{I_0<5}\frac{f_I+tg_I}{l(t)}x^I.}
Each substitution lowers the exponent by at least one. Four
substitutions per term in each position suffice. Clearing
$l(t)^{4\cdot52}$ gives total degree at most
$4\cdot52+2=210$, including the two degrees in the section
coefficients.

Let $I$ be their ideal in the polynomial ring over $\CC$, and
let $Z$ be the open subscheme of its zero scheme over the above
open line where the sections have no common zero. This condition
is open by properness. There is a universal morphism to $G$ over
$Z$. Our morphism gives an $R_m$-point of $Z$ above the given
parameter $t$, with closed point $z$.

Suppose an irreducible component through $z$ dominates the line.
As in Lemma~\ref{lem:finiteflat}, complete $t$ to a system of
parameters in its local ring and cut by the remaining parameters.
This gives an integral curve through $z$ on which $t$ is
nonconstant. Normalizing and completing at a point over $z$ gives
\eqn{R=\CC[[t]]\hra R'=\CC[[s]],\qquad
 t\mpt s^e u,\quad u\in(R')^\times,\quad \rank_R R'=e.}
Write $v:Y_{R'}\ra Y$ for the projection. The universal quotient
gives a bundle $F$ on $Y_{R'}$, with $v_*F$ locally free. By the
filtration by powers of $s$ we have
\eqn{[(v_*F)|_{Y_0}]=\sum_{j=0}^{e-1}[s^jF/s^{j+1}F]
 =e[u|_{Y_0}^*\sQ].}
Thus $\lambda(v_*F)=e\lambda(u^*\sQ)\ne0$. Apply
Theorem~\ref{thm:effect}.

Otherwise $t$ belongs to the radical of $I$ in the local ring of
$\bA^N$ at $z$. Apply Koll\'ar's algebraic B\'ezout theorem
\cite[Theorem~6.1]{kollar99effective} to the principal ideals of
the nonzero equations. Their arithmetic degrees are at most $210$.
It gives prime ideals $P_j\supset I$ and positive integers $b_j$
with
\eqn{
 \prod_jP_j^{b_j}\subset I,\qquad
 \sum_j b_j\le N\,210^{L a(2d)^{52}} .
}
After localization at $z$ each $P_j$ either contains $t$ or
becomes the unit ideal. Thus $t^{\sum_jb_j}$ vanishes in
$\sO_{Z,z}$, hence in $R_m$. This proves \eqref{eq:degree-explicit}.
Since $a(d)=O((1+d)^2)$, taking $d=\mu_m$ gives
\eqref{eq:degree-growth} and the converse implication.}

\subsection{Approximation of dg modules with bounded total dimension}\label{sec:dg}
Let $(A,\mathfrak m,k)$ be an excellent Henselian local ring.
Put $A_j=A/\mathfrak m^{j+1}$ and $\cB_j=\cB\otm_A^{\mathbf L}A_j$
for a unital associative dg $A$-algebra $\cB$. For dg modules
we use cohomological grading and left actions. All changes of
scalars are derived. Call a module pseudo-perfect if its
underlying complex over the base is perfect. We use the same
convention over $A_j$ and denote restriction by a subscript.
For a pseudo-perfect module over $\cB_0$ put
\eqn{b(V)=\sum_i\dim_k H^i(V).}

\thm{\label{thm:dg-approx}
Suppose $\cB$ is homotopically finitely presented as a dg
$A$-algebra. For $B,h\ge0$ there is an integer $M\ge h$ such
that for $m\ge M$ and any pseudo-perfect $\cB_m$-module $E$
with $b(E_0)\le B$, there exists a pseudo-perfect $\cB$-module
$L$ with
\eq{\label{eq:dg-approx}
 L_h\simeq E_h\quad\text{in the derived category of }\cB_h.
}
Suppose further that $A$ is the completion at a rational point
of a smooth integral affine curve over $k$ and $\cB$ is obtained
by base change from a homotopically finitely presented dg algebra
over its coordinate ring. There is a constant $C>0$ depending only
on these data such that for any $m\ge h$ and any pseudo-perfect
$\cB_m$-module $E$ with $b(E_0)\le B$, if
\eq{\label{eq:dg-rate}
 m+1>(h+1)\exp\bigl(C(1+B)^2\bigr),
}
there exist a finite free local $A$-algebra $A'$ of positive
rank and a pseudo-perfect module $L'$ over $\cB\otm_A A'$ with
\eqn{L'\otm_A^{\mathbf L}A_h\simeq E_h\otm_A A'
 \quad\text{over }\cB_h\otm_A A'.}
Both assertions apply to perfect modules over a smooth proper
dg algebra, with a smooth proper model over the curve in the
second assertion.}

\pf{We use the description of the fiber of the moduli of
objects over the moduli of perfect complexes in
\cite[proof of Proposition~3.13 and Lemma~3.14]{tv07moduli}.
We keep track of the matrix entries as the degrees vary.
For another use of equations for differentials and maps of
complexes in descent, see \cite[Lemma~2.1]{csw09descent}.

By \cite[Proposition~2.2(4)]{tv07moduli} there are maps
\eqn{\cB\xra{i} F\xra{r}\cB,\qquad ri=\id_{\cB}}
in the homotopy category of dg algebras, where $F$ is a finite
cell algebra. In the curve case make this choice over the
coordinate ring before base change. Indeed derived base change
preserves the retraction and takes the chosen cell presentation
to a cell presentation. We may write $F$ as a free graded
associative algebra on homogeneous generators $y_1,\ldots,y_q$
with differential
\eqn{\partial y_j=P_j(y_1,\ldots,y_{j-1}),}
where each $P_j$ is a finite linear combination of words,
including possibly the empty word.

Represent the underlying complex of $E$ by a bounded complex
$U$ of finite free $A_m$-modules. By splitting off two-term
contractible summands whenever a differential has a unit entry,
we may assume the differential vanishes modulo $\mathfrak m$.
Thus a homogeneous basis of $U$ has exactly $b=b(E_0)$ elements.
The case $b=0$ is immediate. Since $U$ is bounded and free,
the ordinary dg algebra $D_U=\End_{A_m}(U)$ computes derived
endomorphisms and commutes with base change. For the space
$\mathcal P_m$ of pseudo-perfect $\cB_m$-modules the cited
description gives
\eqn{\operatorname{fib}_{U}\bigl(
 \mathcal P_m\ra\Perf(A_m)^\simeq\bigr)
 \simeq\operatorname{Map}_{\mathrm{dgAlg}_{A_m}}(\cB_m,D_U).}
Write $\rho$ for the action corresponding to $E$ with the
chosen identification of its underlying complex with $U$.

Precomposition with $r_m$ and $i_m$ gives the diagram
\eqn{\xymatrix{
 \cB_m\ar[r]^-{i_m}\ar[dr]_{\rho}&F_m\ar[d]^{\rho r_m}\\
 &D_U .
}}
It commutes up to homotopy since $r_m i_m\simeq\id$. As $F_m$
is cofibrant we can represent $\rho r_m$ by a strict dg algebra
map. Restricting along $i_m$ recovers the initial module up to
equivalence.

Let $a_1,\ldots,a_b$ be the degrees of the basis vectors.
Write $D$ for the differential of $U$ and $X_j$ for the action
of $y_j$. Keep a variable in row $u$ and column $v$ of a
matrix of degree $e$ only if $a_u-a_v=e$, and put zero elsewhere.
The matrix degrees are $1,|y_1|,\ldots,|y_q|$, respectively.
The equations for the complex and the action are
\al{
 D^2&=0, \nonumber\\
 DX_j-(-1)^{|y_j|}X_jD&=P_j(X_1,\ldots,X_{j-1})\label{eq:dg-matrices}
 \qquad(1\le j\le q).
}
The grading enters only through the sets of allowed entries.
For each $b$ there are at most
\eqn{2^{(q+1)b^2}}
choices for the tuple of these sets, independently of the gaps
between the occupied degrees.

Apply strong Artin approximation
\cite[Theorem~3.16 and Remark~3.17]{rond18approx} to each of
these systems over $A$ and take the maximum of the required
orders. Retain the original $a_u$ for the lifted matrices.
They give a bounded finite free complex $\widetilde U$ with
an $F$-action. Put $L=i^*\widetilde U$. Since the matrices agree
over $A_h$, we have
\eqn{L_h\simeq i_h^*(\widetilde U_h)\simeq i_h^* r_h^*E_h
       \simeq E_h}
by $ri\simeq\id$. This proves \eqref{eq:dg-approx}.

Over the curve fix polynomial representatives of the finitely
many coefficients of the $P_j$ in the chosen curve coordinates.
Let $d\ge2$ bound the length of each word plus the degree of
its coefficient. In \eqref{eq:dg-matrices} the total degrees
are at most $d$, with at most $r=(q+1)b^2$ variables and as
many scalar equations. Since
\eqn{c(h+1)(1+r)(2d)^r\le(h+1)\exp(C(1+B)^2),}
Lemma~\ref{lem:finiteflat} gives the matrices over $A'$ under
\eqref{eq:dg-rate}. Restrict their action along the base change
of $i$ as before.

For a smooth proper dg algebra the associated dg category
is of finite type by \cite[Corollary~2.13]{tv07moduli}.
The regular module is a compact generator, so
\cite[Corollary~2.12]{tv07moduli} gives homotopical finite
presentation of the given algebra. Properness makes every
perfect module pseudo-perfect. Conversely for a pseudo-perfect
left module $P$ apply $(-)\otm_{\cB}P$ to a finite construction
of the diagonal bimodule from the free bimodule, allowing
retracts. We have
\eqn{(\cB\otm_A\cB)\otm_{\cB}P\simeq\cB\otm_A P\in\Perf(\cB),
 \qquad \cB\otm_{\cB}P\simeq P.}
Thus $P$ is perfect.
These arguments commute with base change. This proves also
Theorem~\ref{thm:intro-dg}\eqref{it:approx-complexes}.}

Let $X\subset\PP^N_A$ be smooth and projective over $A$ and set
\eqn{T=\bigoplus_{i=0}^N\sO_X(-i),\qquad
 b_T(F)=\sum_j\dim_k\Ext^j_{X_0}(T_0,F)
 \quad(F\in\Perf(X_0)).}

\cor{\label{cor:dg-scheme}
The conclusions of Theorem~\ref{thm:dg-approx} hold for
$E\in\Perf(X_m)$ with $b_T(E_0)\le B$ and $L\in\Perf(X)$,
respectively $L'\in\Perf(X_{A'})$. In the estimate over a
curve assume the embedded smooth projective family is defined
over a neighborhood of the point.}

\pf{Let $u:X\hra\PP^N_A$ be the closed immersion. After any
affine base change, with the same notation, we have
\eqn{\dHom_X(T,F)\simeq
 \bigoplus_{i=0}^N\dHom_{\PP^N_A}(\sO(-i),Ru_*F).}
If this vanishes, $Ru_*F=0$ by \cite[0A9V]{sp}, hence $F=0$
by conservativity. Thus $T$ generates $\Perf(X)$ by compact
generation \cite[0GEG]{sp}.

By \cite[0A1H]{sp}, $\dHom_X(T,T)$ is perfect over $A$
and its formation commutes with base change. The dg algebra
$\cB=\dHom_X(T,T)^{\mathrm{op}}$ is smooth and proper by
\cite[Lemma~3.27]{tv07moduli}. For every $A$-algebra $B$ we have
the commutative square
\eqn{\xymatrix@C=48pt{
 \Perf(X)\ar[r]^-{\dHom_X(T,-)}\ar[d]&\Perf(\cB)\ar[d]\\
 \Perf(X_B)\ar[r]_-{\dHom_{X_B}(T_B,-)}&\Perf(\cB\otm_A B).
 }}
The horizontal functors are equivalences, as one sees on the
generator and then by cones and retracts. This also applies
over the affine neighborhood in the curve case. Since
\eqn{b_T(E_0)=b\bigl(\dHom_{X_0}(T_0,E_0)\bigr),}
the assertion follows from Theorem~\ref{thm:dg-approx}.}

For the family $Y$ in \eqref{eq:pencil} fix the Segre embedding
and the corresponding $T$. Put
\eqn{b_m=\min\{b_T(E_0):E\in\Perf(Y_m),\
 \deg(\chern_{52}(E_0)\cdot\alpha)\ne0\}.}

\cor{\label{cor:det-size}
The integers $b_m$ are finite and nondecreasing. The following
conditions are equivalent.
\enmt{
\item The determinant is algebraic for every smooth complex
quintic surface.
\item The sequence $(b_m)$ is bounded.
\item $\displaystyle\liminf_{m\to\infty}
 b_m/\sqrt{\log(m+1)}=0$.
}
If the first condition fails, then $\log(m+1)\le C(1+b_m)^2$
for every $m$, for a constant independent of $m$.}

\pf{By Theorem~\ref{thm:effect} the required rational class
exists at every order. Clear denominators and represent a
difference $[F]-[G]$ by $F\oplus G[1]$. Restriction gives
monotonicity. Under the first condition we may use one complex
over $Y$ at all orders, proving the second, which implies
the third.

Apply Corollary~\ref{cor:dg-scheme} with $h=0$. If
\eqref{eq:dg-rate} holds with $B=b_m$, let $L'$ be the
resulting perfect complex on $Y_{A'}$ and $p:Y_{A'}\ra Y$.
Then $p_*L'$ is perfect since $A'$ is finite free over $R$.
By base change and the projection formula,
\eqn{(p_*L')|_{Y_0}\simeq E_0^{\oplus\rank_R A'},\qquad
 \lambda(p_*L')=\rank_R(A')\,\lambda(E)\ne0,}
extending $\lambda$ additively to perfect complexes.
Theorem~\ref{thm:effect} gives the first condition. Taking the
contrapositive proves the estimate and the remaining implication.}

\subsection{Filtrations on the closed fiber}
Let $\cB$ be smooth and proper over $A$. By a filtration of
$E_0$ we mean a finite sequence
\eqn{0=P_0\ra P_1\ra\cdots\ra P_s=E_0,\qquad
 F_i=\operatorname{cofib}(P_{i-1}\ra P_i)}
in $\Perf(\cB_0)$. We shall use the condition
\eq{\label{eq:forward-ext}
 \Ext^1_{\cB_0}(F_i,F_j)=0\qquad (i<j).
}
There is no condition on the groups in the opposite direction.

\lemm{\label{lem:lift-flag}
Let $E\in\Perf(\cB_m)$. Any filtration of $E_0$ satisfying
\eqref{eq:forward-ext} lifts to a filtration of $E$.}

\pf{Replace $\cB$ by a semi-free dg algebra resolution over
$A$ and use its ordinary base changes. Represent $E$ by a
semi-free module $Q$ and the $F_i$ by semi-free modules over
$\cB_0$. Represent the connecting maps by chain maps and put
\eqn{P_i=\operatorname{Cone}(F_i[-1]\ra P_{i-1}),\qquad
 P_i^\#=P_{i-1}^\#\oplus F_i^\#,\qquad
 d_{P_i}=\begin{pmatrix}d_{P_{i-1}}&u_i\\0&d_{F_i}\end{pmatrix},}
where $\#$ denotes the underlying graded module.
Then $P=P_s$ is semi-free. Choose a quasi-isomorphism
$f_0:P\ra Q_0$ inducing the given identification.

Let $U\subset\End_{\cB_0}(P)$ be the subcomplex preserving the
filtration. Filter the quotient $W$ by the largest allowed
distance $j-i$ below the diagonal. Since the differential of
$P$ is upper triangular,
\eqn{\operatorname{gr}_r W\simeq\bigoplus_{j-i=r}
 \dHom_{\cB_0}(F_i,F_j)\quad(r>0),\qquad H^1(W)=0}
by \eqref{eq:forward-ext}. Set $V=\Hom^\bullet_{\cB_0}(P,Q_0)$.
Postcomposition with $f_0$ gives a quasi-isomorphism
$\End_{\cB_0}(P)\ra V$ since $P$ is semi-free.
The exact sequence for $U\hra\End_{\cB_0}(P)$ gives
\eqn{H^1(U)\twoheadrightarrow H^1(V),\qquad
      H^2(U)\hra H^2(V).}

Suppose we have lifted the filtered module and its map to $Q$
through level $a<m$. Write $I=\mathfrak m^{a+1}/\mathfrak m^{a+2}$.
Lift the differential $\delta$ and the map $f$ on free generators
to level $a+1$, keeping $\delta$ upper triangular and imposing
the Leibniz rule. The defects are
\eqn{c=\delta^2\in U^2\otm_k I,\qquad
 b=d_Qf-f\delta\in V^1\otm_k I.}
Indeed the kernel on the free graded modules is their reduction
over $k$ tensored with $I$, which is finite dimensional. With $D$
the differential on the map complexes we have
\eqn{Dc=0,\qquad Db=-f_0c.}
By injectivity on $H^2$ write $c=Du$ and put
$\delta_1=\delta-u$. Then $\delta_1^2=0$ and the new defect
$b_1=b+f_0u$ is closed since $I^2=0$. By surjectivity on
$H^1$ choose $v\in U^1\otm_k I$ and $w\in V^0\otm_k I$ with
\eqn{Dv=0,\qquad b_1=f_0v+Dw.}
Again using $I^2=0$, we obtain
\eqn{(\delta_1+v)^2=0,\qquad
 d_Q(f-w)-(f-w)(\delta_1+v)=b_1-Dw-f_0v=0.}

All the lifted complexes and their factors compute derived
reduction over the base. Indeed a graded-free complex over a
local Artin ring with finite total cohomology modulo its
maximal ideal is homotopy equivalent over the ring to a bounded
finite free complex. Split its reduction into representatives
of cohomology and pairs $L\ra dL$. Lift these bases so that
the lifted graded module has the form
$\widetilde H\oplus\widetilde L\oplus\widetilde{dL}$. We have
\eqn{\widetilde L\xra{d}P_{\mathrm{lift}}[1]
 \xra{\mathrm{pr}}\widetilde{dL}[1],}
where $P_{\mathrm{lift}}$ denotes the lifted complex. The
composite is an isomorphism of graded modules. Indeed lift
its inverse modulo the maximal ideal on basis elements.
Even in infinite rank both composites are invertible since
\eqn{(\id+u)^{-1}=\sum_{j=0}^{a+1}(-u)^j\qquad
 (u\equiv0\bmod\mathfrak m,\ \mathfrak m^{a+2}A_{a+1}=0).}
Thus we have a graded split exact sequence of complexes
\eqn{0\lra \widetilde L\oplus d\widetilde L
 \lra P_{\mathrm{lift}}\lra H'\lra 0.}
The first complex is contractible and $H'$ is bounded finite
free. Hence $P_{\mathrm{lift}}\ra H'$ is a homotopy equivalence.

In particular these complexes are $K$-flat over the base. Since
our dg algebra is also $K$-flat over the base, extension to its
derived reduction is computed by ordinary reduction of these
modules. The factors are pseudo-perfect, hence perfect by
smoothness. The lifted map is a quasi-isomorphism by reduction
and Nakayama's lemma. This proves the induction.}

\prop{\label{thm:filtered-approx}
For $B,h\ge0$ take the same $M$ as in Theorem~\ref{thm:dg-approx}.
Suppose $m\ge M$ and $E\in\Perf(\cB_m)$ admits on its closed
fiber a filtration satisfying \eqref{eq:forward-ext} with
$b(F_i)\le B$ for every $i$. Then
\eqn{[E_h]\in\im\bigl(K_0(\cB)\ra K_0(\cB_h)\bigr).}
There is no bound on $s$. In the curve case of that theorem
\eqref{eq:dg-rate} suffices with rational coefficients, without
extending the base in the conclusion.}

\pf{By Lemma~\ref{lem:lift-flag} we have lifted factors
$E_i$ at level $m$. Apply Theorem~\ref{thm:dg-approx} to
each $E_i$ to obtain $L_i$. Then
\eqn{[E_h]=\sum_i[(E_i)_h]=\Bigl[\bigoplus_i L_i\Bigr]_h.}
Over a curve let $A_i'$ be the respective finite free algebras
and $L_i'$ the approximations. For restriction of scalars
$\operatorname{Res}_i$ to $A$ we have
\eqn{[(\operatorname{Res}_i L_i')_h]=
 (\rank_A A_i')[(E_i)_h],}
since restriction commutes with reduction and its composite
with extension of scalars multiplies classes by the rank.
Divide by each rank before summing.}

\eg{On $\PP^2$ the ideal of a rational point $z$ gives indecomposable
sheaves $\sI_z^n(n)$ with $h^0=n+1$. If $x,y$ cut out $z$,
the consecutive relations between the monomials $x^{n-i}y^i$
give the resolution
\eqn{0\ra \sO(-1)^n\ra\sO^{n+1}\ra\sI_z^n(n)\ra0.}
Thus a filtration with factors $\sO$ followed by $\sO(-1)[1]$,
one copy at a time, satisfies \eqref{eq:forward-ext}, with
a bound independent of $n$. The sheaves are indecomposable
since they are torsion-free of rank one.}

\cor{\label{cor:postnikov}
In the setting of Corollary~\ref{cor:dg-scheme}, cut the
cohomological truncation filtration of $E_0$ between $i$ and
$i+1$ whenever
\eqn{\Hom_{X_0}(\sH^i E_0,\sH^{i+1}E_0)=0.}
For a nonempty interval $J$ between cuts put
$B_J=\sum_{i\in J}b_T(\sH^i E_0)$. In
Proposition~\ref{thm:filtered-approx} one may use
$B=\max_J B_J$, taking zero for the zero object.

In particular, if the determinant fails to be algebraic for
some smooth complex quintic surface, every $E\in\Perf(Y_m)$
with nonzero pairing in Corollary~\ref{cor:det-size} has
an interval $J$ whose truncation factor itself has nonzero
pairing and satisfies
\eqn{\log(m+1)\le C(1+B_J)^2}
with nonzero forward Hom between each two consecutive
cohomology sheaves in $J$.}

\pf{For $i<j$ the individual factors satisfy
\eqn{\Ext^1(\sH^iE_0[-i],\sH^jE_0[-j])
 \simeq\Ext^{1+i-j}(\sH^iE_0,\sH^jE_0).}
This group vanishes across every cut. Writing $F_J$ for the
truncation factor on $J$, exactness and subadditivity give
\eqn{\Ext^1(F_J,F_{J'})=0\quad(J<J'),\qquad
 b_T(F_J)\le\sum_{i\in J}b_T(\sH^i E_0)=B_J.}
Apply Corollary~\ref{cor:dg-scheme} and
Proposition~\ref{thm:filtered-approx}. For the last assertion
some $F_J$ has nonzero pairing by additivity. It lifts to
level $m$ by Lemma~\ref{lem:lift-flag}, so
\eqn{b_m\le b_T(F_J)\le B_J.}
Now use Corollary~\ref{cor:det-size}.}

\subsection{First order obstructions on fiber powers}\label{sec:obstructions}
For a smooth complex variety $X$ and $E\in\Perf(X)$ use the
semiregularity maps
\eqn{s_{E,j}:\Ext^2_X(E,E)\lra H^{j+2}(X,\Omega_X^j),
 \qquad v\mpt\Tr\bigl(v\,(-\Atiyah(E))^j/j!\bigr).}
Here we use the sign convention for the Atiyah class in
\cite[Proposition~4.2]{bf03semiregularity} and write
$s_E=(s_{E,j})_{j\ge0}$. We use the Hodge cohomology Chern
character. For $\xi\in H^1(X,T_X)$ put
$o_E(\xi)=\xi\lrcorner(-\Atiyah(E))$. Then
\eq{\label{eq:ks-trace}
 s_{E,j}(o_E(\xi))=\xi\lrcorner\chern_{j+1}(E).
}
Indeed contraction is a derivation on forms and the $j+1$
terms agree after taking the trace by cyclicity. This argument
also gives the identity in algebraic coherent cohomology on an
open subvariety. Let $X_\xi$ be the first order deformation
with class $\xi$. The conormal sequence
\eqn{0\lra\sO_X\lra\Omega^1_{X_\xi/\CC}|_X
 \lra\Omega^1_X\lra0}
gives the exact sequence
\eqn{\Ext^1_X(E,E\otm\Omega^1_{X_\xi/\CC}|_X)
 \lra\Ext^1_X(E,E\otm\Omega^1_X)
 \xra{\xi\lrcorner\,}\Ext^2_X(E,E).}
If $E$ lifts to $X_\xi$, functoriality of the Atiyah class
places $-\Atiyah(E)$ in the image of the first map.
Thus $o_E(\xi)=0$.

Write $G=\mathfrak A_{52}$ for the alternating group acting
on the factors of $Y_0$. In statements about cohomology we
also denote the class of the cycle \eqref{eq:alpha} by $\alpha$.

\prop{\label{prop:invariant-test}
Suppose that $E$ is a $G$-equivariant perfect complex on $Y_0$
and $\chern(E)=N\alpha$ in cohomology, $N\in\QQ^\times$.
If $s_E$ is injective on $\Ext^2(E,E)^G$, then the primitive
determinant is algebraic for every smooth complex quintic
surface. The rank of this restriction is at least four.
In particular it suffices that $\dim\Ext^2(E,E)^G=4$.}

\pf{We apply the semiregularity theorem of Pridham
\cite[Corollary~2.25 and Remark~2.27]{pri24semiregularity}
to the underlying complex at each step. Suppose that $E_m$ is an equivariant
lift over $Y_m$. Put $\cY_j=[Y_j/G]$. Apply the
square-zero obstruction sequence for perfect complexes
\cite[Lemma~1.8 and Corollary~2.25]{pri24semiregularity} on
$\cY_{m+1}$ to the small extension $R_{m+1}\ra R_m$
with kernel $I$. A lift exists if and only if the obstruction
vanishes in
\eqn{\Ext^2_{\cY_m}(E_m,E_m\otm^{\mathbf L}_{R_m} I)
 \simeq \Ext^2_{\cY_0}(E,E)\otm_\CC I.}
Here we used flatness of $\cY_m$ over $R_m$ and adjunction
for the closed fiber. In the descent spectral sequence
\eqn{H^p(G,\Ext^q_{Y_0}(E,E))
 \ \Longrightarrow\ \Ext^{p+q}_{\cY_0}(E,E)}
the terms with $p>0$ vanish by averaging. By functoriality
the equivariant and ordinary obstructions correspond under
\eqn{\Ext^2_{\cY_0}(E,E)\otm_\CC I
 \xra{\sim}\Ext^2_{Y_0}(E,E)^G\otm_\CC I
 \hra\Ext^2_{Y_0}(E,E)\otm_\CC I,\qquad
 o_m^G\mpt o_m.}

Write $Z=Y_{m+1}$ and $A=R_{m+1}$. On a small analytic disk,
the primitive determinant has type $(52,52)$ throughout.
The Betti class of $E_m$ equals that of $E$ since the underlying
topological spaces agree. Thus its horizontal extension satisfies
\eqn{\chern_p(E_m)^{\mathrm{hor}}\in
 F^p H^{2p}_{\mathrm{dR}}(Z/A)\qquad(p\ge1).}
By \cite[Remark~2.21 and Corollary~2.25]{pri24semiregularity},
$o_m$ maps to zero under
\eqn{\Ext^2_{Y_0}(E,E)\otm I
 \xra{s_{E,p-1}\otm 1} H^{p+1}(Y_0,\Omega^{p-1}_{Y_0})\otm I
 \hra \mathbb H^{2p}(Z,\Omega^{<p}_{Z/A}).}
Indeed the trace and Atiyah classes with coefficients in $I$
reduce to those on $Y_0$. The last arrow is injective by
degeneration and base change as in
\cite[Remark~2.27]{pri24semiregularity}. Hence
\eqn{o_m\in\ker(s_E\otm\id_I)\cap
 \bigl(\Ext^2_{Y_0}(E,E)^G\otm_\CC I\bigr)=0.}
It follows that $o_m^G=0$.
Starting with $E$, we obtain lifts to every order. Apply
Corollary~\ref{cor:dg-scheme} with $h=0$ and $B=b_T(E)$,
forgetting the action. The resulting complex on $Y$ has
pairing $N\delta$ on $Y_0$. Apply Theorem~\ref{thm:effect}.

For $\beta\in H^2(S_0,\sO_{S_0})$ let $v_\beta$ be multiplication
on $E$ by $\sum_i\mathrm{pr}_i^*\beta$. This is an invariant
class in $\Ext^2(E,E)$ and
\eqn{s_{E,52}(v_\beta)=N\Big(\sum_i\mathrm{pr}_i^*\beta\Big)\alpha.}
Project to degree four in the first position and degree two
in every other position. Up to a nonzero scalar this gives
\eqn{H^{0,2}(S_0)\hra W_\CC
 \xra{\sim} W_\CC^\vee\xra[\sim]{\lrcorner\,\alpha}
 \bigwedge^{51}W_\CC,\qquad
 \beta\mpt(\beta,-)\lrcorner\alpha.}
Here we used nondegeneracy of the pairing and $\alpha\ne0$.
Since $h^{0,2}(S_0)=4$, the rank assertion follows.}

\subsection{The support and the infinitesimal variation}

\lemm{\label{lem:separation}
Let $X$ be smooth and projective over $\CC$ and let
$E\in\Perf(X)$ have support of codimension at least $c\ge1$.
Partition the irreducible components of codimension $c$ into
sets $\mathcal D_a$ such that components in distinct sets meet
in codimension at least $c+2$ in $X$. Write
\eqn{z_a=\sum_{D\in\mathcal D_a}\sum_i(-1)^i
 \operatorname{length}_{\sO_{X,\eta_D}}
 \sH^i(E)_{\eta_D}\,[D].}
If $o_E(\xi)=0$, then
$\xi\lrcorner\operatorname{cl}(z_a)=0$ in
$H^{c+1}(X,\Omega_X^{c-1})$ for every $a$.}

\pf{Remove the intersections between distinct sets and the
intersections of the listed components with all irreducible
components of higher codimension. The removed set $Z$ has
codimension at least $c+2$ since no irreducible component
contains another. On $U=X\setminus Z$ the complex splits
according to these disjoint closed supports. Indeed the
cohomology sheaves split, and all Ext groups between sheaves
on disjoint supports vanish. Thus the truncation triangles give
\eqn{E|_U\simeq\bigoplus_a E_a\oplus E',\qquad
 \operatorname{Supp}(E_a)\subset U\cap\bigcup_{D\in\mathcal D_a}D,}
where $E'$ is supported on the remaining components.

Let $\mathcal F_a^i$ be the subsheaf of $\sH^i(E)$ of
sections supported on $\bigcup_{D\in\mathcal D_a}D$.
Then $\mathcal F_a^i|_U=\sH^i(E_a)$. By the leading term
formula on $X$ \cite[0FEV]{sp} we have
\eqn{\chern_c(E_a)=\sum_i(-1)^i\chern_c(\mathcal F_a^i)|_U
 =\operatorname{cl}(z_a)|_U.}
Naturality gives $o_{E_a}(\xi|_U)=0$. By \eqref{eq:ks-trace},
$\xi\lrcorner\operatorname{cl}(z_a)$ vanishes on $U$.
In the exact sequence
\eqn{H_Z^{c+1}(X,\Omega_X^{c-1})\lra H^{c+1}(X,\Omega_X^{c-1})
 \lra H^{c+1}(U,\Omega_U^{c-1})}
the first term vanishes by depth, since $X$ is regular,
$\Omega_X^{c-1}$ is locally free and $\operatorname{codim}_X Z\ge c+2$.}

\lemm{\label{lem:pair-dim}
Let $S$ be a smooth integral projective complex surface. In
$S^{2r}$ consider a product of integral surfaces in $S\times S$
dominant over both factors, one for each pair of a perfect
matching of the $2r$ positions. Two such products belonging to
distinct matchings meet in dimension at most $2r-2$.}

\pf{The two matchings give a disjoint union of alternating
cycles, counting a common edge twice. A common edge contributes
at most two to the dimension. On a cycle of length $2a\ge4$
consider the generic point of an irreducible component of the
intersection. Call a coordinate fixed if it is a complex point.
Each projection of a surface correspondence has finite fibers
outside finitely many points. Indeed a curve of positive
dimensional fibers would have inverse image of dimension at
least two, contrary to irreducibility and dominance.

Write $z_i$ for the coordinates on this cycle. With no fixed
coordinates, successive coordinates are algebraic over their
neighbors. Otherwise each maximal string of nonfixed coordinates
starts in a fiber of dimension at most one and all subsequent
coordinates are algebraic over the first. Thus
\eqn{\operatorname{trdeg}_\CC\CC(z_1,\ldots,z_{2a})\le
 \begin{cases}2&\text{if no coordinate is fixed},\\
 \#\{\text{strings}\}\le a&\text{otherwise}.
 \end{cases}}
For $a\ge2$ both bounds are at most $2a-2$.
If the cycle lengths are $2a_1,\ldots,2a_s$, the dimension is at most
\eqn{\sum_{\nu=1}^s 2a_\nu-2\#\{\nu:a_\nu>1\}\le 2r-2,}
since the matchings are distinct.}

Let $W$ denote the primitive second cohomology of $S_0$.
We use the Jacobian ring
\eqn{J=\CC[x_0,x_1,x_2,x_3]/(x_0^4,x_1^4,x_2^4,x_3^4).}
The tangent space of quintic equations modulo projective
changes of coordinates and scaling is $J_5$. By the residue
description of Griffiths \cite{griffiths69periods}, the three
graded pieces of the Hodge filtration on $W_\CC$ in decreasing
order are $J_1,J_6,J_{11}$. Differentiating the residue
representatives for $v\in J_5$ gives
\eqn{\left.\frac{d}{dt}\frac{P\Omega}{(f_0+tv)^p}\right|_{t=0}
 =-\frac{p vP\Omega}{f_0^{p+1}},\qquad
 J_1\xra{-v}J_6\xra{-2v}J_{11},}
where $\Omega$ is the homogeneous volume form and $p=1,2$.
The infinitesimal variation $N_v$ is skew for the graded cup
pairing by flatness. The map $v\mpt N_v$ is injective. Indeed each monomial
of degree five surviving in $J$ can be multiplied by some
$x_i$ without vanishing, and distinct surviving products for
this $i$ are distinct monomials.

\prop{\label{prop:all-positions}
Let $E\in\Perf(Y_0)$ satisfy $\chern(E)=N\alpha$ in cohomology,
$N\ne0$. Allow the surfaces in the $52$ positions to deform
independently, with parameters $\mathbf v=(v_i)\in J_5^{52}$
and Kodaira--Spencer class $\xi_{\mathbf v}$. Then
\eqn{\ker\bigl(\mathbf v\mpt s_E(o_E(\xi_{\mathbf v}))\bigr)
 =\Delta J_5,\qquad
 \dim_\CC\Ext^2(E,E)\ge2248.}
Under the injectivity hypothesis of
Proposition~\ref{prop:invariant-test}, the kernel of
$\mathbf v\mpt o_E(\xi_{\mathbf v})$ is exactly $\Delta J_5$.}

\pf{By \eqref{eq:ks-trace} the only possibly nonzero component
of the trace of this obstruction is the one with $j=51$.
Up to the scalar $N$ it is
\eqn{\sum_{i=1}^{52}(N_{v_i})_i\alpha,}
where the subscript denotes action on a single factor. Suppose
the sum vanishes. Interchange positions $i$ and $j$ and use
alternation. Subtraction gives
\eqn{(D_i-D_j)\alpha=0,\qquad D=N_{v_i}-N_{v_j}.}
Contraction in the other $50$ positions spans $\bigwedge^2 W_\CC$,
since $\alpha$ is a nonzero volume tensor. Thus for distinct
basis vectors $e_a,e_b$ we have
\eqn{De_a\otm e_b+e_b\otm De_a=e_a\otm De_b+De_b\otm e_a.}
For $c\ne a,b$ the coefficient of $e_c\otm e_b$ gives
$D_{ca}=0$. Varying $b$ kills all off-diagonal entries.
The coefficient of $e_a\otm e_b$ gives $D_{aa}=D_{bb}$.
Since $D$ lowers the
Hodge grading, $D=0$. Injectivity of the variation gives
$v_i=v_j$. Conversely the diagonal action on the determinant
is zero because $N_v$ has trace zero.

This gives $51\cdot40$ independent images in component $51$.
Multiplication by $\sum_i\mathrm{pr}_i^*\beta_i$, with
$\beta_i\in H^2(S_0,\sO_{S_0})$ arbitrary, contributes
$52\cdot4$ more in component $52$. Indeed the projection to
degree four in position $i$ and degree two elsewhere detects
$\beta_i$ alone, as in Proposition~\ref{prop:invariant-test}.
The two subspaces have disjoint images, whence
\eqn{\dim_\CC\Ext^2(E,E)\ge\rank s_E
 \ge(52-1)\dim J_5+52h^{0,2}(S_0)=2248.}
Finally a simultaneous
deformation gives an invariant obstruction for a linearized
complex. Injectivity on invariants forces it to vanish.}

\lemm{\label{lem:fermat-centralizer}
Every degree-preserving endomorphism of $J_1\oplus J_6\oplus J_{11}$
commuting with all $N_v$, $v\in J_5$, is scalar.}

\pf{Let $A,B,C$ be its three components. For multiplication
$m_v$ by $v\in J_5$ we have
\eqn{B m_v=m_v A\quad\text{on }J_1,\qquad
 C m_v=m_v B\quad\text{on }J_6.}
For distinct $i,j$
choose $k$ different from both. Multiplication by $x_i^3x_k^2$
kills $x_i$ and is injective on the span of the other variables.
Thus $Ax_i=a_i x_i$. Each monomial of degree six containing
$x_i$ is the product of $x_i$ with a monomial of degree five,
so it is a $B$-eigenvector of eigenvalue $a_i$. Applying this
to $x_i^3x_j^3$ gives $a_i=a_j$. Finally the products
$J_5J_6$ span $J_{11}$.}

\prop{\label{thm:pair-support}
Let $E$ be a perfect complex on $Y_0$ with support of dimension
at most $52$ whose components of dimension $52$ have the product
form in Corollary~\ref{thm:intro-support}. Let $\xi_g$ be the
simultaneous first order deformation of the
$52$ factors given by $g$ in \eqref{eq:pencil}. If
$o_E(\xi_g)=0$, then the projection of $\chern_{52}(E)$ to
$W^{\otm52}$ is a sum of products of the inverse cup tensors
on pairs of factors. In particular its projection to
$\bigwedge^{52}W$ is zero.}

\pf{Group the top components by their matching $a$.
Lemma~\ref{lem:pair-dim} shows that the matching is unique
for each component and that Lemma~\ref{lem:separation} applies
with $c=52$. Hence $\xi_g\lrcorner\operatorname{cl}(z_a)=0$
for each $a$. The projector to $W^{\otm52}$ commutes with the
infinitesimal variation since it is defined by the relative
hyperplane and diagonal classes. Write $T_a$ for this projection
of $\operatorname{cl}(z_a)$ in graded de Rham cohomology.

Spread the components of $z_a$ out to flat cycles on the
constant variety over a smooth integral scheme $B$ of finite
type over $\ol\QQ$. Write $\mathcal Z$ for their linear
combination. Since $B_\CC$ is connected, the inclusions
$i_b:Y_0\hra Y_0\times B_\CC$ give
\eqn{\operatorname{cl}_{\mathrm B}(\mathcal Z_b)
 =i_b^*\operatorname{cl}_{\mathrm B}(\mathcal Z)
 =\operatorname{cl}_{\mathrm B}(z_a)\qquad(b\in B(\CC)).}
Taking $b\in B(\ol\QQ)$ and passing to the Hodge filtration
shows that the class of $z_a$ in Hodge cohomology is defined
over $\ol\QQ$.
The projector and the infinitesimal variation are also defined
over this field. Write $g=\sum_{|b|=5}g_bx^b$. Then
\eqn{0=\sum_{|b|=5}g_b\left(\sum_{i=1}^{52}
             (N_{x^b})_i T_a\right),}
where $x^b$ denotes its image in $J_5$. Algebraic independence
of the $g_b$ over $\ol\QQ$ gives the vanishing of each inner sum.

Put $V_{ij}=W_{\CC,i}\otm W_{\CC,j}$. Since $T_a$ is a sum of
products of pair classes, we have
\aln{T_a&\in\bigotimes_{\{i,j\}\in a} V_{ij}^{2,2},\\
 \bigl((N_v)_i+(N_v)_j\bigr)T_a
 &\in V_{ij}^{1,3}\otm
 \bigotimes_{\{k,l\}\in a\setminus\{\{i,j\}\}}V_{kl}^{2,2}.}
These last summands are distinct. Hence
$((N_v)_i+(N_v)_j)T_a=0$ for every pair and every $v\in J_5$.
Contract the other pairs with arbitrary linear functionals.
The resulting two-tensor $u$ has type $(2,2)$ and defines a
degree-preserving endomorphism $A_u$ by the cup pairing.
Skew-adjointness gives
\eqn{A_{(N_v\otm1+1\otm N_v)u}=N_vA_u-A_uN_v=0.}
By Lemma~\ref{lem:fermat-centralizer}, $A_u$ is scalar.
Writing $Q^{-1}$ for the inverse cup tensor, we have
$u\in\CC Q^{-1}$. Applying this to every pair gives
\eqn{T_a\in\bigotimes_{\{i,j\}\in a}\CC(Q^{-1})_{ij}.}
Each of these tensors is symmetric in a pair and hence killed
by alternation. Summing over $a$ proves the assertion.
Since $\alpha$ belongs to the alternating summand and the
projector is self-adjoint, this proves
Corollary~\ref{thm:intro-support}.}

\cor{No object\label{cor:graph-thick} of the thick subcategory of $\Perf(Y_0)$ generated
by the structure sheaves of products of graphs of automorphisms
of $S_0$ on matched pairs, allowing all matchings, can both
pair nontrivially with $\alpha$ and lift to $Y_1$.}

\pf{Each object is supported on a finite union of these products.
This property is preserved by shifts, cones and retracts. Every
component of dimension $52$ must equal one of the products.
Apply Corollary~\ref{thm:intro-support}.}

For $Z=(\Gamma_\sigma)^{26}\subset Y_0$ define
\eqn{E_{\mathrm{gr}}=
 \bigoplus_{\tau\in\mathfrak S_{52}}
 \tau_*\sO_Z[\epsilon(\tau)],\qquad
 \epsilon(\tau)=
 \begin{cases}0&\tau\text{ even},\\1&\tau\text{ odd}.\end{cases}}
Left multiplication on the indices gives a $G$-linearization.

\prop{\label{prop:graph-rank}
In cohomology $\chern(E_{\mathrm{gr}})=52!\,2^{-26}\alpha$.
For the simultaneous deformation $\xi_v$ of all factors the map
\eqn{J_5\lra\Ext^2(E_{\mathrm{gr}},E_{\mathrm{gr}})^G,\qquad
 v\mpt o_{E_{\mathrm{gr}}}(\xi_v)}
has kernel $J_5^\sigma$ and rank $28$. Its image lies in the
kernel of semiregularity.}

\pf{Write $p_1:S_0^2\ra S_0$ for the first projection.
Grothendieck--Riemann--Roch gives
\eqn{\chern(\sO_{\Gamma_{\sigma^{\pm1}}})
 =[\Gamma_{\sigma^{\pm1}}]\,p_1^*\Todd(T_{S_0})^{-1}.}
The two graphs have the same ambient part. Since
$\Todd(T_{S_0})\in\QQ[h]$ and $hW=0$, subtraction gives
\eqn{\chern(\sO_{\Gamma_\sigma})-\chern(\sO_{\Gamma_{\sigma^{-1}}})
 =[\Gamma_\sigma]-[\Gamma_{\sigma^{-1}}]=:\gamma\in W^{\otm2}.}
Antisymmetrizing first within each pair and then over all
positions gives, by \eqref{eq:alpha},
\eqn{\chern(E_{\mathrm{gr}})
 =52!\,\altop_{52}\bigl((\gamma/2)^{\boxtimes26}\bigr)
 =52!\,2^{-26}\alpha.}
Since the determinant stays of type $(52,52)$,
\eqref{eq:ks-trace} kills the image of the obstruction map.

If $v$ is invariant, choose an invariant polynomial representative
by averaging. The automorphism $\sigma$ extends to the resulting
first order surface, and its graphs and their products give a
lift of the complex.

Conversely, restriction to the direct summand $\sO_Z$ gives
$o_{\sO_Z}(\xi_v)=0$. Write $u$ for the primitive part of
$[\Gamma_\sigma]$. Apply \eqref{eq:ks-trace} to $[Z]$ and
project to $W^{\otm52}$. We obtain
\eqn{\sum_{i=1}^{26}u^{\otm(i-1)}\otm
 \bigl((N_v\otm1+1\otm N_v)u\bigr)\otm
 u^{\otm(26-i)}=0.}
The summands have distinct Hodge types on the individual
pairs, as in Proposition~\ref{thm:pair-support}. Since $u$ acts
on $W$ by $\sigma$ or its inverse, $N_v$ commutes with
$\sigma$. By equivariance
\eqn{N_{\sigma v}=\sigma N_v\sigma^{-1}=N_v,}
so $\sigma v=v$ by injectivity.

The monomials in $J_5$ with $x_0$-exponent $0,1,2,3$ have
multiplicities $12,12,10,6$, respectively, by expansion of
$(1+x+x^2+x^3)^3$ in the remaining variables. Only exponent
zero contributes invariants, giving rank $40-12=28$.}

\rk{The rank in Proposition~\ref{prop:graph-rank} is that of
the simultaneous first order obstruction map. It gives a lower
bound on the dimension of the invariant kernel of $s_E$ for
this complex. Proposition~\ref{prop:invariant-test} leaves open
the existence of another representative with injective invariant
semiregularity. A representative lifting to first order and
pairing nontrivially must either have support of dimension
greater than $52$ or have a component of dimension $52$ outside
the class in Corollary~\ref{thm:intro-support}.}

\subsection{First order variation and classes on all powers}\label{sec:images}
Let $f:\mathcal X\ra B$ be a smooth projective family of
geometrically connected varieties of even dimension $n>0$,
with a relative polarization, over a smooth variety over $\ol\QQ$.
Fix $b\in B(\ol\QQ)$ and put $T=(T_bB)\otm_{\ol\QQ}\CC$.
Take an arc over $R=\CC[[t]]$ through $b$
whose tangent $g\in T$ lies in no proper
$\ol\QQ$-linear subspace after scalar extension. Write $X$ for
the pullback to $R$ and $X_j$ for its restriction to $R_j$.
Write $h$ for the polarization class on $X_0$. Suppose
\eq{\label{eq:only-middle}
 H=H^*(X_0,\QQ)=\bigoplus_{i=0}^n\QQ h^i\oplus W,\quad
 W=(h^{n/2})^\perp\subset H^n(X_0,\QQ),\quad d=\dim W\ge3.
}
The orthogonal group $\mathrm O(W)$ for the cup
pairing acts on $H$ by fixing the powers of $h$.
Use the Hodge decomposition to regard the infinitesimal
variation in a direction $v\in T$ as an endomorphism
$N_v$ of $W_\CC$ of type $(-1,1)$. Write $\overline{N_v}$ for
complex conjugation of this endomorphism in the Betti real
structure. Assume that
\eq{\label{eq:inf-lie}
 \operatorname{Lie}_{\CC}\langle N_v,\overline{N_v}:v\in T\rangle
 =\mathfrak{so}(W_\CC).
}
Finally assume that a generator $\omega$ of $\bigwedge^d W$
in $H^{\otm d}$ is algebraic on $X_0^d$.

For $r\ge0$ let $I_j(r)$ be the image of
\eqn{K_0(X_j^r)_\QQ\lra K_0(X_0^r)_\QQ
 \xra{\chern_{\mathrm B}} H^{\otm r}.}
All powers are fiber powers and $\chern_{\mathrm B}$ is the
rational Betti Chern character. Write $I_R(r)$ for the image
from $X^r$ and $I_{\mathrm{for}}(r)$ for the image from
$\lim_j K_0(X_j^r)_\QQ$. These images record only the class
in cohomology on the closed fiber.

\thm{[The image on all fiber powers]\label{thm:all-images}
Under the preceding hypotheses, for every $r\ge0$ and $j\ge1$,
\eq{\label{eq:inf-images}
 I_1(r)=I_j(r)=I_{\mathrm{for}}(r)
        =(H^{\otm r})^{\SO(W)}.
}
There is one group $D$ for all $r$ such that
\eqn{I_R(r)=(H^{\otm r})^D,\qquad
 D=\begin{cases}
 \SO(W)&\text{if }\omega\in I_R(d),\\
 \mathrm O(W)&\text{otherwise}.
 \end{cases}}
In particular $I_R(r)=I_1(r)$ for $r<d$. In the second case
the inclusion is strict for every $r\ge d$.}

\pf{For a homogeneous algebraic class $\beta$ on $X_0^r$ put
\eqn{\rho_r(v)\beta=\sum_{i=1}^r(N_v)_i\beta,\qquad v\in T,}
where $N_v$ kills the ambient classes. Suppose $\rho_r(g)\beta=0$.
The class of $\beta$ in Hodge cohomology is defined
over $\ol\QQ$. Indeed spread a representing cycle out over a
smooth integral scheme of finite type over $\ol\QQ$ and
specialize at a closed point, as in the proof of
Proposition~\ref{thm:pair-support}. For $\beta$ of codimension $p>0$ the map
\eqn{T\lra H^{p+1}(X_0^r,\Omega^{p-1}_{X_0^r}),\qquad
 v\mpt\rho_r(v)\beta}
is defined over $\ol\QQ$. Its kernel contains $g$, so it is
all of $T$. This vanishing is automatic in codimension zero.
In Betti cohomology $\beta$ is rational, and the Tate
normalization in a fixed degree is a common scalar. Thus
\eqn{\rho_r(v)\beta=\overline{\rho_r(v)}\beta=0
       \quad(v\in T),\qquad
 \beta\in(H^{\otm r})^{\SO(W)}}
by \eqref{eq:inf-lie} and connectedness of $\SO(W)$.
By \eqref{eq:ks-trace} this argument applies to Chern characters
of restrictions of perfect complexes from $X_1^r$, and hence
to $I_1(r)$ by additivity. In particular, applying it to the
relative tangent bundle for $r=1$ shows that its Chern character
on $X_0$ belongs to $\QQ[h]$, since $W^{\SO(W)}=0$.
The same holds for its Todd class.

Conversely, write $Q^{-1}$ for the inverse cup tensor on $W$.
We have
\eqn{Q^{-1}=[\Delta_{X_0}]
 -\frac1{\deg(h^n)}\sum_{i=0}^n h^{n-i}\boxtimes h^i.}
For the polarization bundle $\mathcal H$ take the truncated
logarithm
\eqn{u=\sum_{i=1}^n\frac{(-1)^{i-1}}i([\mathcal H]-1)^i
 \in K_0(X)_\QQ,\qquad \chern_{\mathrm B}(u_0)=h.}
Choose $\tau\in\QQ[u]$ with
$\chern_{\mathrm B}(\tau_0)=\Todd(T_{X_0})$. For the relative
diagonal $\Delta$ we have by Grothendieck--Riemann--Roch
on the closed fiber
\eqn{\chern_{\mathrm B}((\Delta_*\tau)_0)
 =(\Delta_0)_*\bigl(\chern_{\mathrm B}(\tau_0)\Todd(T_{X_0})^{-1}\bigr)
 =[\Delta_{X_0}].}
Thus $h^i\in I_R(1)$ and $Q^{-1}\in I_R(2)$. They generate the
orthogonal invariants by the first fundamental theorem
\cite[Theorem~2.1]{lz17special}.

We claim that $\omega\in I_{\mathrm{for}}(d)$. In rational
$K$-correspondences take $n+1$ classes on $X$ with closed
fiber Chern characters $1,h,\ldots,h^n$ as above. For the
pairing by multiplication and pushforward we have
\eqn{\chi(X_0,u_0^iu_0^j)=
 \int_{X_0} h^{i+j}\Todd(T_{X_0})
 =\begin{cases}\deg(h^n)&i+j=n,\\0&i+j>n\end{cases}
 \qquad(i+j\ge n).}
The matrix is invertible and constant by perfect base change.
Write $v_i$ for the dual classes. As in \eqref{eq:proj}, we have
\aln{\Pi&=[\sO_\Delta]-\sum_{i=0}^n v_i\boxtimes u^i,\\
 U_R(X)&\simeq\unitobj_R^{\oplus(n+1)}\oplus M,\qquad
 M=\Pi U_R(X).}
The closed fiber Todd class is ambient, so the subtracted
projectors have ambient image and kill $W$.
The Hochschild realization of $M_0$ is supported in even
degrees by \eqref{eq:only-middle} and the
Hochschild--Kostant--Rosenberg isomorphism. Put
$b_i=\dim_\CC\pi_i H_\CC(M_0)$. By Hodge symmetry,
\eqn{\sum_i b_i=d,\qquad b_i=b_{-i},\qquad\sum_i i b_i=0.}
Thus the realization of $\bigwedge^d M_0$ is a line in degree zero.

Choose a rational $K$-class on $X_0^d$ with Chern character
$\omega$ in cohomology, using algebraicity and the rational
Chow Chern character. Project to $\bigwedge^d M_0$. This leaves
the Betti class unchanged. By Corollary~\ref{thm:lifting}
the resulting map from the unit lifts uniquely in the homotopy
category to the same summand at every Artin level. In the
commutative square
\eqn{\xymatrix@C=30pt{
 \Hom_{\mathrm{h}\cM_{R_{j+1}}}(\unitobj_{R_{j+1}},\bigwedge^d M_{j+1})
 \ar[r]\ar[d]_{\sim}& K_0(X_{j+1}^d)_\QQ\ar[d]\\
 \Hom_{\mathrm{h}\cM_{R_j}}(\unitobj_{R_j},\bigwedge^d M_j)
 \ar[r]&K_0(X_j^d)_\QQ
 }}
the horizontal maps are induced by inclusion of the summand.
Thus the lifts give compatible rational $K_0$-classes. We use only the
map to the determinant on the special fiber, with no
inverse in Chow motives.

By \cite[Corollary~4.2]{lz17special}, the additional special
orthogonal invariants are spanned by permutations of $\omega$
tensored with inverse cup tensors and ambient factors. Products
and permutations preserve each of the images under consideration.
The inclusions
\eqn{I_R(r)\subset I_{\mathrm{for}}(r)\subset I_j(r)\subset I_1(r)}
prove \eqref{eq:inf-images} and the first case for $D$.

Suppose some $I_R(r)$ contains a tensor outside the orthogonal
invariants. Project in each position to the ambient lines or
to $W$ and contract the ambient factors with their duals.
By Lemma~\ref{lem:unit0} the relative kernels above induce
these operations. Indeed multiplication by $v_i$ and
pushforward give
\aln{\chern_{\mathrm B}(v_{i,0})&=
 \frac{h^{n-i}}{\deg(h^n)\Todd(T_{X_0})},\\
 \ell_i(x)&=\int_{X_0}x\chern_{\mathrm B}(v_{i,0})\Todd(T_{X_0}),
 \qquad\ell_i(h^j)=\delta_{ij},\quad \ell_i(W)=0.}
For some $s$ we obtain $T\in I_R(s)\cap W^{\otm s}$ outside
the orthogonal invariants. In the orthogonal decomposition
\eqn{(W^{\otm s})^{\SO(W)}=(W^{\otm s})^{\mathrm O(W)}
 \oplus(W^{\otm s})^{\det}}
the determinant component of $T$ is nonzero. The cup pairing
on this component is nondegenerate by complete reducibility
and self-duality of the character. Thus $T$ pairs nontrivially
with a permutation of $\omega$ tensored with inverse cup tensors.
Reordering the
positions, write $s=d+2e$ and contract the last $e$ pairs by
the cup pairing $Q$. The resulting tensor $T'$ satisfies
\eqn{(T',\omega)=\bigl(T,\omega\otm(Q^{-1})^{\otm e}\bigr)\ne0.}
Choose $\nu\in\QQ[u]$ with closed fiber character
$\Todd(T_{X_0})^{-1}$. On each pair the contraction is induced
by
\eqn{K_0(X^2)_\QQ\xra{\Delta^*}K_0(X)_\QQ
 \xra{\cdot\,\nu}K_0(X)_\QQ\xra{q_*}K_0(R)_\QQ,}
where $q:X\ra\Spec R$. Consequently
\eqn{0\ne\altop_d T'\in I_R(d)\cap\bigwedge^d W=\QQ\omega.}
This proves the
second case by contraposition. Tensoring $\omega$ with units
proves strictness for $r\ge d$.}

\subsection{The Lie algebra at the Fermat quintic}

\lemm{\label{lem:lie-quintic}
For the family of smooth quintic surfaces at $S_0$ the
infinitesimal variations and their complex conjugates generate
$\mathfrak{so}(W_\CC)$.
}

\pf{Use the Jacobian ring of \S\ref{sec:obstructions} and put
$U=J_1$, $V=J_6$. Identify $J_{11}$ with $U^\vee$ by the
cup pairing. Write $e_i=x_i$ for the basis of $U$, $f_i$ for
the dual basis and $w_a=x^a$ for the monomial basis of $V$.
For a degree-six exponent $a$ put $a^*=(3,3,3,3)-a$.
The character of $\mu_5^4/\mu_5$ on the residue monomial
corresponding to $x^a$ is
\eqn{\chi_a(\zeta)=\prod_{i=0}^3\zeta_i^{a_i+1},}
where the extra factors come from the numerator of the
residue form. All the characters on $W$ are distinct.
Thus conjugation takes $e_i$ to a nonzero multiple of $f_i$
and $w_a$ to a nonzero multiple of $w_{a^*}$. The only
nonzero pairings in $V$ are between complementary monomials.

Write $a\wedge b$ for the operator $z\mpt(a,z)b-(b,z)a$.
For each surviving degree-five monomial $x^r$, the operator
$N_r=N_{x^r}$ is given by
\eqn{N_r=c\sum_{r_i<3} f_i\wedge w_{r+\varepsilon_i},}
where $c\ne0$ is independent of $r$ and $\varepsilon_i$ is the
$i$-th coordinate vector.
Indeed this gives multiplication on $U$, and skew-adjointness
determines the action on $V$. We show that each summand belongs
to the generated Lie algebra.

For another exponent $s$ of degree five set
\eqn{P_s=\{s+\varepsilon_k:s_k<3\},\qquad
 H_s=[N_s,\overline{N_s}].}
No two members of $P_s$ are complementary, since
$2s+\varepsilon_k+\varepsilon_l$ has an even coordinate.
In the bracket all mixed terms with $k\ne l$ vanish by
orthogonality. Each remaining bracket is a nonzero multiple
of $[f_k\wedge w_a,e_k\wedge w_{a^*}]$ for $a=s+\varepsilon_k$.
Indeed for $b_a=(w_a,w_{a^*})\ne0$ this last bracket acts
in the ordered basis $(f_k,e_k,w_a,w_{a^*})$ by
\eqn{b_a\operatorname{diag}(-1,1,-1,1)}
and is zero on all other basis vectors. Thus $H_s$ kills $f_i$ exactly
when $s_i=3$, and kills $w_a$ if neither $a$ nor $a^*$ belongs
to $P_s$.

Fix a term $i$ of $N_r$ and another term $j$. Put
$a=r+\varepsilon_i$, $b=r+\varepsilon_j$. There are six
choices of $s$ with $s_i=3$, since the other entries sum to
two. All members of $P_s$ have $i$-th entry three, so
\eqn{P_s\cap\{a,b,a^*,b^*\}\subset
 \begin{cases}\{b^*\}&r_i=0,\\
 \varnothing&r_i=1,\\
 \{a\}&r_i=2.
 \end{cases}}
Each prescribed member excludes at most three choices, by
subtracting $\varepsilon_k$ with $k\ne i$. Choose $s(j)$
with empty intersection. Then $\operatorname{ad}H_{s(j)}$
kills term $i$ and has eigenvalue $\lambda_j\ne0$ on term $j$.
All these operators are diagonal on the terms of $N_r$. Thus
\eqn{\left(\prod_{\substack{j\ne i\\r_j<3}}
  (1-\lambda_j^{-1}\operatorname{ad}H_{s(j)})\right)N_r
  =c f_i\wedge w_{r+\varepsilon_i}.}

We have obtained $f_i\wedge w_a$ whenever $a_i>0$.
For $i\ne j$ choose $a_i=a_j=3$. By conjugation and bracketing
we obtain
\eqn{[f_i\wedge w_a,e_j\wedge w_{a^*}]
 =b_a f_i\wedge e_j.}
These operators generate $\mathfrak{sl}(U)$, acting dually
on $U^\vee$. Since every degree-six monomial has some positive
exponent, this gives $U^\vee\wedge V$ and, by conjugation,
$U\wedge V$. For $a,b\perp z$ we have
\eqn{[a\wedge z,b\wedge z]=(z,z)a\wedge b.}
Taking $z$ nonisotropic in $V$ and then in $U\oplus U^\vee$
gives $\bigwedge^2(U\oplus U^\vee)$ and $\bigwedge^2 V$,
respectively. This proves the lemma.}

\cor{\label{cor:images-quintic}
For the pencil \eqref{eq:pencil} the images of the Betti
Chern character on the closed fiber from level one, from
any higher finite level and from compatible formal classes
coincide on every power. They are the $\SO(W)$-invariants.
For $r\le51$ each such class comes from $K_0(S^r)_\QQ$.
For $r=52$ the possible cokernel is at most one-dimensional,
generated by the image of $\alpha$. Surjectivity onto $I_1(r)$
for even one $r\ge52$ is equivalent to algebraicity of the
primitive determinant for every smooth complex quintic surface.}

\pf{Take the open parameter space of smooth quintic equations
and the Fermat point. The tangent of \eqref{eq:pencil} satisfies
the linear independence hypothesis. Weak Lefschetz gives
\eqref{eq:only-middle}, Lemma~\ref{lem:lie-quintic} gives
\eqref{eq:inf-lie} and Lemma~\ref{lem:fermat} supplies $\omega$.
Apply Theorem~\ref{thm:all-images}. At $r=52$ the determinant
character occurs just once, on $\bigwedge^{52}W$. For
$x\in K_0(Y)_\QQ$ the relative projector $P$ gives
\eqn{\chern_{\mathrm B}((Px)|_{Y_0})=
 \frac{\deg(\chern_{52}(x|_{Y_0})\cdot\alpha)}{\delta}\,\alpha.}
Since $\delta\ne0$, the condition $\alpha\in I_R(52)$ is
equivalent to the nonzero pairing in Theorem~\ref{thm:effect}.
This proves Theorem~\ref{thm:intro-images}.}

\eg{\label{eg:rational-direction}
Replace $g$ in \eqref{eq:pencil} by any quintic form over $\QQ$
and denote the resulting first order image on one factor by
$I^{(g)}_1(1)$. Then $I^{(g)}_1(1)$ contains a class with nonzero
projection to $W$. Thus no nonempty Zariski open set of directions
suffices for Corollary~\ref{cor:images-quintic}.}

\pf{Let $\zeta$ be a primitive fifth root of unity. On the Fermat
surface take the lines
\eqn{L_{ij}:\ x_0=-\zeta^i x_1,\quad x_2=-\zeta^j x_3,\qquad
 M:\ x_0=-x_2,\quad x_1=-x_3}
with $i,j\in\ZZ/5$. The primitive divisor classes
\eqn{D_k=\sum_{i\in\ZZ/5}L_{i,ki}-h\quad(1\le k\le4),\qquad
 D=5M-h}
are represented by divisors over $\QQ$, since Galois permutes
the summands of each sum. Each line has self-intersection $-3$
by adjunction. Two distinct $L_{ij}$ meet precisely when one
index agrees, and $M$ meets precisely the $L_{ii}$. Hence
\eqn{D_kD_l=-20\delta_{kl},\qquad DD_k=20\delta_{1k},
 \qquad D^2=-80.}
This matrix is nonsingular. The five coherent first Chern
classes are therefore linearly independent over $\QQ$.

On the rational model consider
\eqn{\QQ D\oplus\bigoplus_{k=1}^4\QQ D_k
 \xra{c_1}H^1(\Omega^1)\xra{\xi_g\lrcorner\,}H^2(\sO).}
The target has dimension four over $\QQ$ by Serre duality
and adjunction. Choose a nonzero integral combination of
the five divisors in the kernel of the composite, and let
$L$ be the associated line bundle. If local splittings of the
thickening differ by $t\theta_{ij}$ and $L$ is given by
the cocycle $u_{ij}$, its obstruction is, up to sign,
\eqn{\left[\frac{\theta_{ij}(u_{jk})}{u_{jk}}\right]
 =\xi_g\lrcorner c_1(L)=0\quad\text{in } H^2(\sO).}
The resulting lift
over $\CC[t]/(t^2)$ has the required class on the closed fiber.
Finally, rational directions are Zariski dense.}

\cor{\label{cor:rank-quotient}
Let $m\ge1$ and let $F$ be a vector bundle on $Y_m$ with
$\deg(\chern_{52}(F_0)\cdot\alpha)\ne0$. Then $\rank F\ge52$.
If $F$ is a quotient of a trivial bundle of rank $a$, then
$52\le\rank F\le a-52$.}

\pf{By Corollary~\ref{cor:images-quintic}, each component of
$\chern(F_0)$ is special orthogonally invariant. A tensor on
which the orthogonal group acts by the determinant uses at least
$52$ primitive positions, each of degree two. Thus $\chern_i(F_0)$
is orthogonally invariant for $i<52$, and so is $c_i(F_0)$
by Newton's identities. Modulo orthogonal invariants,
\eqn{\chern_{52}(F_0)\equiv-\frac{c_{52}(F_0)}{51!}.}
Since a reflection negates $\alpha$ and preserves the intersection
pairing, $c_{52}(F_0)$ is nonzero. Apply the same argument to
the kernel of the quotient, whose pairing has the opposite sign.}

\cor{\label{cor:first-semireg}
Let $E$ be a perfect complex on $Y_0$ pairing nontrivially
with $\alpha$, with an action of a subgroup $G'\subseteq
\mathfrak S_{52}$ lifting the permutation action. Suppose
\eqn{s_E(o_E(\xi_g))=0,\qquad
 \ker(s_E)\cap\Ext^2(E,E)^{G'}=0.}
Then the primitive determinant is algebraic for every smooth
complex quintic surface. In the first condition it suffices
that the underlying complex lift to $Y_1$.}

\pf{By \eqref{eq:ks-trace} and the first paragraph of the proof
of Theorem~\ref{thm:all-images}, every component of $\chern(E)$
is special orthogonally invariant. The ambient and inverse cup
tensors extend horizontally as Hodge classes. On a disk through
the Fermat point the determinant line is a local system of type
$(52,52)$. Hence the entire Chern character extends horizontally
in the required filtration. Apply the obstruction argument of
Proposition~\ref{prop:invariant-test} with $G'$ in place of $G$.
At each step, for $I=\ker(R_{m+1}\ra R_m)$, we obtain
\eqn{o_m\in\ker(s_E\otm\id_I)\cap
 \bigl(\Ext^2_{Y_0}(E,E)^{G'}\otm_\CC I\bigr)=0.}
The resulting lifts have fixed closed fiber $E$, so
Corollary~\ref{cor:dg-scheme} and Theorem~\ref{thm:effect}
give the conclusion.}

\cor{\label{cor:rep-images}
For \eqref{eq:pencil} identify rational $K$-correspondences between
powers inducing the same map on total Betti cohomology of the
closed fiber. For formal kernels from power $a$ to power $b$
use $\lim_j K_0(S_j^{a+b})_\QQ$. After finite sums and splitting
idempotents we obtain $\operatorname{Rep}_\QQ(\SO(W))$ at each
level $j\ge1$ and formally, and $\operatorname{Rep}_\QQ(D)$
over $R$ as in Theorem~\ref{thm:all-images}. Base change induces
restriction along $\SO(W)\subseteq D$.}

\pf{The source Todd factor in Lemma~\ref{lem:unit0} is invertible
and orthogonally invariant. For the indicated group $D'$,
K\"unneth, Poincar\'e duality and Theorem~\ref{thm:all-images}
identify the image of kernels with
\aln{(H^{\otm(a+b)})^{D'}&\xra{\sim}
 \Hom_{D'}(H^{\otm a},H^{\otm b}),\\
 \gamma&\mpt\bigl(x\mpt(p_2)_*(\gamma\,p_1^*(x\Todd(T_{S_0^a})))\bigr),}
where $p_1,p_2$ are the two projections.
Base change and Grothendieck--Riemann--Roch on the closed fiber
identify convolution and exterior product with composition and
tensor product. All degrees are even.

For either group the matrix entries of $W\subset H$ generate
the coordinate ring since the inverse matrix is linear in the
entries. Let $C_l\subset\QQ[D']$ consist of polynomials in the
entries of degree at most $l$. By the coaction on a finite
dimensional representation $V$ and self-duality of $W$, for
some $l$ we have maps of representations
\eqn{V\hra C_l^{\oplus\dim V},\qquad
 \bigoplus_{i=0}^l (W^{\otm i})^{\oplus(\dim W)^i}
 \twoheadrightarrow C_l.}
Complete reducibility gives essential surjectivity.}

We continue to identify kernels having the same Betti
realization as in Corollary~\ref{cor:rep-images}. Thus the
actions below are actions in ordinary categories. By degree
$\le l$ we mean the full subcategory of summands of finite
sums of tensor powers of $H$ of orders at most $l$, including
the unit. We use this convention on both sides.

\prop{[Diagrams in the middle exterior power]\label{thm:middle-action}
Let $\dim W=2a>0$ in Theorem~\ref{thm:all-images}. Suppose
$\delta=(-1)^a\det(W)$ is a nonsquare in $\QQ^\times$, where
$\det(W)$ denotes the determinant of the pairing in a basis.
Put $L=\QQ(\sqrt\delta)$ and $P=\bigwedge^a W$.
In degree $\le a-1$ restriction from $D$ to $\SO(W)$ is
an equivalence. In degree $\le a$ it is essentially surjective.

If $D=\mathrm O(W)$, a diagram $Z$ in degree $\le a$ on the
special orthogonal side comes by restriction in this degree
if and only if the diagram of $L$-spaces
\eqn{\Hom_{\SO(W)}(P,Z)}
has a $\QQ$-form. Necessity holds even without a degree
bound on the preimage.

For the quintic pencil we have $a=26$ and $L=\QQ(\sqrt5)$.
On $P^{\oplus2}$ let a generator of the cyclic group of
order five act by
\eq{\label{eq:fifth-action}
 \begin{pmatrix}0&-1\\1&(\sqrt5-1)/2\end{pmatrix}
 \quad\text{in }M_2(\End_{\SO(W)}P).}
This action comes from $R$ if and only if the primitive
determinant is algebraic for every smooth complex quintic.}

\pf{For either group $G$, a homomorphism between tensor
powers of $H$ of orders $b,c$ is an invariant tensor of
order $b+c$, by self-duality. For $b+c<2a$ the two spaces
coincide. At $b=c=a$ the only additional line is generated
by the alternating tensor $\omega$ by
\cite[Corollary~4.2]{lz17special}. The corresponding
endomorphism factors through $P$ on both sides.

Take a rational basis of $W$ with exterior product $\omega$.
For the induced pairing $(\, ,\, )_a$ define $s$ by
\eqn{x\wedge s(y)=(x,y)_a\,\omega\qquad(x,y\in P).}
In an orthogonal basis $(e_i)$ write $\omega=c\,e_1\wedge
\cdots\wedge e_{2a}$, $q_i=(e_i,e_i)$. For $|I|=a$ we have
\eqn{s(e_I)=c\,\sgn(I,I^c)\Bigl(\prod_{i\in I}q_i\Bigr)e_{I^c},
 \qquad \delta=(-1)^ac^2\prod_{i=1}^{2a}q_i.}
Hence
\eqn{s^2=\delta\id_P,\qquad
 gsg^{-1}=\det(g)s\quad(g\in\mathrm O(W)),}
where $\delta$ is computed in the chosen rational basis.

Over $\ol\QQ$ take an orthonormal basis. The diagonal signs
act on basis wedges by distinct characters. In $H^{\otm b}$
for $b\le a$ the character attached to a subset of size $a$
occurs only for $b=a$, on the permutations of those $a$
vectors. Equivariance for permutations of the subset forces
the image of its wedge to be alternating. Permutations of all
the basis vectors then give one common scalar. Thus
\eqn{\Hom_{\mathrm O(W)}(P,H^{\otm b})=
 \begin{cases}0&b<a,\\
 \QQ\cdot\mathrm{alt}&b=a,\end{cases}
 \qquad \End_{\SO(W)}(P)=\QQ[s]=L.}
For the endomorphism assertion we used the additional
line above and $s\ne0$.

Split off $P$ by the alternating projector on $W^{\otm a}$.
For the remaining summands of the tensor powers the two
groups give the same morphisms, and there are no maps in
either direction between these summands and $P$. Thus in
degree $\le a$ restriction, when $D=\mathrm O(W)$, has the form
\eqn{\xymatrix@C=68pt{
 \cB\times\mathrm{Vect}^{\mathrm{fin}}_\QQ
 \ar[r]^-{\id\,\times\,(-\otm_\QQ L)}&
 \cB\times\mathrm{Vect}^{\mathrm{fin}}_L ,
 }}
where $\cB$ is the common category on the remaining summands.
This proves the assertions in bounded degree. For an arbitrary
$\mathrm O(W)$-representation $Z'$ the space
$V=\Hom_{\SO(W)}(P,Z')$ carries the semilinear involution
$\iota(f)=g f g^{-1}$ for a rational reflection $g$. Since
$gsg^{-1}=-s$, we have functorially in $Z'$
\eqn{V=V^\iota\oplus V^\iota s,\qquad
 V^\iota\otm_\QQ L\xra{\sim}V.}
This proves necessity also for unbounded preimages.

For the quintic, the intersection form on integral $H^2$
modulo torsion is unimodular. The primitive form has signature
$(8,44)$ by the Hodge numbers and the Hodge index theorem.
Since $(h,h)=5$, its determinant has square class $5$.
Choose the generator of the determinant line so that $s^2=5$.
Writing $z=(\sqrt5-1)/2$, we have
\eqn{(x^2-zx+1)(x^2+(1+z)x+1)=x^4+x^3+x^2+x+1.}
Thus \eqref{eq:fifth-action} defines an action of order five.
Its trace on the multiplicity space is $z\notin\QQ$, which
excludes a rational form. The assertion now follows from
Corollary~\ref{cor:rep-images} and
Theorem~\ref{thm:intro-images}.}

\section{Algebraization of prescribed formal classes}\label{sec:prescribed}

Let $(A,\mathfrak m)$ be a complete noetherian local ring with
residue field $\CC$. Fix a coefficient field. Put
$A_j=A/\mathfrak m^{j+1}$ and for $M\in\cG_A$ write
\eqn{K^{\wedge}(M)=\lim_j K_{A_j}(M_j),\qquad
 K^{\wedge}_0(M)=\pi_0 K^{\wedge}(M).}
As in \S\ref{sec:rigid} the spectra are rational.
Call $x\in K^{\wedge}_0(M)$ algebraizable if it is in the
image of $\pi_0 K_A(M)$. Write $x_0$ for its restriction to
$\pi_0 K_\CC(M_0)$. For a smooth projective $X/A$ use $X$
in place of $U_A(X)$. Thus the comparison for $X$ is the
first map of \eqref{eq:intro-complete}.

For comparison with \S\ref{sec:mixed}, put
$N(Y)=\HNcyc(Y/\QQ)$ and $N^\wedge=\lim_j N(X_j)$.
For $X$ smooth projective over $A$ we have
\eq{\label{eq:both-arrows}
 \xymatrix@C=24pt{
 K(X)_\QQ\ar[r]^-\rho\ar[d]&
 K^\wedge(X)\ar[r]^-\sigma\ar[d]&K(X_0)_\QQ\ar[d]\\
 N(X)\ar[r]& N^\wedge\ar[r]&N(X_0).
 }}
The vertical maps are the negative cyclic characters.
The right square is cartesian by the proof of
Lemma~\ref{lem:relHC} at each order and passage to the limit.
Thus $x_0\in K_i(X_0)_\QQ$ lies in the image of $\pi_i\sigma$
if and only if its character comes from $\pi_iN^\wedge$.
For fixed compatible classes in $K_i(X_0)_\QQ$ and
$\pi_iN^\wedge$, the set of classes in $\pi_iK^\wedge(X)$
above them is a torsor under
\eqn{\coker\bigl(K_{i+1}(X_0)_\QQ\oplus\pi_{i+1}N^\wedge
                         \lra\pi_{i+1}N(X_0)\bigr).}
For a prescribed lift we must still determine membership
in $\im(\pi_i\rho)$.

Put $F_j=\operatorname{fib}(K(X_j)\ra K(X_0))$ before
rationalization. On affines $F_j/n=0$ for every $n>0$
by Gabber rigidity \cite[Theorem~1.4]{cmm21henselian},
since all positive integers are units.
In nonpositive degrees one also uses nilpotent invariance
of $K_0$ on rings and the Bass sequence. By Zariski descent
$F_j$ is rational, hence so is $\lim_j F_j$. Comparing
the fiber sequences
\eqn{\xymatrix{
 (\lim_j F_j)_\QQ\ar[r]\ar[d]_\sim&
 (\lim_j K(X_j))_\QQ\ar[r]\ar[d]& K(X_0)_\QQ\ar[d]^{\id}\\
 \lim_j(F_j)_\QQ\ar[r]&K^\wedge(X)\ar[r]&K(X_0)_\QQ
 }}
we see that the middle vertical map is an equivalence.

\subsection{Reduction to the closed class}

\prop{\label{thm:formal-cover}
Let $u:L\ra M$ be a morphism in $\cG_A$ such that
\eq{\label{eq:cover}
 \pi_i H_\CC(L_0)\lra\pi_i H_\CC(M_0)
 \quad\text{is an isomorphism for }i<-1
 \text{ and surjective for }i=-1.
}
Suppose every element of $K^{\wedge}_0(L)$ vanishing on the
closed fiber is algebraizable. Then $x\in K^{\wedge}_0(M)$ is
algebraizable if and only if $x_0$ comes from $\pi_0 K_A(M)$.

Under the same hypotheses on $u$ and $L$, take $M=eU_A(X)$
with $X/A$ smooth projective and $e$ an idempotent rational
kernel. Use $T$ as in Corollary~\ref{cor:dg-scheme}.
Then $x$ is algebraizable if and only if for arbitrarily large
$m$ there are $E\in\Perf(X_m)$ and $a\in\ZZ\setminus\{0\}$
such that
\eq{\label{eq:formal-bounded}
 e_0[E_0]=a x_0,\qquad
 E_0\text{ has a filtration satisfying \eqref{eq:forward-ext}
 with } b_T(F_i)\le B
}
for a fixed $B$. The integer $a$ and the filtration may vary.}

\pf{Put $N=\operatorname{cofib}(u)$. The complex $H_\CC(N_0)$
is connective by \eqref{eq:cover}. By Theorem~\ref{thm:rigidity}
applied to maps from the unit, the transition maps on
$K_{A_j}(N_j)$ induce isomorphisms on $\pi_0$ and surjections
on $\pi_1$. Thus the Milnor sequences give
\eqn{K^{\wedge}_0(N)\xra{\sim}\pi_0 K_\CC(N_0),\qquad
 \pi_1K^{\wedge}(N)\twoheadrightarrow\lim_j\pi_1 K_{A_j}(N_j)
 \twoheadrightarrow\pi_1K_\CC(N_0).}
In particular the exact functor
\eqn{P(D)=\operatorname{fib}\bigl(K^{\wedge}(D)\ra K_\CC(D_0)\bigr)}
satisfies $\pi_0 P(N)=0$. Consider the commutative diagram
with exact rows and columns
\eqn{\xymatrix{
 \pi_0P(L)\ar[r]\ar[d]&\pi_0P(M)\ar[r]\ar[d]&\pi_0P(N)=0\ar[d]\\
 K^{\wedge}_0(L)\ar[r]^-{u_*}\ar[d]&K^{\wedge}_0(M)\ar[r]\ar[d]&
 K^{\wedge}_0(N)\ar[d]^{\sim}\\
 \pi_0 K_\CC(L_0)\ar[r]&\pi_0 K_\CC(M_0)\ar[r]&\pi_0 K_\CC(N_0).
 }}
Subtract an algebraic lift of $x_0$ from $x$. The difference
maps to zero in $K^{\wedge}_0(N)$ and lifts to $\pi_0P(M)$,
hence to $\pi_0P(L)$. Its preimage in $K^{\wedge}_0(L)$
thus has zero closed class. Apply the hypothesis and compose
with $u$.

For the last assertion apply Proposition~\ref{thm:filtered-approx}
at $h=0$ under the equivalence of Corollary~\ref{cor:dg-scheme}.
For sufficiently large $m$ in \eqref{eq:formal-bounded} we obtain
\eqn{y\in K_0(X),\quad y|_{X_0}=[E_0],\qquad
 (a^{-1}ey)|_{X_0}=a^{-1}e_0[E_0]=x_0.}
Conversely, clear denominators
in one algebraic lift, represent a difference by a direct sum
using a shift and take a filtration with one factor.}

\subsection{Corrections by line bundles}
Let $X/A$ be smooth projective with geometrically connected
fibers. Let $M\in\cG_A$ satisfy
\eq{\label{eq:level-one}
 \pi_i H_\CC(M_0)=0\qquad(i<-1).
}
We impose this condition only on the target of the
correspondences below. For a small
extension $D\ra D'$ of local Artin $A$-algebras with residue
field $\CC$, write $I$ for its kernel. Here small means
$\mathfrak m_D I=0$. Theorem~\ref{thm:rigidity} gives
\eq{\label{eq:line-relative}
 \pi_0\operatorname{fib}\bigl(K_D(M_D)\ra K_{D'}(M_{D'})\bigr)
 \simeq I\otm_\CC\pi_{-1}H_\CC(M_0).
}
Indeed the lowest degree tensor formula in the proof identifies
the bottom group after restriction to the residue field.
This identification is natural in the extension and in
correspondences. The comparison in \eqref{eq:good} is natural
for change of base, and the map on the bottom group of $J_D$
is the map on ideals.

A line bundle $L$ on $X_D$ with a trivialization on $X_{D'}$
gives a relative class $[L]-1$, using the path supplied by the
trivialization. The transition functions $1+v_{ij}$ classify
such pairs by $I\otm_\CC H^1(X_0,\sO)$.

\lemm{\label{lem:line-tangent}
There exists a $\CC$-linear map
\eqn{\lambda_X:H^1(X_0,\sO)\lra\HHom_{-1}(X_0/\CC)
       =\bigoplus_i H^{i+1}(X_0,\Omega^i).}
Its projection to $H^1(X_0,\sO)$ is an isomorphism.
For every $b:U_D(X_D)\ra M_D$ the image of the rigidified
line class in \eqref{eq:line-relative} is given by
\eqn{1_I\otm\bigl(\pi_{-1}H_\CC(b_0)\circ\lambda_X\bigr).}}

\pf{Compare the given extension with the split extension
$D\oplus I\ra D$, where $I$ is a square-zero summand with
action through the residue field. In the commutative diagram
\eqn{\xymatrix@C=74pt{
 D\ar[d]&D\oplus I\ar[l]_-{(d,v)\mapsto d+v}\ar[d]
                  \ar[r]^-{(d,v)\mapsto(\ol d,v)}&\CC\oplus I\ar[d]\\
 D'&D\ar[l]\ar[r]&\CC
 }}
both maps on the kernels are the identity on $I$.
Extend $b$ along the inclusion
$D\ra D\oplus I$. Its two restrictions are $b$ and the constant
extension of $b_0$. The rigidified bundles correspond by the
same cocycles $1+v_{ij}$. By naturality of \eqref{eq:line-relative}
it suffices to use the split extension of $\CC$ and the
constant map. Denote the resulting function by
\eqn{f_I:I\otm_\CC H^1(X_0,\sO)\lra
 I\otm_\CC\pi_{-1}H_\CC(M_0).}
Naturality for the projections from $\CC^2$, addition and
scalar multiplication gives
\eqn{f_{\CC^2}(v,w)=(f_\CC(v),f_\CC(w)),\qquad
 f_\CC(av+bw)=af_\CC(v)+bf_\CC(w).}
Thus $f_I=1_I\otm f_\CC$ and we may take $I=\CC\epsilon$.

First take a smooth projective curve $C$ over $\CC$ and the
identity of its motive. We obtain a linear map $\lambda_C$
to $\HHom_{-1}(C/\CC)=H^1(C,\sO)$. A nonzero tangent vector
gives a nontrivial line bundle, since units lift along the
splitting. Its difference from the trivial bundle is nonzero
even in rational $K_0$, since
\eqn{\det([L]-1)=L\in
 \ker\bigl(\Pic(C_{\CC[\epsilon]/(\epsilon^2)})\ra\Pic(C)\bigr)
 \simeq H^1(C,\sO)}
and this additive group is torsion-free. Thus $\lambda_C$ is
injective and hence bijective.

For general $X_0$ choose a basis $v_i$ of $H^1(X_0,\sO)$.
Put $P=\Pic^0(X_0)$, a smooth variety with
$T_0P=H^1(X_0,\sO)$. Choose pointed smooth projective curves
and tangent vectors
\eqn{h_i:(C_i,c_i)\hra(P,0),\qquad
 w_i\in T_{c_i}C_i,\qquad dh_i(w_i)=v_i.}
Indeed we may cut by sufficiently ample hypersurfaces with
prescribed first jets at the origin. Let $P_i$ be the pullback
to $C_i\times X_0$ of a Poincar\'e bundle normalized at a point
of $X_0$. It is trivialized over $c_i$.

The difference of the graphs of $w_i$ and the constant section
of $C_i$ defines a relative class over the dual numbers using
their common reduction. Let $\gamma_i\in\HHom_{-1}(C_i/\CC)$
be its image under \eqref{eq:line-relative} for the curve.
Define $\lambda_X$ by linear extension of
\aln{\lambda_X(v_i)&=\HHom_{-1}(P_i)(\gamma_i),\\
 \pi_{-1}H_\CC(b_0)\lambda_X(v_i)
 &=\pi_{-1}H_\CC(b_0\circ P_i)(\gamma_i).}
Indeed the transform of the difference of the graphs by $P_i$
is $[P_i|_{w_i}]-[P_i|_{c_i}]$, the rigidified line class.
Applying \eqref{eq:line-relative} to $b_0\circ P_i$
gives the displayed composite. This uses
only the curve and $M_0$ as the two objects satisfying
\eqref{eq:level-one}.

For $\dim X_0\ge2$ repeat this calculation over the split
extension of $\CC$ with target the constant motive of a smooth
complete intersection curve $i:C\hra X_0$ and map given by
restriction. We obtain the commutative square
\eqn{\xymatrix{
 H^1(X_0,\sO)\ar[r]^-{\lambda_X}\ar[d]_{i^*}&
 \HHom_{-1}(X_0/\CC)\ar[d]^{i^*}\\
 H^1(C,\sO)\ar[r]^-{\lambda_C}_-{\sim}&H^1(C,\sO).
 }}
The left vertical map is injective by weak Lefschetz.
By naturality of the Hochschild--Kostant--Rosenberg isomorphism,
the right vertical map kills all summands except $H^1(X_0,\sO)$.
Thus the first projection of $\lambda_X$ is injective, hence
bijective. For dimension zero both spaces vanish.}

\lemm{\label{lem:lift-pic}
Every line bundle on $X_j$ trivial on $X_0$ lifts to $X_{j+1}$.}

\pf{Put $\mathcal J_j=\mathfrak m\sO_{X_j}$. Since constant
units lift, the sequence of units and the logarithm give
\eqn{\ker\bigl(\Pic(X_j)\ra\Pic(X_0)\bigr)
 \simeq H^1(X_j,1+\mathcal J_j)
 \xra{\log}H^1(X_j,\mathcal J_j).}
For $1\le a\le j$ we show that the natural map
\eqn{(\mathfrak m^a/\mathfrak m^{j+1})\otm_\CC H^1(X_0^{\rm an},\CC)
 \lra H^1(X_j,\mathfrak m^a\sO_{X_j})}
is surjective. Here we use Serre's coherent
cohomology comparison for projective complex schemes, including
the thickenings, and their common underlying topological space.
Indeed one can push forward to projective space and resolve
by sums of line bundles since analytification is exact.
Put $V=H^1(X_0^{\rm an},\CC)$, $J_a=\mathfrak m^a\sO_{X_j}$
and $I_a=\mathfrak m^a/\mathfrak m^{j+1}$. Flatness gives
$J_a/J_{a+1}=(I_a/I_{a+1})\otm_\CC\sO_{X_0}$. In the diagram
\eqn{\xymatrix@C=16pt{
 I_{a+1}\otm V\ar[r]\ar[d]&I_a\otm V\ar[r]\ar[d]&
 (I_a/I_{a+1})\otm V\ar@{->>}[d]\ar[r]&0\\
 H^1(J_{a+1})\ar[r]& H^1(J_a)\ar[r]&
 (I_a/I_{a+1})\otm H^1(X_0,\sO)
 }}
the rows are exact at the middle terms. The right vertical
map is surjective by Hodge decomposition. Descending induction
on $a$ proves the assertion. For $a=1$,
lift the coefficients from $\mathfrak m/\mathfrak m^{j+1}$
to $\mathfrak m/\mathfrak m^{j+2}$ to obtain the required lift.}

\prop{\label{prop:line-correction}
Assume \eqref{eq:level-one}. Let $b_\nu:U_A(X)\ra M$,
$1\le\nu\le l$, be maps in $\cG_A$. If
\eqn{\sum_{\nu=1}^l \pi_{-1}H_\CC(b_{\nu,0})
           \bigl(\lambda_X(H^1(X_0,\sO))\bigr)
           =\pi_{-1}H_\CC(M_0),}
every element of $K^{\wedge}_0(M)$ with zero closed class
is the image of
\eq{\label{eq:line-correction}
 \sum_{\nu=1}^l b_{\nu,*}([L_\nu]-1),\qquad L_\nu|_{X_0}\simeq\sO,
}
for line bundles $L_\nu$ on $X$.}

\pf{Choose representatives for $b_\nu$ and a point $(x_j)_j$
of the limit of the $K$-theory spaces representing the given
class. Write the expression in \eqref{eq:line-correction} at level $j$ as
\eqn{f_j(\mathbf L)=\sum_\nu b_{\nu,j,*}([L_\nu]-1)
   \in\Omega^\infty K_{A_j}(M_j).}
At level zero take trivial bundles and a path from their
image to $x_0$. Suppose the bundles and paths have been
constructed through level $j$. Lift the bundles with their
identifications to $\widetilde{\mathbf L}$ over $A_{j+1}$
by Lemma~\ref{lem:lift-pic}. Put $I=\mathfrak m^{j+1}/\mathfrak m^{j+2}$.
The difference $x_{j+1}-f_{j+1}(\widetilde{\mathbf L})$,
with the path at level $j$, defines by \eqref{eq:line-relative} a class
\eqn{\delta\in\pi_0\operatorname{fib}
  \bigl(K_{A_{j+1}}(M_{j+1})\ra K_{A_j}(M_j)\bigr)
  \simeq I\otm_\CC\pi_{-1}H_\CC(M_0).}
Choose $v_\nu\in I\otm_\CC H^1(X_0,\sO)$ with
\eqn{\delta=\sum_\nu
 (1_I\otm(\pi_{-1}H_\CC(b_{\nu,0})\circ\lambda_X))(v_\nu).}
Take the rigidified bundles $P_\nu$ corresponding to $v_\nu$.
By Lemma~\ref{lem:line-tangent} the relative class of
\eqn{f_{j+1}(\widetilde{\mathbf L}\otm\mathbf P)
 -f_{j+1}(\widetilde{\mathbf L})
 =\sum_\nu b_{\nu,j+1,*}\bigl([\widetilde L_\nu]([P_\nu]-1)\bigr)}
is $\delta$, since the composite of tensoring by $\widetilde L_\nu$
and applying $b_{\nu,j+1}$ restricts to $b_{\nu,0}$. Thus the
new difference is zero in the relative group. A path to zero
in the fiber gives a path at level $j+1$ restricting to the
previous path up to the specified homotopy.

Write $S_j=\Omega^\infty K_{A_j}(M_j)$. The maps from line
bundles, addition and the actions of the $b_\nu$ commute with
restriction. Since path spaces commute with limits, we have
\eqn{\operatorname{Path}_{\lim_j S_j}
 \bigl((f_j(\mathbf L_j))_j,(x_j)_j\bigr)\simeq
 \lim_j\operatorname{Path}_{S_j}(f_j(\mathbf L_j),x_j).}
The paths and homotopies just constructed give a point on
the right. Equivalently, after replacing the tower by fibrations,
lift the homotopies relative to the endpoints at each step.
By Grothendieck existence \cite[088E]{sp} the
compatible line bundles come from $X$. Local freeness holds
along the closed fiber by completion and hence everywhere by
properness. The resulting expression gives the specified
component in the limit of spectra, including its path data.}

\cor{\label{cor:curves}
In Proposition~\ref{thm:formal-cover} one may take $L$ to be a
finite sum of motives of smooth projective curves with
geometrically connected fibers over $A$. In this case it
suffices that $\pi_i H_\CC(M_0)=0$ for $i<-1$ and that $u_0$
be surjective on Hochschild homology in degree $-1$.}

\pf{For each curve apply Proposition~\ref{prop:line-correction}
with $b_1$ the identity.}

\thm{\label{thm:surface}
Suppose $X/A$ has relative dimension two. Let $M=eU_A(X)$
for an idempotent rational kernel $e$ such that
$e_0H^2(X_0,\sO)=0$, using the action on $\HHom_{-2}$.
Then $eK_0(X)_\QQ\ra K^{\wedge}_0(M)$ is surjective.
If $H$ is very ample, every class vanishing at level zero
has the form
\eqn{e\bigl([L_1]-1+([H]-1)([L_2]-1)\bigr),\qquad
                   L_i|_{X_0}\simeq\sO.}}

\pf{The hypothesis gives \eqref{eq:level-one} for $M$. We have
\eqn{\HHom_{-1}(X_0/\CC)=H^1(X_0,\sO)\oplus H^2(X_0,\Omega^1).}
In this decomposition the action of $[H_0]-1$ has matrix
\eqn{\begin{pmatrix}0&0\\c\,c_1(H_0)\cup(-)&0\end{pmatrix},
 \qquad c\in\CC^\times.}

Indeed for a bundle $B$ on $X_0$ we have
\eqn{F\otm B=\Delta^*(F\boxtimes B),\qquad
 \HHom(-\otm B)(v)=v\cdot\chern_{\HHom}(B).}
The normalized shuffle formula makes the
Hochschild--Kostant--Rosenberg map multiplicative. On $\PP^N$
the degree zero Hodge component of $\chern_{\HHom}(\sO(1)-1)$
vanishes by restriction to a point. To test its $H^1(\Omega^1)$
component restrict to a line. Pairing $\sO,\sO(1)$ with
$R\Gamma,R\Gamma(-\otm\sO(-1))$ gives
\eqn{\bigl(\chi(\PP^1,\sO(j-i))\bigr)_{0\le i,j\le1}
 =\begin{pmatrix}1&2\\0&1\end{pmatrix}.}
Thus the Hochschild images are independent on the line.
The component in $H^1(\Omega^1)$ on $\PP^N$ is therefore
a nonzero multiple of $c_1(\sO(1))$. Pull back to $X_0$,
where higher components act by zero on $\HHom_{-1}$.

Hard Lefschetz gives an isomorphism
$c_1(H_0):H^1(\sO)\ra H^2(\Omega^1)$. By Lemma~\ref{lem:line-tangent}
the projection of $\lambda_X$ to $H^1(\sO)$ is invertible. Thus
\eqn{\HHom_{-1}(X_0/\CC)=\operatorname{im}\lambda_X
 \oplus([H_0]-1)\operatorname{im}\lambda_X.}
Project both summands by $e_0$ and apply
Proposition~\ref{prop:line-correction} to get the assertion
for classes vanishing at level zero.

It remains to lift the closed class of $x\in K^{\wedge}_0(M)$.
Use the inclusion of $M$ into $U_A(X)$ to obtain compatible
classes $x_j\in K_0(X_j)_\QQ$. We show that $x_0$ lifts to
$K_0(X)_\QQ$ for any such system, independently of the projector.
Choose $a>0$ with $a\det(x_0)$ represented by a line bundle
$L_0$, using additive notation in $\Pic\otm\QQ$. Inductively
choose compatible $L_j$ representing $a\det(x_j)$. Put
$I_j=\mathfrak m^{j+1}/\mathfrak m^{j+2}$. In the exact sequence
\eqn{H^1(X_0,\sO)\otm_\CC I_j\lra\Pic(X_{j+1})
 \xra{r}\Pic(X_j)\xra{\partial} H^2(X_0,\sO)\otm_\CC I_j}
the obstruction $\partial L_j$ vanishes rationally and hence
integrally. For any lift $\widetilde L$ we have
\eqn{a\det(x_{j+1})-\widetilde L\in(\ker r)\otm\QQ.}
Since $\ker r$ is a quotient of an additive complex vector
space it is divisible. An actual bundle in $\ker r$ therefore
corrects the discrepancy.
Algebraize by \cite[088E]{sp}.

On the smooth surface the Chow Chern character gives
\eqn{x_0-\rank(x_0)[\sO_{X_0}]-([L_0]-1)/a
   =\sum_z c_z[\sO_z]\qquad(c_z\in\QQ),}
since the left hand side has zero rank and first Chern class.
The closed points $z$ lift to sections by smoothness and Henselianity,
and the sections are regular immersions. Project the resulting
lift by $e$. This proves the positive assertion of
Theorem~\ref{thm:intro-surface}.}

\cor{\label{cor:surface-source}
Suppose $M$ satisfies \eqref{eq:level-one}. Let
$u_i:U_A(S_i)\ra M$ be finitely many morphisms from smooth
projective families of geometrically connected surfaces over
$A$. Assume that
\eqn{\bigoplus_i\HHom_{-1}(S_{i,0}/\CC)\lra\pi_{-1}H_\CC(M_0)}
is surjective. Then an element of $K^{\wedge}_0(M)$ algebraizes
if and only if its closed class lifts to $\pi_0K_A(M)$.
No vanishing of $H^2(S_{i,0},\sO)$ is required.}

\pf{For each $S_i$ take a very ample $H_i$ and put
\eqn{b_{i,1}=u_i,\qquad b_{i,2}=u_i\circ
 \bigl(-\otm([H_i]-1)\bigr):U_A(S_i)\lra M.}
The calculation in
Theorem~\ref{thm:surface} gives the spanning condition of
Proposition~\ref{prop:line-correction}. Its proof applies to
different sources by choosing the line bundles on the respective
$S_i$ and adding their images at each step. Subtract a lift
of the closed class and apply the proposition.}

\subsection{Lower bounds from differential forms}

Fix a projective embedding of $X$ and use $T$ as in
Corollary~\ref{cor:dg-scheme}. Let $e$ be a rational idempotent
kernel on $X$, possibly the identity. For
$v\in e_jK_0(X_j)_\QQ$ put
\eqn{\beta_j(v)=\min\{b_T(E_0): E\in\Perf(X_j),\
 e_j[E]=a v\text{ for some }a\in\ZZ\setminus\{0\}\}.}
This minimum exists by clearing denominators and using shifts.
The transpose $e^t$ interchanges the factors in the kernel.
Write $V_p=H^0(X_0,\Omega^p)$. Consider
\eq{\label{eq:form-test}
 V_p\hra\HHom_p(X_0/\CC)
 \xra{\HHom_p(e_0^t)}\HHom_p(X_0/\CC)\lra V_p,
}
using the inclusion and projection in the
Hochschild--Kostant--Rosenberg decomposition.

\thm{\label{thm:large-towers}
Suppose $\dim A>0$ and \eqref{eq:form-test} is nonzero for
some $p\ge2$. Given any function $g:\NN\ra\NN$, there is a
$\QQ$-subspace
\eqn{W\subset\lim_j e_jK_0(X_j)_\QQ,\qquad \dim_\QQ W=|\CC|,}
such that every $0\ne v\in W$ satisfies
\eq{\label{eq:arbitrary-growth}
 v_0=0,\qquad \beta_j(v_j)>g(j)\quad(j\ge p).
}
At every finite level the elements of $W$ are restrictions
of projections of rational combinations of classes of sections
over $A$. The image of $W$ in the cokernel of
\eqn{eK_0(X)_\QQ\lra\lim_j e_jK_0(X_j)_\QQ}
has dimension $|\CC|$, and the cokernel itself has this dimension.}

We use the construction by differences of points in
\cite[Appendix~B, Proposition~B.5 and Lemma~B.7]{bek14deformation}.
For the constant family over $\CC[[t]]$ the graph pairing
in \cite[Lemma~2 and proof of Theorem~1]{hex26forms}
evaluates a $p$-form on sections and separates the
coefficient differentials at different orders. This
already gives the dimension assertion for $e=1$ in that
case. Indeed constant pullback splits closed restriction,
and the relative groups are uniquely divisible by
\cite[Theorem~1.4]{cmm21henselian} on affines and Zariski
descent. Thus rationalizing the inverse limit of these
$K_0$-groups gives the limit of their rationalizations.
We replace the absolute Chern character of the constant family
by the action of kernels on relative Hochschild homology along
an arc. The transpose in \eqref{eq:form-test} lets us retain
the prescribed summand. To bound the size at a single finite order we count
the parameters of the matrices in \eqref{eq:dg-matrices}.

Choose a local $\CC$-algebra map and an element $u$ such that
\eqn{A\lra D=\CC[[s]],\qquad
 u\in\mathfrak m,\quad u\mpt s^d,\quad
 \mathfrak mD=(s^d),\quad d\ge1.}
Indeed, pass to a one-dimensional
complete local domain quotient and normalize. The normalization
is finite by excellence, local by completeness and a discrete
valuation ring with residue field $\CC$. Choose $u$ of least
positive valuation and absorb the unit into the uniformizer
by taking a $d$-th root. Thus for $N\le d(j+1)-1$ there is
a map $A_j\ra D_N=D/(s^{N+1})$.

Choose $\omega_0\in V_p$ with nonzero image $\eta_0$ in
\eqref{eq:form-test}. Lift $\omega_0$ to a relative form on
$X_D$. Here one can spread the smooth projective family over
a finite type integral $\CC$-subalgebra of $D$. Hodge numbers
are locally constant there by semicontinuity and the equality
\eqn{\sum_{a+b=p}h^{a,b}(X_t)=b_p(X_t)}
on complex fibers, whose right side is locally constant by
smooth proper base change. Hence
formation of the spaces of forms commutes with base change
by cohomology and base change. Choose a closed point $z$ of
$X_0$ and relative \'etale coordinates $x_1,\ldots,x_r$ on
$X/A$ centered at $z$ such that the coefficient of
$dx_1\wedge\cdots\wedge dx_p$ in $\eta_0$ at $z$ is nonzero.

After passage to the arc, descend the embedded family, the
kernel, the lifted form, the point and the chart to
$B=k[[s]]$ for a countable algebraically closed subfield
$k\subset\CC$. Indeed the data involve finitely many power
series and hence countably many coefficients. For the kernel
use a finite rational expression in vector bundles and
descend their transition matrices. We need no idempotence
assertion over $B$. The map $B\ra D$ is
faithfully flat. Write $Z/B$ for the resulting family and
$\omega$ for the descended form. For $k\subset L\subset\CC$
put $D_N(L)=L[s]/(s^{N+1})$.

For $F\in\Perf(Z_{D_N(L)})$ use the $B$-linear functor
\eqn{\Perf(Z)\lra\Perf(D_N(L)),\qquad
 Q\mpt R\Gamma(Z_{D_N(L)},F\otm Q_{D_N(L)}).}
Apply relative Hochschild homology to $\omega\in\HHom_p(Z/B)$
and compose with
\eqn{\HHom_p(D_N(L)/B)\lra\Omega^p_{D_N(L)/B}
       = D_N(L)\otm_L\Omega^p_{L/k}.}
Denote the resulting value by $\tau_N([F])$. It is additive
by the action of kernels as in \S\ref{sec:rigid}, so extends
to rational classes. It commutes with reduction and extension
of $L$ by perfect base change. We use derived Hochschild
homology even for the nonflat $B$-algebra $D_N(L)$. The arrow
is the comparison to ordinary Hochschild chains followed by
\eqn{a_0\otm\cdots\otm a_p\mpt
       a_0\,da_1\wedge\cdots\wedge da_p/p!.}
One obtains the comparison by augmenting a simplicial
polynomial resolution. On the smooth source the normalized
maps in all degrees give the Hochschild--Kostant--Rosenberg
isomorphism by the affine formula and Zariski descent.
The displayed description of the differentials follows from
$D_N(L)=(B/(s^{N+1}))\otm_k L$.

For a section $y$ over $D_N$, the functor for the structure
sheaf of $y$ is pullback. For the projected class we have
\eq{\label{eq:pullform}
 \tau_N(e_{D_N}[y])=y^*\eta,\qquad
 \eta=\operatorname{pr}_{H^0(\Omega^p)}
             \bigl(\HHom_p(e^t_B)\omega\bigr).
}
Indeed let $p_i$ be the two projections of the fiber square
and $P$ a perfect representative of a term of $e$. With
derived pushforwards the projection formula gives
\aln{R\Gamma\bigl((p_2)_*(p_1^*F\otm P)\otm Q\bigr)
 &\simeq R\Gamma(p_1^*F\otm P\otm p_2^*Q)\\
 &\simeq R\Gamma\bigl(F\otm(p_1)_*(P\otm p_2^*Q)\bigr).}
Apply additivity to the kernel.
Only the indicated summand contributes to pullback. The section
factors through an affine open of $Z$ containing its closed
point, and all positive sheaf cohomology vanishes there.
The form $\eta$ reduces to $\eta_0$ after extension to $\CC$.

For $\theta\in\bigwedge^p_\CC\Omega^1_{\CC/k}$ let $r(\theta)$
be the dimension of the span in $\Omega^1_{\CC/k}$ of all
contractions of $\theta$ by $p-1$ linear functionals.
If $\theta$ belongs to $\bigwedge^p U$ then
$r(\theta)\le\dim U$. Projection onto a subspace cannot
increase $r$. A sum of $q$ nonzero scalar multiples of wedges
of disjoint sets of $p$ basis vectors has $r=pq$ if $p\ge2$.
Indeed contraction by the duals of any $p-1$ members isolates
the remaining member.

\lemm{\label{lem:parameter-count}
There is a constant $c$ independent of $N$ such that for every
$F\in\Perf(X_{D_N})$ and $0\le l\le N$,
\eqn{r\bigl([s^l]\tau_N(e_{D_N}[F])\bigr)
       \le c(N+1)b_T(F_0)^2.}
Here $[s^l]$ extracts the coefficient of $s^l$.}

\pf{Take the dg algebra of Corollary~\ref{cor:dg-scheme}
over $B$ for $Z$ and the given embedding. Use the finite
cell retraction over $B$ in the proof of
Theorem~\ref{thm:dg-approx}, with $q$ generators. A minimal
free model over $D_N$ and the strict action after precomposition
with the retraction have matrix entries, including those of
the differential, of the form
\eqn{\sum_{j=0}^N a_{\nu j}s^j,\qquad
 1\le\nu\le b,\qquad b\le(q+1)b_T(F_0)^2.}
Put $L=k(a_{\nu j}:1\le\nu\le b,\ 0\le j\le N)$. The equations
\eqref{eq:dg-matrices} hold over $D_N(L)$ by injectivity into
$D_N$. Restrict the action along the map to the cell algebra
in the homotopy category and apply the inverse equivalence of
Corollary~\ref{cor:dg-scheme}. Since both constructions commute
with derived base change, we obtain
\eqn{F_L\in\Perf(Z_{D_N(L)}),\qquad
 F_L\otm_{D_N(L)}D_N\simeq F.}
No coefficients of the isomorphism need be adjoined.

Put $U=\langle dL\rangle_\CC\subset\Omega^1_{\CC/k}$.
Since the kernel is defined over $B$, we have
\eqn{[s^l]\tau_N(e_{D_N}[F])\in\bigwedge^p U,\qquad
 \dim_\CC U\le\operatorname{trdeg}_k L\le(q+1)(N+1)b_T(F_0)^2.}
This gives the assertion with $c=q+1$.}

\pf{[Proof of Theorem~\ref{thm:large-towers}]
Increase $g$ to a nondecreasing function with $g(j)\ge j$.
For each $n\ge1$ choose $q_n$ with
\eqn{p q_n>c(dpn+1)g(pn+p-1)^2.}
Index the desired towers by a set $\Lambda$ of cardinality
$|\CC|$. From a transcendence basis of $\CC/k$ choose distinct
elements
\eqn{a_{\lambda n i l},\qquad \lambda\in\Lambda,\quad n\ge1,
 \quad 1\le i\le q_n,\quad 1\le l\le p.}
For each triple $(\lambda,n,i)$ take the section $y_{\lambda n i}$
over $A$ through $z$ with coordinates
\eqn{x_l=a_{\lambda n i l}u^n\ (1\le l\le p),\qquad
              x_l=0\ (l>p).}
Use the \'etale chart and Henselianity. Write $y_*$ for the
section with all coordinates zero. Since the two sections agree
modulo $\mathfrak m^n$, the expression
\eqn{v^\lambda=\sum_{n\ge1}\sum_{i=1}^{q_n}
          e\bigl([y_{\lambda n i}]-[y_*]\bigr)}
is a finite sum at every level and defines a compatible system
with zero closed class.

Let $v$ be a finite rational linear combination with a nonzero
coefficient at $\lambda$. For $j\ge p$ take $n=\lfloor j/p\rfloor$
and $N=dpn$. Restrict to $D_N$, which is a quotient of $D$
receiving a map from $A_j$. In the coefficient of $s^N$ of
$\tau_N(v_j|_{D_N})$, project the differentials to the span
of the $da_{\lambda n i l}$ for these fixed $\lambda,n$,
using the chosen transcendence basis. Over $B$,
\eqn{d(a s^{dn'})=s^{dn'}da,\qquad
 y_{\lambda n'i}^*(dx_1\wedge\cdots\wedge dx_p)
 =s^{dpn'}\bigwedge_{l=1}^p da_{\lambda n'i l}.}
Thus terms with $n'>n$ vanish modulo $s^{N+1}$. All other
blocks of parameters are killed by the projection. By
\eqref{eq:pullform} the result is a nonzero scalar multiple of
\eqn{\sum_{i=1}^{q_n}da_{\lambda n i1}\wedge\cdots
                          \wedge da_{\lambda n ip}.}
The scalar is the coefficient at $\lambda$ times the chosen
coefficient of $\eta_0$ at $z$. Therefore for any $E$ with
$e_j[E]=a v_j$, $a\ne0$, Lemma~\ref{lem:parameter-count}
applied to its restriction gives
\eqn{c(N+1)g(j)^2\le c(N+1)g(pn+p-1)^2
 <p q_n\le c(N+1)b_T(E_0)^2.}
This proves \eqref{eq:arbitrary-growth} and independence.

An algebraizable system has bounded $\beta_j$ by restriction
of a single representative after clearing denominators. Thus
the span injects into the cokernel. For the upper bound,
$A$ is a quotient of a power series ring in finitely many
variables over $\CC$. Each $K_0(X_j)$ has cardinality at most
$|\CC|$, since vector bundles have finite presentations on
a finite affine cover. The same bound holds for a countable
product.

For a surface take $p=2$. The two extreme Hochschild groups
are $H^0(\Omega^2)$ and $H^2(\sO)$. They are in perfect duality
under the evaluation induced by $R\Gamma(-\otm-)$, since
$U_\CC(X_0)$ is self-dual under this evaluation and Hochschild
homology preserves duals. By the projection formula,
\eqn{\langle\HHom_2(e_0^t)\omega,v\rangle
 =\langle\omega,\HHom_{-2}(e_0)v\rangle
 \quad(\omega\in H^0(\Omega^2),\ v\in H^2(\sO)).}
Hence \eqref{eq:form-test} is nonzero exactly when $e_0$ acts
nontrivially on $H^2(\sO)$. This completes the proof of
Theorem~\ref{thm:intro-surface}.}

\eg{Let $X=E\times_A F$ for two elliptic schemes over $A$
with $\dim A>0$. Put $\sigma=(-1_E,1_F)$. On
$H^2(X_0,\sO)=H^1(E_0,\sO)\otm H^1(F_0,\sO)$ the involution
acts by $-1$. Thus every prescribed class on the summand
$(1+\sigma)/2$ algebraizes, although this summand retains
$H^1(F_0,\sO)$ in Hochschild degree $-1$. On $(1-\sigma)/2$
the cokernel has dimension $|\CC|$ and
\eqref{eq:arbitrary-growth} holds.}

\rk{On the powers of the quintic, a nonzero two-form pulled
back from one factor gives Theorem~\ref{thm:large-towers} for
the identity kernel. For the primitive determinant the
Hochschild realization of the transpose is concentrated in
degree zero by duality. Thus \eqref{eq:form-test} vanishes
for this projector. By \eqref{eq:milnor} the problem on the
determinant summand is entirely the lifting of its closed class.}

\subsection{The two images at finite order}\label{sec:jets}

In this subsection let $R$ be a complete noetherian local ring
with maximal ideal $\mathfrak n$ and residue field $k$.
Let $X/R$ be a smooth projective surface with geometrically
connected fibers. Put $X(n)=X\times_R R/\mathfrak n^n$ for
$n\ge1$. We use integral $K$-groups.

\prop{[Finite order on surfaces]\label{thm:jetdet}
For every $n\ge1$ the determinant induces an isomorphism
\eqn{\coker\bigl(K_0(X)\ra K_0(X(n))\bigr)
 \xra{\sim}\coker\bigl(\Pic(X)\ra\Pic(X(n))\bigr).}
In particular
\eqn{\im\bigl(K_0(X)\ra K_0(X(n))\bigr)
 =\im\bigl(\pi_0\lim_m K(X(m))\ra K_0(X(n))\bigr).}}

\pf{The determinant is surjective. Suppose $z\in K_0(X(n))$
has determinant coming from $X$. Fix a very ample bundle $H$
on $X$. By the resolution property write $z=[E']-[F]$.
Adding the kernel of a surjection
$(H^{-N})^{\oplus l}\twoheadrightarrow F$ to both terms gives
\eqn{z=[E]-l[H^{-N}],\qquad \det E\in\im(\Pic(X)\ra\Pic(X(n))).}
It suffices to lift the class of $G=E\otm H^t$ for $t$
large. We may suppose $h=\rank G\ge2$.

First suppose $k$ is infinite. Choose $t$ such that
$G\otm H^{-1}$ is generated by finitely many sections.
Multiply them by projective coordinates. On the closed
fiber the resulting space of sections generates all first
jets at every geometric point. Indeed the coordinates
generate first jets of $H$, and one can choose a local
basis among the generators of $G\otm H^{-1}$.
Choose $h-1$ general linear combinations on the closed fiber
and lift their coefficients to $R/\mathfrak n^n$. Write
\eqn{f:\sO^{h-1}\lra G,\qquad Z=V(I_{h-1}(f)),}
where $I_{h-1}$ is the ideal of maximal minors. For the rank
$a$ stratum $\Sigma_a$ of $h\times(h-1)$ matrices,
\eqn{\operatorname{codim}\Sigma_a=(h-a)(h-1-a)
 =\begin{cases}2&a=h-2,\\
 \text{at least }6&a\le h-3.
 \end{cases}}
At a geometric point $x$ with $f_x\in\Sigma_{h-2}$, failure
of transversality imposes one further equation on the first jet,
\eqn{\det\bigl(T_xX(1)\xra{df_x}
 N_{\Sigma_{h-2},f_x}\bigr)=0.}
Both spaces have dimension two. The bad incidence thus has
codimension at least three before projection from the surface.
On a nonempty open of choices over $k$, the rank is at least
$h-2$ and the rank $h-2$ locus is finite and smooth over $k$.

Near $Z$ elementary operations give
$f=\id_{h-2}\oplus(a,b)^t$. The map $(a,b)$ to the relative
affine plane is \'etale there by the Jacobian criterion.
Thus $a,b$ form a regular sequence, and $Z$ is finite \'etale
by properness. Taking the exterior product with the columns
of $f$ and using the Koszul sequence gives
\eqn{0\lra\sO^{h-1}\xra{f}G\lra\det G\otm\mathcal I_Z\lra0.}
Consequently
\eqn{[G]=(h-1)[\sO]+[\det G]-[\sO_Z],}
since line bundles on $Z$ are trivial. Lift $Z$ to a finite
\'etale $R$-scheme $\widetilde Z$ and lift its map to $X$
by smoothness and completeness. Factor this lift as
\eqn{\widetilde Z\xra{\Gamma}\widetilde Z\times_R X
 \xra{p}X,\qquad
 (p_*\Gamma_*\sO_{\widetilde Z})|_{X(n)}\simeq\sO_Z.}
Indeed $\Gamma$ is a regular section of a smooth morphism
and $p$ is finite \'etale. Both pushforwards preserve perfect
complexes and commute here with base change. Since $\det G$
lifts, this gives a lift of $[G]$.

For finite $k$ the same open has points over every sufficiently
large finite extension, by taking a principal open and counting
zeros of a polynomial. Use two such extensions of coprime
degrees and their finite \'etale local lifts over $R$.
Write $p_i$ for the projections and choose lifts $y_i$ of
$p_{i,n}^*z$ by the preceding construction. For integers $c_i$
with $\sum_i c_i\deg p_i=1$, finite flat base change gives
\eqn{\left.\sum_i c_i p_{i*}y_i\right|_{X(n)}
 =\sum_i c_i p_{i,n*}p_{i,n}^*z=z.}
This proves injectivity. For a compatible system $(x_n)$
choose successive identifications
\eqn{\det(x_{n+1})|_{X(n)}\xra{\sim}\det(x_n).}
By Grothendieck existence \cite[088E]{sp} the resulting
line bundle comes from $X$.}

\rks{For a complete discrete valuation ring the determinant
criterion in Proposition~\ref{thm:jetdet} also follows from
L\"uders \cite[Theorem~1.2]{lueders19zero}. We give the
deduction to specify the role of the base. Write $\mathcal K_i$
for the Zariski sheaf of $K$-groups. In degree two the improved
Milnor sheaf agrees with $\mathcal K_2$ on local rings, including
those with finite residue field
\cite[Propositions~4.2.8(3) and~4.3.3]{kerz08milnor}.
Taking $d=2$ and $j=0$ in the cited theorem of L\"uders gives
the bottom surjection in
\eqn{\xymatrix{
 F^2K_0(X)\ar[r]\ar@{->>}[d]&F^2K_0(X(n))\ar[d]^{\sim}\\
 H^2(X,\mathcal K_2)\ar@{->>}[r]&H^2(X(n),\mathcal K_2).
}}
Here $F$ is the descent filtration for nonconnective $K$-theory.
Indeed for $Y=X,X(n)$ the Brown--Gersten spectral sequence
\cite[V.10.11--12]{weibel13kbook} is
\eqn{E_2^{a,b}=H^a(Y,\mathcal K_{-b})\Longrightarrow
                              K_{-a-b}(Y).}
No differential leaves $(2,-2)$ since $\dim Y\le3$.
The only possible incoming differential is $d_2^{0,-1}$,
which vanishes since global units lift to $K_1(Y)$.
The first two edge maps are rank and, in rank zero,
determinant, the latter given by determinants of transition
matrices. Thus
\eqn{\operatorname{gr}^2 K_0(Y)=H^2(Y,\mathcal K_2),\qquad
 F^2K_0(Y)=\ker(\rank,\det),\qquad F^3K_0(X(n))=0,}
the last equality by dimension. Subtracting the rank and
the reduced class of a lift of the determinant reduces the
assertion to the top surjection. This argument uses no
identification of the cohomology groups with Chow groups.}

\cor{\label{cor:dense-surface}
Return to $A$ as in \S\ref{sec:prescribed} and assume
$\dim A>0$. For every rational idempotent kernel $e$ on
a smooth projective surface $X/A$ as above, the image of
$eK_0(X)_\QQ$ is dense in $\lim_j e_jK_0(X_j)_\QQ$
for the inverse limit topology of discrete groups.
Its codimension is zero if $e_0H^2(X_0,\sO)=0$ and $|\CC|$
otherwise. In the latter case, over each prescribed finite
restriction in the image there are $|\CC|$ distinct classes
modulo the algebraic image. The same assertions hold for
$K^\wedge_0(eU_A(X))$ with the topology defined by the
finite restrictions.}

\pf{Let $x=(x_j)$ be in the inverse limit. By the determinant
construction in the proof of Theorem~\ref{thm:surface} there
are $a>0$ and $L\in\Pic(X)$ with
\eqn{[L|_{X_j}]=a\det(x_j)\quad\text{in }\Pic(X_j)_\QQ
 \quad(j\ge0).}
For fixed $j$, Proposition~\ref{thm:jetdet} tensored with $\QQ$
gives $y\in K_0(X)_\QQ$ with
\eqn{y|_{X_j}=x_j,\qquad (ey)|_{X_j}=e_jx_j=x_j.}
This gives density for both groups.

The dimension assertion follows from Theorem~\ref{thm:intro-surface}
and the Milnor surjection. For the upper bound each group in
the Milnor sequence has cardinality at most $|\CC|$ by finite
presentation and countability of the tower. Subtracting $ey$
gives a representative with zero restriction at level $j$.
Translate by a fixed lift to obtain the last assertion.}

\subsection{Traces and higher groups of the formal limit}\label{sec:higher}
Keep the notation of \S\ref{sec:prescribed}. For $M\in\cG_A$ put
\eq{\label{eq:higher-maps}
 \rho_i:\pi_i K_A(M)\lra\pi_i K^\wedge(M),\qquad
 \bar\rho_i:\pi_i K_A(M)\lra\lim_j\pi_i K_{A_j}(M_j).
}
The second map is the composite of the first with the Milnor
surjection. We shall determine how surjectivity for the quintic
determinant depends on $i$.

\prop{\label{prop:degree-one}
Suppose $H_\CC(M_0)$ is connective and the images of
$\pi_0 K_A(M)$ span $\pi_0 H_\CC(M_0)$ over $\CC$. A class in
$\pi_1 K^\wedge(M)$ algebraizes if and only if its closed class
comes from $\pi_1 K_A(M)$.}

\pf{First take the unit. For $j\ge1$ put
$I=\mathfrak m^j/\mathfrak m^{j+1}$. Consider the exact sequence
\eqn{K_2(A_j)_\QQ\lra K_2(A_{j-1})_\QQ
 \lra\pi_1 K(A_j,A_{j-1})_\QQ\xra{\iota} K_1(A_j)_\QQ.}
Identify the source of $\iota$ with $I$ by \eqref{eq:bottom}.
For the split
pair $(\QQ[\epsilon]/\epsilon^2,\QQ)$ the relative group maps
isomorphically onto $1+\QQ\epsilon$ by the splitting and the
description of $K_1$ of a local ring. Sending $\epsilon$ to
each $v\in I$ identifies $\iota$ with $v\mpt 1+cv$ for a
fixed nonzero $c\in\QQ$. Thus $\iota$ is injective and the
first arrow is surjective. The Milnor sequence gives
\eqn{\pi_1 K^\wedge(\unitobj_A)
 \simeq\lim_j (A_j^\times\otm_\ZZ\QQ)
 \simeq(\CC^\times\otm_\ZZ\QQ)\oplus\mathfrak m}
by the coefficient field, the logarithm and completeness.
The same logarithm decomposition for $A$ identifies the map
$K_1(A)_\QQ\ra\pi_1 K^\wedge(\unitobj_A)$ with the identity
on this direct sum.

Choose finitely many maps $u_i:\unitobj_A\ra M$ realizing the
spanning condition. For the map
\eqn{(u_i)[-1]:\unitobj_A^{\oplus h}[-1]\ra M[-1]}
the condition \eqref{eq:cover} follows from connectivity
and the surjection $\CC^h\ra\pi_0 H_\CC(M_0)$. Apply
Proposition~\ref{thm:formal-cover} using
$K^\wedge_0(M[-1])=\pi_1K^\wedge(M)$.}

Let $B\ra D$ be a map of noetherian $\QQ$-algebras of finite
dimension and $N\in\cG_B$. For a map
$x:\unitobj_D[i]\ra N_D$ apply $D_D$ of \S\ref{sec:rigid}
and extend scalars along $\HHom(B/\QQ)\ra B$. Evaluating on
the suspended unit gives
\eq{\label{eq:base-trace}
 h_{D/B}(x)\in
 \pi_i\bigl(H_B(N)\otm_B\HHom(D/B)\bigr).
}
Indeed \eqref{eq:base} identifies the target module after
scalar extension, using
$\HHom(D/\QQ)\otm_{\HHom(B/\QQ)} B\simeq\HHom(D/B)$.
This construction commutes with tensor products and pairings
defined over $B$. For a commutative square of rings as on
the left we have the commutative square on the right
\eqn{\xymatrix@C=14pt@R=14pt{
 B\ar[r]\ar[d]&D\ar[d]\\
 B'\ar[r]&D'
 }\qquad
 \xymatrix@C=20pt@R=14pt{
 \pi_iK_D(N_D)\ar[r]^-{h_{D/B}}\ar[d]&
 \pi_i(H_B(N)\otm_B\HHom(D/B))\ar[d]\\
 \pi_iK_{D'}(N_{D'})\ar[r]^-{h_{D'/B'}}&
 \pi_i(H_{B'}(N_{B'})\otm_{B'}\HHom(D'/B')).
 }}
This follows from associativity of scalar extension and
naturality of the Hochschild augmentations.
The composite
\eqn{\pi_i K_D(N_D)\xra{h_{D/B}}
 \pi_i(H_B(N)\otm_B\HHom(D/B))
 \lra\pi_i H_D(N_D)}
induced by the augmentation is $H_D$ on maps. For the unit,
$h_{D/B}$ is the relative Dennis trace. Indeed before scalar
extension, spectral Yoneda identifies a transformation
\eqn{\Map_{\cG_D}(\unitobj_D,-)\lra D_D(-)}
with its value on $\id_{\unitobj_D}$. Both realization and
the character of Lemma~\ref{lem:relHC} with the circle action
forgotten give $1\in\pi_0\HHom(D/\QQ)$. The same argument
applies to perfect kernels. Thus the normalized projection
to differentials takes products of units to wedges of logarithmic
differentials by Example~\ref{eg:unbounded-nil}. For nonflat $D$
we use the comparison to ordinary chains of \S\ref{sec:prescribed}.

Suppose $\dim A>0$. As in \S\ref{sec:prescribed}, take an arc
$A\ra D=\CC[[s]]$ with $\mathfrak mD=(s^d)$ and $u\in\mathfrak m$
mapping to $s^d$, $d\ge1$. Write $D_N=D/(s^{N+1})$.
For $\alpha=(\alpha_j)\in\lim_j\pi_a K_{A_j}(M_j)$,
apply $H_{D_N}$ to the pullbacks of $\alpha_N$. The resulting
classes determine a class
\eqn{v\in\pi_a H_D(M_D)\simeq\lim_N\pi_a H_{D_N}(M_{D_N}).}
Here the complex is perfect over the complete discrete valuation
ring. Its reductions have finite length homology in each degree,
so the Milnor term vanishes.

\thm{\label{thm:higher-large}
If $v$ is nonzero after inverting $s$, then for every $p\ge2$
\eqn{\dim_\QQ\operatorname{coker}\rho_{a+p}
 =\dim_\QQ\operatorname{coker}\bar\rho_{a+p}=|\CC|.}
Already systems vanishing on the closed fiber give this lower
bound. In particular for $M=eU_A(X)$ with $X$ smooth projective
and $a=0$, it suffices that $\alpha_0$ have nonzero Hochschild
class.}

\pf{We adapt the coefficient estimate of Bloch, Esnault and
Kerz \cite[Appendix~B, Lemmas~B.2 and~B.3]{bek14deformation}.
For a fixed algebraic form we bound the dimension of the
space of differentials needed for its coefficients through
order $N$. This gives a linear bound for the contraction
rank in every degree $p\ge2$. We apply the estimate to the
trace of a class of degree $a+p$ along the chosen arc.

Write $M_D=N_D$ for an object $N$ over $B=k[[s]]$,
$k\subset\CC$ a countable algebraically closed subfield.
Indeed $D$ is the filtered union of these rings. Smooth
projective schemes and their embeddings descend by finite
presentation. For generators $P,Q$ over some $B_0=k_0[[s]]$
we have
\eqn{\colim_{k\supset k_0}
 \Map_{\cG_{k[[s]]}}(P_{k[[s]]},Q_{k[[s]]})
  \xra{\sim}\Map_{\cG_D}(P_D,Q_D)}
by \eqref{eq:map} and continuity of $K$-theory. Indeed perfect complexes
and their finite diagrams on a product descend by a finite
affine cover, and $K$-theory preserves filtered colimits.
Exactness and retracts give the assertion on maps for all
descended objects. Thus finite cofibers descend, as do
idempotents and the equations for them in the homotopy
category. This proves the claim.

Choose $\ell:H_B(N)\ra B[a]$ nonzero on $v$ after extension
to $D$. Indeed over the fraction field the dual separates
vectors after scalar extension, and one can clear denominators
by perfectness. For $E=D,D_N$ use \eqref{eq:base-trace},
then $\ell$ and the normalized projection to define, for $p\ge0$,
\eqn{\lambda_{E,p}:\pi_{a+p} K_E(N_E)\lra
 \HHom_p(E/B)\lra\Omega^p_{E/B}.}
In degree $a$ this assigns to the pullbacks of $\alpha_N$
the reductions of $c(s)=\ell(v)\ne0$. Write $e$ for its
valuation and $c_e$ for its leading coefficient. By linearity
over $\HHom(E/B)$ of the realized morphism, for $y$ in
degree $a$ and units $z_i$ of $E$ we have
\eqn{\lambda_{E,p}(y\cdot[z_1]\cdots[z_p])
 =\lambda_{E,0}(y)\,d\log z_1\wedge\cdots\wedge d\log z_p.}

For an algebraic class the compatible values at the finite
levels come from an element of $\Omega^p_{D/B}$. Apply
coefficientwise differentiation, the $B$-derivation
\eqn{\sum b_i s^i\mpt\sum (db_i)s^i\in
       \Omega^1_{\CC/k}[[s]].}
Modulo $s^{N+1}$ this gives the identification of differentials
over $D_N$ used in \S\ref{sec:prescribed}. Write a form over $D$ as
\eqn{\theta=\sum_{\nu=1}^h b_{\nu0}\,db_{\nu1}\wedge\cdots\wedge db_{\nu p}.}
After coefficientwise differentiation the coefficient of $s^N$
belongs to $\bigwedge^p U_N$, where
\eqn{U_N=\big\langle d([s^l]b_{\nu j}):1\le\nu\le h,\
          1\le j\le p,\ 0\le l\le N\big\rangle_\CC.}
Thus the contraction rank of \S\ref{sec:prescribed} satisfies
$r([s^N]\theta)\le\dim U_N\le hp(N+1)$.

Index disjoint elements $b_{\lambda nij}$ of a transcendence
basis of $\CC/k$ by $\lambda$ in a set of cardinality $|\CC|$,
$n\ge1$, $1\le i\le n^2$, $1\le j\le p$. At level $m$ take
\eqn{z_{\lambda,m}=\alpha_m\cdot
 \sum_{n=1}^m\sum_{i=1}^{n^2}
 \prod_{j=1}^p[1+b_{\lambda nij}u^n].}
These are compatible since the new factors restrict to the
identity unit, hence to zero in $K_1$. In a nonzero finite
linear combination choose $\lambda$ with coefficient $q\ne0$.
At $N=dpn+e$ project the coefficient of $s^N$ in the trace
onto the exterior power of the span of the $db_{\lambda nij}$
with this $\lambda,n$. The logarithmic differential formula
gives precisely
\eqn{q c_e\sum_{i=1}^{n^2}
 db_{\lambda ni1}\wedge\cdots\wedge db_{\lambda nip}.}
Indeed each factor contributes
$s^{dn}db_{\lambda nij}/(1+b_{\lambda nij}s^{dn})$
and the other blocks project to zero. The projected form has
contraction rank $pn^2$ since $p\ge2$. An algebraization would give
\eqn{pn^2\le hp(dpn+e+1)\qquad(n\ge1)}
with $h$ fixed, a contradiction. The Milnor surjection gives the same lower
bound for the spectral limit. All groups involved have
cardinality at most $|\CC|$. This follows on the generators
from finite presentations over rings of cardinality at most
$|\CC|$, then by finite constructions and the Milnor sequence
for countable towers.

Finally for $eU_A(X)$, $H_D(M_D)$ has free homology by the
Hodge decomposition of Hochschild homology and cohomology
and base change along the arc as in \S\ref{sec:prescribed}.
Its summands are free as well. Thus a nonzero closed value
is nonzero generically.}

\subsection{Pairings on curves and unit summands}
Let $L=eU_\CC(X)$ be a summand for $X/\CC$ smooth projective.
Suppose $H_\CC(L)$ is concentrated in degree zero and put
$V=\pi_0 H_\CC(L)$. For a smooth projective connected complex
curve $C$ write $E_C=\CC(C)$. A class
$y\in\pi_1 K_{E_C}(L_{E_C})$ gives a rational differential
\eqn{\omega_y=h_{E_C/\CC}(y)\in V\otm_\CC\Omega^1_{E_C/\CC}.}
Say that a collection of these differentials spans $V$ if
the values on tangent vectors at points of regularity span
$V$ over $\CC$. Use the same conventions for $L^\vee$ and
$V^\vee$.

\lemm{\label{lem:curve-residue}
Suppose that differentials coming from $L$ span $V$ and
those coming from $L^\vee$ span $V^\vee$. The curves and
classes may vary. Then $L$ contains a direct summand
$\unitobj_\CC^{\oplus h}$ with $h=\dim V$.}

\pf{For each $z\in C$ the localization boundary
$K_1(X_{E_C})\ra K_0(X)$ is defined by regularity and
d\'evissage. It commutes with $e$ by compatibility of
pullback, tensoring with a perfect kernel and proper
pushforward with supports. Let $w$ be a uniformizer at $z$
and use the sign $\partial_z[w]=1$. In the exact sequence
\eqn{\pi_1 K_{\sO_{C,z}}(L_{\sO_{C,z}})\lra
 \pi_1 K_{E_C}(L_{E_C})\xra{\partial_z}\pi_0 K_\CC(L)}
obtained by projection to the summand, the class
$y-(\partial_z y)[w]$ lies in the image of the first map.
Its trace is regular by \eqref{eq:base-trace}. Consequently
\eqn{\omega_y-H_\CC(\partial_z y)\frac{dw}{w}
 \in V\otm_\CC\Omega^1_{\sO_{C,z}/\CC},\qquad
 \operatorname{Res}_z\omega_y=H_\CC(\partial_z y).}
This also applies to the dual summand.

Suppose $h>0$. If all these boundary images vanish for both
collections, all the forms are holomorphic. Take classes
$y,y'$ on curves $C,C'$ for the two collections such that
some tangent values pair nontrivially. On the function field
of $C\times C'$ pull the classes back by the two projections
and pair them. We obtain a class in $K_2(\CC(C\times C'))_\QQ$
whose trace in differentials is
\eqn{\gamma=
  \langle\operatorname{pr}_1^*\omega_y\wedge
            \operatorname{pr}_2^*\omega_{y'}\rangle}
by the tensor compatibility of \eqref{eq:base-trace}. Thus
$\gamma$ is a nonzero holomorphic two-form. By Matsumoto's
theorem for fields and Example~\ref{eg:unbounded-nil}, on a
dense open $U$ we have
\eqn{\gamma|_U=\sum_i q_i\,d\log f_i\wedge d\log g_i,\qquad
 q_i\in\QQ,\quad f_i,g_i\in\sO(U)^\times.}
Since $d\log f_i$ and $d\log g_i$ have periods in $2\pi i\ZZ$,
we have $[\gamma|_U]\in(2\pi i)^2 H^2(U,\QQ)\subset H^2(U,\RR)$.
Put $S=C\times C'$. Removing finitely many boundary points
does not change $H^2(S,\CC)$, and we may thereby make the
boundary curves smooth and disjoint. The Gysin sequence gives
\eqn{[\gamma]-\overline{[\gamma]}
 \in\ker\bigl(H^2(S,\CC)\ra H^2(U,\CC)\bigr)
 =\sum_{D\subset S\setminus U}\CC[D]\subset H^{1,1}(S),}
where $D$ runs over the irreducible boundary curves.
Since $[\gamma]$ has type $(2,0)$, Hodge decomposition gives
$[\gamma]=0$, contradicting injectivity for holomorphic two-forms.

Interchanging the two objects if necessary, take a boundary
$b:\unitobj_\CC\ra L$ with nonzero realization. Choose $y'$ in
the dual collection whose differential pairs nontrivially
with this realization. Pairing $b$ with $y'$ gives a rational
$K_1$-class of $E_{C'}$ with nonzero logarithmic differential.
After clearing denominators this is a nonconstant rational
function, so it has nonzero valuation at some point $z'$.
Put $a=\partial_{z'}y'$. By the projection formula
\eqn{c=\operatorname{ord}_{z'}\langle b,y'\rangle
 =\langle b,a\rangle\in\QQ^\times,\qquad
 \unitobj_\CC\xra{b}L\xra{c^{-1}a^\vee}\unitobj_\CC}
with composite the identity. Project the two collections
to the complementary summand and its dual. Their tangent
values still span since the new projections are defined over
$\CC$. Induction proves the lemma.}

Let $F$ be a field admitting an embedding into $\CC$,
$X/F$ smooth projective and $L=eU_F(X)$ with $H_F(L)$
concentrated in degree zero. Put $V=\pi_0 H_F(L)$. For a
field extension $E/F$ consider
\eq{\label{eq:span-field}
 h_{E/F}:\pi_1 K_E(L_E)\lra V\otm_F\Omega^1_{E/F}.}
We call the span of all contractions of its image with
$E$-linear functionals on $\Omega^1_{E/F}$ the subspace
$W_E(L)\subset V\otm_F E$.

\cor{\label{cor:spread-curve}
If $W_E(L)=V\otm_F E$ and
$W_E(L^\vee)=V^\vee\otm_F E$, then
$L_{\ol F}$ contains $\unitobj_{\ol F}^{\oplus\dim V}$ as
a summand. If a map $L\ra L^\vee$ induces an isomorphism on
Hochschild homology, the first condition suffices.}

\pf{For the last assertion use naturality under the given map.
Choose finitely many classes witnessing the two conditions,
descend them to a finitely generated extension of $F$ inside
$E$, and spread them over a smooth integral affine $F$-variety
by continuity. Write $S$ for this variety and $\omega_i$,
$\omega'_j$ for the two collections of one-forms. The maps
\eqn{\bigoplus_i T_{S/F}\xra{\sum_i\omega_i}V\otm_F\sO_S,\qquad
 \bigoplus_j T_{S/F}\xra{\sum_j\omega'_j}V^\vee\otm_F\sO_S}
are surjective at the generic point. Indeed their matrices
have full rank even after extending to $E$ and mapping
differentials to $\Omega^1_{E/F}$. Both maps are therefore
surjective on a nonempty open.
Take a complex point $s$ of this open after extending $F$ to
$\CC$, and finitely many nonzero tangent vectors giving spanning
values. In \'etale coordinates $p$ near $s$ form the cartesian square
\eqn{\xymatrix{
 C_v\ar[r]\ar[d]& S_\CC\ar[d]^p\\
 p(s)+\CC\,dp_s(v)\ar[r]&\mathbb A^n_\CC
}}
for each such $v$, shrinking $S_\CC$ about $s$. Restrict the
classes to the components through $s$ and apply
Lemma~\ref{lem:curve-residue} to their smooth projective
completions. Put $h=\dim V$. The resulting maps
\eqn{\unitobj_\CC^{\oplus h}\xra{i}L_\CC
 \xra{p}\unitobj_\CC^{\oplus h},\qquad pi=\id}
and their composite relation descend to a smooth integral
algebra of finite type over $\ol F$ after shrinking. Specialize
at an $\ol F$-point.}

We next descend the unit summands to the local ring.

\lemm{\label{lem:basis-descent}
Let $A$ be an excellent strictly Henselian regular local
$\QQ$-algebra with fraction field $E$, and $L\in\mathcal H_A$.
Suppose $H_A(L)$ is free of rank $h$ in degree zero. If
$L_{\ol E}$ contains $\unitobj_{\ol E}^{\oplus h}$ as a
summand, so does $L$.}

\pf{Take the columns and rows of the splitting over a finite
Galois extension $E'/E$. Their Hochschild images $v_i,w_i$
are dual bases. For $\sigma\in\Gal(E'/E)$ put
\eqn{a_{ji}(\sigma)=\langle w_j,\sigma v_i\rangle,\qquad
 \sigma v_i=\sum_j a_{ji}(\sigma)v_j.}
Each coefficient is the realization of a scalar in
$K_0(E')_\QQ=\QQ$. Thus $a(\sigma\tau)=a(\sigma)a(\tau)$
since the Galois action fixes all coefficients.
At a prolongation of a height one point extend the columns
and rows over the corresponding discrete valuation ring by
Lemma~\ref{lem:support-ideal}. For an inertia element $\sigma$,
the reductions of a column and of its translate agree. Pairing
with the rows and using invariance of $K_0$ of the valuation
ring under reduction gives
\eqn{a_{ji}(\sigma)=\langle\ol w_j,\ol v_i\rangle
 =\delta_{ji}\qquad(\sigma\text{ in inertia}),}
where bars denote reduction. As in Theorem~\ref{thm:generic}, purity and excellence
give a finite \'etale cover for the image representation.
It is trivial since $A$ is strictly Henselian.

The two bases are therefore invariant. Transfer each of the
maps divided by $[E':E]$. For each column and row $f$ we have
\eqn{\operatorname{res}_{E'/E}
 \left(\frac{\operatorname{Tr}_{E'/E}(f)}{[E':E]}\right)
  =\frac1{[E':E]}\sum_{\sigma\in\Gal(E'/E)}\sigma f.}
The average therefore preserves both realized bases. The resulting
maps over $E$ still have identity pairing matrix since scalar
extension on $\End_{\mathrm{h}\cG_E}(\unitobj_E)$ is injective.
Lift them over $A$ by Lemma~\ref{lem:support-ideal} and use
$K_0(A)=K_0(E)=\ZZ$ for their composites.}

Let $A=\CC[[t_1,\ldots,t_d]]$ with $d>0$, $X/A$ smooth
projective and $L=eU_A(X)$. Fix an equivalence
\eqn{x_0:\unitobj_\CC^{\oplus h}\xra{\ \sim\ }L_0,\qquad h>0 .}
Write $x_m$ for its unique lift in the homotopy category over
$A_m$ by Corollary~\ref{thm:lifting}. Use the dual basis for
$L^\vee$. Choose a countable algebraically closed subfield
$k\subset\CC$ such that $X,e$ descend to $B=k[[t_1,\ldots,t_d]]$
by the filtered union argument in Theorem~\ref{thm:higher-large}.
Write $B_m=B/(t_1,\ldots,t_d)^{m+1}$. For each of the two
objects the chosen basis identifies its rational $K_1$ at
level $m$ with
\eq{\label{eq:units-identification}
 (A_m^\times\otm_\ZZ\QQ)^h
 \simeq\bigl((\CC^\times\otm_\ZZ\QQ)\oplus
                 \mathfrak m/\mathfrak m^{m+1}\bigr)^h,
}
using the logarithm on principal units.

\prop{\label{thm:degree-one-quintic}
The following conditions are equivalent.
\enmt{
\item $\rho_0$ is surjective for $L$ and $L^\vee$.
\item $\rho_1$ is surjective for $L$ and $L^\vee$.
\item For each of $L,L^\vee$ and each coordinate of
\eqref{eq:units-identification} at $m=0$, the image from $A$
contains a vector supported in that coordinate with entry
$[z]$ for some $z\in\CC$ transcendental over $k$.
\item $L$ contains $\unitobj_A^{\oplus h}$ as a summand.
}
If a pairing $L\otm L\ra\unitobj_A$ induces a perfect pairing
on the closed Hochschild realization, one may test just $L$
in the first three conditions. In this case, if they fail,
the cokernel for $L$ in degree one at every finite order
and the cokernels of $\rho_1$ and $\bar\rho_1$ have dimension
$|\CC|$ over $\QQ$. For every $p\ge2$ the cokernels of
$\rho_p$ and $\bar\rho_p$ have this dimension unconditionally.}

\pf{For $P=L,L^\vee$, Theorem~\ref{thm:rigidity} and the
Milnor sequence as in \eqref{eq:milnor} give
$K^\wedge_0(P)\simeq\pi_0K_\CC(P_0)\simeq\QQ^h$.
Suppose $\rho_0$ is surjective for $P$. Lifting a basis, take
$u:\unitobj_A^{\oplus h}\ra P$. Every $u_m$ is an equivalence
by Corollary~\ref{cor:conservative}. In the commutative square
\eqn{\xymatrix{
 K_1(A)_\QQ^{\oplus h}\ar[r]^-{\rho_1}\ar[d]_{u_*}&
 \pi_1K^\wedge(\unitobj_A^{\oplus h})\ar[d]^{\sim}\\
 \pi_1 K_A(P)\ar[r]^-{\rho_1}&\pi_1K^\wedge(P)
 }}
the upper horizontal map is surjective by
Proposition~\ref{prop:degree-one} for the unit. Hence the
lower horizontal map is surjective. This implies
the third condition for the same object since all constant
units give compatible systems. Conversely the fourth condition
gives surjectivity in degree zero for both objects since the
projector onto $h$ copies of the unit on the closed fiber is
necessarily the identity in the matrix algebra over $\QQ$.

We prove that the third condition implies the fourth.
Write $N$ for the object over $B$ giving $L$ and put
$E=\operatorname{Frac}(A)$, $F=\operatorname{Frac}(B)$.
By perfectness and the closed fiber criterion, $H_B(N)$
is free of rank $h$ in degree zero. For the calculation of
$W_E(N_F)$ in \eqref{eq:span-field} take the trace
\eqref{eq:base-trace} of each of the given classes over $A$
relative to $B$. In a basis of $H_B(N)$ its projection to
differentials lies in $(\Omega^1_{A/B})^h$. For
$\ell\in\Hom_\CC(\Omega^1_{\CC/k},\CC)$ use the $B$-derivation
\eqn{\partial_\ell:A\lra A,\qquad
 \sum_\nu a_\nu t^\nu\mpt\sum_\nu\ell(da_\nu)t^\nu.}
It preserves $\mathfrak m$ and extends to an $F$-derivation of $E$.

Let $\theta_i$ denote the trace in differentials of a lift
of the class in coordinate $i$, with entry $[z_i]$ there.
By tensor compatibility and naturality we have
\eqn{\theta_i|_\CC=H_\CC(x_{0,i})\,d\log z_i,\qquad
 (\partial_{\ell_i}\lrcorner\theta_i)\bmod\mathfrak m
 =H_\CC(x_{0,i}),}
where $x_{0,i}$ is the corresponding column of $x_0$ and
we choose $\ell_i(d\log z_i)=1$ by transcendence. These
$h$ contracted vectors reduce to a basis, hence form a
basis over $E$. This proves the spanning assertion for $N_F$.
For the dual we argue in the same way. If we are given
a pairing with adjoint $q:L\ra L^\vee$ over $A$, let $\theta'_i$
be the trace of the image of the $i$-th lift under $q$. Then
\eqn{(\partial_{\ell_i}\lrcorner\theta'_i)\bmod\mathfrak m
 = H_\CC(q_0)H_\CC(x_{0,i}).}
These vectors again form a basis. We need no descent of $q$ to $B$.

The field $F$ embeds into $\CC$ by cardinality and transcendence
degree. Apply Corollary~\ref{cor:spread-curve}, extend the
splitting to $\ol E$ and apply Lemma~\ref{lem:basis-descent}.

Suppose the pairing is given and the conditions fail. Clearing
denominators in rational units, we obtain a coordinate axis $U$
such that
\eqn{U\simeq\CC^\times\otm_\ZZ\QQ,\qquad
 U\cap\im\bigl(\pi_1K_A(L)\ra\pi_1 K_\CC(L_0)\bigr)
 \subset k^\times\otm_\ZZ\QQ.}
The intersection is countable. A transcendence basis is
multiplicatively independent, so $\dim_\QQ U=|\CC|$.
The lower bound passes to each finite order and to both limits by surjectivity to
the closed fiber. The upper bounds and the assertions for
$p\ge2$ follow from Theorem~\ref{thm:higher-large} and its
cardinality argument, using one of the columns of $(x_m)_m$.}

\cor{\label{cor:first-units}
Under the pairing hypothesis of Proposition~\ref{thm:degree-one-quintic}
choose
$z_1,\ldots,z_h\in\CC$ algebraically independent over $k$.
The conditions of that theorem are equivalent to lifting
the single class
\eqn{\sum_{i=1}^h x_{1,i}[1+z_i t_1]\in e_1 K_1(X_1)_\QQ}
to $eK_1(X)_\QQ$. For $h=1$ it suffices that at some finite
level $m$ the image in \eqref{eq:units-identification}
contain an element outside $B_m^\times\otm_\ZZ\QQ$. If the
conditions fail and $h=1$, the image at every finite order
is countable.}

\pf{In the presence of a lift apply the coefficientwise
derivations used in the theorem, choosing functionals dual
to $dz_1,\ldots,dz_h$. Since $d\log(1+z_i t_1)=t_1\,dz_i$
over $B$ at order one, the matrix $C$ of contracted columns
in a basis of $H_B(N)$ satisfies
\eqn{C\equiv t_1 H_\CC(x_0)\pmod{\mathfrak m^2},\qquad
 \det C\equiv t_1^h\det H_\CC(x_0)\pmod{\mathfrak m^{h+1}}.}
The initial term of the determinant is nonzero.
Applying the adjoint to the lift replaces the leading columns
by the images of the same basis under the closed pairing.
Thus both sets of traces span generically and the proof of
the theorem applies. Conversely lift the columns in degree zero and use
the units $1+z_i t_1$ of $A$.

Suppose $h=1$. Since $H_B(N)$ is free of rank one in degree zero,
the degree zero trace of $x_m$ is $H_{A_m}(x_m)$. Thus
\eqn{h_{A_m/B}(x_m[z])\longmapsto H_{A_m}(x_m)\,d\log z,\qquad
 \Omega^1_{A_m/B}=A_m\otm_\CC\Omega^1_{\CC/k}.}
Here $H_{A_m}(x_m)$ is a basis and the kernel
of $d\log$ on rational units is $B_m^\times\otm_\ZZ\QQ$.
Indeed clear denominators and write $z=z_0\exp(f)$, with
$f=\sum_{1\le|\nu|\le m}a_\nu t^\nu$. Then
\eqn{d\log z=d\log z_0+\sum_{1\le|\nu|\le m}t^\nu da_\nu,}
and the constants of $\CC/k$ are $k$.
A nonzero value is detected by some coefficientwise derivation.
The same calculation applies to the adjoint image since the
adjoint carries $x_m$ to a generator on the dual. This proves
both spanning assertions in rank one. Finally
$B_m$ is countable, being finite dimensional over $k$.}

\cor{\label{cor:one-unit}
In \eqref{eq:pencil} take $k$ countable algebraically closed
containing the coefficients of $g$, and $z\in\CC$ transcendental
over $k$. Algebraicity of the
determinant for every smooth complex quintic surface is
equivalent to lifting the single class
$x_1[1+zt]\in P K_1(Y_1)_\QQ$ to $P K_1(Y)_\QQ$.}

\pf{Take $L=P U_R(Y)$ and the pairing of
Corollary~\ref{cor:oriented-quintic}, both defined over
$B=k[[t]]$. Thus Proposition~\ref{thm:degree-one-quintic} and
Corollary~\ref{cor:first-units} give the comparison in degrees
one and higher in Theorem~\ref{thm:intro-higher}. The
single class criterion follows by Theorem~\ref{thm:effect}.}

\section{Algebraic and continuous classes in mixed characteristic}
\label{sec:mixed}

\subsection{The image of algebraic classes}
Let $K$ be a finite extension of $\Qp$ with ring of integers
$R$, uniformizer $\varpi$ and residue field $k$. Let $X/R$
be smooth projective of relative dimension $d$. Write
$X(n)=X\times_R R/\varpi^n$ and $X_k=X(1)$. In
\eq{\label{eq:mixed-arrows}
 K_j(X)_\QQ\xra{\rho_j} K^{\mathrm{cts}}_j(X)_\QQ
 \xra{\sigma_j} K_j(X_k)_\QQ,\qquad
 K^{\mathrm{cts}}_j(X)_\QQ=
 \bigl(\pi_j\lim_n K(X(n))\bigr)\otm_\ZZ\QQ
}
we rationalize \emph{after} taking the limit. The powers
of $p$ give a cofinal sequence of thickenings. In particular
we distinguish $K^{\mathrm{cts}}_j(X)_\QQ$ from the inverse
limit of the rational groups.

First consider a fixed integral class at a finite level.
By the crystalline condition on $x\in K_0(X_k)_\QQ$ we mean
\eq{\label{eq:cryscond}
 \chern_{\mathrm{crys}}(x)\in
 \bigoplus_i F^iH^{2i}_{\mathrm{dR}}(X_K/K)
}
under crystalline to de Rham comparison. By
\cite[Theorem~D]{ammn22square} this is equivalent to
$x\in\im\sigma_0$.

\prop{[An integral test on surfaces]\label{thm:integral-surface}
Assume $d=2$ and the fibers are geometrically connected.
Let $e=v_\varpi(p)$ and choose $b\ge0$ with
$\varpi^b H^2(X,\sO_X)_{\rm tors}=0$. Put
\eqn{n_0=1+\lfloor e/(p-1)\rfloor,\qquad m=\max(n,n_0).}
A class $y\in K_0(X(n))$ comes from $K_0(X)$ if and only if
its closed restriction satisfies \eqref{eq:cryscond} and $y$
comes from $K_0(X(m+b))$. In particular, if $e<p-1$ and
$H^2(X,\sO_X)$ is torsion free, the crystalline condition
suffices at every order.}

\pf{We use the logarithm on a sufficiently deep thickening
as in the proof of \cite[Theorem~4.2.1]{liu25lifting}.
Here we keep the class at order $n$ fixed and use a further
$b$ orders to test the torsion obstruction.

Necessity follows from \eqref{eq:mixed-arrows}. Conversely,
take a lift through order $m+b$ and denote its determinant
at order $m$ by $L$. By \eqref{eq:cryscond} some positive
multiple of the closed class is the restriction, up to
torsion, of an integral continuous class. Taking determinants
and using existence as in Proposition~\ref{thm:jetdet}, we see
that $L|_{X_k}$ comes from $\Pic(X)$ rationally.
The kernel of $\Pic(X(m))\ra\Pic(X_k)$ is killed by a power
of $p$ by the successive square-zero sequences. Hence $L$
comes from $\Pic(X)$ rationally.

Write $\mathfrak X$ for the completion of $X$. Since
$m>e/(p-1)$ the logarithm and exponential converge and give
\eqn{1+\varpi^m\sO_{\mathfrak X}
 \xra[\sim]{\log}\varpi^m\sO_{\mathfrak X}
 \xra[\sim]{\varpi^{-m}}\sO_{\mathfrak X}.}
The same identification carries level $m+b$ onto
$\varpi^b\sO_{\mathfrak X}$. By formal functions and
Grothendieck existence, the connecting map gives an injection
\eqn{\Pic(X(m))/\im\Pic(X)\hra H^2(X,\sO_X)=M.}
Write $\partial_l$ for the connecting map at level $l$
normalized by $\varpi^{-l}\log$. In the commutative square
\eqn{\xymatrix{
 \Pic(X(m+b))\ar[r]^-{\partial_{m+b}}\ar[d]&
 M\ar[d]^{\varpi^b}\\
 \Pic(X(m))\ar[r]_-{\partial_m}&M
 }}
the class $L$ lifts on the left. Since it comes from $X$
rationally, we obtain
\eqn{\partial_m L\in M_{\rm tors}\cap\varpi^b M
 =\varpi^b M_{\rm tors}=0.}
Thus $L$ lifts integrally. Apply Proposition~\ref{thm:jetdet}
at order $m$ and restrict to order $n$.}

We now fix a continuous class, including its choices at
all orders. For $j\ge0$ put
\aln{C_r&=R\Gamma(X_K,\Omega^{<r}_{X_K/K}),\qquad
 D_j=\bigoplus_{r\ge1}H^{2r-j-1}(C_r),\\
 D'_j&=\bigoplus_{r\ge1}H^{2r-j-1}(C_{r-1}),\qquad
 N_j=\ker(D_j\ra D'_j).}
Here $\Omega^{<r}$ is the quotient by forms of degree at
least $r$, and $C_0=0$. The triangle
\eqn{R\Gamma(X_K,\Omega^{r-1}_{X_K/K})[1-r]\lra
 C_r\lra C_{r-1}\lra
 R\Gamma(X_K,\Omega^{r-1}_{X_K/K})[2-r]}
and Hodge to de Rham degeneration give
\eq{\label{eq:hodge-last}
 D_j/N_j\simeq D'_j,\qquad
 N_j\simeq\bigoplus_{r\ge1}H^{r-j}(X_K,\Omega^{r-1}_{X_K/K}).
}
In particular $N_j=0$ for $j\ge d+2$.

By Antieau, Mathew, Morrow and Nikolaus
\cite[Theorem~4.14, (29)]{ammn22square} there is a natural
exact sequence
\eq{\label{eq:mixed-sequence}
 K_{j+1}(X/p)_\QQ\lra D_j\xra{\delta_j}
 K^{\mathrm{cts}}_j(X)_\QQ\lra K_j(X/p)_\QQ
 \lra\bigoplus_{r\ge1}H^{2r-j}(C_r).
}
Here $X/p=X\times_R R/p$, also for ramified $R$. For a smooth
formal $R$-scheme $\mathfrak Z$ as below, write $\widehat L$
for the $p$-completed cotangent complex. Transitivity gives
\eqn{\sO_{\mathfrak Z}\otm_R L_{R/\Zp}
 \lra\widehat L_{\mathfrak Z/\Zp}
 \lra\widehat L_{\mathfrak Z/R}
 \simeq\Omega^{1,\mathrm{cts}}_{\mathfrak Z/R}.}
The last identification follows by reduction modulo $p^l$ and
smoothness. The complex $L_{R/\Zp}$ is perfect since $R$ is a
finite flat complete intersection. It is killed by a power of
$p$ since $K/\Qp$ is separable.

For the $p$-completed derived de Rham complexes the natural maps
\eqn{(\widehat{\mathrm{dR}}_{\mathfrak Z/\Zp}/F^r)[1/p]
 \lra(\widehat{\mathrm{dR}}_{\mathfrak Z/R}/F^r)[1/p]
 \lra\Omega^{<r,\mathrm{cts}}_{\mathfrak Z/R}[1/p]}
are equivalences. Indeed on the $i$-th Hodge quotient use the
finite filtration on the $i$-th derived exterior power of the
triangle above, shifted by $-i$. The second map is an
equivalence even before inversion of $p$. For $\mathfrak X$
proper, coherent comparison term by term gives $C_r$.

For degrees at least two we shall use the negative cyclic
character over the fraction field. The following vanishing
uses the comparison with topological $K$-theory.

\lemm{\label{lem:curve-trace}
Let $F$ be a field admitting an embedding into $\CC$, $Z/F$
smooth projective and $U/F$ a smooth affine curve. The maps
\aln{K_j(Z)_\QQ&\lra\HNcyc_j(Z/F) &&(j>0),\\
 K_j(Z\times_F U)_\QQ&\lra\HNcyc_j(Z\times_F U/F) &&(j\ge2)}
are zero.}

\pf{After extending scalars we may take $F=\CC$, since
negative cyclic homology here commutes with field extension.
Indeed the Hochschild complex is bounded above by smoothness
and the dimension bound. In each degree only finitely many
steps in the tower for circle fixed points are needed.
For a smooth complex variety $T$ the maps to periodic cyclic
homology are, by Hochschild--Kostant--Rosenberg,
\eqn{\HNcyc_j(T/\CC)\lra\HPcyc_j(T/\CC),\qquad
 \prod_r\mathbb H^{2r-j}(T,\Omega^{\ge r}_T)
 \lra\prod_r H^{2r-j}_{\mathrm{dR}}(T/\CC).}
By Blanc \cite[Theorem~4.24, Proposition~4.32 and
Remark~4.35]{blanc16topological} we have the comparison
\eqn{\xymatrix@C=36pt{
 K_j(T)_\QQ\ar[r]\ar[d]&
 \HPcyc_j(T/\CC)\ar[d]^{\sim}\\
 KU^{-j}(T^{\mathrm{an}})_\QQ\ar[r]_-{\chern^{\mathrm{top}}}&
 \prod_r H^{2r-j}(T^{\mathrm{an}},\CC).
 }}
The right arrow includes the nonzero scalar on each component
given by the normalization of the Bott generator. Thus each
periodic component is rational in Betti cohomology up to scalar.
The character agrees with that in \S\ref{sec:rigid} over $\CC$.
Indeed \cite[Definition~2.21]{blanc16topological} and the proof
of Lemma~\ref{lem:relHC} both apply equivariant Hochschild
homology to maps out of the unit. Corepresentability is applied
to this equivariant transformation before taking fixed points.

For $T$ smooth projective the map from negative to periodic
cyclic homology is injective
with image $\prod_r F^r H^{2r-j}_{\mathrm{dR}}(T/\CC)$ by
degeneration. For $j>0$ a class in the $r$-th factor which
is rational up to scalar belongs also to $\overline{F^r}$.
It vanishes by purity, since
\eqn{F^r\cap\overline{F^r}
 =\bigoplus_{\substack{a+b=2r-j\\a,b\ge r}}H^{a,b}(T)=0.}
This proves the first assertion.

Work on one connected component of $U$. Let $\bar U$ be
its smooth projective completion and put
$T=Z\times\bar U$, $T'=Z\times U$, $D=T\setminus T'$
with its reduced structure. Consider the diagram
\eqn{\xymatrix@C=18pt{
 K_j(T)_\QQ\ar[r]\ar[d]&K_j(T')_\QQ\ar[r]\ar[d]&
 K_{j-1}(T\ {\rm on}\ D)_\QQ\ar[d]\\
 \HNcyc_j(T/\CC)\ar[r]&\HNcyc_j(T'/\CC)\ar[r]&
 \HNcyc_{j-1}(T\ {\rm on}\ D\,/\CC).
 }}
The rows are exact by localization. For the bottom row use
exactness of circle fixed points on the sequence of
Hochschild spectra. The right vertical map is zero.
Indeed by d\'evissage its source is $K_{j-1}(D)_\QQ$ via
pushforward. By naturality for the functor from perfect
complexes on $D$ to perfect complexes with support, the map
factors through the character of $D$, zero since $j-1>0$.

Thus the character on $T'$ of any given class lifts to
$y\in\HNcyc_j(T/\CC)$. In degree $l=2r-j$ its periodic
restriction belongs to $F^r$ of the rational pure quotient
\eqn{\im\bigl(H^l(T,\QQ)\ra H^l(T',\QQ)\bigr)
 \simeq H^l(Z,\QQ)\oplus
 H^{l-1}(Z,\QQ)\otm_\QQ H^1(\bar U,\QQ),}
after complexification. This follows from K\"unneth and
injectivity on $H^1(\bar U,\QQ)$. Rationality up to scalar
on $T'$ again gives zero. The periodic component of $y$
therefore lies in
\eqn{F^{r-1}H^{l-2}_{\mathrm{dR}}(Z/\CC)\otm_\CC
                     H^2_{\mathrm{dR}}(\bar U/\CC).}
Choose $a\in\bar U\setminus U$. The character of
$\sO_a$ generates the last factor. Since $l-2=2(r-1)-j$,
degeneration on $Z$ gives $y'\in\HNcyc_j(Z/\CC)$ such that
$y$ and $y'\boxtimes\chern(\sO_a)$ agree in periodic cyclic
homology. By injectivity on $T$ we obtain
\eqn{y=y'\boxtimes\chern(\sO_a),\qquad
 y|_{T'}=y'\boxtimes\chern(\sO_a|_U)=0}
already in negative cyclic homology.}

\prop{[Specialization along a smooth parameter]\label{prop:parameter}
Let $S/R$ be smooth of finite type and let $f,g\in S(R)$
coincide modulo $p$. If $j\ge2$, then for every
$z\in K_j(X\times_R S)_\QQ$ we have
\eqn{\rho_j(f^*z)=\rho_j(g^*z).}}

\pf{Choose an affine neighborhood of the common closed point
with an \'etale map to $\mathbb A^l_R$. Write $f_i,g_i$
for the coordinates. It suffices to vary one coordinate at
a time. Indeed every intermediate tuple of coordinates
lifts uniquely with the given point modulo $p$ by formal
\'etaleness and completeness. Fix the other coordinates and
pull back to this affine line. We obtain a smooth affine
relative curve $W/R$ and a map
\eqn{\operatorname{Spf} R\langle t\rangle\lra\widehat W,
 \qquad x_i\mpt g_i+(f_i-g_i)t,}
where the reduction to $W\bmod p$ is constant. The map
exists uniquely with this reduction by formal \'etaleness.
Its endpoints are the given points. We write $R\langle t\rangle$
for the $p$-adic completion of $R[t]$.

Let $\mathfrak Y$ be the completion of $X\times_R\mathbb A^1_R$.
On it take the interpolated continuous class less its value
at zero pulled back from $\mathfrak X$. Denote the difference
by $v$. Its reduction to $\mathfrak Y_k$ is zero. Its
continuous negative cyclic character relative to $R$ is
also zero. Indeed by \cite[Propositions~4.2 and~4.10]{ammn22square}
the character of an algebraic class on $T=X\times_R W$ maps
by completion to the continuous character on $\widehat T$.
The factorization is
\eqn{K_j(T)_\QQ\lra\HNcyc_j(T/R)[1/p]
 \lra\HNcyc^{\mathrm{cts}}_j(\widehat T/R;\Qp).}
We have $\HNcyc_j(T/R)[1/p]\simeq\HNcyc_j(T_K/K)$
since the relative Hochschild complex is bounded above
as in Lemma~\ref{lem:curve-trace}. Use that lemma on $T_K$
and then pull back to $\mathfrak Y$.

For a smooth formal $R$-scheme $\mathfrak Z$ considered here put
\eqn{G(\mathfrak Z)=\operatorname{fib}\bigl(
 K^{\mathrm{cts}}(\mathfrak Z)\ra K(\mathfrak Z_k)\bigr).}
By \cite[Corollary~3.8 and the proof of (23)]{ammn22square}
this fiber is already $p$-complete, since this holds for
each relative term in the tower. We use the outer Cartesian
square of \cite[Proposition~4.10, (25)]{ammn22square}
\eqn{\xymatrix@C=36pt{
 K^{\mathrm{cts}}(\mathfrak Z;\Qp)\ar[r]\ar[d]&
 K(\mathfrak Z_k;\Qp)\ar[d]\\
 \HNcyc^{\mathrm{cts}}(\mathfrak Z/R;\Qp)\ar[r]&
 \HPcyc^{\mathrm{cts}}(\mathfrak Z/R;\Qp).
}}
Since completion is exact, taking horizontal fibers gives
\eqn{G(\mathfrak Z)_\QQ\simeq\operatorname{fib}\bigl(
 \HNcyc^{\mathrm{cts}}(\mathfrak Z/R;\Qp)\lra
 \HPcyc^{\mathrm{cts}}(\mathfrak Z/R;\Qp)\bigr),}
where $(-;\Qp)$ means rationalization of the $p$-completion.
For ramified $R$ the change from $\Zp$ to $R$ in this
calculation only requires comparison on horizontal fibers.
For $B=\Zp,R$ the norm sequence gives
\eqn{\operatorname{fib}\bigl(
 \HNcyc^{\mathrm{cts}}(\mathfrak Z/B;\Qp)\ra
 \HPcyc^{\mathrm{cts}}(\mathfrak Z/B;\Qp)\bigr)
 \simeq\HCyc^{\mathrm{cts}}(\mathfrak Z/B;\Qp)[1].}
The finite Hodge quotients computing the right side agree
after inverting $p$ as in \eqref{eq:mixed-sequence}.
Only finitely many enter each degree by connectivity of
the cotangent complex and the bound on cohomological dimension.
Replacing reduction modulo $p$
by the closed fiber likewise does not change the relative
calculation after inverting $p$, by the bounded torsion
assertion of \cite[Corollary~3.8]{ammn22square}.

Lift $v$ to $\widetilde v\in\pi_j(G(\mathfrak Y)_\QQ)$
using its zero restriction to the closed fiber. In the
exact sequence
\eqn{\HPcyc^{\mathrm{cts}}_{j+1}(\mathfrak Y/R;\Qp)
 \xra{\partial}\pi_j(G(\mathfrak Y)_\QQ)\lra
 \HNcyc^{\mathrm{cts}}_j(\mathfrak Y/R;\Qp)}
the last map on $\widetilde v$ gives the negative cyclic
character of $v$, hence zero. Write $\widetilde v=\partial w$.

The evaluations at $0$ and $1$ agree on the periodic group.
Indeed by
\cite[Construction~4.11]{ammn22square} it suffices to check
this on continuous de Rham cohomology with $p$ inverted.
With $B'=R\langle t\rangle[1/p]$ its complex is
\eqn{R\Gamma_{\mathrm{dR}}(X_K/K)\otm_K
                 [B'\xra{d_t} B'\,dt].}
This follows by the product formula modulo each $p^a$
and perfection of the de Rham complex of $X$ over $R$.
Both evaluations kill degree one cohomology of the
second factor and agree on $\ker d_t=K$. Thus
\eqn{\operatorname{ev}_1(\widetilde v)
 -\operatorname{ev}_0(\widetilde v)
 =\partial\bigl(\operatorname{ev}_1(w)-\operatorname{ev}_0(w)\bigr)=0.}
Passing back to continuous $K$-theory gives
$\rho_j(f^*z)-\rho_j(g^*z)=\operatorname{ev}_1(v)-
\operatorname{ev}_0(v)=0$.}

\thm{[The algebraic image]\label{thm:mixed-image}
There is a countable Henselian discrete valuation subring
$V\subset R$ with completion $R$ and a smooth projective
model $X_V$ such that, writing $L_j=N_j$ for $j=0,1$ and
$L_j=0$ for $j\ge2$, we have
\eq{\label{eq:countable-image}
 \im\rho_j+\delta_j(L_j)=
 \im\bigl(K_j(X_V)_\QQ\ra K^{\mathrm{cts}}_j(X)_\QQ\bigr)
       +\delta_j(L_j).
}
In particular $\im\rho_j$ is countable for every $j\ge2$.
If $D_j/L_j\ne0$, then
\eqn{\dim_\QQ\frac{\ker\sigma_j}{\ker\sigma_j\cap\im\rho_j}
      =\dim_\QQ\coker\rho_j=2^{\aleph_0}.}
In this case every nonempty fiber of $\sigma_j$ meets continuum many
cosets of the algebraic image. If $D_j=0$, then
$\sigma_j$ is injective.}

\pf{Choose a countable subfield of $K$ containing $\varpi$,
lifts of all residue classes and coefficients for a projective
model of $X$ and take its relative algebraic closure $L$ in
$K$. Then $V=L\cap R$ is a discrete valuation ring with
\eqn{\mathfrak m_V=(\varpi),\qquad
 V/\varpi^n V\xra{\sim}R/\varpi^n R,\quad \widehat V=R.}
Indeed successive subtraction of multiples of the chosen
residue representatives gives surjectivity. Simple roots lift
to $R$ and the lifts are algebraic over $L$, so $V$ is
Henselian. The equations define a smooth projective $X_V$
by faithfully flat descent of smoothness. The map $V\ra R$
is flat with identical residue fields and separable extension
of fraction fields, hence regular. By Popescu's theorem
\cite[07GC]{sp} and continuity of $K$-theory,
\eqn{R=\operatorname*{colim}_\alpha B_\alpha,\qquad
 K_j(X)_\QQ=\operatorname*{colim}_\alpha
 K_j(X_V\times_V B_\alpha)_\QQ}
for smooth finite type $V$-algebras $B_\alpha$. Thus each
class comes from
\eqn{z\in K_j(X_V\times_V B)_\QQ,\qquad f:B\ra R,}
for a smooth finite type $V$-algebra $B$. Continuity here
also follows by descent on a finite affine cover with affine
intersections.

Localize $B$ about the reduction of $f$ so as to have an
\'etale map to affine space, with coordinates $x_1,\ldots,x_l$.
Since $V/p\simeq R/p$, Hensel's lemma gives $g:B\ra V$
agreeing with $f$ modulo $p$. Indeed lift the coordinates
first and use the given point modulo $p$ on the \'etale
fiber. For $j\ge2$ apply Proposition~\ref{prop:parameter}
to the smooth parameter scheme $\Spec(B\otm_V R)$, with
the two $R$-points induced by $f$ and $g$. This gives
\eqn{\rho_j(f^*z)=\rho_j(g^*z).}

Let $j=0,1$. Put $R\langle t\rangle=\lim_a(R/p^a)[t]$.
The map
\eqn{x_i\mpt g(x_i)+(f(x_i)-g(x_i))t}
lifts uniquely to $B\ra R\langle t\rangle$ with constant
reduction $f\bmod p$ by formal \'etaleness. Its values at
$0$ and $1$ are $g$ and $f$ by the same uniqueness.

Let $\mathfrak Y$ be the $p$-adic completion of
$X\times_R\mathbb A^1_R$. Subtract the constant pullback of
$g^*z$ from the class obtained by this interpolation on
$\mathfrak Y$. The difference is zero modulo $p$. Apply
\cite[Theorem~4.14, (29)]{ammn22square} to $\mathfrak Y$.
Write $B'=R\langle t\rangle[1/p]$ and denote the complex
of continuous forms of degrees $<r$ on $\mathfrak Y$,
after derived global sections and inversion of $p$, by $C_r(t)$.
By exactness the difference is the boundary of an element
\eqn{w\in\bigoplus_{r\ge1}H^{2r-j-1}(C_r(t)).}
We show that $\operatorname{ev}_1(w)-\operatorname{ev}_0(w)\in N_j$.

Separating the terms containing $dt$ gives the triangle
\eqn{(C_{r-1}\otm_K B'\,dt)[-1]\lra C_r(t)
 \lra C_r\otm_K B'
 \xra{\mathrm{pr}\otm d_t} C_{r-1}\otm_K B'\,dt}
with the usual sign for the connecting map. Indeed modulo
$p^a$ one uses the ordinary product formula for forms on
$(X\bmod p^a)\times\mathbb A^1$. The complexes of sections
of the two truncated complexes on $X$ are perfect over $R$
and commute with derived reduction, by the corresponding
facts for each locally free term. Taking the inverse limit
thus gives the indicated tensors after inverting $p$.
Both evaluations kill the $dt$ terms. By exactness,
\eqn{\im\bigl(H^q(C_r(t))\ra H^q(C_{r-1})\otm_K B'\bigr)
 \subset H^q(C_{r-1})\otm_K\ker d_t=H^q(C_{r-1}),}
since a restricted power series with zero derivative is constant.
Thus the two evaluations agree after projection.
This proves the assertion about $N_j$. Naturality of the
boundary gives
\eqn{\rho_j(f^*z)-\rho_j(g^*z)\in\delta_j(N_j),}
proving \eqref{eq:countable-image}.

The $K$-groups of $X_V$ and $X/p$ are countable. On affines
this follows from the countable category of finite projectives
over a countable ring and the simplicial construction of
$K$-theory, and for negative groups from the Bass sequence.
Use a finite affine cover for the separated schemes.
By \eqref{eq:mixed-sequence} the map
\eqn{D_j/L_j\lra
 K^{\mathrm{cts}}_j(X)_\QQ/\delta_j(L_j)}
has countable kernel. Its image comes from $\ker\sigma_j$.
Quotienting further by the countable image in
\eqref{eq:countable-image} still leaves dimension $2^{\aleph_0}$
if $D_j/L_j\ne0$, since the latter is then a nonzero finite
dimensional $K$-space. We obtain
\eqn{2^{\aleph_0}\le
 \dim_\QQ\frac{\ker\sigma_j}{\ker\sigma_j\cap\im\rho_j}
 \le\dim_\QQ\coker\rho_j\le2^{\aleph_0},}
the last inequality by \eqref{eq:mixed-sequence}. Each
nonempty fiber is a translate of $\ker\sigma_j$.
Finally $K_j(X/p)_\QQ\ra K_j(X_k)_\QQ$
is an isomorphism by \cite[Corollary~3.8 and the proof of
(23)]{ammn22square}, so $D_j=0$ implies injectivity.}

\cor{\label{cor:mixed-fibers}
Suppose $X$ is nonempty. The dimension assertion of
Theorem~\ref{thm:mixed-image} holds for every odd $j\ge3$.
For even $j\ge2$ it holds precisely when
$H^{2a+1}_{\mathrm{dR}}(X_K/K)\ne0$ for some $a$.
For $j=0,1$ it holds if $H^{3-j}(X_K,\sO_{X_K})\ne0$.
In particular on an abelian
threefold with good reduction every closed rational
$K_0$-class satisfying \eqref{eq:cryscond} has continuum many
continuous lifts distinct modulo algebraic classes.}

\pf{For odd $j\ge3$ take $r=(j+1)/2$ in $D_j$ to obtain
$H^0(X_K,\sO_{X_K})$. For even $j\ge2$ only odd cohomology
occurs in $D_j$. If $H^l_{\mathrm{dR}}(X_K/K)\ne0$ for
$l$ odd, take $r=(l+j+1)/2$. Then
\eqn{H^l(C_r)=H^l_{\mathrm{dR}}(X_K/K)/F^r\ne0}
by Hodge symmetry after embedding $K$ into $\CC$, since
$r>l/2$. If all odd cohomology vanishes use injectivity in
Theorem~\ref{thm:mixed-image}. For $j=0,1$ take $r=2$ in
$D'_j$, giving $H^{3-j}(X_K,\sO_{X_K})$.
Apply \cite[Theorem~D]{ammn22square}
in degree zero. This also proves Theorem~\ref{thm:intro-mixed}(2).}

\eg{\label{eg:order-rationalization}
The degree bound for countability cannot be lowered in
general. For $X=\Spec\Zp$, the composite
\eqn{K_1(\Zp)\lra\pi_1\lim_n K(\ZZ/p^n)
 \lra\lim_n(\ZZ/p^n)^\times=\Zp^\times}
is an isomorphism, and $\Zp^\times\otm_\ZZ\QQ\simeq\Qp$.
For $X=\Spec\Zp$, the image of $\rho_3$ is countable
and its cokernel has dimension $2^{\aleph_0}$. On the
other hand
\eqn{\pi_3\lim_n\bigl(K(\ZZ/p^n)\otm\QQ\bigr)=0.}
Indeed the stable general linear group of each finite
ring is a union of finite groups, hence rationally acyclic.
The connected plus construction has the same homology and
is a simple space, so has zero positive rational homotopy
groups by the rational Hurewicz theorem. Apply the Milnor
sequence in degrees three and four. Thus the order of
rationalization in \eqref{eq:mixed-arrows} is essential.}

\subsection{Cohomological coordinates for the algebraic image}
\label{sec:periods}

Keep the notation of \S\ref{sec:mixed} and put $Y=X_k$,
$q=|k|$, $K_0=W(k)[1/p]$. We shall give a criterion for a
specified continuous class to be algebraic. In positive degrees
we use two coordinates, one on $Y$ and one in $D_j$.
We shall compute them on the same rational cycles of matrices.
In degrees at least two both the ground ring of these matrices
and their size can be fixed in advance.

For a smooth separated $k$-scheme $Z$ of finite type and a
smooth $R$-scheme $T$ of finite type with special fiber $Z$ put
\aln{P_r(Z)&=\bigl(R\Gamma_{\mathrm{crys}}(Z/W(k))[1/p]
                      \otm_{K_0}K\bigr)[2r],\\
 N_r(T)&=R\Gamma(\widehat T,\Omega^{\ge r}_{\widehat T/R})[1/p][2r],
 \qquad A_r=\Phi-q^r.}
Here $\Phi$ is pullback by the $q$-power Frobenius, extended
$K$-linearly. We use continuous forms on the $p$-adic
completion. Write $\iota:N_r(T)\ra P_r(Z)$ for the map given
by crystalline comparison \cite[Construction~4.7]{ammn22square}.
In complexes of $K$-vector spaces put
\aln{B_r(Z)&=\operatorname{fib}\bigl(P_r(Z)\xra{A_r}P_r(Z)\bigr),\\
 S_r(T)&=\operatorname{fib}\bigl(N_r(T)\xra{A_r\iota}P_r(Z)\bigr)
       \simeq N_r(T)\times_{P_r(Z)}B_r(Z).}
Omitting $r$ denotes the product over $r\in\ZZ$. We only
use the $K$-linear Frobenius in these complexes.

We recall the rational form of the Beilinson square of
\cite[Proposition~4.10, Constructions~4.7 and~4.11]{ammn22square}.
The following square is cartesian.
\eq{\label{eq:period-square}
 \xymatrix@C=34pt{
 (\lim_a K(T\bmod p^a))_\QQ\ar[r]\ar[d]&
 K(Z)_\QQ\ar[d]^{\chi}\\
 N(T)\ar[r]^-{\iota}&P(Z).
 }}
Indeed put $G=\operatorname{fib}(\lim_a K(T\bmod p^a)\ra K(Z))$.
By the argument of Proposition~\ref{prop:parameter} we have
\eqn{G_\QQ\simeq(G^\wedge_p)_\QQ
     \simeq\operatorname{fib}\bigl(N(T)\xra{\iota}P(Z)\bigr).}
Here the first equivalence uses $p$-completeness and the
second uses (25) and Construction~4.11 of the cited paper.
For ramified $R$ we compare the fibers by the finite Hodge
quotients as in \eqref{eq:mixed-sequence}. By (28) the
map $\chi$ is defined on smooth $k$-schemes independently
of the lift. We normalize both lower terms by the same
scalar $\lambda^{-r}$ in degree $r$ as in
\cite[Proposition~4.12]{ammn22square}, so the universal
character on the right has component $\chern_r$.

We shall need the Frobenius relation for $\chi$ as a
homotopy of natural transformations. For a ring $A$ let
\eqn{C(A)=\widetilde C_*(\mathrm B\GL(A),\QQ),\qquad
 E(A)=\tau_{\ge1}K(A),\qquad
 \GL(A)=\colim_n\GL_n(A).}
We take reduced normalized bar chains. For doubling $\psi$
put copies of a matrix on the odd and the even coordinates
of the countable free module, so the construction commutes
with stabilization. Via the plus construction $C(A)$
is naturally equivalent to the reduced rational chains
of $\Omega^\infty E(A)$ and $\psi$ is induced by addition
to oneself. Denote the stabilization map by
$\epsilon:C(A)\ra E(A)_\QQ$.

\lemm{\label{lem:primitive-retraction}
There is a natural equivalence
\eqn{C^{(1)}(A):=\operatorname{fib}\bigl(C(A)\lra
 \colim(C(A)\xra{\psi-2}C(A)\xra{\psi-2}\cdots)\bigr)
 \xra{\sim} E(A)_\QQ}
given by inclusion followed by $\epsilon$.
In particular $\epsilon$ admits a natural section.}

\pf{The rational homology of a connected infinite loop
space is the graded symmetric algebra on its rational
homotopy by the rational Hurewicz and Milnor--Moore
theorems, as in \cite[IV, after Proposition~1.16]{weibel13kbook}.
Put $V=\pi_*E(A)_\QQ$. On reduced homology we have
\eqn{H_*C(A)=\bigoplus_{l\ge1}\operatorname{Sym}^l V,\qquad
 (\psi-2)|_{\operatorname{Sym}^l V}=2^l-2.}
Thus the map to the colimit is surjective on homology with
kernel $V$. By adjunction stabilization is inverse on $V$
to the Hurewicz map. Taking the fiber and colimit in functors
gives the natural section
\eqn{E_\QQ\xleftarrow{\sim}C^{(1)}\lra C.}}

\lemm{\label{lem:frobenius-character}
On smooth $k$-schemes there exists a natural null homotopy
of $A_r\chi_r$. Its homotopy class is unique.}

\pf{We use the calculation on classifying stacks in the
proof of \cite[Proposition~4.12]{ammn22square}.
Work first on smooth affines. Put $C_n(A)=
\widetilde C_*(\mathrm B\GL_n(A),\QQ)$. Since
$\GL_{n,k}^s$ represents the $s$-simplices, rational Yoneda
gives the following spectrum of natural transformations
\eqn{\Map(C_n,P_r)\simeq
 \operatorname{fib}\bigl(\lim_{[s]\in\Delta}P_r(\GL_{n,k}^s)
                    \lra P_r(\Spec k)\bigr).}
The arrow is restriction to the base point.

Crystalline cohomology of this classifying stack after
extension to $K$ is $K[c_1,\ldots,c_n]$, with $|c_i|=2i$.
Computing with the nerve, inversion of $p$ commutes with
totalization in each degree by the first quadrant
filtration. Frobenius sends $c_i$ to $q^i c_i$, as is
seen on the diagonal torus by taking $q$th powers of
line bundles. In particular
\eqn{A_r=0\ \text{on }H^{2r},\qquad H^{2r-1}=0.}
The groups stabilize in each degree with $n$, since restriction
sets $c_{n+1}=0$ and fixes $c_1,\ldots,c_n$. Thus the Milnor
sequence gives
\eqn{\pi_i\Map(C,P_r)\simeq\lim_n\pi_i\Map(C_n,P_r)
            \qquad(i=0,1).}
Consequently $A_r$ kills $\pi_0$ and $\pi_1$ vanishes.
The same holds for transformations from $E_\QQ$ by
Lemma~\ref{lem:primitive-retraction}.

The map from the constant rational spectrum and the positive part
\eqn{H\QQ\oplus E_\QQ\lra K(-)_\QQ}
given by the free module of rank one and the connective
cover is a Zariski local equivalence. Indeed regular local
rings have zero negative $K$-groups and $K_0=\ZZ$ by rank.
Since $P_r$ satisfies Zariski descent and smooth affines
form a basis, we obtain
\eqn{\Map(K(-)_\QQ,P_r)\simeq P_r(\Spec k)\oplus
                    \Map(E_\QQ,P_r).}
On the first term the same assertions follow from the
cohomology of $\Spec k$. Thus $[A_r\chi_r]=0$ and $\pi_1$
of the mapping spectrum is zero. This proves both assertions.}

\thm{[The two coordinates]\label{thm:period-coordinates}
For every $j>0$ there is a natural isomorphism
\eq{\label{eq:period-coordinates}
 (\sigma_j,\omega_j):K^{\mathrm{cts}}_j(X)_\QQ
   \xra{\sim}K_j(Y)_\QQ\oplus D_j.}
In particular $\sigma_j$ is surjective. No vanishing
of positive rational $K$-groups over $k$ is assumed.}

\pf{By Lemma~\ref{lem:frobenius-character}, $\chi$ factors
through $B$. Pulling back \eqref{eq:period-square} gives
\eqn{\xymatrix@C=33pt{
 (\lim_a K(X\bmod p^a))_\QQ\ar[r]\ar[d]&
 K(Y)_\QQ\ar[d]\\
 S(X)\ar[r]&B(Y).
 }}
Write $H^l=H^l_{\mathrm{crys}}(Y/W(k))[1/p]\otm_{K_0} K$.
For $l\ne2r$ the endomorphism $A_r$ of $H^l$ is invertible
by the Weil bounds \cite[Theorem~1]{km74consequences}.
The exact sequence
\eqn{0\ra H^{2r-j-1}/A_r H^{2r-j-1}\ra\pi_j B_r(Y)
      \ra\ker(A_r|_{H^{2r-j}})\ra0}
gives $\pi_j B(Y)=0$ for every $j>0$. Thus in the square
both $\pi_{j+1}B(Y)$ and $\pi_j B(Y)$ vanish, giving the
direct sum with second term $\pi_j S(X)$.

By proper comparison and Hodge to de Rham degeneration,
$\pi_i N_r(X)\ra\pi_i P_r(Y)$ identifies with inclusion of
$F^r H^{2r-i}_{\mathrm{dR}}(X_K/K)$ for all $i$. Thus
\eqn{\pi_j S_r(X)\simeq
 \frac{H^{2r-j-1}_{\mathrm{dR}}(X_K/K)}
 {A_r F^r H^{2r-j-1}_{\mathrm{dR}}(X_K/K)}
 \xra[\sim]{A_r^{-1}} H^{2r-j-1}(C_r)}
for $r\ge1$, and the group is zero for $r\le0$. Only
finitely many $r$ occur. This defines $\omega_j$.

Explicitly, in the unshifted complexes write a class
in the fiber as $(a,b)$ with
\eqn{d a=0,\qquad d b=A_r\iota(a),\qquad \deg a=2r-j.}
Since $A_r$ is invertible in degree $2r-j$,
$[\iota(a)]=0$. By filtered injectivity choose $a'$ in the
filtered complex with $d a'=a$.
The coordinate is
\eq{\label{eq:period-extract}
 A_r^{-1}[b-A_r\iota(a')]\bmod F^r.}
Changing $a'$ changes this expression by a filtered class.
Replacing $(a,b)$ by $(a+dc,b+A_r\iota(c)-de)$ and $a'$
by $a'+c$ changes the cocycle inside the brackets by $-de$.
We use the inverse of $A_r$ on cohomology before passing
to the Hodge quotient.}

We use universal Chern classes on the bar construction
as in the definition of the rigid syntomic character
\cite[(6.8) and Definition~7]{tamme14relative}. Here we use
completed forms, and keep the reduction of the same cycle
on the special fiber. On $\mathrm B\GL_{n,R}$ compute the complexes
above on the simplicial scheme with terms $\GL_{n,R}^s$.
For $r\ge1$ let
\eq{\label{eq:universal-period}
 \xi_{r,n}\in\pi_0 S_r(\mathrm B\GL_{n,R})}
be the lift of the $r$th component of the de Rham
Chern character of the tautological bundle. More explicitly,
choose a filtered cocycle $a$ representing $\chern_r$ and a
cochain $b$ on the crystalline side with $d b=A_r\iota(a)$.
The cochains have degrees $2r,2r-1$ in the total complexes.

\lemm{\label{lem:universal-period}
The classes \eqref{eq:universal-period} exist, are unique
and are compatible with stabilization. On rank $n$ bar
chains the composite of completion with the map to $S_r$
is evaluation of $\xi_{r,n}$.}

\pf{The Hodge cohomology of $\mathrm B\GL_n$ over $R$
is concentrated on the diagonal with polynomial generators
$c_l$ of bidegree $(l,l)$
\cite[Theorem~10.2]{totaro18hodge}. Here one may first
work over $\ZZ_{(p)}$ and use flat base change. Write $W$
for $\mathrm B\GL_{n,R}$ and $W_a$ for its reduction modulo
$p^a$. For each form degree $l$ the groups are finite free.
The reduction sequence therefore gives
\eqn{H^i(W_a,\Omega^l_{W_a/(R/p^a)})
   \simeq H^i(W,\Omega^l_{W/R})/p^a.}
The transition maps are surjective and only finitely many
bidegrees contribute in each total degree. Taking the limit
gives the completed calculation. By parity the Hodge spectral
sequence degenerates. Thus
\eqn{\pi_0 N_r(\mathrm B\GL_{n,R})\lra
             \pi_0 P_r(\mathrm B\GL_{n,k})}
is injective with image containing $\chern_r$.
By Lemma~\ref{lem:frobenius-character} and its proof,
$A_r\chern_r=0$ and we have the exact sequence
\eqn{0=\pi_1P_r(W_k)\lra\pi_0S_r(W)\lra
      \pi_0N_r(W)\xra{A_r\iota}\pi_0P_r(W_k).}
This proves existence and uniqueness. Restriction to a point is zero and
stabilization preserves the class by the same uniqueness.

For the last assertion use the universal automorphisms
of the free module of rank $n$, subtracting the base
point. They give the composite
\eqn{C_n(A)\lra K(A)_\QQ\lra
 (\lim_a K(A/p^a))_\QQ\lra S_r(\Spec A)}
on smooth $R$-algebras. By the Yoneda calculation in
Lemma~\ref{lem:frobenius-character} it suffices to identify
the associated class on $\mathrm B\GL_{n,R}$. Its image
in $P_r$ is $\chern_r$ by the normalization of
\eqref{eq:period-square} and the calculation of
\cite[proof of Proposition~4.12]{ammn22square}.
The two injectivities above determine the class.}

For a finite ordered affine cover $\mathcal U$ of a separated
scheme put $A_I=\Gamma(\bigcap_{i\in I}U_i,\sO)$ for
$\varnothing\ne I$ and use the total chain complex
\eq{\label{eq:matrix-complex}
 C_n(\mathcal U)_j=
 \bigoplus_{a\ge0}\bigoplus_{|I|=a+1}
 \widetilde C_{j+a}(\mathrm B\GL_n(A_I),\QQ).}
The differential is $(-1)^a\partial_{\rm bar}+\partial_{\check C}$,
where the second term is alternating restriction.
Use $n=\infty$ for the colimit over the ranks. Write
$H_j^{(1)}(\mathcal U)$ for the eigenspace of doubling
with eigenvalue $2$ on $H_j C_\infty(\mathcal U)$.

\lemm{\label{lem:cech-primitive}
Let $\mathcal U$ consist of $h$ affines covering a separated
regular noetherian scheme $T$ of dimension at most $b$.
For $j>0$ the map induced by $\epsilon$ gives an isomorphism
\eqn{H_j^{(1)}(\mathcal U)\xra{\sim}K_j(T)_\QQ.}
On the full homology it is preceded by the projection
\eq{\label{eq:eulerian}
 e_j(\psi)=\prod_{l=2}^{j+h-1}
               \frac{\psi-2^l}{2-2^l}.}
Every class of $H_j C_\infty(\mathcal U)$ comes from
$H_j C_n(\mathcal U)$ if
\eqn{m=j+h-1,\qquad n\ge\max(2m+1,m+b+1).}}

\pf{The Pontryagin product on rational chains of
$\Omega^\infty E$ gives a natural map
\eqn{\bigoplus_{l\ge1}\operatorname{Sym}^l(C^{(1)})
                     \lra C.}
Indeed use the free nonunital commutative algebra on
the map $C^{(1)}\ra C$ into the augmentation ideal.
It is an equivalence by the calculation on homology in
Lemma~\ref{lem:primitive-retraction}. On $C^{(1)}$ the
equivalence with $E_\QQ$ identifies doubling with
multiplication by two. The product commutes with doubling
since it is induced by addition of an infinite loop space.
Thus on the $l$th summand doubling acts by $2^l$. Write
$T_l$ for its totalization on $\mathcal U$. Since each
intersection contributes in degrees $\ge l$, we get
\eqn{T_l\in D(\QQ)_{\ge l-h+1},\qquad
 H_j C_\infty(\mathcal U)\simeq
 \bigoplus_{l=1}^{j+h-1}H_j T_l.}
The composite with $\epsilon$ kills $l>1$ by equivariance.
For $l=1$, Zariski descent gives a cofiber sequence
\eqn{T_1\lra K(T)_\QQ\lra
       \lim_{\varnothing\ne I}H(K_0(A_I)_\QQ).}
The last term is coconnective, proving the assertion in
positive degrees.

For the rank bound use \cite[IV, Corollary~1.14.1]{weibel13kbook}
and the stable range bound $\operatorname{sr}(A_I)\le b+1$.
The comparison on each intersection induces an isomorphism
in degrees $<m$ and a surjection in degree $m$. Thus
\aln{\operatorname{cofib}(C_n(A_I)\ra C(A_I))
   &\in D(\QQ)_{\ge m+1},\\
 \operatorname{cofib}(C_n(\mathcal U)\ra C_\infty(\mathcal U))
   &\in D(\QQ)_{\ge m+1-(h-1)}=D(\QQ)_{\ge j+1}.}
This proves surjectivity.}

For $j\ge2$ take $V,X_V$ as in Theorem~\ref{thm:mixed-image}.
For $j=1$ take $V=R$, $X_V=X$. Choose an ordered affine
cover $\mathcal U$ of $X_V$ by $d+1$ opens and denote its
restrictions by $\mathcal U_R,\mathcal U_k$. Such a cover
exists. In a projective embedding choose successively
$d+1$ hypersurfaces with empty common intersection on $Y$.
At each step prescribe nonvanishing at one closed point
of each remaining irreducible component by interpolation
in large degree. Lift the equations to $V$ and use properness
to see that the principal opens cover.

For a rational cycle $z$ of degree $j$ in \eqref{eq:matrix-complex}
put
\aln{s(z)&=e_j(\psi)[z\bmod\mathfrak m_V]\in H_j^{(1)}(\mathcal U_k),\\
 \mathcal P_r(z)&=\langle \xi_{r,n},z_R\rangle\in\pi_j S_r(X).}
For the first formula stabilize the reduced matrices.
For the second, a bar simplex $[g_1|\cdots|g_l]$ on the
intersection with index $I$ defines a map
\eqn{(U_I)_R\lra\GL_{n,R}^l,\qquad
              U_I=\bigcap_{i\in I} U_i.}
Write $g$ for this map and $\xi_l$ for the component in
simplicial degree $l$ of a reduced normalized cocycle for
$\xi_{r,n}$. In the homological convention
$d(f)=d_S f-(-1)^{|f|}f\partial_{\rm bar}$ we have
\eqn{d_S g^*\xi_l=\sum_{\nu=0}^l(-1)^\nu(d_\nu g)^*\xi_{l-1}.}
Here $d_\nu$ denotes the bar face. For $z_I=\sum_g z_{I,g}[g]$
evaluation on the intersection gives
\eqn{\langle\xi,z_R\rangle_I=\sum_g z_{I,g}g^*\xi_{j+a},
       \qquad a=|I|-1.}
This commutes with restrictions, hence with the total
differential $(-1)^a\partial_{\rm bar}+\partial_{\check C}$
on the source and $(-1)^a d_S+\partial_{\check C}$ on the
target. In particular boundaries give zero in cohomology.
Let $p(z)\in D_j$ be the tuple
obtained from the $\mathcal P_r(z)$ by \eqref{eq:period-extract}.

\thm{[A cohomological criterion]\label{thm:algebraic-periods}
Let $j>0$ and set $n=2(j+d)+1$. Use
Lemma~\ref{lem:cech-primitive} on $\mathcal U_k$ to write
the first coordinate of \eqref{eq:period-coordinates} in
$H=H_j^{(1)}(\mathcal U_k)$. Then
\eq{\label{eq:period-image}
 (\sigma_j,\omega_j)(\im\rho_j)=
 \{(s(z),p(z)):z\in Z_j C_n(\mathcal U)\}\subset H\oplus D_j.}
For $j\ge2$ the rings $A_I$ in this test are countable.

Equivalently define the map
\eq{\label{eq:period-dual}
 H^\vee\oplus\Hom_\QQ(D_j,\QQ)\lra
 H^j\Hom_\QQ(C_n(\mathcal U),\QQ),\qquad
 (\alpha,\beta)\mpt[\alpha s+\beta p],}
where $H^\vee$ is the rational dual and we identify
cohomology of the dual with the dual of homology.
A continuous class
with coordinates $(s_0,p_0)$ algebraizes if and only if
$\alpha(s_0)+\beta(p_0)=0$ for every pair in the kernel
of \eqref{eq:period-dual}. The resulting subspace in
\eqref{eq:period-coordinates} is independent of the cover
and of the indicated countable model.}

\pf{The map out of $H_j C_n(\mathcal U)$ obtained by
stabilization and $\epsilon$ surjects onto $K_j(X_V)_\QQ$.
Indeed in Lemma~\ref{lem:cech-primitive} we have
\eqn{b=d+1,\quad h=d+1,\quad m=j+d,\quad
 m+b+1\le2m+1.}
The diagram
\eqn{\xymatrix@C=35pt{
 H_j C_n(\mathcal U)\ar@{->>}[r]\ar[d]_{(s,p)}&
 K_j(X_V)_\QQ\ar[d]^{\rho_j\circ(-)_R}\\
 H\oplus D_j& K^{\mathrm{cts}}_j(X)_\QQ
                 \ar[l]^-{(\sigma_j,\omega_j)}_-{\sim}
 }}
commutes in the first coordinate by reduction of matrices
and \eqref{eq:eulerian}. For the second, take the finite
limit of the identity of natural transformations of
Lemma~\ref{lem:universal-period} on the intersections of
$\mathcal U_R$. Thus for the class $z$ of a matrix cycle $c$,
\eqn{s(c)=\sigma_j\rho_j(z_R),\qquad
 p(c)=\omega_j\rho_j(z_R).}
The right vertical map has image $\im\rho_j$ by
Theorem~\ref{thm:mixed-image} for $j\ge2$ and by the
choice of $V$ for $j=1$. This proves \eqref{eq:period-image}.

Over $\QQ$ the cohomology of the dual complex is the dual
of homology. Put $W=\im(s,p)$. Then
the kernel in \eqref{eq:period-dual} is $W^\perp$. We have
\eqn{(W^\perp)^\perp=W\subset H\oplus D_j}
since linear functionals separate points of the quotient.
Together with
Theorem~\ref{thm:period-coordinates} this proves
Theorem~\ref{thm:intro-periods}(1).}

\cor{\label{cor:period-obstruction}
Put $D_j^{\rm alg}=p(\ker s)$ with $s,p$ on $H_j C_n(\mathcal U)$.
For $s_0\in\im s$ choose $z_0$ with $s(z_0)=s_0$.
The obstruction for a specified lift of $s_0$ with
second coordinate $p_0$ is
\eqn{p_0-p(z_0)\quad\text{in}\quad D_j/D_j^{\rm alg}.}
There is a natural exact sequence
\eqn{0\lra D_j/D_j^{\rm alg}\lra
 \coker\rho_j\lra H/\im s\lra0.}}

\pf{Subtract the pair associated to $z_0$ in
\eqref{eq:period-image}. Two choices differ by a cycle
in $\ker s$. Projecting to $H$ gives the exact sequence.}

\rks{In \eqref{eq:period-dual} the dual is algebraic
over $\QQ$. A test by continuous functionals can lose
information even for $X=\Spec R$. The rank bound in
\eqref{eq:period-image} does not bound the number of
bar simplices or the sizes of their coefficients.}

In degree zero write $\omega'_0$ for the map to $\pi_0 S(X)$
in the proof of Theorem~\ref{thm:period-coordinates}. Here
$\pi_0 B(Y)$ need not vanish. Since $\pi_1 B(Y)=0$, the same
square gives
\eq{\label{eq:degree-zero-coordinates}
 K^{\mathrm{cts}}_0(X)_\QQ\xra{\sim}
 K_0(Y)_\QQ\times_{\pi_0 B(Y)}\pi_0 S(X).}
On the special fiber the map to $\pi_0 B(Y)$ is given by
the crystalline Chern character. Indeed $\pi_0 B(Y)$
injects into $\pi_0 P(Y)$ by the weight calculation in
degree one.

\cor{[A specified class in degree zero]\label{cor:period-zero}
After subtracting the class of its rank on each connected
component let $x$ have rank zero. Then $x$ is algebraic if
and only if there exist a cover $\mathcal U$ of $X$ by
$d+1$ affine opens and $z\in Z_0 C_{2d+2}(\mathcal U)$
such that
\eqn{\sigma_0 x=s(z),\qquad
 \omega'_0(x)=(\langle\xi_{r,2d+2},z\rangle)_{r\ge1},}
with zero components for $r\le0$. Here the first equality
uses the inclusion
$H_0^{(1)}(\mathcal U_k)\hra K_0(Y)_\QQ$.}

\pf{The components of $Y$ lift to $X$ by properness and
Henselianity. For any given affine cover of $T=X$ or $Y$,
the proof of Lemma~\ref{lem:cech-primitive} in degree zero
identifies the eigenspace with
\eqn{\ker\bigl(K_0(T)_\QQ\lra\prod_i K_0(U_i)_\QQ\bigr).}
Indeed the limit of the discrete $K_0$ terms has no
positive homotopy and its $\pi_0$ is the ordinary limit.
In particular this gives the stated inclusion and also
the formula for $s$ with $j=0$. The same stable range
calculation applies with $m=d$, $b=d+1$ and $n=2d+2$.
On reduced bar chains the universal classes with $r\le0$
vanish by the calculation on $\mathrm B\GL_n$.

Write an algebraic lift as $\sum_\nu a_\nu[E_\nu]$ with
total rank zero, using projectivity. Put $Z_0=Y$.
At step $i$ choose a closed point on each irreducible
component of $Z_i$. They have a common affine neighborhood
by projectivity. Over their semilocal ring the bundles are
free on each connected component. Shrinking to a principal
open $U_i$ about these points, we obtain
\eqn{\sum_\nu a_\nu[E_\nu|_{U_i}]=0,\qquad
 Z_{i+1}=Z_i\setminus U_i,\qquad \dim Z_{i+1}\le d-i-1.}
Thus $Z_{d+1}=\varnothing$. Properness gives a cover of $X$. Now
apply the diagram in the proof of
Theorem~\ref{thm:algebraic-periods} to this cover, using
\eqref{eq:degree-zero-coordinates} in place of the direct sum.
Conversely the image of $z$ in $K_0(X)_\QQ$ is a lift by
the same diagram and the injectivity in
\eqref{eq:degree-zero-coordinates}.}

\subsection{Cyclotomic periods in odd degrees}
\label{sec:cyclotomic-density}

Take $X=\Spec R$ in \eqref{eq:mixed-arrows}. We first
distinguish the image of $\rho_j$ from its closure. Write
$T_p B=\lim_m B[p^m]$, with transition maps multiplication
by $p$, and $V_p B=T_p B\otm_{\Zp}\Qp$.

\prop{\label{prop:local-density}
Let $j=2n-1$, $n\ge2$. We have
\eqn{K^{\mathrm{cts}}_j(R)_\QQ\simeq
 \pi_j(K(R)^\wedge_p)[1/p],\qquad
 \dim_{\Qp} K^{\mathrm{cts}}_j(R)_\QQ=[K:\Qp].}
In the topology of this vector space there is a natural
exact sequence
\eq{\label{eq:local-closure}
 0\lra\overline{\im\rho_j}\lra K^{\mathrm{cts}}_j(R)_\QQ
 \lra V_p K_{j-1}(R)\lra0.}
In particular $\im\rho_3$ is dense for every $K$.}

\pf{The fiber of reduction to $k$ on continuous $K$-theory
is $p$-complete as in Proposition~\ref{prop:parameter}, and
$K_i(k)$ is finite of order prime to $p$ for $i>0$. Thus in
degree $j$ we obtain
\eqn{K^{\mathrm{cts}}_j(R)_\QQ\simeq
 \pi_j\bigl(K^{\mathrm{cts}}(R)^\wedge_p\bigr)[1/p]
 \simeq\pi_j(K(R)^\wedge_p)[1/p],}
using $p$-adic continuity
\cite[Theorem~5.22 in the arXiv version]{cmm21henselian}.
By \cite[IV.2.9 and VI.7.4]{weibel13kbook} the last space
has the asserted dimension and the finite coefficient groups
in degrees $j,j+1$ are finite. Passing to the limit in
\eqn{0\lra K_j(R)/p^m\lra K_j(R;\ZZ/p^m)
       \lra K_{j-1}(R)[p^m]\lra0}
therefore gives
\eqn{0\lra\lim_m K_j(R)/p^m\lra\pi_j(K(R)^\wedge_p)
                 \lra T_p K_{j-1}(R)\lra0.}
Here finiteness in degree $j+1$ kills the Milnor term.
The middle group has its $p$-adic topology, since it is
finitely generated over $\Zp$ and is the inverse limit of
the finite coefficient groups. The first term is compact and the image
of $K_j(R)$ surjects onto each finite quotient in the tower.
Thus after inverting $p$,
\eqn{\ol{\im\rho_j}=\bigl(\lim_m K_j(R)/p^m\bigr)[1/p],}
since every subspace of the finite dimensional target
is closed.
This proves \eqref{eq:local-closure}.
For $j=3$, localization embeds $K_2(R)$ in $K_2(K)$
since $K_2(k)=0$. The latter group is the sum of a finite
group and a uniquely divisible group by
\cite[III.6.2.4]{weibel13kbook}. Thus $T_pK_2(R)=0$.}

For a finite abelian extension $K/\Qp$, Asakura
\cite[Theorem~2.1]{asakura08erratum} considers the map
\eqn{\colim_F H^1(F,\Zp(n))\lra H^1(K,\Zp(n)),}
where $F$ runs over the abelian number fields contained
in $K$ and $n\ne1$. He proves surjectivity for odd $p$
and also for $p=2$ if $\sqrt{-1}\in K$, and finiteness of
the cokernel in general. We give a bound for a single cyclotomic field
which works in every weight $n\ge2$. We also compute the
$\Zp$-module generated by the corresponding polylogarithms
after removing the terms divisible by $p$ in their series.

Let $E/\Qp$ be unramified of degree $f$, with residue field
$k_E$ of cardinality $q=p^f$. Put
\eqn{L=E(\mu_{p^a}),\qquad a\ge0,\qquad
 e=\max\{a,1+v_p(2)\},\qquad f\ge 2e+1.}
Here $v_p(p)=1$. For Coleman's polylogarithm put
\eqn{\operatorname{Li}^{(p)}_n(z)=\operatorname{Li}_n(z)-
                  p^{-n}\operatorname{Li}_n(z^p).}
We use only $z=\xi\zeta$ with $\xi\in\mu_{p^a}$,
$\zeta\in\mu_{q-1}\setminus\{1\}$. Write $E^0$ for the
kernel of $\Tr_{E/\Qp}:\sO_E\ra\Zp$.

\thm{\label{thm:cyclotomic-periods}
Let $\Lambda_n$ be the $\Zp$-span in $L$ of all these
$\operatorname{Li}^{(p)}_n(\xi\zeta)$, where $n\ge2$. Then
\eq{\label{eq:depleted-lattice}
 \Lambda_n=\sum_\xi E^0\xi+
 \sum_{\xi,\,u\in\Zp^\times}\sO_E(\xi^u-u^n\xi),
 \qquad p^{e+v_p(n)}\sO_L\subseteq\Lambda_n\subseteq\sO_L.}
In particular, for every finite abelian $K/\Qp$ contained
in $L$, the $\Qp$-span of the traces
\eqn{\Tr_{L/K}\operatorname{Li}_n(\xi\zeta)}
is $K$ for all $n\ge2$.}

We need the following calculation over a finite field.

\lemm{\label{lem:finite-trace}
Let $N\ge1$, $f\ge 2N-1$ and let $A(u)\in k_E$ for
$1\le u<p^N$ prime to $p$. Suppose
\eqn{\Tr_{k_E/\FF_p}\left(
 \frac{\sum_{p\nmid u} A(u)z^u}{1-z^{p^N}}\right)=0
 \quad(z\in k_E\setminus\{0,1\}).}
Then the $A(u)$ are all equal to one element of $\FF_p$.}

\pf{Write $t=(1-z)^{-1}$. The rational function inside
the trace is the polynomial
\eqn{P(t)=\sum_{p\nmid u}A(u)(t-1)^u t^{p^N-u},}
which vanishes at $0$ and $1$. Thus its trace vanishes
on all of $k_E$. Subtract polynomials $B^p-B$ with
$B(0)=0$ to remove all powers divisible by $p$, starting
with the largest. The remaining polynomial is a sum of
$c_m t^m$ with $1\le m<p^N$ and $p\nmid m$.
Its trace on $k_E^\times$ is given by
\eqn{\sum_m\sum_{h=0}^{f-1} c_m^{p^h}t^{mp^h}.}
All exponents are distinct modulo $p^f-1$. Indeed
multiplication by $p$ rotates the $f$ digits. A nontrivial
rotation by $h$ taking one such $m$ to another would
require both $h<N$ and $f-h<N$, since the digit in
position zero is nonzero both before and after rotation.
This contradicts $f\ge2N-1$. Linear independence of
the characters gives $c_m=0$ for every $m$.

Consequently $P=B^p-B$ with $\deg B\le p^{N-1}$ and
$B(1)\in\FF_p$. Write
\eqn{G(z)=B((1-z)^{-1})-B(1)=\sum_{m\ge1}g_m z^m.}
Since $(1-z^{p^{N-1}})G(z)$ is a polynomial of degree
at most $p^{N-1}$ and $G^p-G$ has no terms with exponent
divisible by $p$, we have
\eqn{g_{m+p^{N-1}}=g_m,\qquad g_{pm}=g_m^p
 \qquad(m\ge1).}
Thus $g_m^{p^{N-1}}=g_{p^{N-1}m}$ is independent of $m$.
All $g_m$ are equal and belong to $\FF_p$. Comparing
coefficients gives $A(u)=-g_u$ for every $u$ in the lemma.}

\pf{[Proof of Theorem~\ref{thm:cyclotomic-periods}]
For $\zeta$ as above the formula
\eqn{\mu_\zeta(b+p^m\Zp)=
 \frac{\zeta^b}{1-\zeta^{p^m}}\qquad(0\le b<p^m)}
defines a bounded $\sO_E$-valued measure. Indeed the
denominator is a unit and summing the geometric progression
over $b+i p^m$, $0\le i<p$, gives compatibility. We have
\eq{\label{eq:depleted-integral}
 \operatorname{Li}^{(p)}_n(\xi\zeta)=\int_{\Zp^\times}x^{-n}\xi^x\,d\mu_\zeta(x).}
For $\xi=1$ this is Coleman's formula as used in the proof
of \cite[Proposition~2.1]{besser02finite}. For $|y-1|<1$
put
\eqn{I_n(y)=\int_{\Zp^\times}x^{-n} y^x\,d\mu_\zeta(x).}
The binomial series for $y^x$ has bounded coefficients, so
$I_n$ is analytic on the disc. For $n=0$ summing over all
residues and subtracting those divisible by $p$ gives
\aln{I_0(y)&=\lim_m\left(
 \frac{1-(y\zeta)^{p^m}}{1-\zeta^{p^m}}\right)
 \left(\frac1{1-y\zeta}-\frac1{1-(y\zeta)^p}\right)\\
 &=h(y\zeta)-h((y\zeta)^p),\qquad h(z)=z/(1-z),}
since $y^{p^m}\ra1$. The polylogarithms are analytic on
this residue disc, and for $n\ge1$
\eqn{y\frac d{dy}I_n(y)=I_{n-1}(y),\qquad
 y\frac d{dy}\operatorname{Li}^{(p)}_n(y\zeta)
   =\operatorname{Li}^{(p)}_{n-1}(y\zeta),}
where $\operatorname{Li}_0=h$. Induction and the values at
$y=1$ give equality. Take $y=\xi$ to obtain
\eqref{eq:depleted-integral} and integrality.

For $b\in L$ and $\xi\in\mu_{p^a}$ put
\eqn{F(x)=x^{-n}\Tr_{L/E}(b\xi^x)\qquad(x\in\Zp^\times).}
We claim that
\eq{\label{eq:trace-integrality}
 \Tr_{L/\Qp}(b\operatorname{Li}^{(p)}_n(\xi\zeta))\in\Zp\quad\text{for all }\zeta
 \quad\Longleftrightarrow\quad
 F\in\Qp+C(\Zp^\times,\sO_E).}
Indeed the left member is the trace to $\Qp$ of the
integral of $F$ against $\mu_\zeta$. Sufficiency follows from
\eqn{\Tr_{E/\Qp}\int_{\Zp^\times}1\,d\mu_\zeta
 =\Tr_{E/\Qp}\bigl(h(\zeta)-h(\zeta^p)\bigr)=0,}
since $\zeta\mpt\zeta^p$ is the unramified Frobenius.

Conversely assume the trace integrality and suppose the
right side fails. Let $s<0$ be the largest integer such that
$F-c\in p^s C(\Zp^\times,\sO_E)$ for some $c\in\Qp$,
and put $U=p^{-s}(F-c)$. By maximality $\bar U$ is not
constant with value in $\FF_p$. Put
$w=\min_x v_p(F(x))$, which is finite since $F\ne0$.
For $x$ attaining this minimum we have
\eqn{v_p(F(x(1+p^e))-F(x))=w+e+v_p(n).}
Indeed $\xi^{x(1+p^e)}=\xi^x$, and
$v_p((1+p^e)^n-1)=e+v_p(n)$ by the binomial expansion,
also for $p=2$ since then $e\ge2$. Thus $s\le w+e+v_p(n)$.
For arbitrary $x,x'\in\Zp^\times$ with
$x'\equiv x\bmod p^{e+1}$ we similarly obtain
\eqn{v_p(F(x')-F(x))\ge w+e+1+v_p(n)>s.}
Thus $\bar U$ factors through the units modulo $p^{e+1}$.
Since $s<0$ the traces of its integrals vanish modulo $p$.
Writing $z=\bar\zeta$ and $N=e+1$, we get
\eqn{\Tr_{k_E/\FF_p}\left(
 \frac{\sum_{1\le u<p^N,\ p\nmid u}\bar U(u)z^u}
 {1-z^{p^N}}\right)=0
 \qquad(z\in k_E\setminus\{0,1\}).}
As $f\ge2N-1$, Lemma~\ref{lem:finite-trace} with
$A(u)=\bar U(u)$ contradicts the choice of $s$.

For all $\xi$ together the right side of
\eqref{eq:trace-integrality} is equivalent to
\aln{\Tr_{L/E}(b\xi)&\in\Qp+\sO_E,\\
 \Tr_{L/E}(b(\xi^u-u^n\xi))&\in\sO_E\qquad(u\in\Zp^\times).}
Since $E/\Qp$ is unramified, $\sO_E$ is self-dual for
the trace pairing and $\Tr_{E/\Qp}(\sO_E)=\Zp$. Dualizing
\eqn{0\lra E^0\lra\sO_E\xra{\Tr_{E/\Qp}}\Zp\lra0}
shows that the elements of $E$ integral against $E^0$ form
$\Qp+\sO_E$. The two conditions therefore express integrality
of $b$ against $E^0\xi$ and $\sO_E(\xi^u-u^n\xi)$,
respectively. Both sides of the equality in
\eqref{eq:depleted-lattice} are finitely generated
$\Zp$-submodules of $L$. The right side contains
\eqn{\sum_\xi\sO_E(1-(1+p^e)^n)\xi
     =p^{e+v_p(n)}\sO_L,}
since $\sO_L=\sO_E[\mu_{p^a}]$. Equality of their trace
duals now proves the formula. Raising $z$ to the $p$-th
power preserves the allowed set, so the $\Qp$-span of the
ordinary polylogarithms contains $\Lambda_n$. Apply
$\Tr_{L/K}:L\twoheadrightarrow K$.}

\cor{[The elementary divisors]\label{cor:cyclotomic-index}
Put $t=v_p(n)$ and
\eqn{l_1=\begin{cases}
 1+t & p>2,\\
 1 & p=2,\ n\text{ odd},\\
 2+t & p=2,\ n\text{ even}.
 \end{cases}
 \qquad
 l_0=\begin{cases}
 l_1 & p-1\mid n,\\
 0 & p-1\nmid n .
 \end{cases}}
For $b\ge2$ put $l_b=1$, except that $l_2=2$ for $p=2$
and $n$ odd. Then
\eqn{\sO_L/\Lambda_n\simeq
 \begin{cases}
 \ZZ/p^{l_0} & a=0,\\
 \displaystyle\bigoplus_{b=1}^a\ZZ/p^{l_b} & a\ge1.
 \end{cases}}}

\pf{Put $M=\Qp(\mu_{p^a})$. Since $E$ is unramified and
$M$ totally ramified, $\sO_L=\sO_E\otm_{\Zp}\sO_M$.
Applying $\Tr_{E/\Qp}\otm1$ to \eqref{eq:depleted-lattice}
identifies the quotient with
\eqn{\sO_M/\sum_{\xi,u}\Zp(\xi^u-u^n\xi).}
Present $\sO_M$ on symbols $[\xi]$ for $\xi\in\mu_{p^a}$.
For $a>0$, choosing a primitive root identifies this
presentation with
\eqn{\Zp[T]/(T^{p^a}-1)\twoheadrightarrow
 \Zp[T]/(\Phi_{p^a}(T)),\qquad
 \Phi_{p^a}(T)=\sum_{i=0}^{p-1}T^{i p^{a-1}}.}
Thus the only relations needed are
$\sum_{\eta\in\mu_p}[\eta\xi]=0$. For $a=0$ there are none.

First impose $[\xi^u]=u^n[\xi]$. Each orbit of roots of
exact order $p^b$ contributes one generator $x_b$ with
annihilator generated by
\eqn{\{u^n-1:u\in\Zp^\times,\ u\equiv1\bmod p^b\}.}
Indeed choose a primitive root in the orbit and use the
relations to express every root in terms of it. Changing
the representative of a unit gives precisely the indicated
relations. For $b=0,1$ this ideal is $(p^{l_b})$, by the
decomposition of units into roots of unity and principal
units and the binomial expansion. For $p=2$ use
$\Zp^\times=\{\pm1\}\times(1+4\Zp)$. This proves the
case $a=0$.

If $a>0$, the relation on $\mu_p$ is
\eqn{x_0+\left(\sum_{u\in\mu_{p-1}}u^n\right)x_1=0,}
using Teichm\"uller representatives. The sum is zero when
$p-1\nmid n$ and $p-1$ otherwise. Thus eliminating $x_0$
imposes no further relation on $x_1$. For $b\ge2$ the
stabilizer ideal is $(p^{b+t})$. All cosets of $\mu_p$
in the orbit are conjugate, so it remains to impose
\eqn{\left(\sum_{i=0}^{p-1}(1+i p^{b-1})^n\right)x_b=0.}
For odd $p$ the sum is $p$ modulo $p^2$ by expansion.
For $p=2$ it is $2$ modulo $4$ unless $b=2$ and $n$ is
odd, in which case $1+3^n\equiv4\bmod8$. These relations
give the asserted direct sum.}

\cor{\label{cor:abelian-density}
Let $K/\Qp$ be finite abelian. For every $n\ge2$ the
image of $\rho_{2n-1}$ is countable and dense and
$V_pK_{2n-2}(R)=0$. One can take the same cyclotomic
field $\QQ(\mu_{p^a(q-1)})$ in all weights to obtain
the density by transfer from its completion $L$ above.}

\pf{By local class field theory choose $E$ and $a$ as
above with $K\subseteq L$, replacing $f$ by a multiple
if necessary. The completion of the indicated cyclotomic
field at the chosen place is $L$. We first work over $L$.
Use the modified syntomic regulator
\eqn{r_{L,n}:K_{2n-1}(\sO_L)_\QQ\lra
 \widetilde H^1_{\rm ms}(\sO_L,n)\simeq L}
with the normalization of \cite[Definition~4.6]{bdj03fields}.
By \cite[Theorem~1.12 and Remark~1.13]{bdj03fields}, the
classes of $\xi\zeta$ over the cyclotomic field have images
$\pm(n-1)!\operatorname{Li}_n(\xi\zeta)$, since logarithms
of roots of unity vanish. Here we use localization at the
chosen prime, which induces an isomorphism on the rational
groups in question by finiteness of the positive $K$-groups
of its residue field. By Theorem~\ref{thm:cyclotomic-periods}
the images span $L$ over $\Qp$.

By \cite[\S4]{bdj03fields}, for $n\ge2$ the comparison from
syntomic to modified syntomic cohomology is an isomorphism
in degree one, compatible with Chern classes. The map from
syntomic to \'etale cohomology carries the regulator to
the \'etale regulator. By the proof of
\cite[Corollary~6.16]{tamme14relative} the composite
\eqn{H^0_{\rm dR}(L)/F^n\lra H^1_{\rm syn}(\sO_L,n)
  \lra H^1_{\et}(L,\Qp(n))}
is the Bloch--Kato exponential. Since
\eqn{\exp:L\xra{\sim}H^1_{\et}(L,\Qp(n))\qquad(n>1),}
both maps are isomorphisms by dimension. In positive $K$-degree
passing from $c_n$ to the Chern character only changes the
regulator by a nonzero rational factor.

To factor the \'etale regulator through completion, evaluate
the integral \'etale Chern class $c_n$ on the simplicial
classifying scheme on the integral Hurewicz image. This gives
compatible homomorphisms
\eqn{K_{2n-1}(\sO_L)\lra H^1_{\et}(L,\mu_{p^m}^{\otm n}).}
The groups $H^0_{\et}(L,\mu_{p^m}^{\otm n})$ are finite, so
their $\lim^1$ vanishes. Thus the values lie in the complete,
finitely generated $\Zp$-module $H^1_{\et}(L,\Zp(n))$.
After extending to the completion and inverting $p$ we get
the factorization
\eqn{K_{2n-1}(\sO_L)_\QQ\lra
 (\lim_m K_{2n-1}(\sO_L)/p^m)[1/p]\lra H^1_{\et}(L,\Qp(n)).}
By Proposition~\ref{prop:local-density} the middle space has
dimension at most $[L:\Qp]$. Its image contains the cyclotomic
regulator classes, which span the target of dimension $[L:\Qp]$.
Thus equality holds. Hence the cyclotomic classes span the rational
continuous group over $\Qp$, and their $\QQ$-span is dense.

Finally $\sO_L/p^m$ is finite free over $R/p^m$ for every
$m$. Restriction and transfer commute with reduction. By
Proposition~\ref{prop:local-density} they give continuous
$\Qp$-linear maps
\eqn{K^{\mathrm{cts}}_{2n-1}(R)_\QQ
 \xra{\mathrm{res}} K^{\mathrm{cts}}_{2n-1}(\sO_L)_\QQ
 \xra{\mathrm{Tr}} K^{\mathrm{cts}}_{2n-1}(R)_\QQ}
with composite multiplication by $[L:K]$. Transfer is
therefore onto, so the transfers of the same classes have
dense rational span. Apply \eqref{eq:local-closure} for the
vanishing and Theorem~\ref{thm:mixed-image} for countability.}

\subsection{A test by symbols on curves and surfaces}
\label{sec:curve-symbols}

For the syntomic regulator of a good reduction curve,
Besser \cite{besser00curves} compares its pairing with
holomorphic differentials with the integral of Coleman
and de Shalit. Here we work with the full degree one
de Rham class and the map to continuous $K$-theory.
We give a criterion for the image of $\rho_2$ using rational
functions, tame symbols and logarithmic differentials. We keep
$R,K,k$ as in \S\ref{sec:mixed} and put $q=|k|$. We assume
geometrically connected fibers. We may make a finite unramified
extension whenever needed. Indeed proper pushforward for this
base change commutes with reduction at every order and its
composite with pullback is multiplication by the degree.
In particular one can treat disconnected fibers componentwise
after such an extension.

Let $Y/R$ be a smooth projective curve or surface. Take a
model $Y_V$ over $V$ as in Theorem~\ref{thm:mixed-image}, put
$L=\operatorname{Frac}(V)$ and let $\eta$ be the generic point
of $Y_k$. We use finite sums
\eq{\label{eq:tame-list}
 s=\sum_i a_i\{f_i,g_i\},\qquad a_i\in\QQ,\quad
 f_i,g_i\in\sO_{Y_V,\eta}^{\times},\qquad
 \partial_xs=0\quad(x\in Y_L^{(1)}),}
where $\partial_x$ is the tame symbol with values in
$\kappa(x)^\times\otm_\ZZ\QQ$. Write $\bar s$ for the sum
obtained by reducing the units in $k(Y_k)$. Thus the functions
in the test can be taken over a countable field.

\lemm{\label{lem:tame-specialization}
For $y\in K_2(Y_k)_\QQ$ we have
\eqn{y\in\im(\sigma_2\rho_2)\quad\Longleftrightarrow\quad
 y|_\eta=\bar s\ \text{in }K^M_2(k(Y_k))_\QQ
 \text{ for some }s\text{ as in }\eqref{eq:tame-list}.}
For a curve every class in $\im\rho_2$ is represented on
some open neighborhood of $\eta$ by such a sum of products
of units, and every such sum occurs, after shrinking.}

\pf{We use localization and the coniveau spectral sequence
\cite[V.6.6, V.6.12 and V.9.5]{weibel13kbook}. By Harder's
theorem \cite[VI.6.1]{weibel13kbook} and localization,
the positive $K$-groups of smooth projective curves over $k$
are torsion, as are the groups in degrees at least two of
their function fields and affine opens. In particular
\eqn{K_2(Y_k)_\QQ\hra K_2(k(Y_k))_\QQ.}
Indeed on the diagonal for $K_2$ the positive codimension
terms are sums of $K_2$ of finite fields or of function
fields of curves over finite fields.

We work on the whole regular model $T=Y_V$. The generic
image of $K_2(T)_\QQ$ is the kernel of all the tame symbols
at points of codimension one on $T$. In fact consider
\eqn{E_1^{c,b}=\bigoplus_{x\in T^{(c)}}K_{-c-b}(\kappa(x))_\QQ
 \Longrightarrow K_{-c-b}(T)_\QQ.}
The first differential gives
\eqn{E_2^{0,-2}=\ker\biggl(K_2(k(T))_\QQ\xra{(\partial_x)}
      \bigoplus_{x\in T^{(1)}}\kappa(x)^\times\otm_\ZZ\QQ\biggr),}
where $k(T)$ denotes the function field. The duality
$R\sHom(-,\sO_T)$ preserves supports and acts on the spectral
sequence by the natural identification of $K$-theory with
that of the opposite category. For $x\in T^{(c)}$ we have
\eqn{R\Hom_{\sO_{T,x}}(\kappa(x),\sO_{T,x})\simeq L_x[-c]}
in cohomological notation, with $L_x$ a line over $\kappa(x)$.
By d\'evissage the action is $(-1)^c$ times field duality.
The latter inverts units and fixes $K_2$ by multiplicativity
and Matsumoto's theorem. We obtain a commutative square
\eqn{\xymatrix{
 E_2^{0,-2}\ar[r]^-{d_2}\ar[d]_{\id}&E_2^{2,-3}\ar[d]^{-\id}\\
 E_2^{0,-2}\ar[r]^-{d_2}&E_2^{2,-3}.
 }}
Thus $d_2=0$ on the indicated term over $\QQ$.
Every codimension three point is closed and lies over
the closed point by properness. Its residue field is finite.
Since $\dim T\le3$, we have
\eqn{E_1^{3,-4}=\bigoplus_{x\in T^{(3)}}K_1(\kappa(x))_\QQ=0,
        \qquad E_\infty^{0,-2}=E_2^{0,-2}.}

The horizontal tame symbols of \eqref{eq:tame-list} vanish
by assumption. At the only vertical divisor both entries
are units. Thus $s$ lifts to $K_2(Y_V)_\QQ$.
Conversely every algebraic class admits such an expression
at the generic point. At $\eta$ the local ring is a
discrete valuation ring with infinite residue field. Its
$K_2$ is generated by unit symbols
\cite[Propositions~4.2.1 and~4.3.3]{kerz08milnor}. For the
closed immersion $i$ of the residue field, localization gives
\eqn{K_2(\kappa(\eta))_\QQ\xra{i_*}K_2(\sO_{T,\eta})_\QQ
             \lra K_2(k(T))_\QQ,\qquad i^*i_*=0.}
The last identity follows from the resolution by
multiplication by $\varpi$. Thus two lifts of the same generic
class have the same reduction at $\eta$. For a curve
$K_2(\kappa(\eta))_\QQ=0$ by the function field calculation,
so the lifts already agree on some neighborhood by continuity.
Apply
Theorem~\ref{thm:mixed-image} and use the injection for
$K_2(Y_k)_\QQ$ to obtain the assertions.}

For a smooth $R$-scheme $T$ put
\eqn{G_2(T)=\bigl(\pi_2\operatorname{fib}(
 K^{\mathrm{cts}}(T)\ra K(T_k))\bigr)_\QQ,\qquad
 H^i(T)=H^i_{\mathrm{dR}}(T_K/K).}
For a curve $C/R$
as above and an affine open $U$ meeting $C_k$, we use
\eq{\label{eq:curve-comparison}
\xymatrix@C=36pt{
 K^{\mathrm{cts}}_2(C)_\QQ\ar[d]\ar[r]^-{\sim}&
 G_2(C)\ar[d]\ar[r]^-{\sim}& H^1(C)\ar[d]^{j_U}\\
 K^{\mathrm{cts}}_2(U)_\QQ\ar[r]^-{\sim}&G_2(U)\ar[r]^-{\sim}&
 \Omega^1_{B/K}/dB ,
}}
where $B=\Gamma(\widehat U,\sO)[1/p]$ and differentials
are continuous. The left isomorphisms follow from the
vanishing in degrees two and three on the special fibers.
For the right ones use the relative character in the
proof of Proposition~\ref{prop:parameter}, before the rescaling
in \eqref{eq:period-square}, and the norm sequence
\eqn{\HCyc^{\mathrm{cts}}[1]\lra
 \HNcyc^{\mathrm{cts}}\lra\HPcyc^{\mathrm{cts}}}
over $R$ with $p$ inverted. In degree two the fiber gives
precisely the de Rham complex in degrees $<2$ contributing
in degree one, as in \eqref{eq:mixed-sequence}. We take
the sign of the norm for which its composite from
$\HHom_0$ to $\HHom_1$ is the Connes operator $d$. Write
$\omega_z\in H^1(C)$ for the coordinate of $z$ in this
normalization.

\lemm{\label{lem:restriction-curve}
The map $j_U$ is injective. For any $R$-linear lift $F$ of
the $q$-power Frobenius on $\widehat U$ the composite
$(F^*-q^2)j_U$ is injective as well.}

\pf{The first assertion follows from
\cite[Theorem~2.3.2]{cd25injectivity} applied to a lift of the
complement of $U_k$. We give a direct proof in this case.
After finite unramified extension lift the missing points
to disjoint sections with sum $D$. We have
\eqn{\widehat U=\widehat{C\setminus D},\qquad
 H^1_{\mathrm{dR}}(C_K/K)\hra
 H^1_{\mathrm{dR}}((C_K\setminus D_K)/K),}
the injection by the residue sequence. On the affine
complement represent the class by a differential $\omega$
with poles on $D_K$. Suppose $\omega=dh$ on $\widehat U$
with $h\in B$. Multiplying by a power of $p$ we may take
$h$ integral and $\omega$ a section of $\Omega^1_{C/R}(mD)$
for some $m>0$.

At each section take a parameter $t$. Expanding modulo
$\varpi^n$ in $(R/\varpi^n)((t))$ for all $n$ gives
\eqn{h=\sum_{i\in\ZZ}b_i t^i,\quad
 b_i\in R,\quad\lim_{i\ra-\infty}b_i=0,\qquad
 \sum_i ib_i t^{i-1}dt=\omega\in t^{-m}R[[t]]dt.}
If $i<1-m$ then $ib_i=0$, whence $b_i=0$ by torsion
freeness. Thus the pole orders are uniformly bounded.
By faithful flatness of the local completions the reductions
extend uniquely, and formal functions gives
\eqn{(h\bmod\varpi^n)_n\in\lim_n H^0(C(n),\sO_{C(n)}(mD))
       \simeq H^0(C,\sO_C(mD)).}
The derivative of this section agrees with $\omega$ off
$D$ by $\varpi$-adic separatedness at the generic point
of the special fiber. This proves the first assertion.

By \cite[Construction~4.7, (24)]{ammn22square} the map
we have a commutative square after scalar extension to $K$
\eqn{\xymatrix{
 H^1(C)\ar[r]^-{j_U}\ar[d]_{\Phi-q^2}&
 \Omega^1_{B/K}/dB\ar[d]^{F^*-q^2}\\
 H^1(C)\ar[r]_-{j_U}&\Omega^1_{B/K}/dB .
 }}
By Poincar\'e duality an eigenvalue $q^2$ of $\Phi$ would
give the eigenvalue $q^{-1}$, impossible since $\Phi$
preserves the crystalline lattice.}

\prop{[The image on a curve]\label{thm:curve-symbol-test}
An element $z\in K_2^{\mathrm{cts}}(C)_\QQ$ belongs to
$\im\rho_2$ if and only if there exist a sum
\eqref{eq:tame-list} for $C_V$, an affine open $U$ as
above on which all the functions are units, and a Frobenius
lift $F$ such that, with $\ell_F(f)=\log(F^*f/f^q)$,
we have in $\Omega^1_{B/K}/dB$
\eq{\label{eq:curve-logarithms}
 (F^*-q^2)j_U(\omega_z)=
 \sum_i a_i\bigl(\ell_F(f_i)\,d\log(F^*g_i)
        -q\ell_F(g_i)\,d\log f_i\bigr).}}

\pf{Such lifts of Frobenius exist by formal smoothness,
and the logarithms converge since the quotients are $1$
modulo $\varpi$. We compute the right side directly in the
relative character. For a dagger lift the form divided by
$-q^2$ is the modified syntomic cup product of
\cite[(5.1)--(5.2)]{bdj12curves} with $\gamma=0$.

Under the outer square of \cite[Proposition~4.10, (25)]{ammn22square}
the relative class of a unit $h\equiv1\bmod\varpi$ maps
to $\log h$ in continuous cyclic homology in degree zero.
Indeed take $h=1+\varpi t$ on $\operatorname{Spf} R\langle t\rangle$.
This is also the completion of
$\Spec R[t,(1+\varpi t)^{-1}]$, so the algebraic trace
of the unit computes its continuous trace.
If its image is $b(t)\in K\langle t\rangle$, the norm
followed by the projection to Hochschild homology gives
\eqn{db=d\log(1+\varpi t),\qquad b(0)=0}
by the Connes operator and the Dennis trace of a unit.
Since $\ker d=K$, we get $b=\log(1+\varpi t)$. Pull back
along $t\mpt(h-1)/\varpi$. By multiplicativity of the square
and linearity of the norm sequence over negative cyclic
homology, multiplication on the right by $[g]$ gives
\eqn{\xymatrix@C=34pt{
 \HHom_0=B\ar[r]^-{\cdot\,d\log g}\ar[d]_{\sim}&
 \HHom_1=\Omega^1_{B/K}\ar[d]\\
 \HCyc_0=B\ar[r]^-{\cdot\,[g]}&
 \HCyc_1=\Omega^1_{B/K}/dB .
 }}
Here we use the continuous groups with $p$ inverted.
The upper map uses the underlying Hochschild class of $[g]$.
Thus $[h][g]$ maps to $\log h\,d\log g$ modulo exact forms.
By bilinearity and graded commutativity,
\aln{(F^*-q^2)([f][g])
   &=[F^*f/f^q][F^*g]+q[f][F^*g/g^q]\\
   &=[F^*f/f^q][F^*g]-q[F^*g/g^q][f].}
The identity proves necessity by Lemma~\ref{lem:tame-specialization}.
Conversely the sum comes from an algebraic class after shrinking $U$.
The lift $F$ restricts to the smaller formal open since it
fixes the underlying points. Lemma~\ref{lem:restriction-curve}
applied there proves equality with $z$.}

We shall need the action of correspondences between curves.
All maps induced by kernels act on the relative groups
$G_2$ as well as on continuous and algebraic $K$-theory.
Indeed the pairings on spectra for the projections and
perfect kernels commute with restriction by derived base
change. Taking limits and relative fibers gives a pairing
\eqn{K_0(T\times_R T')\otm_\ZZ G_2(T)\lra G_2(T')}
for smooth projective $T,T'$ over $R$. On $G_2$ the maps are
$\Qp$-linear since the relative spectra before rationalization
are $p$-complete, as in Proposition~\ref{prop:parameter}.

\lemm{\label{lem:curve-kernel-action}
Let $C,D$ be smooth projective curves over $R$ with
geometrically connected fibers. For $P\in K_0(C\times_R D)_\QQ$
the map $G_2(C)\ra G_2(D)$ corresponds under
\eqref{eq:curve-comparison} to the action of
$c_1(P_K)$ from $H^1(C)$ to $H^1(D)$.}

\pf{Let $\eta$ be the generic point of $D_k$ and put
$S=C\times_R\Spec\sO_{D,\eta}$. On this regular surface
we have
\eqn{K_0(S)\xra[\sim]{(\rank,\det)}
                   \ZZ\oplus\Pic(S).}
Indeed the filtration by codimension of support gives
\eqn{\bigoplus_{x\in S^{(2)}}\ZZ[\kappa(x)]
       \lra K_0(S)\xra{(\rank,\det)}\ZZ\oplus\Pic(S)\lra0.}
By properness every closed point $x$ lies in the special
fiber. Take a parameter $u$ there and lift it to $\sO_{S,x}$.
Then $(\varpi,u)$ is a regular system of parameters. The
closure $W$ of the prime $(u)$ is integral and horizontal,
with
\eqn{\sO_{W,x}=\sO_{S,x}/(u),\qquad
        \mathfrak m_{W,x}=(\varpi).}
Thus $W$ is regular at $x$ and finite over the discrete
valuation ring by properness and quasi-finiteness. In its
semilocal coordinate ring take $t\equiv\varpi\bmod\mathfrak m_x^2$
and $t\equiv1\bmod\mathfrak m_y$ at all other closed points
by the Chinese remainder theorem. Then
\eqn{0\lra\sO_W\xra{t}\sO_W\lra\kappa(x)\lra0}
gives $[\kappa(x)]=0$ in $G_0(S)=K_0(S)$.

After clearing denominators let $M=\det P$. The equality
$P=\rank(P)+[M]-1$ on $S$ spreads to $C\times_R U$
for some open neighborhood $U$ of $\eta$. The constant
kernel acts through $G_2(\Spec R)=0$. By base change
and Lemma~\ref{lem:restriction-curve} on $D$, it suffices
to compute the action of $[M]-1$.

We may extend the residue field since comparison commutes
with pullback. Choose $N$ sufficiently ample on the product.
We take smooth geometrically connected divisors over $R$
\eqn{D_1\in|MN|,\quad D_0\in|N|,\qquad
 M=\sO(D_1-D_0),\qquad v_i:D_i\lra D}
with $v_i$ generically separable on the special fiber.
Indeed over $\bar k$ take general members by Bertini. For
either system $|L|$ the incidence variety of pointed members
is a projective bundle over the product. The condition
\eqn{d(p_2|_H)_x:T_xH\xra{\sim}T_{p_2(x)}D_{\bar k}
        \qquad(x\in H,\ H\in|L|)}
is open and nonempty by separation of first jets. Thus it
holds at a point of a smooth geometrically connected member.
Descend to a finite extension and lift the sections by Serre
vanishing. On each fiber $v_i$ is nonconstant by ampleness,
hence finite flat between smooth curves. Properness and the
fiberwise criterion for flatness give finiteness and flatness
over $D$.

The divisor sequences give in $K_0(C\times_R D)$
\aln{[M|_{D_1}]&=[M]-[N^{-1}],\qquad [\sO_{D_0}]=1-[N^{-1}],\\
 [M]-1&=[M|_{D_1}]-[\sO_{D_0}],}
where we include the pushforwards. Tensoring by a line
bundle acts trivially on $G_2(D_1)$, by triviality near
the generic point of the special fiber and
Lemma~\ref{lem:restriction-curve}. Thus it suffices to
compare the actions $v_*u^*$ for the two projections
$u:D_i\ra C$ and $v:D_i\ra D$. Pullback is natural.
Choose an affine $U\subset D$ meeting the special fiber
over which $v$ is \'etale. Put $U'=v^{-1}U$ and write
$B,B'$ for the completed coordinate rings with $p$ inverted.
We claim that the square
\eqn{\xymatrix@C=36pt{
 G_2(U')\ar[r]^-{\sim}\ar[d]_{v_*}&
 \Omega^1_{B'/K}/dB'\ar[d]^{\operatorname{Tr}_{B'/B}}\\
 G_2(U)\ar[r]^-{\sim}&\Omega^1_{B/K}/dB
 }}
commutes. After finite \'etale surjective base change
$W\ra U$ splitting $U'$, both vertical arrows are addition
by base change. Pullback on completed de Rham cohomology
is injective since trace commutes with $d$ and its composite
with pullback is multiplication by $\deg(W/U)$.
The proper cohomological pushforward restricts to the
same trace, first on $U_K$ by the usual trace formula for
finite \'etale maps, then on $\widehat U$ by completion.
Apply Lemma~\ref{lem:restriction-curve} once more.}

Let $X/R$ be a smooth projective surface with geometrically
connected fibers. After a finite
unramified extension choose a smooth geometrically connected
ample section $i:C\hra X$ by Bertini as above. Put
\eqn{L_C=i_*i^*:H^1(X)\xra{\sim}H^3(X).}
Choose a rational divisor $\Lambda$ on $X\times_R X$
whose action from $H^3(X)$ to $H^1(X)$ is $L_C^{-1}$.
Indeed hard Lefschetz and Poincar\'e duality identify
the inverse, after embedding $K$ in $\CC$, with a rational
class of type $(1,1)$ under
\aln{H^1(X_\CC,\QQ)\otm H^1(X_\CC,\QQ)
   &\xra{\sim}\Hom_\QQ(H^3(X_\CC,\QQ),H^1(X_\CC,\QQ)),\\
   u\otm v&\mpt\bigl(x\mpt(\textstyle\int x u)v\bigr).}
By the Lefschetz theorem on $(1,1)$-classes it is the class
of a rational divisor. Spread its line bundles over a smooth geometrically
connected variety over $\bar K$ and specialize at a
$\bar K$-point. The classes are unchanged by constancy
of the Betti Chern class in the constant family. Descend
the divisor to $\Lambda'$ over a finite extension $K'/K$.
For the projection $f:(X\times_R X)_{K'}\ra(X\times_R X)_K$
we obtain
\eqn{\Lambda_K=[K':K]^{-1}f_*\Lambda',\qquad
 (\Lambda_K)_*=L_C^{-1},}
since the required action on de Rham cohomology is defined
over $K$. Take closures on the regular product over $R$.

Write $\Lambda=\sum_j t_j\Lambda_j$ and use the operator
\eqn{B(z)=(p_2)_*\left(p_1^*z\cdot
 \sum_j t_j([\sO(\Lambda_j)]-1)\right).}

\prop{[The image on a surface]\label{thm:surface-symbol-test}
For $z\in K_2^{\mathrm{cts}}(X)_\QQ$ the following conditions
are necessary and sufficient for $z\in\im\rho_2$.
\enmt{
\item The generic restriction of $\sigma_2 z$ equals $\bar s$
for a sum \eqref{eq:tame-list} for $X_V$.
\item Both $i^*z$ and $i^*Bz$ satisfy the test of
Proposition~\ref{thm:curve-symbol-test} on $C$.
}
In particular for $\sigma_2 z=0$ only the two curve
tests are needed.}

\pf{Necessity follows by functoriality and
Lemma~\ref{lem:tame-specialization}. By (1) subtract the
image of an algebraic class with the prescribed reduction.
We may thus assume $z\in\ker\sigma_2$. By the relative comparison in \eqref{eq:period-square}
and Hodge to de Rham degeneration the relative group in
degree two is
\eqn{G_2(X)\simeq H^1(X)\oplus H^3(X).}
Indeed only $r=2,3$ occur and the indicated Hodge
quotients are the full groups. Put $h=\dim_K H^1(X)$.
By duality $\dim_{\Qp}G_2(X)=2[K:\Qp]h$.

Consider on the relative groups
\eqn{\xymatrix@C=36pt{
 G_2(C)^{\oplus2}\ar[r]^-{(c,d)}&
 G_2(X)\ar[r]^-{(a,b)^t}&G_2(C)^{\oplus2},
 }\qquad
 \begin{array}{ll}
 a=i^*,& b=i^*B,\\
 c=Bi_*,&d=i_* .
 \end{array}}
Here $ad=0$ by self-intersection since line bundles act
trivially on $G_2(C)$. By base change and the projection
formula the correspondence inducing $ac=bd$ is the restriction
of the kernel of $B$ along $i\times i$. By
Lemma~\ref{lem:curve-kernel-action} this operator on
$H^1(C)$ is
\eqn{P=i^*L_C^{-1}i_*,\qquad P^2=P,\qquad \rank_K P=h.}
Consequently
\eqn{2[K:\Qp]h\le
 \rank_{\Qp}\begin{pmatrix}P&0\\bc&P\end{pmatrix}
 =\rank_{\Qp}\left(\binom ab(c,d)\right)
 \le\dim_{\Qp}G_2(X)=2[K:\Qp]h.}
Thus $(c,d)$ is onto and $(a,b)^t$ is injective. In particular
$\im a=\im P$. For $x\in G_2(X)$ put $y=x-cax$. Then
\eqn{ay=ax-Pax=0,\qquad b(\ker a)=\im P.}
Indeed $b$ is injective on $\ker a$, which has dimension
$[K:\Qp]h$, and $ad=0$, $bd=P$. Now $dby\in\ker a$ and
$bdby=Pby=by$, so $dby=y$. This proves
\eqn{\id=ca+db(\id-ca).}
The same identity holds on $\ker\sigma_2$ by the natural
surjection from the relative group. By (2) both $az$ and
$bz$ come from algebraic classes. All four operators preserve
algebraic images, so the identity gives $z\in\im\rho_2$.}

\section{Homological correspondences and the standard conjecture D}
\label{sec:period-kernels}

\subsection{Reduction to one curve and geometric coniveau}
\label{sec:one-curve}

Keep $K,R,k$ and the maps $\rho_j,\sigma_j$ of
\eqref{eq:mixed-arrows}. Let $X/R$ be smooth projective
of relative dimension $d$
with geometrically connected fibers. Write
\eqn{W(X)=\ker\sigma_2,\qquad
 U(X)=W(X)\cap\im\rho_2,\qquad
 Q(X)=W(X)/U(X).}
If two lifts have the same special class and one is algebraic,
the other is algebraic precisely when their difference vanishes
in $Q(X)$. We shall determine when $Q(X)$ is a direct summand
of $Q(C)$ for a single curve $C/R$ by means of correspondences.

Fix a prime $\ell\ne p$. In the following condition $N^i$
is geometric coniveau, the sum of the images of cohomology
with supports in closed subsets of codimension at least $i$:
\eq{\label{eq:odd-coniveau}
 N^i H^{2i+1}_{\et}(X_{\ol K},\Ql(i))
   =H^{2i+1}_{\et}(X_{\ol K},\Ql(i))
       \qquad(0\le i<d).}
By a kernel from $X$ to $X'$ we mean a class in
$K_0(X\times_R X')_\QQ$. We write its action on $W,U,Q$
without a subscript. These actions are well defined by
base change, and their compositions are given by convolution.

\thm{[Reduction to one curve]\label{thm:one-curve}
The following conditions are equivalent.
\enmt{
\item We have \eqref{eq:odd-coniveau}.
\item There exist a smooth projective curve $C/R$ with
geometrically connected fibers and kernels
$a:X\ra C$, $b:C\ra X$ such that $ba=1$ on $W(X)$.
\item There exist such $C,a,b$ with $ba=1$ on $Q(X)$.
}
For any pair as in (3) and any $z\in W(X)$,
\eq{\label{eq:one-curve-test}
 z\in\im\rho_2(X)\quad\Longleftrightarrow\quad
 az\in\im\rho_2(C).}
Thus the test on the right is given by \eqref{eq:tame-list}
and \eqref{eq:curve-logarithms} on a fixed curve over $R$.}

We recall the action on odd cohomology. Put
$H(X)=\bigoplus_{i=0}^{d-1}H^{2i+1}(X)$, using de Rham
cohomology. For a kernel $P:X\ra X'$ write
\eq{\label{eq:odd-action}
 P^H(x)=(p_2)_*\bigl(\chern(P_K)\,p_1^*(\Todd(T_{X_K})\,x)\bigr)
 \qquad(x\in H(X)).}
This rule preserves compositions by Grothendieck--Riemann--Roch.
Every rational Chow correspondence on the generic fibers,
allowing sums of different codimensions, acts in this way.
Indeed the rational Chern character on the smooth generic
product is an isomorphism and the Todd factor is invertible.
Localization gives the surjection
\eqn{K_0(X\times_R X')\lra K_0(X_K\times_K X'_K)}
by regularity. Between curves \eqref{eq:odd-action} is
the action of $c_1(P_K)$, since the other terms give zero
on $H^1$. In particular by Lemma~\ref{lem:curve-kernel-action}
we have
\eq{\label{eq:odd-curves}
 \omega_{Pz}=P^H(\omega_z)\qquad(X,X'\text{ curves}).}
Here $\omega$ is the unrescaled coordinate of
\eqref{eq:curve-comparison}. In the proof of the theorem
we apply this formula only to composites between curves.

Choose an embedding $K\hra\CC$. For $0\le i<d$ let $J_i/K$
be the distinguished model of the algebraic intermediate
Jacobian in degree $2i+1$ of \cite[Theorem~A]{acmv20distinguished},
and put $J=\prod_i J_i$. By that theorem there are cycles
\eqn{\Gamma_i\in\CH^{\dim J_i+i}(J_i\times_K X_K)_\QQ}
inducing isomorphisms
\eqn{H^1_{\et}((J_i)_{\ol K},\Ql)
 \xra{\sim}N^iH^{2i+1}_{\et}(X_{\ol K},\Ql(i)).}
In particular the inertia action on $H^1_{\et}((J_i)_{\ol K},\Ql)$
is trivial by smooth proper base change for $X$ and $\ell\ne p$.
Thus $J_i$ has good reduction by the N\'eron--Ogg--Shafarevich
criterion \cite[Theorem~1]{st68good}. Put
\eqn{V_i=\im\bigl(H^1_{\mathrm{dR}}(J_i/K)
   \xra{(\Gamma_i)_*}H^{2i+1}(X)\bigr).}
By comparison $\dim_K V_i=2\dim J_i$ and the Hodge types
of $V_i\otm_K\CC$ are $(i,i+1),(i+1,i)$. We use only the
maps from the $J_i$, without assuming an algebraic splitting
of the coniveau filtration.

In the exact sequence
\eqn{K_3(X_k)_\QQ\xra{\partial}G_2(X)
   \lra K^{\mathrm{cts}}_2(X)_\QQ\xra{\sigma_2}K_2(X_k)_\QQ}
the boundary factors by \eqref{eq:period-square} through
$\pi_3 B(X_k)\ra\pi_3 P(X_k)$. As $\pi_3 B(X_k)=0$, we have
$\partial=0$. The comparison on relative groups is $\Qp$-linear
since it is induced by the $p$-completed square before inverting
$p$. Thus
\eqn{W(X)\simeq G_2(X)\simeq\bigoplus_{i=0}^{d-1}
             H^{2i+1}(X)/F^{i+2}}
as $\Qp$-vector spaces, and the actions on $W$ are
$\Qp$-linear. We do not need to identify these actions
on the displayed Hodge quotients.

\lemm{\label{lem:odd-rank}
For any curve $C$ as in Theorem~\ref{thm:one-curve} and
kernels $a:X\ra C$, $b:C\ra X$, we have
\eq{\label{eq:odd-rank}
 \rank_{\Qp}(ab\mid W(C))
 \le [K:\Qp]\sum_i\dim_K V_i
 \le \dim_{\Qp} W(X).}
The second inequality is an equality if and only if
\eqref{eq:odd-coniveau} holds.}

\pf{For a cycle in $C_K\times_K X_K$ of codimension $i+1$,
the projection of its support to $X_K$ has codimension at
least $i$. Hence the degree $2i+1$ component of $b^H$ takes
values in $V_i$, by \'etale comparison and the description
of $\im(\Gamma_i)_*$. By \eqref{eq:odd-curves} we have
\eqn{\rank_{\Qp}(ab\mid W(C))
  =[K:\Qp]\rank_K(a^H b^H)
  \le [K:\Qp]\sum_i\dim_K V_i.}

By the relative comparison above,
\eqn{\dim_{\Qp} W(X)=[K:\Qp]\sum_i
 \dim_K\bigl(H^{2i+1}(X)/F^{i+2}\bigr).}
By the Hodge types of $V_i$ we have an exact sequence
\eqn{0\lra V_i\lra H^{2i+1}(X)/F^{i+2}
 \lra \bigl(H^{2i+1}(X)/V_i\bigr)/F^{i+2}\lra0.}
Under Betti comparison the quotient $H^{2i+1}(X)/V_i$ comes
from a rational Hodge structure. If nonzero it has by Hodge
symmetry a nonzero component of first index at most $i$.
Thus the last term vanishes precisely when $V_i=H^{2i+1}(X)$.
By comparison this gives the assertion on equality.}

\lemm{\label{lem:jacobian-split}
For any $X$ there are a curve $C/R$ as in
Theorem~\ref{thm:one-curve} and a kernel $b:C\ra X$ with
$\im b^H=\bigoplus_i V_i$. If \eqref{eq:odd-coniveau}
holds there is also a kernel $a:X\ra C$ with
\eqn{b^H a^H=1_{H(X)},\qquad a^H b^H=j r,}
where $j:H^1_{\mathrm{dR}}(J/K)\hra H^1(C)$ and its
retraction $r$ are induced by rational correspondences
over $K$.}

\pf{If $J=0$, take $\PP^1_R$ and zero kernels.
Otherwise choose a smooth complete intersection curve
$C$ in the abelian scheme of $J$, taking the whole scheme
if $\dim J=1$. Indeed on the closed fiber apply
\cite[Theorem~1.1]{poonen04bertini} successively in a
projective embedding. Lift each hypersurface equation
to $R$ to obtain
\eqn{C=\mathcal J\cap H_1\cap\cdots\cap H_{\dim J-1},}
where $\mathcal J/R$ is the abelian scheme. Smoothness
follows from the relative Jacobian criterion along the
closed fiber and properness.
Geometric connectedness follows from connectedness of
ample divisors in dimension at least two and smoothness.
By weak Lefschetz, restriction gives the injection $j$.

The map $\operatorname{Jac}(C_K)\ra J$ on Albanese varieties
induces $j$. By Poincar\'e reducibility over $K$ we have
\eqn{\xymatrix@C=36pt{
 H^1_{\mathrm{dR}}(J/K)\ar@<.6ex>[r]^j&
 H^1(C)\ar@<.6ex>[l]^r
 }\qquad rj=1,}
where $r$ comes from a homomorphism up to isogeny in the
opposite direction. In particular $r$ is induced by a divisor
on $C_K\times_K J$. Likewise the actions of divisors on
$C_K\times_K C_K$ on $H^1(C)$ are precisely those of
rational endomorphisms of the Jacobian.

Indeed, for $D=J,C_K$ a divisor on $C_K\times_K D$ modulo
pullbacks gives a map to the Picard variety of the other
factor after choosing base points. The Poincar\'e bundle
gives the inverse construction, using the canonical principal
polarization of $\operatorname{Jac}(C_K)$. For homomorphisms
over $K$ one can choose the points over a finite extension
and take normalized trace.

Use the projections of $J$ to its factors and the inclusions
at the origins of the other factors to form
\eqn{g=\bigoplus_i(\Gamma_i)_*:H^1_{\mathrm{dR}}(J/K)
   \hra H(X),\qquad \im g=\bigoplus_i V_i.}
By \eqref{eq:odd-action} choose $b$ realizing $gr$. This
proves the first assertion. Under \eqref{eq:odd-coniveau},
$g$ is an isomorphism. Choose a kernel $a_0$ realizing the
transpose of the Chow correspondence for $gr$. Then
\eqn{\int_{X_K} b^H(x)\,y=\int_{C_K}x\,a_0^H(y)
 \qquad(x\in H^1(C),\ y\in H(X)).}
By Poincar\'e duality $a_0^H$ is injective. Hence
\eqn{T=a_0^H b^H:H^1(C)\lra H^1(C),\qquad
 \ker T=\ker r.}
The endomorphism $T$ comes from a divisor by composition.
By the preceding splitting there is an endomorphism $S$
induced by a divisor with $TST=T$. Since $\im(1-ST)\subset
\ker T=\ker r$, we have $rST=r$. Compose $a_0$ on the left
with a kernel realizing $jrS$ to obtain $a$. Then
\eqn{a^H b^H=jrST=jr,\qquad b^H a^H b^H=grjr=gr=b^H.}
As $b^H$ is surjective, $b^H a^H=1$.}

\pf{[Proof of Theorem~\ref{thm:one-curve}]
Assume (1) and take $a,b$ from
Lemma~\ref{lem:jacobian-split}. By \eqref{eq:odd-curves}
the endomorphism $ab$ of $W(C)$ is idempotent of rank
$[K:\Qp]\dim_K H(X)=\dim_{\Qp} W(X)$. Thus $a$ is
injective and $b$ is surjective. The equality
$a(ba-1)b=0$ gives (2). Clearly (2) implies (3).

Suppose (3) holds. Then
\eqn{(ba-1)W(X)\subset U(X).}
The left hand side is a $\Qp$-subspace and the right
hand side is countable by Theorem~\ref{thm:mixed-image}.
Hence $ba=1$ on $W(X)$. Now $ab$ has rank
$\dim_{\Qp}W(X)$ on $W(C)$, so Lemma~\ref{lem:odd-rank}
gives (1). The criterion \eqref{eq:one-curve-test}
follows by applying $a$ and $b$ to algebraic classes.
This proves Theorem~\ref{thm:intro-one-curve}(2) as well.}

\cor{[Action of kernels]\label{cor:odd-functor}
On schemes satisfying \eqref{eq:odd-coniveau} there is
a unique natural isomorphism of $\Qp$-vector spaces
\eqn{\theta_X:W(X)\xra{\sim}H(X)}
for all kernels acting by \eqref{eq:odd-action}, whose
value on curves is \eqref{eq:curve-comparison}.
For the kernels of Lemma~\ref{lem:jacobian-split} we have
\eqn{\theta_X(U(X))=b^H\omega_{U(C)},\qquad
 Q(X)\xra[\sim]{a} (jr)\bigl(H^1(C)/\omega_{U(C)}\bigr),}
where $\omega_{U(C)}$ denotes the subspace over $\QQ$ of
coordinates of algebraic classes on $C$.}

\pf{Use the diagram
\eqn{\xymatrix@C=32pt{
 W(C)\ar@{->>}[r]^b\ar[d]_{\omega}&
 W(X)\ar@{^(->}[r]^a\ar@{-->}[d]^{\theta_X}&
 W(C)\ar[d]^{\omega}\\
 H^1(C)\ar@{->>}[r]_{b^H}&H(X)\ar@{^(->}[r]_{a^H}&H^1(C).
 }}
The outer square commutes by \eqref{eq:odd-curves}.
Both rows have surjective first and injective second arrow.
Thus $\theta_X=b^H\omega a$ is the unique isomorphism
making both squares commute. Given a kernel $P:X\ra X'$,
apply \eqref{eq:odd-curves} to $a'Pb$ for the two choices
of curves. We obtain
\eqn{(a')^H\theta_{X'}Pb=\omega a'Pb
  =(a')^HP^Hb^H\omega=(a')^HP^H\theta_X b.}
Cancel $(a')^H$ on the left and $b$ on the right.
Taking $P=1$ gives independence of the choices. The formulas
follow from $ba=1$ and $a^H b^H=jr$ since both kernels
preserve algebraic classes.}

\cor{\label{cor:odd-category}
Form the additive category generated by the objects
$Q(X)$ indexed by the
$X$ satisfying \eqref{eq:odd-coniveau}, taking as morphisms
only the maps induced by rational kernels. Its idempotent
completion is equivalent to the opposite of the isogeny
category of abelian varieties over $K$ with good reduction.
Under this equivalence $Q(X)$ corresponds to $\prod_i J_i$.}

\pf{By Theorem~\ref{thm:one-curve} curves generate after
idempotent completion. A kernel between curves acts by
zero on $Q$ if and only if it acts by zero on $W$, by
the same countability argument. By \eqref{eq:odd-curves}
and the description of divisors in the proof of
Lemma~\ref{lem:jacobian-split} we obtain
\eqn{\Hom(Q(C),Q(D))\simeq
 \Hom_K(\operatorname{Jac}(D_K),\operatorname{Jac}(C_K))_\QQ.}
Here the action on first cohomology is faithful by Betti
comparison. Composition corresponds to composition in
the opposite order. Good reduction is preserved under
isogenies and direct factors by \cite[Theorem~1]{st68good}.
Every abelian variety with good reduction occurs as a
factor by the same complete intersection construction.
The projector $jr$ identifies the factor for $X$.}

We now drop \eqref{eq:odd-coniveau}. Marcolli and Tabuada
\cite[Theorems~1.3 and~1.7]{mt14jacobians} construct a
Jacobian functor on noncommutative Chow motives. Over an
algebraically closed subfield of $\CC$ they identify its
value on a smooth projective scheme up to isogeny under
a nondegeneracy hypothesis on the pairings between the
parts of odd cohomology generated by curves. We use the
rank of the same pairings, allowing a radical, to compute
a summand of the obstruction group over $R$.

Let $\cA$ be the idempotent completion of the additive
hull of the category with objects indexed by all $X$ as
above and morphisms the maps on $Q$ induced by kernels. Use $\cB$
for the full additive subcategory generated by the curves
and their direct summands. Thus $\cB$ is the category of
Corollary~\ref{cor:odd-category}. A map induced by a
kernel acts by zero on $Q$ if and only if it acts by zero
on $W$, since its image on $W$ would lie in a countable
subspace. Hence $W$ gives a faithful functor on $\cA$.
We measure the rank of an idempotent by the $\Qp$-dimension
of its image under $W$.

Write $V=\bigoplus_i V_i\subset H(X)$ and put
\eqn{m_X=\rank_K\left(V\times V\lra K,\quad
                  (x,y)\mpt\int_{X_K}x\,y\right).}
Equivalently this is the sum over $i$ of the ranks of
the pairings between $V_i$ and $V_{d-1-i}$.

\thm{[The largest summand from curves]\label{thm:largest-curve}
There is an idempotent $e$ on $Q(X)$ induced by a kernel
such that $eQ(X)\in\cB$ and
\eq{\label{eq:curve-residual}
 v(1-e)u=0\qquad
 (B\xra{u}Q(X)\xra{v}B',\quad B,B'\in\cB).}
Its rank is $[K:\Qp]m_X$. Every direct summand of $Q(X)$
belonging to $\cB$ is isomorphic to a direct summand of $eQ(X)$.
The object $eQ(X)$ represents on $\cB$ the functor
\eq{\label{eq:curve-quotient}
 B\mpt
 \frac{\Hom_{\cA}(B,Q(X))}
 {\{u:vu=0\text{ for all }v:Q(X)\ra B',\ B'\in\cB\}}.}
In particular the representing object is functorial in
$Q(X)$ and is independent of $e$ up to unique isomorphism
compatible with the representation.}

\pf{Take $b:C\ra X$ as in Lemma~\ref{lem:jacobian-split}
with $\im b^H=V$, and choose $a_0:X\ra C$ realizing
the transpose of this Chow correspondence. Then
$\ker a_0^H=V^\perp$. By \eqref{eq:odd-curves} the
endomorphism $T=a_0 b$ on $W(C)$ acts on $H^1(C)$ by
$a_0^H b^H$. Thus
\eqn{\ker T^H=(b^H)^{-1}(V\cap V^\perp),\qquad
  \rank_K T^H=\dim_K V-\dim_K(V\cap V^\perp)=m_X.}
By Poincar\'e
reducibility choose a rational endomorphism of the
Jacobian giving a kernel $S$ on $C$ with
\eqn{TST=T,\qquad STS=S}
on $W(C)$. Namely invert $T$ between a complement of its
kernel and its image, and take zero on a complement of
its image. It follows that
\eqn{e=bSa_0,\qquad e^2=bSTS a_0=e}
on $W(X)$ and hence on $Q(X)$. The maps $a_0$ and $bS$
identify the images of $e$ and $TS$, since
\eqn{(bS)a_0=e,\qquad a_0(bS)=TS,\qquad
 (bS)(TS)=bS,\qquad (TS)a_0=a_0 e.}
Thus $eQ(X)\in\cB$ and its rank is $[K:\Qp]m_X$.

It suffices to check \eqref{eq:curve-residual} for curves
and actual kernels $u,v$. By the support argument in
Lemma~\ref{lem:odd-rank}, $\im u^H\subset V$, and application
to the transpose of the Chow correspondence of $v$ gives
$V^\perp\subset\ker v^H$. Since
\eqn{a_0^H(1-b^H S^H a_0^H)b^H=T^H-T^H S^H T^H=0,}
the middle operator carries $V$ into $V^\perp$. Thus
$v^H(1-b^H S^H a_0^H)u^H=0$. Apply
\eqref{eq:odd-curves} to the composite between curves.
If $vu=1_B$, then $veu=1_B$, proving the summand assertion.

Finally consider the surjection
\eqn{\Hom_{\cA}(B,Q(X))\lra\Hom_{\cB}(B,eQ(X)),
 \qquad u\mpt eu.}
Its kernel is the denominator in \eqref{eq:curve-quotient}.
Indeed $eu=0$ gives $vu=v(1-e)u=0$ by
\eqref{eq:curve-residual}, and conversely take for $v$ the
projection to $eQ(X)$. Postcomposition preserves the
denominator. Yoneda gives the asserted functoriality without
a functorial choice of the idempotent on $Q(X)$.}

\eg{\label{eg:odd-complete}
For a smooth projective threefold it suffices that $H^3$
on the geometric generic fiber be supported on a divisor.
Indeed $H^1$ has coniveau zero and an ample class $h$ gives
\eqn{h^2:H^1_{\et}(X_{\ol K},\Ql)
 \xra{\sim}H^5_{\et}(X_{\ol K},\Ql(2))}
by hard Lefschetz. Thus $H^5$ has coniveau at least two.
More generally Theorem~\ref{thm:one-curve} applies to smooth
complete intersections of odd dimension and Hodge level one,
including cubic threefolds and cubic fivefolds.
In fact the only odd cohomology is in the middle degree
by weak Lefschetz and duality. The Abel--Jacobi map onto
the intermediate Jacobian is surjective in these cases
by \cite[\S6]{acmv20distinguished}. Hence the dimension
of $H^1$ of the distinguished model equals the middle
Betti number and \eqref{eq:odd-coniveau} follows by
\cite[Theorem~A]{acmv20distinguished}.

Conversely if some $H^{2i+1}$ contains a nonzero Hodge
component of first index greater than $i+1$, then
\eqref{eq:odd-coniveau} fails by the Hodge types of $V_i$.
For example, no such retraction on $Q$ exists for a
smooth quintic threefold with good reduction, since
$H^{3,0}\ne0$ by adjunction.}

\subsection{The action of kernels on relative periods}

Let $X,Y$ be smooth projective over $R$ as in
\S\ref{sec:mixed}. In this subsection and
\S\ref{sec:ker-detect} we allow disconnected geometric
fibers. The formulas involving the relative dimension
are taken on each open and closed part of constant
relative dimension. For $j>0$ put
\eqn{W_j(X)=\ker\sigma_j,\quad U_j(X)=W_j(X)\cap\im\rho_j,
 \quad Q_j(X)=W_j(X)/U_j(X).}
Thus $Q_2=Q$. A kernel $P\in K_0(X\times_R Y)_\QQ$
acts on these groups by proper base change at each order.
We use the sum of Chow correspondences
\eq{\label{eq:kernel-class}
 \gamma(P)=\chern(P_K)p_1^*\Todd(T_{X_K})
   =\sum_l\gamma_l(P),\qquad
 \gamma_l(P)\in\CH^l(X_K\times_K Y_K)_\QQ.}
Write $d=\dim X_K$ and $H^a(X)=H^a_{\mathrm{dR}}(X_K/K)$.

\prop{[Relative periods and correspondences]\label{thm:ker-rr}
For every $j>0$ we have the commutative square
\eq{\label{eq:rr-square}
 \xymatrix@C=45pt{
 W_j(X)\ar[r]^{P_*}\ar[d]_{\omega_j}^{\sim}&
 W_j(Y)\ar[d]^{\omega_j}_{\sim}\\
 D_j(X)\ar[r]_{\gamma(P)_*}&D_j(Y).
 }}
Here $\omega_j$ is restricted from Theorem~\ref{thm:period-coordinates}.
More precisely, for $s=r+l-d$ the contribution of $\gamma_l(P)$ is
\eqn{H^{2r-j-1}(X)/F^r\lra H^{2s-j-1}(Y)/F^s,\qquad
 x\mpt(p_2)_*(p_1^*x\cdot\gamma_l(P)).}
In particular the action on $W_j$ is $K$-linear in these coordinates.}

We first compare the relative spectra. In addition to
pullbacks we shall need naturality for the functors
\eqn{\Phi_P:\Perf(X)\lra\Perf(Y),\qquad
 B\mpt R(p_2)_*(p_1^* B\otm P).}

\lemm{\label{lem:ker-orbit}
Put $G_X=\operatorname{fib}(K^{\mathrm{cts}}(X)\ra K(X_k))$.
The comparison of \cite[Proposition~4.10]{ammn22square}
on horizontal fibers gives an equivalence
\eq{\label{eq:ker-orbit}
 (G_X)_\QQ\simeq\Sigma\HCyc(X_K/K)}
natural for perfect kernels over $R$. On the right we use the
functor on cyclic homology induced by the generic kernel.}

\pf{We follow the construction of \cite[Corollary~2.10, Theorem~2.12
and (23)--(25)]{ammn22square}, keeping the maps on categories of
perfect complexes. The cyclotomic trace and reduction give
\aln{(G_X)_\QQ
 &\simeq\operatorname{fib}\bigl(
 \operatorname{TC}^{\mathrm{cts}}(X;\Qp)\ra
 \operatorname{TC}(X_k;\Qp)\bigr)\\
 &\simeq\operatorname{fib}\bigl(
 \operatorname{TC}(X;\Qp)\ra\operatorname{TC}(X/p;\Qp)\bigr).}
Indeed the relative terms before rationalization are
$p$-complete as in Proposition~\ref{prop:parameter}. For the
first equivalence apply (23) at each order, using nilpotent
reduction to $X_k$. For the second use
\cite[Corollary~3.8 and Proposition~4.2]{ammn22square} for
$X_k\hra X/p$ and completion, respectively. For a reduction
$R\ra R'$ put $X'=X_{R'}$, $Y'=Y_{R'}$. Derived base change
gives the commutative square
\eqn{\xymatrix{
 \Perf(X)\ar[r]^-{\Phi_P}\ar[d]&\Perf(Y)\ar[d]\\
 \Perf(X')\ar[r]^-{\Phi_{P_{R'}}}&\Perf(Y').
}}
Thus the comparison maps commute with $\Phi_P$. We check
that they are equivalences by Zariski descent from affines.

Put $M=\operatorname{THH}(\Perf(X);\Zp)$, bounded below
by finite affine descent. In the following comparison we
complete at $p$ and write $\mathbb S$ for the sphere.
Consider the natural maps
\aln{M\otm_{\mathbb S}\operatorname{THH}(\FF_p)
   &\lra\operatorname{THH}(\Perf(X/p);\Zp),\\
 M\otm_{\mathbb S}\ZZ&\lra\HHom(\Perf(X)/R;\Zp).}
The first is cyclotomic and comes from exterior product
followed by passage to the product over $\ZZ$. For
$B\in\Perf(X)$ and $V\in\Perf(\FF_p)$, base change and
the projection formula give
\eqn{\Phi_{P_{R/p}}(B|_{X/p}\otm_{\FF_p} V)
   \simeq\Phi_P(B)|_{Y/p}\otm_{\FF_p} V,}
where $P_{R/p}$ is the reduction of $P$ modulo $p$.
The second map is circle equivariant and given by
linearization followed by change of base to $R$, natural
for $R$-linear exact functors. Thus both maps commute with
the kernel functors, using the symmetric monoidal
construction of topological Hochschild homology on stable
categories \cite[Constructions~2.5--2.6]{mathew20kaledin}.

The first map induces an equivalence on $\operatorname{TC}(-;\Qp)$,
the second on $p$-completed circle orbits after inverting $p$.
For a finite affine cover use the descent diagram over the
finite poset of nonempty subsets. Tensoring with a fixed
spectrum and taking orbits preserve these limits by exactness.
For $X=\Spec A$, the first assertion is the comparison for
\eqn{A\otm_{\mathbb S}\FF_p\lra A/p}
in \cite[Proposition~2.22 and Definition~2.14]{ammn22square},
since $A$ is $p$-torsion free. For the second use the proof
of \cite[Theorem~2.12]{ammn22square} for linearization over
$\ZZ$, then the proof of \cite[Proposition~4.10]{ammn22square}
for change of base to $R$. This step uses only orbits, so
requires no exchange of rationalization and circle fixed points.

Put $M'=M\otm_{\mathbb S}\ZZ^{\mathrm{triv}}$ and
$M''=M\otm_{\mathbb S}\operatorname{THH}(\FF_p)$.
By \cite[Corollary~2.10, (14)]{ammn22square} the square
\eqn{\xymatrix@C=38pt{
 \operatorname{TC}(M';\Zp)\ar[r]\ar[d]&
 \operatorname{TC}(M'';\Zp)\ar[d]\\
 (M')^{hS^1}\ar[r]&(M')^{tS^1}
}}
is Cartesian after inverting $p$. Its top row is induced by
$\ZZ^{\mathrm{triv}}\ra\operatorname{THH}(\FF_p)$.
The unit $M\ra M\otm_{\mathbb S}\ZZ^{\mathrm{triv}}$ induces
an equivalence on $\operatorname{TC}(-;\Qp)$ by
\cite[Remark~2.4]{ammn22square}. The composite into the first
comparison above induces reduction. Taking horizontal fibers
in (14), the norm sequence gives
\eqn{(G_X)_\QQ\simeq
 \bigl(\Sigma(M\otm_{\mathbb S}\ZZ)_{hS^1}\bigr)^\wedge_p[1/p]
 \simeq\bigl(\Sigma\HHom(X/R)_{hS^1}\bigr)^\wedge_p[1/p].}
By smoothness and properness $\HHom(X/R)$ is perfect over
$R$. The orbit filtration has quotients $\HHom(X/R)[2i]$,
$i\ge0$. Thus in each degree we have only finitely many
terms, and completion leaves the homology unchanged. Flat
base change to $K$ identifies the last complex with
$\Sigma\HCyc(X_K/K)$, compatibly with the generic kernels.
On the affine intersections these are the maps of (25),
using Proposition~4.2 of loc. cit. to pass to the completed
rings, before rescaling the Hodge factors. Descending the
comparison gives \eqref{eq:ker-orbit}.}

\lemm{\label{lem:ker-HP}
In the normalization of \eqref{eq:period-square}, the action
of $P_K$ on $\HPcyc_m(X_K/K)$ is $\gamma(P)_*$ on
$\bigoplus_r H^{2r-m}(X)$. It carries the image of negative
cyclic homology into the corresponding image for $Y$.}

\pf{We use duality as in the calculation for Hochschild
homology in \cite[Theorem~2]{ramadoss10mukai}. In characteristic
zero the multiplicative Hochschild--Kostant--Rosenberg
comparison and Hodge to de Rham degeneration give
\eqn{\xymatrix@C=40pt{
 \HNcyc_m(X_K/K)\ar@{^(->}[r]\ar[d]_{\sim}&
 \HPcyc_m(X_K/K)\ar[d]^{\sim}\\
 \bigoplus_r F^r H^{2r-m}(X)\ar@{^(->}[r]&
 \bigoplus_r H^{2r-m}(X).
}}
Indeed on a smooth affine $\Spec A$ the comparison is given
by the mixed algebra of forms, using \eqref{eq:mixed-forms}
with ground field $K$ in place of $\QQ$. In the periodic complex
\eqn{\left(\bigoplus_{a\ge0}\Omega^a_{A/K}[a]\right)((u)),
 \qquad \partial=u\,d,\qquad |u|=-2,}
the power map of degree $k>0$ multiplies each $df$ by $k$
on Hochschild homology. The change of circle action sends
$u$ to $k^{-1}u$, so
\eqn{\psi^k(\omega_a u^b)=k^{a-b}\omega_a u^b,\qquad
 r=a-b.} Thus the
differential preserves the weight and the terms with $b\ge0$
have $a\ge r$. Exterior product adds the weights and is
given by wedge product. By descent this gives the filtered
de Rham product in the Adams splitting of
\cite[Construction~4.11 and proof of Proposition~4.12]{ammn22square}.
In particular de Rham K\"unneth gives the K\"unneth isomorphism
over the graded field $\HPcyc_*(K/K)$.

For a perfect complex $B$ on a smooth projective $K$-scheme,
let $c(B)$ be the image of $1$ in periodic homology under
the functor given by $B$. We check the normalization.
The classes $c(\sO(1))$ on projective spaces give a single
power series $f(h)$ in $h=c_1(\sO(1))$ by linear restriction.
The Segre embedding gives
\eqn{f(x+y)=f(x)f(y),\qquad f(0)=1.}
Thus $f(h)=\exp(\lambda h)$. To identify $\lambda$, apply
(25) of \cite[Proposition~4.12]{ammn22square} to $\sO(1)$
on $\PP^1_R$ before rescaling. The two composites are
\eqn{\xymatrix@C=32pt{
 {[\sO(1)]}\ar@{|->}[r]\ar@{|->}[d]&
 {[\sO(1)_k]}\ar@{|->}[d]\\
 c^-(\sO(1))\ar@{|->}[r]&c(\sO(1))=1+\lambda h,
}}
where $c^-$ is the negative cyclic class. Indeed the left
vertical map is natural for the functor from the unit given
by $\sO(1)$, by the comparison maps in Lemma~\ref{lem:ker-orbit}.
For the bottom row the relative Hochschild complex is
perfect. Its upper bound makes the tower computing circle
fixed points stationary in each degree, so we may invert
$p$ before taking fixed points. Use the norm sequence for
the periodic term.

The right vertical map is the crystalline character with
the scalar of the cited proposition in weight one. Thus
$\lambda$ is precisely that nonzero scalar. Multiplying the
$r$-th component by $\lambda^{-r}$ preserves products,
sending $u$ to $\lambda u$. In these coordinates
$c(\sO(1))=\exp(h)$ on every projective space.
By pullback this gives $c(B)=\chern(B)$ for globally
generated line bundles, then for all line bundles by ample
twists and for vector bundles by the splitting principle.
Additivity gives the assertion for perfect complexes.

The self-duality of $\Perf(X_K)$ has evaluation
$(B,C)\mpt R\Gamma(X_K,B\otm C)$ and coevaluation
$\sO_\Delta$, as in \eqref{eq:map}. In periodic homology
the coevaluation is
\eqn{\chern(\sO_\Delta)=\Delta_*\bigl(\Todd(T_{X_K})^{-1}\bigr)}
by Grothendieck--Riemann--Roch. Put $t=\Todd(T_{X_K})$.
The pairing $(x,y)\mpt\int_{X_K}xy\,t$ satisfies the
triangle identity, since by the projection formula
\eqn{(p_2)_*\bigl(p_1^*(xt)\cdot\Delta_*(t^{-1})\bigr)
      =(p_2\Delta)_*(xt\,t^{-1})=x.}
Here we use graded symmetry in the exterior product.
The triangle identity determines the evaluation uniquely.
Contracting against $\chern(P_K)$ gives the action of
\eqref{eq:kernel-class}, namely
\eqn{x\mpt(p_2)_*\bigl(p_1^*(xt)\cdot\chern(P_K)\bigr)
         =\gamma(P)_*x.}
The assertion on negative cyclic homology follows by
naturality, or from the filtration shift $l-d$ for a
correspondence of codimension $l$.}

\pf{[Proof of Proposition~\ref{thm:ker-rr}]
Since $\sigma_{j+1}$ is surjective by
Theorem~\ref{thm:period-coordinates}, the relative group
$\pi_j(G_X)_\QQ$ maps isomorphically to $W_j(X)$.
By Lemma~\ref{lem:ker-orbit} and the norm sequence we get
\eqn{W_j(X)\simeq
 \HPcyc_{j+1}(X_K/K)/\HNcyc_{j+1}(X_K/K)
 \simeq D_j(X).}
To identify this isomorphism with the restriction of
$\omega_j$, use the commutative square in weight $r$
\eqn{\xymatrix{
 N_r(X)\ar[r]^-{\iota}\ar[d]_{\id}&P_r(X_k)\ar[d]^{A_r}\\
 N_r(X)\ar[r]^-{A_r\iota}&P_r(X_k).
}}
On horizontal fibers the map to $S_r(X)$ of \S\ref{sec:periods}
sends $(a,b)$ to $(a,A_rb)$. For $da'=a$, formula
\eqref{eq:period-extract} gives
\eqn{A_r^{-1}[A_rb-A_r\iota(a')]
      =[b-\iota(a')]\pmod{F^r}.}
Thus $A_r^{-1}$ is applied on cohomology before passing to
the quotient. No commutation with pushforward is needed.
Lemma~\ref{lem:ker-HP} and additivity in the kernel give
\eqref{eq:rr-square}.}

For a curve only the component $r=2$ contributes to
$D_2$. With the sign of the norm in \eqref{eq:curve-comparison}
we therefore have $\omega_2(z)=\lambda^{-2}\omega_z$ on
$W_2(C)$. More generally under \eqref{eq:odd-coniveau}
we have $F^{i+2}H^{2i+1}(X)=0$. The uniqueness in
Corollary~\ref{cor:odd-functor} then gives
\eqn{\theta_X=\lambda^2\omega_2|_{W(X)}:
 W(X)\xra{\sim}H(X).}

\subsection{Detection by one elliptic curve}\label{sec:ker-detect}

We use homological equivalence on generic fibers, computed
in de Rham cohomology or, after a choice of $K\hra\CC$, in
Betti cohomology. It is independent of this choice by comparison.
Let $P:X\ra Y$ be a rational kernel. For an elliptic curve
$E/R$ write $P_E=P\boxtimes[\sO_{\Delta_E}]$, a kernel
from $X\times_R E$ to $Y\times_R E$.

\thm{[Detection by one elliptic curve]\label{thm:ker-detect}
For $j\ge2$ the map $P_*:Q_j(X)\ra Q_j(Y)$ is zero if and
only if $\gamma(P)_*$ vanishes on all the cohomology of $X_K$
of parity $j+1$. For any fixed $E$ the following are equivalent:
\enmt{
\item $\chern(P_K)$ is homologically trivial.
\item $P_*$ is zero on $Q_2(X)$ and $Q_3(X)$.
\item $(P_E)_*:Q_2(X\times_R E)\ra Q_2(Y\times_R E)$ is zero.
\item For every smooth projective $Z/R$,
$P\boxtimes[\sO_{\Delta_Z}]$ acts by zero
on $Q_2(X\times_R Z)$.
}
In (3) and (4) one may replace $2$ by any one $j\ge2$.}

\pf{By Theorem~\ref{thm:mixed-image} and Proposition~\ref{thm:ker-rr},
\eqn{P_*Q_j(X)=0\quad\Longleftrightarrow\quad
 P_*W_j(X)\subset U_j(Y)\quad\Longleftrightarrow\quad
 P_*W_j(X)=0.}
Indeed a nonzero $K$-vector space is uncountable. To pass
from $D_j$ to cohomology, put
\eqn{B_j(X)=\bigoplus_{r\in\ZZ}
 H^{2r-j-1}_{\rm B}(X_\CC,\QQ)(r).}
This is a rational Hodge structure of weight $-j-1$.
The summand of codimension $l$ in \eqref{eq:kernel-class}
has Hodge bidegree $(0,0)$ from index $r$ to index $r+l-d$.
In a rational Tate basis comparison divides the Betti
coordinate of index $r$ by $(2\pi\sqrt{-1})^r$. Thus we have
a commutative diagram
\eqn{\xymatrix@C=48pt{
 B_j(X)_\CC\ar[r]^{\gamma(P)_*}\ar@{->>}[d]&
 B_j(Y)_\CC\ar@{->>}[d]\\
 D_j(X)\otm_K\CC\ar[r]_{\gamma(P)_*}&D_j(Y)\otm_K\CC,
 }}
where the vertical maps are quotient by $F^0$.
If the induced map on this quotient is zero, then
\eqn{\im(\gamma(P)_*:B_j(X)_\CC\ra B_j(Y)_\CC)
 \subset F^0\cap\ol{F^0}=0.}
Here we used rationality of the image and the negative weight.
This proves the parity assertion.

By Grothendieck--Riemann--Roch for the diagonal,
$\gamma(P_E)=\gamma(P)\boxtimes[\Delta_E]$. For $\epsilon\in
\ZZ/2$ we have
\eqn{H^{[\epsilon]}(X\times_R E)=
 (H^{[\epsilon]}(X)\otm H^{[0]}(E))\oplus
 (H^{[1-\epsilon]}(X)\otm H^1(E)),}
where brackets denote parity and tensor products are
over $K$. Both factors supplied by $E$ are nonzero.
Thus (2) and (3) both say that $\gamma(P)_*$ vanishes on
all cohomology. By K\"unneth and Poincar\'e duality this is
equivalent to vanishing of the whole class of $\gamma(P)$,
hence to (1) since the Todd class is invertible.
The exterior product formula gives (4) from (1). Taking
$Z=E$ gives (3) from (4). This proves
Theorem~\ref{thm:intro-detect}(1).}

\cor{\label{cor:hom-kernels}
On rational kernels the largest tensor ideal contained in
the kernel of $Q_2$ consists of exactly the kernels with
homologically trivial generic Chern character. The additive
category generated by the $Q_2(X\times_R E)$, taking only
maps induced by $P_E$ and adjoining direct summands, is
equivalent to the idempotent completion of the category of
homological correspondences of all codimensions between
the generic fibers.}

\pf{Any such ideal is killed also after taking exterior
product with the identity of $E$. Apply
Theorem~\ref{thm:ker-detect}. Conversely homologically trivial
correspondences form a tensor ideal by K\"unneth and the
composition formula. More explicitly, for the indicated maps
we have
\eqn{\{(P_E)_*:P\in K_0(X\times_R Y)_\QQ\}
 \xra{\sim}\bigoplus_l
 \CH^l(X_K\times_K Y_K)_\QQ/{\sim_{\rm hom}},
 \qquad (P_E)_*\mpt\gamma(P).}
Surjectivity follows from localization and the Chern
character as in \eqref{eq:odd-action}. Composition follows
from Grothendieck--Riemann--Roch. Passing to sums and summands
proves the assertion.}

\rk{The objects on the right are taken with Tate twists
identified. Compare the passage to homological motives by
periodic cyclic homology in \cite[\S3]{mt14jacobians}.
The groups $Q_j$ are rational vector spaces. We do not use
all rational linear maps between them, nor a tensor product
formula for these groups. For example $Q_2(\Spec R)=0$
although $Q_2(E)\ne0$. Thus the kernel of $Q_2$ itself is
not a tensor ideal.}

\subsection{Natural projections and the standard conjecture D}
\label{sec:ker-D}

We return to geometrically connected fibers. Use
$\cA,\cB$ and $V=V(X)\subset H(X)$ of
Theorem~\ref{thm:largest-curve}. To decide when the
projection onto the representing object is natural, put
\eqn{T_X=\sum_{C,u}\im\bigl(W(C)\xra{u} W(X)\bigr),\qquad
 L_X=\bigcap_{C,v}\ker\bigl(W(X)\xra{v} W(C)\bigr),}
where $C$ runs over the curves of \S\ref{sec:one-curve} and
$u,v$ over rational kernels. Both spaces are functorial by
composition. Put $F_X=\bigoplus_i F^{i+2}H^{2i+1}(X)$.

\prop{\label{prop:curve-trace}
Under $W(X)\simeq H(X)/F_X$ we have
\eq{\label{eq:trace-ann}
 T_X\simeq V,\qquad L_X=V^\perp/F_X,\qquad
 T_X\cap L_X\simeq V\cap V^\perp.}
For the projector $e$ of Theorem~\ref{thm:largest-curve},
restriction of the quotient map gives an isomorphism
$eW(X)\simeq T_X/(T_X\cap L_X)$.}

\pf{The Hodge types of $V_i$ give $V\cap F_X=0$ and
$F_X\subset V^\perp$. Indeed
\eqn{F^{i+2}H^{2i+1}(X)\cdot V_{d-1-i}\subset
 F^{d+1}H^{2d}(X)=0.}
The possible images from $H^1$ span $V$ by the support
argument of Lemma~\ref{lem:odd-rank} and the single kernel
$b$ of Lemma~\ref{lem:jacobian-split}. The transposes of
the Chow correspondences give all the opposite tests
by \eqref{eq:kernel-class}. Thus \eqref{eq:rr-square} gives
\eqref{eq:trace-ann}. Now $eW(X)\subset T_X$, $eL_X=0$
by factorization through curves, and $(1-e)T_X\subset L_X$
by \eqref{eq:curve-residual} and faithfulness on $W$.
These three assertions give the last isomorphism.}

\thm{[Natural projection onto the part from curves]\label{thm:projection}
Let $\mathcal S$ be any family as in \S\ref{sec:one-curve}
containing all the curves, with all rational kernels as
morphisms. The following are equivalent:
\enmt{
\item On the $Q(X)$, $X\in\mathcal S$, there is a natural
idempotent induced objectwise by kernels, equal to the
identity on curves and with image in $\cB$.
\item $V(X)\cap V(X)^\perp=0$ for all $X\in\mathcal S$.
\item For each $X\in\mathcal S$ and every curve $C/R$ as
above, numerical and homological equivalence agree on
\eqn{\bigoplus_l\CH^l(C_K\times_K X_K)_\QQ\circ\pi_C,}
where $\pi_C=\Delta_{C_K}-z\times C_K-C_K\times z$ for a
rational zero-cycle $z$ of degree one.
}
It suffices in (3) to take the curve of
Lemma~\ref{lem:jacobian-split} for each $X$. When the
projection exists it is unique and is induced on $W$ by
projection onto $T_X$ along $L_X$.}

\pf{By faithfulness a natural idempotent $e$ on $Q$ induces
one on $W$. For kernels $u:C\ra X$ and $v:X\ra C'$ we have
\eqn{\xymatrix@C=30pt{
 W(C)\ar[r]^u\ar[d]_{1}&W(X)\ar[r]^v\ar[d]_{e_X}&
 W(C')\ar[d]^{1}\\
 W(C)\ar[r]_u&W(X)\ar[r]_v&W(C').
 }}
Thus $e_X|_{T_X}=1$. Since $e_X$ factors through a sum
of curves, $e_X|_{L_X}=0$. By \eqref{eq:trace-ann} this
gives (2).

Conversely, by (2) and \eqref{eq:trace-ann},
\eqn{T_X\cap L_X=0,\qquad
 \dim_K T_X=\operatorname{codim}_K L_X,\qquad
 W(X)=T_X\oplus L_X.}
The projector of Theorem~\ref{thm:largest-curve} acts as
the corresponding projection by Proposition~\ref{prop:curve-trace}.
Both spaces are functorial, so the projections commute with
all kernels. They preserve $U(X)$ and give the required unique
idempotent on $Q(X)$.

For (3) we use ordinary Chow composition over $K$.
Let $u=u\pi_C$ be numerically trivial. For every
correspondence $v:X_K\ra C'_K$ to a curve, $vu$ is
numerically trivial by the projection formula. For the
divisor component $D=(vu)_1$ and an ample divisor $H$ over
$K$ on $C_K\times_K C'_K$ we have
\eqn{D^2=D\cdot H=0,\qquad (vu)_*|_{H^1(C)}=D_*|_{H^1(C)}.}
By the Hodge index theorem $D$ is homologically trivial.
Taking all such $v$ gives
\eqn{u_*H^1(C)\subset V\cap V^\perp}
by transposition and the support bound. Under (2) the action
is zero, and $u$ kills even cohomology by $\pi_C$. Thus the
class of $u$ vanishes by K\"unneth and duality.

Conversely choose $b:C_K\ra X_K$ as in
Lemma~\ref{lem:jacobian-split}, as a Chow correspondence,
and replace it by $b\pi_C$. Put $a={}^tb$, $T=ab$.
Choose a divisor correspondence $S$ on $C_K\times_K C_K$
with $T_*S_*T_*=T_*$ on $H^1$ as in
Theorem~\ref{thm:largest-curve}. Then
\eqn{u=b(1-ST)\pi_C,\qquad
 u_*H^1(C)=b_*(\ker(T_*|_{H^1(C)}))=V\cap V^\perp.}
For every $v:X_K\ra C_K$, $(vu)_*$ is zero on all
cohomology by transposition and the support bound on
the transpose of $v$. Thus $vu$ is homologically trivial.
Testing a component of $u$ with a cycle of complementary
codimension and taking $v$ to be its transpose gives
\eqn{\deg(u\cdot{}^tv)=\deg((vu)\cdot\Delta_{C_K})=0,}
where we take the component of top codimension in each
product. This proves numerical triviality of $u$.
Consequently (3) for this one curve implies (2).}

Recall the standard conjecture D of Grothendieck
\cite{grothendieck69standard,kleiman94standard}. We use
rational cycles over the ground field, tested against
complementary cycles over the same field. Over $\CC$ we
use Betti cohomology.

\thm{[The standard conjecture D]\label{thm:standard-projection}
For fixed $R$, a natural projection as in
Theorem~\ref{thm:projection} on all the $Q(X)$ exists if
and only if D holds on all the generic fibers $X_K$.
For this assertion it suffices to require the projection
on the full family consisting of curves and all products
$X\times_R E$ for a single elliptic curve $E/R$.

The standard conjecture D over $\CC$ is equivalent to the
existence of these projections for $R=\ZZ_p$ for all
sufficiently large primes $p$. In this test one may take
$E$ to be the smooth proper model of any one elliptic curve
over $\QQ$ at its primes of good reduction. No compatibility
between different primes is required.}

\pf{If D holds on all generic fibers, apply it to
$C_K\times_K X_K$ in Theorem~\ref{thm:projection}(3).
Conversely let $z\in\CH^i(X_K)_\QQ$ be numerically trivial.
On $E_K\times_K X_K\times_K E_K$ put
\eqn{u=p_2^*z\cdot p_{13}^*\pi_E,\qquad u\pi_E=u.}
For any complementary cycle $w$ the projection formula gives
\eqn{\deg(u\cdot w)=\deg\bigl(z\cdot
 p_{2*}(p_{13}^*\pi_E\cdot w)\bigr)=0.}
By (3) for the target $X\times_R E$, $u$ is homologically
trivial. Its action on $H^1(E)$ sends $a$ to
$\operatorname{cl}(z)\otm a$. Hence $\operatorname{cl}(z)=0$.

For the assertion over $\CC$, first suppose D holds there.
For any $K\hra\CC$, numerical triviality over $K$ persists
over $\CC$. Indeed spread a complementary cycle $w$ over a
smooth integral finite type $K$-scheme $S$ and take its
closure $\wt w$ on $X_K\times_K S$. For $z$ over $K$ write
\eqn{(p_S)_*(p_X^*z\cdot\wt w)=a[S],\qquad
 a=\deg(z_\CC\cdot w).}
Refined pullback at a closed point of $S$ preserves this
degree and transfer multiplies it by the residue degree.
Thus a nonzero intersection over $\CC$ gives one over $K$.
Now apply comparison and the first assertion.

Conversely, let a connected smooth projective variety over
$\CC$ and a numerically trivial cycle be defined over a
finitely generated subfield $L\subset\CC$. Choose a smooth
integral finite type $\ZZ$-scheme $S$ with function field $L$
over which the variety extends to a smooth projective scheme
with geometrically connected fibers. After shrinking take
an \'etale map $f:S\ra\mathbb A^n_\ZZ$. Choose a closed
point of $S_\QQ$ with residue field $M$. It spreads out to
\eqn{\Spec\sO_M[1/N]\lra S}
for some $N>0$. By Chebotarev there are arbitrarily large
primes $p\nmid N$ splitting completely in $M$. Take the
resulting point $s\in S(\FF_p)$.

Choose $a\in\ZZ_p^n$ lifting $f(s)$, with coordinates
algebraically independent over $\QQ$. This is possible
successively since each residue class is uncountable.
Hensel's lemma gives the dotted arrow
\eqn{\xymatrix@C=42pt{
 \Spec\FF_p\ar[r]^-s\ar@{^{(}->}[d]&S\ar[d]^f\\
 \Spec\ZZ_p\ar[r]_-a\ar@{-->}[ur]&\mathbb A^n_\ZZ.
 }}
Since $f$ is quasi-finite and $a$ is dominant, the lift
is dominant. Pulling back the family gives
\eqn{L\hra\Qp,\qquad X/\ZZ_p\quad\text{with the prescribed
 generic fiber after scalar extension}.}
An embedding $\Qp\hra\CC$ extending the original embedding of
$L$ exists by choosing transcendence bases. Our cycle over
$\Qp$ is numerically trivial since its extension to $\CC$ is.
Choose $p$ large enough to use the hypothesis. The first part
gives vanishing of its de Rham class, hence of the original
Betti class. Taking components proves the assertion in
general. This proves Theorem~\ref{thm:intro-projection}(3).}

\rk{Marcolli and Tabuada use a numerical comparison on
products with curves to identify the curve part in periodic
homology \cite[Theorem~1.3]{mt14jacobians}. In
Theorem~\ref{thm:projection} we need only the part cut out
by $\pi_C$. The proof above tests D by an exterior product
with this projector. Compare \cite[Theorem~4]{long26coniveau}
for a different use of a fixed curve, computing the
intersection of geometric coniveau with a tensor product
of the Tate subspace and the first cohomology of the curve.}

\subsection{Lifting the summand to a kernel over the valuation ring}
\label{sec:kernel-maximal}

Vial \cite[Theorem~2]{vial13projectors} constructs Chow
projectors for algebraic intermediate Jacobians under a
nondegeneracy hypothesis. We lift the projection on $Q$
in the category of rational kernels over $R$, allowing a
radical. We keep the hypotheses of \S\ref{sec:one-curve}. Let
$\mathcal H_R$ be the additive category of rational
$K$-correspondences on these schemes, with direct summands.
Thus
\eqn{\Hom_{\mathcal H_R}(U_R(X),U_R(Y))=
 K_0(X\times_R Y)_\QQ.}
As in \S\ref{sec:rigid} this is a full subcategory of the
homotopy category of rational localizing motives over $R$.
The proof of \eqref{eq:map} up to and including the convolution
formula uses no assumption that the base contains $\QQ$.
The functor
\eqn{Q:\mathcal H_R\lra\cA,\qquad U_R(X)\mpt Q(X)}
is full. Indeed this holds by definition on the generators,
and we may multiply a lift on either side by the corresponding
projector.

For each curve $C/R$ choose a rational zero-cycle $z$ of degree
one on $C_K$, for instance a closed point divided by its degree.
For curves $C,D$ use the isomorphism
\eq{\label{eq:kernel-chow}
 K_0(C_K\times_K D_K)_\QQ\xra{\sim}
 \bigoplus_l\CH^l(C_K\times_K D_K)_\QQ,\qquad
 P\mpt\chern(P)p_1^*\Todd(T_{C_K}).}
Under this map convolution is composition of Chow correspondences by
Grothendieck--Riemann--Roch. Let $\pi_C$ correspond to
\eqn{\Delta_{C_K}-z\times C_K-C_K\times z.}
The last two terms are orthogonal idempotents by the
degree formula and $\CH^2(C_K)=0$. Thus $\pi_C^2=\pi_C$.

\lemm{\label{lem:curve-nilpotence}
Each $\pi_C$ lifts to an idempotent $\wt\pi_C$ over $R$.
Write $h^1_R(C)=\wt\pi_C U_R(C)$ and let $\mathcal J_R$
be the full subcategory of sums and summands of these objects.
Then $Q$ induces an equivalence
\eqn{\mathcal J_R/\cN\xra{\sim}\cB,\qquad
 \cN=\ker(Q|_{\mathcal J_R}),\qquad \cN^4=0.}
The isomorphism class of $h^1_R(C)$ is independent of both
choices.}

\pf{The proof of Lemma~\ref{lem:support-ideal} applies to
$R$. In fact localization gives surjectivity on kernels,
and for the immersion $i$ of the special fiber the vertical
classes satisfy
\eqn{Li^*i_*u=(1-[N_i^\vee])u=0,\qquad
 (i_*v)\circ(i_*u)=i_*\bigl((Li^*i_*v)\circ u\bigr)=0.}
Here we used the trivial conormal line, flat pullback to
the triple product and the projection formula. Thus the
vertical ideal $J$ has $J^2=0$. If $x$ lifts $\pi_C$, then
$h(x)=3x^2-2x^3$ is an idempotent lifting $\pi_C$, since
\eqn{h(x)-x=(1-2x)(x^2-x),\qquad
 h(x)^2-h(x)=(x^2-x)^2(4x^2-4x-3).}

By \eqref{eq:odd-curves}, $\wt\pi_C$ acts as the identity
on $W(C)$ and hence on $Q(C)$. In particular
$Q(h^1_R(C))=Q(C)$. Consider a map from $h^1_R(C)$ to
$h^1_R(D)$ killed by $Q$. Its generic correspondence
$\gamma$ satisfies
\eqn{\gamma=\pi_D\gamma\pi_C,\qquad
 \gamma_*:H^1(C)\lra H^1(D)\ \text{is zero},}
by faithfulness of $W$ on $\cA$ and \eqref{eq:odd-curves}.
Composition with either projector preserves codimension.
The codimension zero part vanishes. For the divisor part
we have
\eqn{\CH^1(C_K\times_K D_K)_\QQ
 \big/\bigl(p_C^*\CH^1(C_K)_\QQ+p_D^*\CH^1(D_K)_\QQ\bigr)
 \simeq\Hom_K(\operatorname{Jac} C_K,\operatorname{Jac} D_K)_\QQ.}
Indeed after a finite extension admitting base points we
can use the description in Lemma~\ref{lem:jacobian-split}.
Normalized trace descends the isomorphism to $K$.
Faithfulness on $H^1$ kills the image of $\gamma_1$ on the
right, and the projectors kill the pullbacks.
Hence only codimension two remains. For a third curve $B$,
\eqn{\CH^2(D_K\times_K B_K)_\QQ\circ
 \CH^2(C_K\times_K D_K)_\QQ
 \subset\CH^3(C_K\times_K B_K)_\QQ=0.}
Passing to matrices and summands gives
\eqn{\cN^2\subset J,\qquad \cN^4\subset J^2=0.}
Since $\cB$ is generated by the $Q(C)$ under sums and
summands, fullness and two iterations of $h$ lift every
projector. This proves the equivalence. To compare two
choices include both among the generators and lift the
identity of $Q(C)$ in both directions. Each composite
has the form $1-n$ for $n\in\cN$, hence is invertible with
inverse $1+n+n^2+n^3$.}

\thm{[A maximal summand over $R$]\label{thm:kernel-maximal}
Every idempotent $e$ on $Q(M)$, $M\in\mathcal H_R$, with
image in $\cB$ lifts to an idempotent $E$ on $M$ with
$EM\in\mathcal J_R$. For every $M$ there is such a pair
$e,E$ satisfying
\eq{\label{eq:kernel-residual}
 v(1-E)u\in\cN\qquad
 (D\xra{u}M\xra{v}D',\quad D,D'\in\mathcal J_R).}
For $EM\in\mathcal J_R$, condition \eqref{eq:kernel-residual}
is equivalent to $(1-E)M$ having no nonzero summand in
$\mathcal J_R$. In this case every summand of $M$ belonging
to $\mathcal J_R$ is isomorphic to a summand of $EM$.
Any two such projectors satisfying \eqref{eq:kernel-residual}
are conjugate by an automorphism of $M$.

For $M=U_R(X)$ we can take $e$ as in
Theorem~\ref{thm:largest-curve}. In particular
\eqn{E\circ E=E\ \text{in }K_0(X\times_R X)_\QQ,\qquad
 \dim_{\Qp} E W(X)=[K:\Qp]m_X.}}

\pf{By Lemma~\ref{lem:curve-nilpotence} there is a
$D\in\mathcal J_R$ and a splitting
\eqn{Q(D)\xra{i}Q(M)\xra{r}Q(D),\qquad ri=1,\quad ir=e.}
Lift $i,r$ to $u,v$. Then $vu$ is invertible and
\eqn{E=u(vu)^{-1}v,\qquad E^2=E,\qquad Q(E)=e,\qquad EM\simeq D.}

For $M=U_R(X)$ take the indicated $e$. Then
\eqref{eq:kernel-residual} follows from
\eqref{eq:curve-residual}. Taking direct sums proves the
same assertion for $M_0=\bigoplus_i U_R(X_i)$. Now let
$M$ be a summand of $M_0$, with inclusion $j$ and retraction
$p$ after applying $Q$. If $e_0$ is the projector on $Q(M_0)$
just constructed, write $e_0=i_0r_0$ with $r_0i_0=1_B$,
$B\in\cB$. Put $d=jp$, $f=r_0di_0$. By
\eqref{eq:curve-residual} for $e_0$,
\eqn{f-f^2=r_0d(1-e_0)di_0=0.}
Thus $e=pi_0fr_0j$ is an idempotent with image isomorphic
to $fB$. For $u':B_1\ra Q(M)$ and $v':Q(M)\ra B_2$
with $B_1,B_2\in\cB$, the same identity gives
\eqn{v'eu'=v'pe_0de_0ju'=v'pde_0ju'=v'pju'=v'u'.}
Lifting $e$ as above gives \eqref{eq:kernel-residual}.

If $vu=1_D$ in \eqref{eq:kernel-residual}, then $vEu$ is
invertible by nilpotence, so $D$ is a summand of $EM$.
If $u$ factors through the complementary inclusion then
$vEu=0$, whence $D=0$.
Conversely, if $Q(v(1-E)u)\ne0$, its image is a nonzero
object $B'$ of $\cB$ by Corollary~\ref{cor:odd-category}
and Poincar\'e reducibility. Taking a section onto this
image and a retraction from $Q(D')$ exhibits $B'$ as a
summand of $Q((1-E)M)$. The first assertion lifts this
summand, proving the converse.

Let $F$ be a second such projector. By
\eqref{eq:kernel-residual} applied in both directions,
$E(1-F)E$ on $EM$ and $F(1-E)F$ on $FM$ have fourth
power zero. Thus
\eqn{(E-F)^2=E(1-F)E+(1-E)F(1-E).}
The two terms annihilate each other, and
\eqn{\bigl((1-E)F(1-E)\bigr)^5=
 (1-E)F\bigl(F(1-E)F\bigr)^4F(1-E)=0.}
Thus $(E-F)^{10}=0$. The map $w=FE+(1-F)(1-E)$ satisfies
\eqn{wE=Fw,\qquad
 w\bigl(EF+(1-E)(1-F)\bigr)=1-(E-F)^2.}
The reversed product is the same. Hence $w$ is invertible,
as claimed.}

\cor{\label{cor:kernel-tower}
For $M=U_R(X)$ the projector $E$ splits each $K_j(X(n))_\QQ$
compatibly with reduction. It also splits the diagram
\eqn{K_j(X)_\QQ\lra K^{\mathrm{cts}}_j(X)_\QQ
 \lra K_j(X_k)_\QQ.}
and the kernels and cokernels of its arrows.}

\pf{Before rationalization apply base change on localizing
motives and map out of the unit at each level. For an integral
kernel $P:X\ra Y$ denote its derived restriction to level
$n$ by $P_n$. By \eqref{eq:map} before rationalization we
get a map of cones over towers of spectra
\eqn{\xymatrix@C=22pt{
 K(X)\ar[r]\ar[d]_{P_*}&
 \cdots\ar[r]&K(X(2))\ar[r]\ar[d]_{(P_2)_*}&K(X_k)\ar[d]^{(P_1)_*}\\
 K(Y)\ar[r]&\cdots\ar[r]&K(Y(2))\ar[r]&K(Y_k).
 }}
Take the limit, project to the first term and rationalize
the resulting diagram. This additive functor on the homotopy
category extends to rational kernels and sends $E$ to an
idempotent. The same argument applies to each evaluation.
In particular the middle group is
$(\pi_j\lim_n K(X(n)))\otm_\ZZ\QQ$.}

\eg{\label{eg:kernel-natural}
The maximal projectors in Theorem~\ref{thm:kernel-maximal}
cannot be chosen naturally for all kernels, even on the
unit and an elliptic curve $C/R$. Indeed $Q(\unitobj_R)=0$,
so its projector is zero by Lemma~\ref{lem:curve-nilpotence}
applied to the image. Naturality on $C$ would give
$E_C\wt\pi_C=\wt\pi_C E_C$. Then $E_C$ acts as the identity
on $h^1_R(C)$, since its complementary summand there belongs
to $\mathcal J_R$ and must be zero.

Choose a point $x\in C(K)$ of infinite order. There are
uncountably many points by smoothness at the origin and
Hensel's lemma, and only countably many torsion points.
The class $[x]-[0]\ne0$ in $\CH^1(C_K)_\QQ$ is fixed by
$\pi_C$ for $z=[0]$. Lift the corresponding kernel from
the unit and compose with $\wt\pi_C$ to obtain
\eqn{0\ne u:\unitobj_R\lra U_R(C),\qquad E_Cu=u.}
Naturality would give $E_Cu=uE_{\unitobj_R}=0$.}

\cor{[Summands of full curve motives]\label{cor:full-curve}
Let $\mathcal T_R$ be the full subcategory of $\mathcal H_R$
of sums and summands of the $U_R(C)$ for curves $C/R$. Put
\eqn{n(M)=\rank_\QQ\bigl(
 \Hom(\unitobj_R,M)\times\Hom(M,\unitobj_R)\lra\QQ,\quad
 (u,v)\mpt vu\bigr).}
For $M=U_R(X)$ this is the sum of the dimensions of the
rational Chow groups of $X_K$ modulo numerical equivalence.
With $E$ as in Theorem~\ref{thm:kernel-maximal} there is
a decomposition
\eqn{M\simeq\unitobj_R^{\oplus n(M)}\oplus EM\oplus M'}
such that every summand of $M$ in $\mathcal T_R$ is isomorphic
to a summand of the first two terms, and $M'$ has no nonzero
summand in $\mathcal T_R$.}

\pf{Since $K_0(R)\xra{\sim}K_0(K)$ and kernels restrict
surjectively to the generic fiber, for $U_R(X)$ the pairing
is given on $K_0(X_K)_\QQ$ by
\eqn{(u,v)\mpt\int_{X_K}\chern(u)\chern(v)\Todd(T_{X_K}).}
The Todd class is invertible, so the rank is that of the
intersection pairing over $K$, as asserted. This rank is
finite by Betti realization. It is additive in $M$, hence
finite for every $M$. Splitting dual families of length
$n(M)$ splits off $n(M)$ copies of the unit. For
$D\in\mathcal J_R$ we have $n(D)=0$, since otherwise the
unit would belong to $\mathcal J_R$, contrary to
$Q(\unitobj_R)=0$ and Lemma~\ref{lem:curve-nilpotence}.
We may therefore split off the units from $(1-E)M$.

We have $U_R(C)\simeq\unitobj_R^{\oplus2}\oplus h^1_R(C)$.
Over $K$ this is the decomposition defined by $z$ and $\pi_C$
under \eqref{eq:kernel-chow}, with both remaining projectors
factoring through the unit. Lift the isomorphism and its
inverse by fullness of generic restriction and use $J^2=0$.
In particular $\unitobj_R$ belongs to $\mathcal T_R$.

Let $B\in\mathcal T_R$. Split off $n(B)$ copies of the unit,
leaving $B_0$ with $n(B_0)=0$. For a retraction
\eqn{B_0\xra{(i_1,i_D)}
 \unitobj_R^{\oplus m}\oplus D\xra{(p_1,p_D)}B_0,\qquad
 D\in\mathcal J_R,}
we have $i_1p_1=0$ by the vanishing of the pairing on $B_0$.
Hence $(p_1i_1)^2=0$ and $p_Di_D=1-p_1i_1$ is invertible.
Thus $B_0\in\mathcal J_R$. If $B$ is a summand of $M$,
then $n(B)\le n(M)$ and $B_0$ is isomorphic to a summand
of $EM$ by Theorem~\ref{thm:kernel-maximal}. For a summand
of $M'$ both parts vanish.}

\subsection{The Dwork pencil and its mirror}\label{sec:dwork-rank}

Put
\eqn{D_t:\quad \sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4x_i
 \quad\text{in }\PP^4,\qquad t^5\ne1,\qquad
 H=\ker(\mu_5^5\xra{\prod}\mu_5)/\mu_5,}
where the denominator is diagonal. On middle cohomology put
$P=125^{-1}\sum_{h\in H}h^*$, using geometric points of $H$.
The sum is defined over the field of definition of $D_t$.

Pineda Montoya \cite[Theorems~A and~B]{pm26cylinder}
computes the cylinder of a single moving family for $t\ne0$,
including its integral image. Its rational image is $\ker P$.
Over a field of characteristic zero the decomposition by
correspondences in \cite[Theorem~A]{pm26dwork} gives the
same summand. We first compute the obstruction group
using the specialization of \cite[Proposition~1.2]{pm26quintic}
and Frobenius at two small primes. We then give the deduction
for all smooth nonzero rational parameters from
\cite[Theorem~A]{pm26mirror}.

\prop{\label{thm:dwork-mod-three}
Let $t\in\QQ\cap(2+3\ZZ_3)$ and let $X/R$ be a smooth projective
model of $D_t\times_\QQ K$. Then
\eqn{N^1H^3(D_t,\QQ)=\ker P,\qquad
 m_X=200,\qquad \dim_{\Qp}W(X)=203[K:\Qp],}
where we use rational Betti cohomology. Thus the largest summand
of $Q(X)$ from curves has rank $200[K:\Qp]$ and its complement
has rank $3[K:\Qp]$. This applies in particular to the displayed
model over $\ZZ_3$.}

\pf{We first compute the part supplied by lines.
A four-dimensional kernel for the map to the cohomology of
a moving family of lines was predicted in
\cite[\S1.5]{cdgvs12lines}. We adapt the specialization
argument of \cite[proof of Proposition~1.2]{pm26quintic}.
We use the sum of the translates of a horizontal family and
compute the self-pairing of the cones by a diagonal symmetry.
We then use Frobenius at $3$ to exclude further coniveau.

Over $U=\{t\in\mathbb A^1_\CC:t^5\ne1\}$ take the relative
scheme of lines. Its geometric generic fiber contains the
$5000$ distinct van Geemen lines of \cite[\S1.2]{cdgvs12lines}.
If finite, it would have length
\eqn{\int_{\operatorname{Gr}(2,5)}c_6(\operatorname{Sym}^5 S^\vee)
 =[x^4y^3](x-y)\prod_{a=0}^5(ax+(5-a)y)=2875,}
by the zero scheme description for the tautological bundle $S$
and the Grassmannian integration formula for the roots $x,y$
of $S^\vee$. Thus we may take a projective curve in the
generic fiber (cut by hyperplanes if necessary, taking the
sum of conjugates over a finite extension) and close it
over $U$. Sum the translates of
the resulting surface under $H\rtimes S_5$. Each component
is flat over the smooth base curve as it dominates $U$.

Over this cycle take the fiber square of the universal line
and push it to the relative square of the threefold. Its
action $T_t$ on $H^3(D_t,\QQ)$ is flat in $t$, since a global
cycle class restricts to a section of the local system.
For the fiber cycle $\sum_a m_a[C_a]$ of lines, pull the
incidence back to the normalizations and write
\eqn{\widetilde C_a\xleftarrow{p_a} S_a\xra{u_a}D_t,\qquad
 \alpha_a=p_{a*}u_a^*,\qquad \beta_a=u_{a*}p_a^*.}
Flat pullback by the $\PP^1\times\PP^1$-bundle and proper
pushforward commute with restriction to a fiber. Since the
normalizations have degree one, we get
\eqn{T_t=\sum_a m_a\beta_a\alpha_a,\qquad
 \im T_t\subset N^1 H^3(D_t,\QQ).}

At $t=0$ write the coordinates of a line as binary
linear forms $l_i$. Grouping the nonzero $l_i$ according
to their proportionality classes gives
\eqn{0=\sum_i l_i^5=\sum_\nu
 \left(\sum_{l_i=a_i L_\nu} a_i^5\right)L_\nu^5.}
The $L_\nu^5$ are independent by Vandermonde. Each class
has size at least two and there are at least two classes.
Thus some class has size two. Each line joins a vertex
$x_i=r x_j$, $r^5=-1$, on a coordinate line to a point
of the Fermat plane curve $F_{ij}$ in the other coordinates.
The fifty families so obtained are permuted transitively
by $H\rtimes S_5$. Hence they all occur with the same
positive multiplicity $c$ in our fiber cycle.

Fix $i,j$ and index the five pairs of incidence maps by $r$.
For $r\ne s$ the cones meet transversally along $F_{ij}$,
away from both vertices, and each projection restricts to
the identity there. Thus $\alpha_r\beta_s=1$ on $H^1(F_{ij})$.
Scaling $x_i$ alone permutes the five cones cyclically over
their common base. Its invariant part on $H^3(D_0)$ is zero,
since the quotient by this $\mu_5$ is $\PP^3$. Hence
\eqn{\sum_r\beta_r=0,\qquad \alpha_r\beta_r=-4,\qquad
 \rank(\alpha_r\beta_s)_{r,s}=4\cdot12=48,}
using $g(F_{ij})=6$.

By the residue description of \cite{griffiths69periods}
the monomials $\prod x_k^{a_k-1}$ of degrees $0,5,10,15$
in the Jacobian ring give the decomposition
\eqn{H^3(D_0,\CC)=\bigoplus_a H_a,\quad
 1\le a_k\le4,\quad\sum_k a_k\equiv0\bmod 5,\quad
 \dim H_a=1,}
where $(\zeta_k)$ acts by $\prod_k\zeta_k^{a_k}$ on $H_a$.
Simultaneous scaling of $x_i,x_j$ fixes the images of the
five $\beta_r$. Its averaging projector $P_{ij}$ satisfies
\eqn{\im P_{ij}=\bigoplus_{a_i+a_j=5} H_a,\qquad
 \rank P_{ij}=4\cdot12=48.}
Thus these images span $\im P_{ij}$. Since
\eqn{\sum_r\beta_r\alpha_r\beta_s=-4\beta_s+
 \sum_{r\ne s}\beta_r=-5\beta_s,}
and the sum of the $\beta_r\alpha_r$ vanishes on the
orthogonal complement by transposition, we have
\eqn{T_0=-5c\sum_{i<j} P_{ij}.}
A tuple with no opposite pair uses at most two residues,
and two distinct residues with multiplicities $b,5-b$,
$0<b<5$, cannot have sum zero. Thus $T_0$ kills precisely
the four constant characters, which give $\im P$.
By flatness of both operators,
\eqn{\im T_t=\ker P\subset N^1 H^3(D_t,\QQ),\qquad
       \dim\ker P=204-4=200.}

It remains to exclude coniveau one in $\im P$. Now take
$t$ as in the theorem. For $r=3$, and also
for $r=7$ if $t\in2+7\ZZ_7$, the equation is smooth at $r$.
Work in geometric \'etale cohomology with coefficients
in $\QQ_\ell$ for $\ell\ne r$. The invariant summand is a
$G_\QQ$-stable $\Ql$-subspace. For $a=1,2$, $r^a\not\equiv
1\bmod 5$, so $F_r^a$ permutes the nontrivial $H$-characters
without fixed points. Thus for geometric Frobenius $F_r$,
\eqn{\operatorname{Tr}(F_r^a\mid\im P)
 =\operatorname{Tr}(F_r^a\mid H^3)\qquad(a=1,2).}

For $q=r,r^2$ put $y_i=x_i^5$, a bijective change on
$\PP^4(\FF_q)$. Where a coordinate vanishes, we get the
same points as on $\sum y_i=0$. This hyperplane has
$\bigl((q-1)^4-1\bigr)/q$ points with all coordinates
nonzero. Indeed for a nontrivial additive character $\psi$,
\eqn{\frac{1}{q(q-1)}\sum_{b\in\FF_q}
 \left(\sum_{a\in\FF_q^\times}\psi(ba)\right)^5
 =\frac{(q-1)^5-(q-1)}{q(q-1)}.}
On the threefold with all coordinates nonzero normalize
$\sum y_i=1$. This leaves $\prod y_i=u=(5t)^{-5}$.
Let $b_j(s,u)$ count ordered $j$-tuples of nonzero elements
with sum $s$ and product $u$.
We compute recursively, using $\iota^2=-1$ in the
quadratic extensions.
\aln{b_0(s,u)&=\mathbf 1_{(s,u)=(0,1)},&
 b_{j+1}(s,u)&=\sum_{a\in\FF_q^\times}b_j(s-a,u/a).}
\eqn{\begin{array}{c|c|rrrrr|r}
 q&u&b_1(1,u)&b_2(1,u)&b_3(1,u)&b_4(1,u)&b_5(1,u)&
 ((q-1)^4-1)/q\\ \hline
 3&1&1&1&0&1&10&5\\
 9&1&1&1&12&43&520&455\\
 7&3&0&0&9&20&195&185\\
 49&3&0&2&45&2224&109075&108335
\end{array}}
Put $a_r=\operatorname{Tr}(F_r\mid\im P)$ and
$c_r=\operatorname{Tr}(F_r^2\mid\im P)$. By the trace formula
and weak Lefschetz,
\aln{\operatorname{Tr}(F_r^a\mid H^3)
 &=((q-1)^4-1)/q-b_5(1,u),\quad q=r^a,\quad a=1,2,\\
 (a_3,c_3)&=(-5,-65),\qquad (a_7,c_7)=(-10,-740).}
The cup form on $\im P$ is nondegenerate with multiplier
$r^3$. Thus
\eqn{f_r(T)=T^4-a_r T^3+\tfrac12(a_r^2-c_r)T^2-r^3a_r T+r^6.}
In particular under the respective congruences we get
\al{\label{eq:frob-three} f_3(T)&=T^4+5T^3+45T^2+135T+729,\\
\label{eq:frob-seven} f_7(T)&=T^4+10T^3+420T^2+3430T+117649.}
Now $f_3$ reduces to the irreducible fifth cyclotomic
polynomial over $\FF_2$ since $2$ has order four modulo five.

Thus $\im P$ is irreducible over $\QQ_2$ for the absolute
Galois group of $\QQ$. Its intersection with geometric
coniveau one is Galois stable and proper. Indeed, by
\cite[Theorem~A]{acmv20distinguished} and comparison,
coniveau one has no $(3,0)$ part, whereas $H^{3,0}$ is
$H$-invariant by the residue formula. This proves the
claimed equality over $\CC$, and the same comparison
computes $V$ over $K$. Here we use the global representation
before extending the ground field to $K$.

The averaging projector is self-adjoint, so its kernel
is nondegenerate. As $H^1=H^5=0$ and $\dim F^3H^3=1$,
Theorems~\ref{thm:period-coordinates} and
\ref{thm:largest-curve} give the assertions on ranks.}

\prop{[Endomorphisms of the complementary summand]\label{thm:dwork-end}
Keep the notation of Proposition~\ref{thm:dwork-mod-three}.
Let $P$ also denote the endomorphism on $Q(X)$ obtained by
lifting the averaging correspondence via \eqref{eq:kernel-class}.
Then $1-P$ is the projection of Theorem~\ref{thm:projection}
on $X$ and the curves. The object $P Q(X)$ is indecomposable
in $\cA$. If also $t\in 2+7\ZZ_7$, then
\eqn{\operatorname{End}_{\cA}(P Q(X))=\QQ.}
In particular this holds for $t=2$ at every place of good
reduction and after every finite extension of the local field.}

\pf{The first assertion follows from \eqref{eq:trace-ann}
and Theorem~\ref{thm:ker-detect}, since $P$ is self-adjoint
and $\ker P=V$ on odd cohomology. Put
$A=\operatorname{End}_{\cA}(P Q(X))$. The same detection
theorem and comparison give injections
\eqn{A\hra\End_\QQ(PH^3_{\rm B}(D_t,\QQ)),\qquad
 A\otm\Ql\hra\End_{\Ql}(P H^3_{\et}(D_{t,\ol\QQ},\Ql)).}
In particular $A$ has finite dimension.

The correspondences giving a basis of $A$ may be taken
over one number field $L$. Indeed extend the cycles to
$\CC$ and spread them out on a smooth connected base $S$
over $\ol\QQ$. For each spread $Z$ on $D_t^2\times S$ and
the original point $s$ we have
\eqn{\operatorname{cl}(Z_s)=\operatorname{cl}(Z_{s_0})
 \quad\text{in }H^*_{\rm B}(D_t^2,\QQ)
 \quad(s_0\in S(\ol\QQ)),}
since the local system is constant. Descend the finitely
many specializations to $L$. Consequently,
\eq{\label{eq:dwork-centralizer}
 A\otm\Ql\hra
 \End_{G_L}\bigl(PH^3_{\et}(D_{t,\ol\QQ},\Ql)\bigr).}
For $\ell\ne r$ this algebra commutes with $F_r^b$ for some
$b>0$, since a positive power belongs to $G_L$.

Both polynomials \eqref{eq:frob-three} and \eqref{eq:frob-seven}
are irreducible over $\QQ$. For the second put $z=T+343/T$.
Then
\eqn{T^{-2}f_7(T)=z^2+10z-266,\qquad
 z=-5\pm\sqrt{291},\qquad z^2<4\cdot343}
at either real embedding of $\QQ(z)$ for a root $T$. Thus
$T$ is quadratic over $\QQ(z)$. As
\eqn{f_3(T)\equiv T^3(T+5)\pmod3,\qquad
 f_7(T)\equiv T^3(T+10)\pmod7,}
each $f_r$ has exactly one $r$-adic unit root.
If two distinct roots had quotient a root of unity, an
automorphism of the splitting field carrying the first to
the unit root would give two unit roots. Thus every positive
power still has four distinct eigenvalues. Its centralizer
is the algebra $\Ql[F_r]$ of dimension four. We have proved
\eq{\label{eq:residual-centralizer}
 A\otm\Ql\hra\Ql[T]/(f_r(T)).}
At $r=3$, $\ell=2$ the target is a field. Thus $A$ is a
field and the object is indecomposable.

If the congruence at $7$ holds, use $\ell=11$ at both
primes. Modulo $11$, $f_3$ is irreducible. Indeed for
$z=T+27/T$ the polynomial $z^2+5z-9$ has nonsquare
discriminant $61\equiv6$, and the norm of $z^2-108$
is $7101\equiv6$ as well. Thus $A\otm\QQ_{11}$ is a field.
On the other hand
\eqn{f_7(T)\equiv (T-4)(T-6)(T^2-2T+2)\pmod {11}.}
The simple root $4$ lifts, so \eqref{eq:residual-centralizer}
at $7$ gives a unital map of this field to $\QQ_{11}$.
It follows that $\dim_\QQ A=1$.}

\cor{[Rational parameters]\label{cor:dwork-mirror}
Let $t\in\QQ\smallsetminus\{0,1\}$ and let $X/R$ be a smooth
projective model of $D_t\times_\QQ K$. Then
\eqn{N^1H^3(D_t,\QQ)=\ker P,\qquad
 m_X=200,\qquad\End_{\cA}(P Q(X))=\QQ.}
The ranks of $(1-P)Q(X)$ and $P Q(X)$ are respectively
$200[K:\Qp]$ and $3[K:\Qp]$. If the split crepant
mirror $W_t$ of \cite[Proposition~1.1]{pm26quintic}
has a smooth projective model $Y/R$, then
\eqn{Q(X)\simeq (1-P)Q(X)\oplus Q(Y),\qquad
 \Hom_{\cA}(B,Q(Y))=\Hom_{\cA}(Q(Y),B)=0
 \quad(B\in\cB).}}

\pf{By \cite[Theorem~A]{pm26dwork} we have $\ker P\subset
N^1H^3(D_t,\QQ)$. Write $V_\ell=PH^3_{\et}(D_{t,\ol\QQ},\Ql)$.
By \cite[Theorem~A and Lemma~8.2]{pm26mirror}, for every
number field $L$ we have
\eqn{V_\ell\simeq H^3_{\et}(W_{t,\ol\QQ},\Ql),\qquad
 \ol{\rho_{V_\ell}(G_L)}^{\,\mathrm{Zar}}=\mathrm{GSp}(V_\ell).}
Thus $V_\ell$ is absolutely irreducible, and its commutant
consists of the scalars. As in the proof of
Proposition~\ref{thm:dwork-mod-three}, $H^{3,0}$ excludes
$V_\ell$ from coniveau one. This gives the equality and
the ranks. The spreading argument of \eqref{eq:dwork-centralizer}
applies to this $t$, so
\eqn{\Ql\subset A\otm\Ql\subset\End_{G_L}(V_\ell)=\Ql.}
This proves Corollary~\ref{cor:intro-dwork}.

Suppose now that $Y$ exists. Use the graph $q$ of the
rational quotient in \cite[Proposition~1.1]{pm26quintic}.
Its middle cohomology identities are
\eqn{q_*q^*=125,\qquad q^*q_*=125P.}
On both sides $H^1=H^5=0$. Lift $q^*$ and $q_*/125$
as in \eqref{eq:kernel-class}. By Theorem~\ref{thm:ker-detect}
the composites on $Q$ are $1$ on $Q(Y)$ and $P$ on $Q(X)$.
All maps from curves into $Q(X)$ are killed by $P$, and
all maps to curves kill its image by Theorem~\ref{thm:projection}.
This gives both vanishings.}

\rk{For another test on the parameter, suppose $t\in\QQ$,
$t^5\ne1$, and $4x^5-5tx^4+1$ is irreducible over $\QQ$.
By \cite[Theorem~1.1(2)]{ty22dwork} the mirror representation
modulo two is irreducible. Hence the representation over
$\QQ_2$ is irreducible, by intersecting a putative proper
nonzero subspace with a stable lattice and reducing modulo
two. Using the graph identities above on geometric cohomology
over $\QQ$, the proof of Proposition~\ref{thm:dwork-mod-three}
again gives $m_X=200$. This argument for the rank does not
require good reduction of the mirror at $p$.}

\section{Formal systems of motives}\label{sec:existence}
Let $(A,\mathfrak m)$ be a complete noetherian local ring
with residue field $\CC$ and a fixed coefficient field. Put
$A_j=A/\mathfrak m^{j+1}$. We consider the functor
\eq{\label{eq:completion-functor}
 c:\cG_A\lra\widehat{\cG}_A=\lim_j\cG_{A_j}.
}
We take the limit of stable $\infty$-categories. In particular
the equivalences between successive restrictions are part
of an object. For $T\in\cG_\CC$ write $\underline T$ for
its constant lift, over $A$ or in the limit. We first give
a description of mapping spectra and a criterion for recognizing
objects of the limit. We then consider the essential image
of \eqref{eq:completion-functor}.

\subsection{Equivariant Hochschild modules}
For a ring $R$ as in \S\ref{sec:rigid}, put
$B_R=\HHom(R/\QQ)$ as before. Let $\mathcal D_R$ be the
category of $S^1$-equivariant $B_R$-modules which are perfect
as underlying $B_R$-modules. Equivariance includes the circle
action on the ring. The mapping spectrum from $V$ to $W$ is
$(V^\vee\otm_{B_R}W)^{hS^1}$. Put
\eqn{\mathcal P_A=\cG_\CC
       \times_{\mathcal D_\CC}\lim_j\mathcal D_{A_j}.}
The two functors to $\mathcal D_\CC$ are $D_\CC$ and evaluation
at zero. In particular a point of the pullback includes an
identification of the two closed realizations.

\thm{[Reconstruction of formal motives]\label{thm:reconstruction}
The symmetric monoidal functor
\eq{\label{eq:reconstruction}
 \Phi:\widehat{\cG}_A\lra\mathcal P_A,\qquad
 X\mpt (X_0,(D_{A_j}(X_j))_j)
}
is fully faithful. Let $P\in\cG_\CC$ with connective endomorphism
spectrum and $H_\CC(P)$ supported in two consecutive degrees.
On both sides restrict to objects with closed motive in
$\operatorname{thick}(P)$. Then $\Phi$ is an equivalence, and
both categories identify with
\eq{\label{eq:formal-morita}
 \Perf\bigl(\lim_j\End_{\cG_{A_j}}(\underline P_j)\bigr).
}
If $H_\CC(X_0)$ is supported in two consecutive degrees,
$X$ is equivalent to $\underline{X_0}$, without any hypothesis
on $\End(X_0)$.}

We use the following extension of the Tate vanishing in
Lemma~\ref{lem:relHC}. It applies also before a module in
$\mathcal P_A$ has been realized by a motive.

\lemm{\label{lem:relative-tate}
Let $R$ be local Artin over $\CC$ with residue field $\CC$.
Suppose $V\in\mathcal D_R$ and
$V\otm_{B_R} B_\CC\simeq D_\CC(T)$ for $T\in\cG_\CC$.
Then
\eqn{V^{tS^1}\xra{\ \sim\ }D_\CC(T)^{tS^1}.}}

\pf{Write $J=\operatorname{fib}(B_R\ra B_\CC)$ and
$G=\operatorname{gr}_{\mathfrak m_R} R$. Filter $J$ by total
order in the cyclic bar construction as in
Lemma~\ref{lem:bar-order}. In order $n>0$ we have
$\operatorname{gr}^n J\simeq (B_G)_n$ with action through
$B_R\ra B_\CC$. Indeed multiplication by a tensor of positive
order raises the filtration, and the tensors of order zero
act through $G_0=\CC$. Both assertions hold in cyclic objects
before realization. Put $N=V\otm_{B_R}J$. The inclusion and
projection of weight $n$ exhibit
\eqn{\operatorname{gr}^n N\simeq
 D_\CC(T)\otm_{B_\CC}(B_G)_n}
as an equivariant retract of
\eqn{D_\CC(T)\otm_{B_\CC}\operatorname{fib}(B_G\ra B_\CC).}
The latter
module is the relative realization of the constant lift of
$T$ to the nilpotent extension $G$ by \eqref{eq:base}.
Its Tate construction vanishes by the proof of
Lemma~\ref{lem:relHC}.

Write $N_n=N/F^nN$ for the finite quotients. By exactness
$N_n^{tS^1}=0$. In the commutative square of norms
\eqn{\xymatrix{
 N_{hS^1}[1]\ar[r]\ar[d]&N^{hS^1}\ar[d]\\
 \lim_n (N_n)_{hS^1}[1]\ar[r]^-{\sim}&\lim_n N_n^{hS^1}
}}
the vertical maps are equivalences. Indeed $F^nN$ has
connectivity tending to infinity by Lemma~\ref{lem:bar-order}
and boundedness below of $V$. Homotopy orbits preserve
connectivity and homotopy fixed points commute with limits.
Thus $N^{tS^1}=0$, as required.}

\lemm{\label{lem:pair-lift}
For $X,Y\in\mathcal P_A$ suppose
$H_\CC(X_0)^\vee\otm_\CC H_\CC(Y_0)$ is $a$-connective.
The fiber of
\eqn{\Map_{\mathcal P_A}(X,Y)\lra\Map_{\cG_\CC}(X_0,Y_0)}
is $(a+1)$-connective. In particular if $a\ge-1$, every
closed morphism lifts in the homotopy category. Evaluation
at zero is conservative on $\mathcal P_A$.}

\pf{Let $V_j,W_j$ be the two module systems and put
$U_j=V_j^\vee\otm_{B_{A_j}}W_j$. By definition of $\mathcal P_A$
we have a cartesian square
\eqn{\xymatrix{
 \Map_{\mathcal P_A}(X,Y)\ar[r]\ar[d]&
 \lim_j U_j^{hS^1}\ar[d]\\
 \Map_{\cG_\CC}(X_0,Y_0)\ar[r]&U_0^{hS^1}.
}}
Thus the fiber in question is $\lim_j M_j$ for
$M_j=\operatorname{fib}(U_j^{hS^1}\ra U_0^{hS^1})$.
For $j>0$ the fiber
of $U_j^{hS^1}\ra U_{j-1}^{hS^1}$ is
\eqn{\bigl(U_j\otm_{B_{A_j}}
 \operatorname{fib}(B_{A_j}\ra B_{A_{j-1}})\bigr)_{hS^1}[1]}
by Lemma~\ref{lem:relative-tate} at both levels and the norm
sequence. The calculation of Theorem~\ref{thm:rigidity} applies
to $U_j$ since its residue complex is the one in the hypothesis.
Thus the successive fibers are $(a+1)$-connective. Starting
with $M_0=0$ we obtain
\eqn{\pi_i M_j=0\quad(i\le a),\qquad
 \pi_{a+1}M_j\twoheadrightarrow\pi_{a+1}M_{j-1}.}
Hence $\lim_j^1\pi_{a+1}M_j=0$. The Milnor sequence gives
the bound in the limit.

A perfect module over $B_{A_j}$ with zero residue complex is
zero. Indeed tensor first with $A_j$ and use perfect Nakayama,
then the lowest degree tensor formula over the connective
ring $B_{A_j}$. Apply this to the cofiber of a morphism of
pairs which is an equivalence at order zero.}

\pf{[Proof of full faithfulness in Theorem~\ref{thm:reconstruction}]
At each order $j$ the square
\eqn{\xymatrix@C=22pt{
 \Map_{\cG_{A_j}}(X_j,Y_j)\ar[r]\ar[d] &
 D_{A_j}(X_j^\vee\otm Y_j)^{hS^1}\ar[d]\\
 \Map_{\cG_\CC}(X_0,Y_0)\ar[r] &
 D_\CC(X_0^\vee\otm Y_0)^{hS^1}
}}
is cartesian. To identify the horizontal maps with the
character of Lemma~\ref{lem:relHC}, use duality and spectral
Yoneda. For $R=A_j,\CC$ we have an equivalence of spectra
\eqn{\operatorname{Nat}\bigl(\Map_{\cG_R}(\unitobj_R,-),
        D_R(-)^{hS^1}\bigr)\simeq D_R(\unitobj_R)^{hS^1}.}
Realization and the Goodwillie--Jones character each take
$\id_{\unitobj_R}$ to the image of $1\in\HNcyc_0(\QQ/\QQ)$,
by normalization on the free module of rank one. The identification
over $\QQ$ gives one natural in $R$ by scalar extension.

Put $P_j=X_j^\vee\otm Y_j$. By the proof of
Lemma~\ref{lem:relHC} the relative character gives an equivalence
\eqn{\operatorname{fib}\bigl(K_{A_j}(P_j)\ra K_\CC(P_0)\bigr)
 \xra{\sim}
 \operatorname{fib}\bigl(D_{A_j}(P_j)^{hS^1}\ra D_\CC(P_0)^{hS^1}\bigr).}
Taking the limit of the squares proves
full faithfulness.}

\subsection{Lifting a filtration of the closed motive}\label{sec:closed-filtration}
We recall a fact about a connective associative ring spectrum
$E$. We use perfect right modules. For $Z\in\Perf(E)$ choose
a bounded complex of finite projective $\pi_0 E$-modules in
degrees $[a,b]$ representing $Z\otm_E\pi_0 E$. Such a complex
exists since scalar extension preserves perfect modules.
Then $Z$ admits a filtration
\eqn{0=Z_{a-1}\lra Z_a\lra\cdots\lra Z_b=Z,\qquad
 \operatorname{cofib}(Z_{i-1}\ra Z_i)\simeq T_i[i],}
where $T_i$ lifts the projective in degree $i$. Indeed the
idempotent defining this projective belongs to
$\pi_0\End_E(E^{\oplus n})=M_n(\pi_0 E)$ and splits in
$\mathrm h\Perf(E)$. The module
$Z$ is bounded below and $a$-connective by the lowest degree
tensor formula. Write $Z'=Z\otm_E\pi_0E$ and $T'_a=T_a\otm_E\pi_0E$.
Projectivity and the same formula give
\eqn{[T_a[a],Z]\simeq\Hom_{\pi_0E}(T'_a,\pi_aZ)
 \simeq\Hom_{\pi_0E}(T'_a,\pi_aZ')\simeq[T'_a[a],Z'].}
Thus the inclusion of the bottom term, given by the
projection $T'_a\ra\pi_a Z'$, lifts to $T_a[a]\ra Z$.
Pass to the cofiber and repeat. A perfect module with zero
reduction is zero by the same connectivity argument. This
also proves that a map of perfect modules is an equivalence
if its reduction is.

\pf{[Proof of Theorem~\ref{thm:reconstruction}, continued]
We use the finite version of the Morita argument of
Schwede and Shipley (see \cite[Theorem~7.1.2.1]{ha} for
the presentable version).
For any object $P$ of an idempotent complete stable category,
$\Map(P,-)$ identifies $\operatorname{thick}(P)$ with the
perfect modules over $\End(P)$. Indeed it sends $P$ to the
free module and is fully faithful first for maps out of $P$,
then for maps out of its thick closure by exactness. Its
image is closed under finite cofibers and retracts.

Apply this to $P$ on the closed fiber. If $X\in\mathcal P_A$
and $X_0\in\operatorname{thick}(P)$, the preceding filtration
gives a triangle
\eqn{T_a[a]\lra X_0\lra Z_0}
where $T_a$ is a summand of a finite sum of copies of $P$
and $Z_0$ has the remaining terms in degrees $[a+1,b]$.
If $H_\CC(P)$ is supported in $[l,l+1]$, then
\eqn{H_\CC(T_a[a])\in\Perf(\CC)_{\le l+a+1},\qquad
      H_\CC(X_0)\in\Perf(\CC)_{\ge l+a}.}
Thus $H_\CC(T_a[a])^\vee\otm_\CC H_\CC(X_0)$ is
$(-1)$-connective. By Lemma~\ref{lem:pair-lift} the first
arrow lifts. Taking its cofiber gives a triangle
\eqn{\Phi(\underline T_a[a])\lra X\lra Z}
restricting to the preceding one. Repeat with $Z$ in place of $X$.
After the last step the cofiber vanishes by conservativity.
This proves that $X$ is generated by $\Phi(\underline P)$
with the prescribed shifts. Full faithfulness and idempotent
completeness identify this subcategory with
$\operatorname{thick}(\underline P)$ in $\widehat{\cG}_A$.
Applying the same module argument to $\underline P$ gives
\eqref{eq:formal-morita}. The ring there is connective by
Lemma~\ref{lem:pair-lift} with $a=-1$.

Finally if $H_\CC(X_0)$ itself is supported in two consecutive
degrees, lift the identity from $\Phi(\underline{X_0})$ to
$X$ by Lemma~\ref{lem:pair-lift}. The lift is an equivalence
by the same lemma. This gives the first assertion of
Theorem~\ref{thm:intro-reconstruction}.}

\cor{\label{cor:formal-invertible}
Every invertible object of $\widehat{\cG}_A$ is equivalent
to the constant lift of an invertible object over $\CC$.
In particular
\eqn{\Pic(\widehat{\cG}_A)\simeq\Pic(\cG_\CC)}
on isomorphism classes. On the full stable subcategories of
objects with zero closed Hochschild realization, evaluation
at zero is an equivalence of $\infty$-categories.}

\pf{An invertible perfect complex over $\CC$ is a shifted
line. Apply Theorem~\ref{thm:reconstruction}. For the last
assertion apply Lemma~\ref{lem:pair-lift} with arbitrary $a$
and use the constant section.}

\rk{For the equivalence on objects in
Theorem~\ref{thm:reconstruction} one can also use a given
finite sequence of triangles $C_i\ra X_i\ra X_{i+1}$ on the
closed fiber, starting with the prescribed closed motive
and ending with zero. It suffices that
$H_\CC(C_i)^\vee\otm_\CC H_\CC(X_i)$ be $(-1)$-connective
at each step. Indeed the same proof lifts the maps from
the constant $C_i$ and recovers the successive extensions.
The dual procedure with maps to constant objects applies
when the corresponding dual bound holds.}

\subsection{Deformations of the filtration and elliptic curves}
For a local Artin $\CC$-algebra $R$ with residue field $\CC$,
write $\mathcal P_R$ for
$\cG_\CC\times_{\mathcal D_\CC}\mathcal D_R$. This agrees with
the preceding notation since the tower is eventually constant.
Given $f:C\ra T$ in $\mathrm h\cG_\CC$, put
\eqn{L_f=H_\CC(C)^\vee\otm_\CC H_\CC(T),\qquad
      W_f=\pi_{-2} L_f.}
Suppose $L_f$ is $(-2)$-connective. For a small extension
$R\ra S$ with kernel $I$ annihilated by the maximal ideal,
let $Y,X$ in $\mathcal P_R$ have closed motives $C,T$.
The obstruction to lifting a specified map $f_S:Y_S\ra X_S$
over $f$ is the boundary
\eq{\label{eq:small-obstruction}
 \delta_{Y,X}(f_S)\in I\otm_\CC W_f.
}
Indeed the proof of Lemma~\ref{lem:pair-lift} applies to
$R\ra S$. By the calculation of \eqref{eq:bottom} the group in
degree $-1$ of the mapping fiber is the displayed group,
functorially in small extensions. Vanishing is equivalent to
existence of a lift in the homotopy category.

Let $B=\CC[[x_1,\ldots,x_s]]$ and
$\mathcal Y\in\widehat{\cG}_B$ with a specified identification
$\mathcal Y_0\simeq C$. Taking $X=\underline T$ and varying
the source over the first neighborhood of the origin gives
\eqn{\kappa_f:(\mathfrak m_B/\mathfrak m_B^2)^\vee\lra W_f}
by \eqref{eq:small-obstruction}. For an Artin point $p$ of
$B$ denote the corresponding restriction by $\mathcal Y(p)$,
also writing it for its image in the pullback. For
$p\in\mathfrak m_A^s$ use this notation for the system
of restrictions to the points $p\bmod\mathfrak m^{j+1}$.

\prop{\label{thm:vary-source}
If $\kappa_f$ is surjective, then for every $X\in\mathcal P_A$
with closed motive $T$ there are $p\in\mathfrak m_A^s$
and a map $\Phi(\mathcal Y(p))\ra X$ over $f$.
Consequently $\Phi$ is essentially surjective over $T_0$
whenever there are finitely many triangles
$C_i\xra{f_i}T_i\ra T_{i+1}$ ending with zero, each satisfying
the connectivity and surjectivity hypotheses for some family.
If $f=1_T$ and the family is defined over $B$ in $\cG_B$,
every such $X$ comes from $\cG_A$.}

\pf{Suppose the point and map have been chosen over $S=A_{j-1}$
and choose any lift $p$ of the point to $R=A_j$. Write
$I=\mathfrak m^j/\mathfrak m^{j+1}$. For $v\in I^s$ we have
\eqn{\delta_{\mathcal Y(p+v),X_R}(f_S)
 =\delta_{\mathcal Y(p),X_R}(f_S)+(1\otm\kappa_f)(v).}
Indeed put $R'=R\oplus\CC^s$ with square-zero second summand
acted on through the residue field. Lift the source by
$x_i\mpt(p_i,e_i)$ for the usual basis $e_i$, and the target
by base change from $R$. The projections give the diagram
of small extensions
\eqn{\xymatrix{
 R\ar[d]&R'\ar[l]\ar[d]\ar[r]&\CC\oplus\CC^s\ar[d]\\
 S&S\ar@{=}[l]\ar[r]&\CC .
}}
On the right the target is constant. Thus the two components
of the boundary in $(I\oplus\CC^s)\otm_\CC W_f$ are
$\delta_{\mathcal Y(p),X_R}(f_S)$ and $\sum_i e_i\otm\kappa_f(e_i^*)$,
where $e_i^*$ is dual to $x_i$ modulo $\mathfrak m_B^2$.
Apply naturality to
\eqn{R'\lra R,\qquad (r,\textstyle\sum_i c_ie_i)\mpt
 r+\textstyle\sum_i c_iv_i.}

Choose $v$ to annul the boundary and lift the map. Completeness
gives $p$ in the limit, and the Milnor sequence for mapping
spectra lifts the compatible classes. For the filtration take
successive cofibers of the maps so obtained. The last cofiber
vanishes by Lemma~\ref{lem:pair-lift}. Recover the objects in
reverse order by full faithfulness and exactness of $\Phi$.
For the identity the lifted map is an equivalence by the same
lemma. Base change along $B\ra A$ gives the last assertion.}

We apply this criterion to elliptic curves.
Let $E=E_\lambda$ be the smooth projective curve with equation
$y^2=x(x-1)(x-\lambda)$, $\lambda\in\CC\setminus\{0,1\}$,
and origin at infinity. By a marking of an object we mean
an identification of its closed motive with $U_\CC(E)$.
Equivalences are required to respect this identification
in the homotopy category.

\thm{\label{thm:elliptic-existence}
For every $A$ as in \S\ref{sec:existence}, the maps
\eqn{\mathfrak m_A\lra
 \{\text{marked systems in }\widehat{\cG}_A\}/{\simeq}
 \xra{\ \Phi\ }
 \{\text{marked objects in }\mathcal P_A\}/{\simeq},\qquad
 s\mpt c(U_A(E_{\lambda+s}))}
are bijections. In particular every such system algebraizes
by an elliptic scheme.}

\pf{We first show that for $p,q\in\mathfrak m_R$, $R$ local
Artin as above, a morphism from $U_R(E_{\lambda+p})$ to
$U_R(E_{\lambda+q})$ reducing to the identity implies $p=q$.
Put $E_p=E_{\lambda+p}$, $E_q=E_{\lambda+q}$ and
$Z=E_p\times_R E_q$. By \eqref{eq:map} the morphism gives
a rational $K_0$-class on $Z$ reducing to $[\sO_\Delta]$.
Clearing denominators and killing torsion in the equality
on restriction, we obtain
\eqn{\xi\in K_0(Z),\qquad \xi_0=n[\sO_\Delta],\qquad
 (\det\xi)_0=\sO(n\Delta)\quad(n>0),}
since $\det(\sO_\Delta)=\sO(\Delta)$ by the divisor sequence.
For the ideal $\mathcal I$ of $Z_0$ we have the exact sequence
\eqn{\Pic(Z)\lra\Pic(Z_0)\xra{\partial} H^2(1+\mathcal I)
 \simeq H^2(\mathcal I),}
where the isomorphism is the finite logarithm. The last
group is a rational vector space. Thus
$n\partial(\sO(\Delta))=0$ gives a lift $\mathcal L$ of
$\sO(\Delta)$.

Let $p_1:Z\ra E_p$ be the first projection. Since
$\mathcal L$ has degree one on the fibers, $H^1$ vanishes
there and $(p_1)_*\mathcal L$ is a line bundle compatible
with base change. The evaluation map gives a section
\eqn{\sO_Z\lra\mathcal L\otm p_1^*((p_1)_*\mathcal L)^{-1}.}
It is regular on each fiber with a single zero of degree one.
Its zero scheme is therefore finite flat of rank one over
$E_p$, hence the graph of a morphism $f:E_p\ra E_q$ reducing
to the identity. Thus
\eqn{\mathcal L\otm p_1^*((p_1)_*\mathcal L)^{-1}
 \simeq\sO_Z(\Gamma_f),\qquad \Gamma_{f,0}=\Delta.}
By flatness the map on the associated graded sheaves is
\eqn{\operatorname{gr}^i(f^\#)=
 \id_{\mathfrak m_R^i/\mathfrak m_R^{i+1}}\otm f_0^\#
 \quad\text{on}\quad
 (\mathfrak m_R^i/\mathfrak m_R^{i+1})\otm_\CC\sO_E.}
Since $f_0=\id$ and the filtrations are finite, $f$ is an
isomorphism. Translate to carry the origin to the origin.
The resulting isomorphism preserves the linear system of
twice the origin. Thus it commutes with inversion, the
canonical trace involution of the corresponding finite flat
double cover. It preserves the four labelled two-torsion
sections by finite \'etaleness. Hence we have a commutative
square for the quotients by inversion
\eqn{\xymatrix{
 E_p\ar[r]^-{\sim}\ar[d]&E_q\ar[d]\\
 \PP^1_R\ar[r]^-{\sigma}&\PP^1_R,
 }\qquad
 \sigma(0,1,\infty,\lambda+p)=(0,1,\infty,\lambda+q).}
The first three equalities give $\sigma=1$, so $p=q$.

For $T=U_\CC(E)$ the realization is supported in $[-1,1]$
with both extreme groups of dimension one. Hence
the tangent map for the family $U_{\CC[[x]]}(E_{\lambda+x})$ is
\eqn{\kappa_{1_T}:\CC\lra W_{1_T}
 =\Hom_\CC(H^0(E,\Omega^1_E),H^1(E,\sO_E))\simeq\CC.}
If $\kappa_{1_T}$ vanished, the identity would lift over the
dual numbers from the varying curve to the constant one,
by full faithfulness at finite order. This contradicts the
first part with $p=x$ and $q=0$. Proposition~\ref{thm:vary-source}
proves existence. The first part at each order proves uniqueness
of the parameter, and full faithfulness gives both bijections.
This proves the elliptic curve assertion of
Theorem~\ref{thm:intro-elliptic}.}

\cor{\label{cor:elliptic-summand}
The conclusion on marked equivalence classes still holds
with a fixed summand $P$ added to $U_\CC(E)$ and its constant
lift added to the family, provided $H_\CC(P)$ is concentrated
in degree zero. We may also replace the elliptic motive
throughout by the image of $(1-[-1]^*)/2$.}

\pf{The extreme groups and hence the obstruction space are
unchanged. A lift of the identity restricts by inclusion and
projection to a lift of the identity on the elliptic summand.
For the indicated projector, inversion acts by $-1$ on both
extreme groups. Write $\Gamma_{-1}$ for the graph of inversion
and $\rho:E\ra\PP^1$ for the quotient map. With $Z$ as in the
preceding proof, a lift of the identity on the image of the
projector gives
\eqn{\xi\in K_0(Z)_\QQ,\qquad
 2\xi_0=[\sO_\Delta]-[\sO_{\Gamma_{-1}}].}
Taking determinants as above gives a lift of
$\sO(\Delta-\Gamma_{-1})$. On the other hand,
\eqn{\Delta+\Gamma_{-1}=(\rho\times\rho)^*\Delta_{\PP^1}.}
Both quotient maps lift, so $\sO(\Delta+\Gamma_{-1})$ lifts.
Thus $2\partial(\sO(\Delta))=\partial(\sO(2\Delta))=0$.
Since $H^2(\mathcal I)$ is a rational vector space,
$\sO(\Delta)$ lifts and we conclude as before.}

\cor{\label{cor:vary-filtration}
Let $T$ be a successive extension of $T_i[i]$ in increasing
order, $a\le i\le b$, with $H_\CC(T_i)$ supported in $[-1,1]$.
Suppose each $T_i$ admits a family as in
Proposition~\ref{thm:vary-source} with $\kappa_{1_{T_i}}$
surjective. Then $\Phi$ is an equivalence on the full
subcategories with closed motive equivalent to $T$.
In particular each $T_i$ may be a direct sum of a motive
with realization in degree zero and at most one elliptic
motive or its summand of Corollary~\ref{cor:elliptic-summand}.
The curves may vary with $i$.}

\pf{Write the triangles as
$T_i[i]\xra{f_i}X_i\ra X_{i+1}$ with $X_a=T$, $X_{b+1}=0$.
Then $H_\CC(X_i)$ starts in degree at least $i-1$ and
$H_\CC(X_{i+1})$ in degree at least $i$. In particular
$L_{f_i}$ is $(-2)$-connective. Since
$H_\CC(T_i[i])^\vee\otm_\CC H_\CC(X_{i+1})$ is
$(-1)$-connective, postcomposition with $f_i$ induces
a surjection on $\pi_{-2}$. For the shifted family with
parameter ring $B_i$, naturality of \eqref{eq:small-obstruction}
in the constant target gives
\eqn{\kappa_{f_i}:\bigl(\mathfrak m_{B_i}/\mathfrak m_{B_i}^2\bigr)^\vee
 \xra{\kappa_{1_{T_i[i]}}}W_{1_{T_i[i]}}\xra{(f_i)_*} W_{f_i}.}
Thus $\kappa_{f_i}$ is surjective. Apply
Proposition~\ref{thm:vary-source} and full faithfulness.
For the examples the identity obstruction is surjective by
the proof of Corollary~\ref{cor:elliptic-summand}, or its
target is zero.}

\subsection{Bounded weights and finite Postnikov truncations}
For $P$ as in Theorem~\ref{thm:reconstruction} we say that
$X_0\in\operatorname{thick}(P)$ has weights in $[a,b]$
relative to $P$ if it is a successive extension of $T_i[i]$
in increasing order for $a\le i\le b$, with each $T_i$ a
summand of a finite sum of $P$. Equivalently, for
$E=\End(P)$ the complex
$\Map(P,X_0)\otm_E\pi_0 E$ is represented in $[a,b]$ by
finite projectives, by the filtration argument above.
Here and below endomorphism rings without a homotopy category
subscript are spectra.

\thm{\label{thm:low-width}
Suppose $\End(P)$ is connective and $H_\CC(P)$ is concentrated
in a single degree. Let $X\in\widehat{\cG}_A$ have closed
fiber of weights in $[a,b]$ relative to $P$.
\enmt{
\item If $b-a\le1$, then $X\simeq\underline{X_0}$.
\item If $b-a\le2$ and
$\pi_0\End(P)$ spans $\pi_0\End_\CC(H_\CC(P))$ over $\CC$,
then $X$ comes from $\operatorname{thick}_{\cG_A}(\underline P)$.
}
In particular the second assertion applies to the unit.}

\pf{For the first assertion use the last part of
Theorem~\ref{thm:reconstruction}. For the second shift to
$[0,2]$. By the construction in that theorem, $X$ has a
filtration by the constant lifts of $T_i[i]$ with $0\le i\le2$.
Omit the underlines. For the first two terms and the last
attachment we have triangles
\eqn{T_1\xra{f} T_0\lra C_f,\qquad
 T_2[1]\lra C_f\lra X.}
Since $C_f=\operatorname{fib}(f[1])$, we have
\eqn{\Map(T_2[1],C_f)\simeq
 \operatorname{fib}\bigl(\Map(T_2,T_1)\xra{f_*}\Map(T_2,T_0)\bigr).}
Thus the last attachment amounts to a map $g:T_2\ra T_1$
and a nullhomotopy of $fg$.

For maps between the $T_i$, restriction from the limit to
the closed fiber is bijective on components by
Lemma~\ref{lem:pair-lift} with connectivity bound zero on
the internal Hochschild complex. Thus $f$ and $g$ can be
taken constant. Choose a closed nullhomotopy and extend
it constantly. To correct this nullhomotopy it suffices to
show that
\eqn{\pi_1\Map_{\cG_A}(\underline{T_2},\underline{T_0})
 \lra\pi_1\Map_{\widehat{\cG}_A}(T_2,T_0)}
is surjective, since the difference of the two nullhomotopies
belongs to the target. Apply Proposition~\ref{prop:degree-one}
to $\underline{T_2}^\vee\otm\underline{T_0}$. Its spanning
hypothesis follows by taking matrices and both projectors,
and any closed class in degree one lifts constantly.
Correcting the nullhomotopy over $A$ and taking the two
cofibers gives the required object.}

We now take the unit as generator.
Write $R$ and $\widehat R$ for the endomorphism ring spectra
of the units of $\cG_A$ and $\widehat{\cG}_A$, respectively.
By \eqref{eq:map} their underlying spectra are $K(A)_\QQ$
and $\lim_j K(A_j)_\QQ$. By
Theorem~\ref{thm:reconstruction},
\eq{\label{eq:unit-formal}
 \{X\in\widehat{\cG}_A:X_0\in\operatorname{thick}(\unitobj_\CC)\}
 \simeq\Perf(\widehat R).
}
The functor on $\operatorname{thick}_{\cG_A}(\unitobj_A)$ is
extension of scalars from $R$, as follows first on the free
module and then by finite constructions. These identifications
are symmetric monoidal by the natural tensor comparison for
maps out of the unit, which is an equivalence on the thick
subcategory generated by the unit.

The ring $\widehat R$ is connective with $\pi_0\widehat R=\QQ$
by Lemma~\ref{lem:pair-lift}, and $\pi_1 R\ra\pi_1\widehat R$
is an isomorphism by the proof of Proposition~\ref{prop:degree-one}.
If $A$ is regular, $R$ is also connective with $\pi_0 R=\QQ$.
Write
\eqn{Q_A=\operatorname{coker}(\pi_2 R\ra\pi_2\widehat R).}

\prop{\label{thm:width-three}
Suppose $A$ is regular. Let $X$ correspond under
\eqref{eq:unit-formal} to a module
$Z$ whose reduction $Z\otm_{\widehat R}\QQ$ has homology
$V_i$ in degrees $0\le i\le3$ and is zero elsewhere.
There is an obstruction
\eqn{o(X)\in\Hom_\QQ(V_3,V_0\otm_\QQ Q_A)}
whose vanishing is equivalent to $X$ coming from
$\operatorname{thick}_{\cG_A}(\unitobj_A)$.
In weights $[0,2]$ the functor from this subcategory is
bijective on equivalence classes of objects in that interval.}

\pf{We describe a presentation over either ring $S=R,\widehat R$.
Write $F_i$ for a finite free $S$-module with its reduction
identified with $V_i$. Take the filtration obtained from
the complex of the $V_i$ with zero differential. The first
two terms split as $F_0\oplus F_1[1]$, since the first
differential is zero on reduction and $\pi_0 S=\QQ$. The
next attaching map $F_2[1]\ra F_0\oplus F_1[1]$ has components
$(a,0)$ for the same reason. For the last attachment use the
exact sequence
\eqn{[F_3[2],F_0]\lra[F_3[2],\operatorname{cofib}(a)]
 \lra[F_3[2],F_2[2]].}
The composite with $F_2[2]$ vanishes by reduction. Thus
the component in $\operatorname{cofib}(a)$ lifts to $F_0$.
Taking cofibers gives the presentation
\eq{\label{eq:block}
 F_2[1]\oplus F_3[2]\xra{\left(\begin{smallmatrix}
 a&\beta\\0&b
 \end{smallmatrix}\right)}
 F_0\oplus F_1[1]\lra Z .
}
Here $a,b$ are matrices over $\pi_1 S$ and $\beta$ is a
matrix over $\pi_2 S$. In particular all these maps vanish
on reduction to $\QQ$.

Write $P=F_2[1]\oplus F_3[2]$, $L=F_0\oplus F_1[1]$
and $v:P\ra L$ for the matrix in \eqref{eq:block}. Given
an equivalence $Z\simeq Z'$ we obtain a map of triangles
\eqn{\xymatrix{
 P\ar[r]^-v\ar[d]_{u_P}
 &L\ar[r]\ar[d]_{u_L}&Z\ar[d]^{\sim}\\
 P'\ar[r]^-{v'}&L'\ar[r]&Z' .
}}
Indeed $[L,P'[1]]=0$ by connectivity. Lift $L\ra Z'$ to
$L'$ and take the cofibers of the two bottom inclusions.
The resulting vertical maps on the two free
terms of \eqref{eq:block} are equivalences since their reductions
induce the given isomorphisms in the four separate degrees.
Connectivity gives
\eqn{u_P=\begin{pmatrix}u_2&y\\0&u_3\end{pmatrix},\qquad
      u_L=\begin{pmatrix}u_0&x\\0&u_1\end{pmatrix}.}
Here
$u_i$ are the induced isomorphisms on the $V_i$ and $x,y$
have entries in $\pi_1 S$. Conversely any such invertible
matrices commuting with the attachments in the homotopy
category give an equivalence of cofibers by choosing a homotopy.
Thus the orbits classify the objects in this interval. In
particular the upper right entries satisfy
\eqn{u_0\beta+x b=a'y+\beta'u_3.}

For $S=\widehat R$ every such product comes from $\pi_2 R$.
The image of $\beta$ modulo this group therefore gives the
asserted map on $V_3$ independently of the presentation.
If $Z$ is extended from $R$, the original module has the
same reduction to $\QQ$ and a presentation over $R$, so the
obstruction is zero. Conversely, if $o(X)=0$, lift all three
matrices and form the cofiber over $R$. Finally when $V_3=0$
only $a$ occurs. Its orbit under changes of bases is the
complete invariant by \eqref{eq:block}, and $\pi_1$ is
unchanged under extension.}

For $S$ connective denote by $\Perf_{[a,b]}(S)$ the full
subcategory defined by the interval condition on the finite
projective complex over $\pi_0 S$ above. For $m\ge0$ put
$S_{\le m}=\tau_{\le m}S$.

\prop{\label{prop:postnikov-formal}
Let $n=b-a\ge1$. Scalar extension gives a bijection
\eqn{\pi_0\bigl(\Perf_{[a,b]}(S)^\simeq\bigr)
 \xra{\ \sim\ }
 \pi_0\bigl(\Perf_{[a,b]}(S_{\le n-1})^\simeq\bigr)}
on equivalence classes. More generally for $m\ge n$ it
identifies the $(m-n)$-truncations of the mapping spaces on
this interval with those after extension to $S_{\le m}$.
Consequently for $A$ regular and $X$ corresponding to
$Z\in\Perf_{[a,b]}(\widehat R)$ in \eqref{eq:unit-formal},
algebraizability in $\operatorname{thick}_{\cG_A}(\unitobj_A)$
is equivalent to
\eq{\label{eq:postnikov-test}
 Z\otm_{\widehat R}\widehat R_{\le n-1}
 \ \in\ \operatorname{im}\bigl(
 \Perf_{[a,b]}(R_{\le n-1})\lra
 \Perf_{[a,b]}(\widehat R_{\le n-1})\bigr)
}
up to equivalence.}

\pf{Write $U_m=U\otm_S S_{\le m}$. If $U$ has a filtration
ending in degree $b$ and $V$ one starting in degree $a$, the
fiber of
\eqn{\Map_S(U,V)\lra\Map_{S_{\le m}}(U_m,V_m)}
is $(m+1+a-b)$-connective. For shifts of free modules this
is the bound on the fiber of $S\ra S_{\le m}$, and finite
extensions and retracts preserve the bound. This proves the
mapping assertion. For $m=n-1$ it gives surjectivity on
components. A lift of an equivalence is an equivalence by
reduction to $\pi_0 S$ and the detection argument in
\S\ref{sec:existence}.

Conversely lift a filtration of a given module over $S_{\le m}$
with $m\ge n-1$. The projective terms lift since the rings
have the same $\pi_0$. Suppose we have lifted the filtration
through degree $i-1$ to $V$. For the next projective $T_i$
the fiber of
\eqn{\Map_S(T_i[i-1],V)\lra
 \Map_{S_{\le m}}((T_i)_m[i-1],V_m)}
is $(m+1+a-(i-1))$-connective, with $m+1+a-(i-1)\ge1$.
Thus the attaching map lifts. Taking its cofiber proves
existence by induction.

For the last assertion put
$C(S)=\pi_0(\Perf_{[a,b]}(S)^\simeq)$. In the commutative square
\eqn{\xymatrix{
 C(R)\ar[r]\ar[d]_{\sim}&C(\widehat R)\ar[d]^{\sim}\\
 C(R_{\le n-1})\ar[r]&C(\widehat R_{\le n-1})
}}
the vertical arrows are bijections. The interval can be
checked over either ring by reduction to their common
$\pi_0=\QQ$. This proves \eqref{eq:postnikov-test}.}

\subsection{Two weights and algebraizations of a split motive}
\label{sec:two-weight-lifts}\label{sec:split-algebraizations}

Let $F:\cC\ra\cD$ be an exact $k$-linear functor between
stable $\infty$-categories over a field $k$. Fix $P\in\cC$,
put $P'=FP$ and write
\eqn{E=\End(P),\qquad E'=\End(P'),\qquad
 H=\operatorname{fib}(E\xra{f}E').}
Suppose $\pi_0 E=\pi_0 E'=k$ via scalars. For a fixed $d\ge1$
assume
\eq{\label{eq:two-negative}
 \pi_{-d}E=\pi_{-d-1}E=\pi_{-d}E'=\pi_{-d-1}E'=0.}
We do not require an adjoint to $F$. Write $M_{n,m}(W)$ for
$n$ by $m$ matrices over $W$, and $M_m(W)=M_{m,m}(W)$.

For $A=P^m$, $B=P^n[-d]$ consider the triangles
\eq{\label{eq:two-fiber}
 B[-1]\xra{i_x} X_x\xra{p_x}A\xra{x}B,\qquad
 [x]\in M_{n,m}(\pi_d E).}
We also write $x$ for its class. We allow $m,n\ge0$.
Use $Y_y$ for the analogous fiber over $P'$. Write
$\mathcal X$ and $\mathcal Y$ for the full subcategories
on these objects for all ranks, without a chosen triangle.

If $E$ is connective, $\mathcal X$ consists precisely of
the objects in $\operatorname{thick}(P)$ whose reduction to
$k$ has homology supported in degrees $-d-1,0$.
Indeed $Z\mpt\Map(P,Z)$ is fully faithful on this subcategory
with values in $\Perf(E)$ by the Yoneda lemma and closure
under finite constructions and retracts. This holds also
when $\cC$ is not idempotent complete.
Write $M=\Map(P,Z)$ and $M_k=M\otm_E Hk$. For $M$ at
least $a$-connective the first term of the fiber sequence
\eqn{M\otm_E\operatorname{fib}(E\ra Hk)\lra M\lra M_k}
is at least $(a+1)$-connective. Thus reduction preserves
the lowest nonzero group of a bounded below module and
detects vanishing. Lift a basis in degree $-d-1$
and take the cofiber
\eqn{E^n[-d-1]\lra M\lra N.}
Now $N_k$ is concentrated in degree zero. Lifting a basis
gives $E^m\xra{\sim}N$, since the bounded below cofiber
has zero reduction. This proves the assertion, the converse
following by reduction of \eqref{eq:two-fiber}.
If $E'$ is also connective, then on $\operatorname{thick}(P)$
\eqn{\Map(P',FZ)\simeq M\otm_E E',\qquad
 (M\otm_E E')\otm_{E'}Hk\simeq M_k.}
The first comparison holds on $P$ and hence on its thick
closure. Thus every lift of $Y_y$ in this closure lies
in $\mathcal X$.

Put
\aln{T_y&=M_{n,m}(\pi_{d+1}E'),\\
 W_y&=y M_m(\pi_1 E')+M_n(\pi_1 E')y\subset T_y,\\
 \partial&:T_y\lra M_{n,m}(\pi_d H).}
Here $\partial$ is the connecting homomorphism for $f$.

\prop{[Lifts with two weights]\label{thm:two-fiber-lifts}
Let $\cL_y$ be the space of pairs $(X,\phi)$, where
$X\in\mathcal X$ and $\phi:FX\simeq Y_y$.
\enmt{
\item A lift exists if and only if every entry of $y$
belongs to $\im\pi_d f$. The equivalence classes of
underlying lifts are the orbits of
\eqn{\{x\in M_{n,m}(\pi_d E): f_*x=y\}}
under $\{(a,b)\in\GL_m(k)\times\GL_n(k):by=ya\}$,
acting by $x\mpt bxa^{-1}$.
\item Write $\cP_y$ for the lift space of the attaching
map with both end terms fixed, i.e.,
\eq{\label{eq:two-marked}
 \cP_y=\operatorname{fib}_y\bigl(
 \Omega^\infty M_{n,m}(E[-d])\lra
 \Omega^\infty M_{n,m}(E'[-d])\bigr).}
If lifts exist, $\pi_0\cP_y$ is a torsor under
$M_{n,m}(\pi_d H)$ and taking fibers induces a bijection
\eqn{\pi_0\cP_y/\partial W_y\xra{\sim}\pi_0\cL_y.}
In particular if $y=0$ or $\pi_1 f$ is surjective then
$\pi_0\cP_y\xra{\sim}\pi_0\cL_y$, with acting group
given by matrices over the exact sequence
\eqn{0\lra\operatorname{coker}\pi_{d+1} f\lra
 \pi_d H\lra\ker\pi_d f\lra0.}
\item The whole space is
\eq{\label{eq:two-moduli}
 \cL_y\simeq\coprod_{[x]}
 \operatorname{Eq}_{\cD}(FX_x,Y_y)_{h\Aut_{\cC}(X_x)},}
with one representative per orbit in (1).
At $(X_x,\phi)$ its loop space, as a pointed space, is
$\Omega^\infty D_x$, where
\eqn{D_x=\operatorname{fib}(\End(X_x)\lra\End(FX_x)).}
Let $D_x^{\rm ar}$ be the analogous relative endomorphism
spectrum of the arrow $x$. There is a fiber sequence
\eq{\label{eq:two-defect}
 D_x^{\rm ar}\lra D_x\lra M_{m,n}(H[d+1]).}
In particular, if $H$ is $s$-connective with $s\ge0$,
forgetting the triangle induces an equivalence through
truncation $d+s$ on the spaces of lifts, with equivalences
of triangles allowed at both ends. For $x=0$ the sequence
splits. The uniform bound $d+s$ is sharp for every $s\ge0$.}}

\pf{We first compare maps with and without the triangles.
For $z:A_1\ra B_1$ of the same form there is a fiber sequence
\eq{\label{eq:fiber-arrow-maps}
 \Map_{\operatorname{Fun}([1],\cC)}(x,z)\lra
 \Map(X_x,X_z)\xra{i_x^*p_{z*}}\Map(B[-1],A_1).}
Indeed rotating the two triangles identifies the first term
with maps of the arrows $p_x,p_z$. The resulting square
\eqn{\xymatrix{
 \Map_{\operatorname{Fun}([1],\cC)}(x,z)\ar[r]\ar[d]&
 \Map(X_x,X_z)\ar[d]^{p_{z*}}\\
 \Map(A,A_1)\ar[r]^-{p_x^*}&\Map(X_x,A_1)
}}
is Cartesian. The cofiber of the bottom arrow is the last
term of \eqref{eq:fiber-arrow-maps}. Its $\pi_0$ and $\pi_1$ vanish
by \eqref{eq:two-negative}. Thus every map of fibers has a
unique class of squares above it. In particular an
equivalence lifts to an equivalence of arrows, by applying
this assertion also to its inverse.

Write $[X_x,X_z]$ for maps in the homotopy category.
The mapping spectrum of arrows is the fiber of
\eqn{\Map(A,A_1)\oplus\Map(B,B_1)\lra\Map(A,B_1),
 \qquad (a,b)\mpt za-bx.}
Consequently we have an exact sequence
\eq{\label{eq:two-ideal}
 0\lra J(x,z)\lra [X_x,X_z]\lra
 \{(a,b):za=bx\}\lra0,}
where $a,b$ are scalar matrices of the indicated sizes and
\eqn{J(x,z)=
 \frac{\pi_1\Map(A,B_1)}
 {z_*\pi_1\Map(A,A_1)+x^*\pi_1\Map(B,B_1)}.}
The boundary map represents the elements of $J(x,z)$ up
to sign by $i_z h p_x$ with $h:A\ra B_1[-1]$. Thus $J^2=0$,
since for a third arrow $w$ we have
\eqn{(i_w h' p_z)(i_z h p_x)=i_w h'(p_z i_z)h p_x=0.}
The same computations apply in $\cD$.
An equivalence is therefore detected on its two scalar
matrices. They specify the ranks, and $F$ induces the
identity on them. If the matrices of $\phi$ are $(a,b)$,
then $bf_*x=ya$. Replacing $x$ by $bxa^{-1}$ makes its
image equal to $y$ in the homotopy category. Two such
matrices of attaching classes are equivalent precisely
under the stabilizer of $y$. This proves (1).

Let $\cL_y^{\rm ar}$ be the space of lifts of $y$ as an
arrow between the indicated end terms up to equivalence.
The map $\cL_y^{\rm ar}\ra\cL_y$ is bijective on components.
Indeed \eqref{eq:fiber-arrow-maps} identifies the homotopy groupoids
of the two cores on each side of $F$. Components of a
homotopy fiber depend only on these groupoids, by the
description in terms of objects and paths.

Evaluation at the two ends gives a fiber sequence of spaces
\eqn{\cP_y\lra\cL_y^{\rm ar}\lra
 \prod_{W=A,B}\operatorname{fib}\bigl(
 \mathrm B\Aut(W)\lra \mathrm B\Aut(FW)\bigr).}
Indeed we take the fiber over the two given end terms
with the identity identifications. Each factor on the right is
connected since $\pi_0\Aut(W)\ra\pi_0\Aut(FW)$ is an
isomorphism. Thus every component has a representative in
$\cP_y$. Translation by one such point identifies $\cP_y$
with $\Omega^\infty M_{n,m}(H[-d])$.

The loops in the factor for $A$ have group of components
$M_m(\operatorname{coker}\pi_1 f)$ by the exact sequence
of the fiber and translation at the identity of $\Aut(A)$.
The same holds with $n$ for $B$. To compute their action,
represent the loops by loops $a,b$ of the two target
automorphism spaces at the identities. They change the
path from $Fx$ to $y$ by the loop
\eqn{t\mpt b(t)y a(t)^{-1}.}
Its class is $y^*b-y_*a$ in $\pi_1\Map(FA,FB)$, which we
identify with $T_y$ by suspension. Indeed the action on
$\pi_1$ is the sum of the two restrictions to the factors.
Concatenating a loop of class $h$ translates $\pi_0\cP_y$
by $\partial h$ up to the choice of path orientation.
Changes of representatives from the source give zero
since $y=f_*x$. Thus the translations have image
$\partial W_y$. This proves (2), including the two cases
where this subgroup vanishes.

Decompose the core of $\mathcal X$ as the disjoint union of
the $\mathrm B\Aut_{\cC}(X_x)$. Taking the fiber at $Y_y$
gives \eqref{eq:two-moduli}, with action by precomposition
through $F$. As $F$ reflects equivalences on $\mathcal X$,
translation by $-\id$ gives
\eqn{\Omega_{(X_x,\phi)}\cL_y
 \simeq\operatorname{fib}_{\id}\bigl(\Aut(X_x)\ra\Aut(FX_x)\bigr)
 \simeq\Omega^\infty D_x.}
The same holds for arrows. Taking relative fibers in
\eqref{eq:fiber-arrow-maps} gives \eqref{eq:two-defect}.
Its last term is $(d+1+s)$-connective, so the map on loop
spaces induces isomorphisms in degrees $<d+s$.

For $x=0$, inclusion of the entry from $B[-1]$ to $A$
in $\End(A\oplus B[-1])$ splits the projection compatibly
with $F$. Thus
\eqn{D_0\simeq D_0^{\rm ar}\oplus M_{m,n}(H[d+1]).}
The second summand has $\pi_{d+1+s}=M_{m,n}(\pi_s H)$.
Here the first possible loss of
surjectivity on the spaces of lifts is in degree $d+2+s$ if $mn>0$ and $\pi_sH\ne0$.

For sharpness let $S$ be the free associative $Hk$-algebra
on $t$ of degree $d$. Use extension of scalars on perfect
right modules along the inclusion into the split square-zero
extension
\eqn{S\hra T=S\oplus S[s+1],\qquad P=S,\qquad s\ge0.}
Here $H\simeq S[s]$ as an $S$-bimodule. For $s\ge1$ one
can also use the projection $T\oplus T[s]\ra T$ with $T$
free on $t$ and $P=T\oplus T[s]$. Then $H=T[s]$.
Take $m=n=1$ and $x=t$. The composite
\eqn{H[d]\lra D_x^{\rm ar}\lra H}
of the rotated boundary in \eqref{eq:two-defect} with
evaluation at $A$ is precomposition by $x$, up to sign.
Indeed in the Cartesian square above the fiber over the
zero map of $X_x$ is $\Map(B,A)$, mapping to $\End(A)$
by precomposition. This description commutes with
extension of scalars. Thus the generator in degree $d+s$
maps to $\pm t$ in $\pi_{d+s}H$. It gives a nonzero class
in $\pi_{d+s}D_x^{\rm ar}$ killed in $\pi_{d+s}D_x$,
proving sharpness on $\pi_{d+s+1}$ of the lift spaces.

For the inclusion with $s=0$, let $e\in\pi_1 T$ be the
shifted unit in the square-zero ideal. For $y=t$ we have
\eqn{\pi_d H=k t,\qquad te\in W_y,\qquad
 \partial(te)=\pm t.}
Thus $\pi_0\cP_t$ is a torsor under $k$ whereas
$\pi_0\cL_t$ is a singleton.}

\cor{[Pairs of endomorphisms]\label{cor:matrix-pairs}
In place of \eqref{eq:two-negative} assume only
$\pi_{-d-1}E=0$. If $\dim_k\ker\pi_d f\ge3$, there is a
$k$-linear additive
functor from finite dimensional $k\langle u,v\rangle$-modules
to $\operatorname{h}\mathcal X$ which preserves and reflects
isomorphism of objects and indecomposability. Short exact
sequences give triangles in $\cC$. Its composite with $F$
takes a module with underlying space $V$ to
\eqn{V\otm_k(P'\oplus P'[-d-1])}
functorially. The full subcategory on the constructed objects
modulo a square-zero ideal is equivalent to the module
category.}

\pf{Choose linearly independent $e_0,e_1,e_2\in\ker\pi_d f$,
maps representing them and null homotopies of their images.
For a pair $U,V$ of endomorphisms of a finite dimensional
space $W$ take the fiber of
\eq{\label{eq:three-symbols}
 x_{U,V}=\id_W\otm e_0+U\otm e_1+V\otm e_2:
 W\otm_k P\lra W\otm_k P[-d].}
To see functoriality, let $D$ be the one object category
given by the free monoid on $u,v$. On $\Fun(D,\Perf(k))$
the generators are natural endomorphisms of evaluation
$\mathrm{ev}$ at this object. Thus \eqref{eq:three-symbols}
gives a fiber sequence
of exact $k$-linear functors
\eqn{\mathcal F\lra\mathrm{ev}\otm_k P
 \xra{x_{u,v}}\mathrm{ev}\otm_k P[-d].}
The chosen null homotopies split $F\ci\mathcal F$ functorially.
Restrict to representations in degree zero. Short exact sequences
give cofiber sequences since this can be checked after evaluation.

For any two such arrows $x,z$, the vanishing of
$\pi_{-d-1}E$ still gives a surjection on $\pi_0$ in the
first map of \eqref{eq:fiber-arrow-maps}. Two squares
inducing the same map of fibers differ by the boundary
of a map $h:B\ra A_1$. On the two ends this changes the
maps by $hx$ and $zh$ up to signs, by rotation of the
triangles. Both vanish since $F$ kills $x,z$ and is
injective on the scalar matrices. Thus the end maps
are well defined and respect composition. We obtain
\eqn{0\lra J'(x,z)\lra [X_x,X_z]\lra
        \{(a,b):za=bx\}\lra0,}
where $J'$ is the image of the ideal of squares with
zero end maps. It has square zero by the factorization
through $i_z h' p_x$ in the proof of \eqref{eq:two-ideal}.

By independence the equation $bx_{U,V}=x_{U',V'}a$ is
equivalent to
\eqn{b=a,\qquad aU=U'a,\qquad aV=V'a.}
This gives the asserted quotient, and the construction
gives a section on maps. In particular isomorphisms are
detected. An idempotent mapping to zero
lies in a square-zero ideal, hence is zero. Applying this
also to the complementary idempotent proves preservation
of indecomposability. Reflection follows from additivity
and detection of the zero object.}

Return to $A$ as in \S\ref{sec:prescribed}, with $\dim A>0$.
We use the map $f:R\ra\widehat R$ of \eqref{eq:unit-formal}.
Theorem~\ref{thm:higher-large} computes the size of its
cokernel in degrees at least two. We need its kernel as well.

\lemm{\label{lem:invisible-symbols}
For every $d\ge2$ we have
\eqn{\dim_\QQ\ker\bigl(K_d(A)_\QQ\lra
                    \pi_d\lim_j K(A_j)_\QQ\bigr)=|\CC|.}
The classes giving this lower bound are multiples of a
single element of $K_1(A)_\QQ$ and remain independent at
the generic point of a single arc.}

\pf{We use the two units over $\QQ[[x]]$ in
\cite[Lemmas~10.6 and~15.2, proof of Theorem~15.1]{hex26cofibers}.
There one symbol gives an obstruction to lifting a closed
cycle class on a smooth proper linear category. We give
the argument for a family of independent symbols and check
vanishing in the limit of spectra.

Take $A\ra\CC[[s]]$ and $a\in\mathfrak m$ mapping to $s^l$,
$l>0$, as in the proof of Theorem~\ref{thm:large-towers}.
Map $B=\QQ[[x]]$ into $A$ by $x\mpt a$. The composite is
injective. Choose $t_\lambda\in1+xB$ algebraically independent
over $\QQ(x)$, indexed by a set of cardinality $|\CC|$.
Indeed $\QQ((x))$ has this transcendence degree by
cardinality. Multiply each member of a transcendence basis
over $\QQ(x)$ by a sufficiently large power of $x$ and add $1$.

Put $B_n=B/(x^n)$. The class $u_\lambda=[1+x][t_\lambda]$
restricts to zero at $x=0$. By Lemma~\ref{lem:relHC},
\aln{K_2(B_n,(x))_\QQ&=\HCyc_1(B_n,(x))=0,\\
 K_3(B_n,(x))_\QQ&=\HCyc_2(B_n,(x)).}
Indeed $\HCyc_1(B_n)=\Omega^1_{B_n/\QQ}/dB_n=0$ by
integration of polynomials. Thus $u_\lambda$ vanishes in
$K_2(B_n)_\QQ$ for every $n$. The second relative group is
finite dimensional by the cyclic complex. The constant
summand $K_3(\QQ)_\QQ$ splits off compatibly. Thus the
tower in degree three is Mittag-Leffler. In the Milnor sequence
\eqn{0\lra\lim\nolimits_n^1 K_3(B_n)_\QQ\lra
 \pi_2\lim_n K(B_n)_\QQ\lra\lim_n K_2(B_n)_\QQ\lra0}
the left term vanishes. The compatible maps $B_{j+1}\ra A_j$
therefore kill $u_\lambda$ in the limit of spectra.

Fix $d-2$ further independent units $v_3,\ldots,v_d$ from
the same family, removing their indices from the indexing
set. The products $u_\lambda[v_3]\cdots[v_d]$ all have the
factor $[1+a]$ over $A$ and still vanish after completion.
Over $L=\CC((s))$ their absolute Dennis
traces project, up to a common nonzero scalar, to
\eqn{d\log(1+x)\wedge d\log t_\lambda\wedge
                     d\log v_3\wedge\cdots\wedge d\log v_d}
by Example~\ref{eg:unbounded-nil}. These are independent
in the algebraic differentials $\Omega^d_{L/\QQ}$. Indeed
$x=s^l$, the $t_\lambda$ and the $v_i$ extend to a
transcendence basis of $L$ over $\QQ$. Finally
$|A|\le|\CC|$ and finite matrices over $A$ give the same
upper bound for the positive $K$-groups.}

\lemm{\label{lem:odd-factor}
Let $R$ be a bounded below commutative rational ring spectrum
with $\pi_0 R=\QQ$, and let $R\ra H\QQ$ be an augmentation.
Let $X$ be the fiber of $x:R^m\ra R^n[-d]$, $d\ge1$.
Suppose all entries of $x$ belong to $z\pi_{d-1}R$ for
some $z\in\pi_1R$. Then every retract of $X$ vanishing
over $H\QQ$ is zero.}

\pf{Put $k=H\QQ$, $B=\operatorname{Sym}_k(k[1])$ and
$S=R\otm_B k$, using $z$ and the augmentation of $B$.
Choose a null homotopy of the image of $z$ in $k$ to
factor the given augmentation through $S$. Since the
generator is odd and the coefficients are rational,
$B$ has augmentation ideal $k[1]$ as a $B$-module.
Tensoring the augmentation triangle with $R$ gives
\eqn{S[1]\lra R\lra S\xra{\delta} S[2].}
In particular extension to $S$ is conservative. The
bar filtration of $R\otm_B k$ has successive quotients
$R[2j]$ for $j\ge0$, so $S$ is bounded below.

We claim that $\Spec\pi_0 S$ is connected. Since the
free commutative algebra functor preserves pushouts,
\eqn{S\otm_R S\simeq S\otm_k(k\otm_B k)
 \simeq\operatorname{Sym}_S(S[2]).}
Here multiplication corresponds to the augmentation.
Its kernel on $\pi_0$ is the sum of the terms
$\pi_{-2j}S$ for $j>0$, hence nilpotent. The two images
of an idempotent $e\in\pi_0 S$ therefore agree by
uniqueness of idempotents modulo a nilpotent ideal.
Applying $\delta\otm_R S$ gives
\eqn{\delta(e)\otm 1=(\delta\otm_R S)(1\otm e)=0.}
Multiplication gives $\delta(e)=0$, so $e$ comes from
$\pi_0 R=\QQ$. This proves the claim.

Over $S$ we have $X_S\simeq S^m\oplus S^n[-d-1]$.
Put $a=d+1$, $D=\pi_0 S$ and $J=(\pi_a S)(\pi_{-a}S)$
in $D$. By graded commutativity $J^N=0$ once
$\pi_{-Na}S=0$. In $\pi_0\End_S(X_S)$ the block matrices
with diagonal blocks over $J$ and arbitrary off-diagonal
blocks form a nilpotent ideal. Indeed its square is
contained in $J\pi_0\End_S(X_S)$. The quotient is
\eqn{M_m(D/J)\times M_n(D/J).}
An idempotent vanishing over $k$ has zero image in this
quotient, since its two projective modules have rank zero
at one point of the connected spectrum of $D/J$. Thus
the idempotent itself is zero. The retract vanishes over
$S$ and hence over $R$.}

\thm{[Algebraizations of a split object]\label{thm:split-algebraizations}
Let $m,n>0$, $d\ge1$ and put
\eqn{Y=\unitobj^m\oplus\unitobj^n[-d-1].}
Consider algebraizations in $\operatorname{thick}(\unitobj_A)$.
\enmt{
\item For regular $A$, the components of the space of pairs
$(X,cX\simeq Y)$ are naturally identified, with the constant
lift as origin, with
\eqn{M_{n,m}\bigl(\pi_d\operatorname{fib}(R\ra\widehat R)\bigr).}
This vector space has dimension $|\CC|$. Forgetting the
identification gives exactly the row and column orbits
in $M_{n,m}(\ker\pi_d f)$.
\item For $d=1$ and regular $A$ there is only one underlying
algebraization up to equivalence. For $d\ge2$ and arbitrary
$A$ there are $|\CC|$ equivalence classes of underlying
algebraizations. For $m=n=1$ these may be taken
indecomposable.
\item For every $d\ge2$ the simultaneous similarity problem
for pairs of rational matrices of size $m$ embeds into
classification of the underlying algebraizations for $n=m$.
The construction preserves and reflects indecomposability.
If $A$ is regular or $d\ge\dim A$, all the assertions of
Corollary~\ref{cor:matrix-pairs} hold, including the
description of morphisms modulo a square-zero ideal.}}

\pf{If $A$ is regular, use $P=\unitobj_A$ and
$F=c$ in Proposition~\ref{thm:two-fiber-lifts}.
Both endomorphism spectra are connective and $\pi_1 f$
is an isomorphism. Thus all possible lifts in the indicated
thick subcategory have the required presentation.
The cokernel in degree $d+1$ has dimension $|\CC|$ by
Theorem~\ref{thm:higher-large} applied to the identity
of the unit. The kernel is zero for $d=1$ and has dimension
$|\CC|$ otherwise by Lemma~\ref{lem:invisible-symbols}.
With the split lift as origin the forgetful map is
\eqn{M_{n,m}(\pi_d\operatorname{fib}(f))\lra
 M_{n,m}(\ker\pi_d f)\lra
 \GL_n(\QQ)\backslash M_{n,m}(\ker\pi_d f)/\GL_m(\QQ).}
The fiber of the first map over each matrix is a torsor
under $M_{n,m}(\operatorname{coker}\pi_{d+1} f)$. Over an
orbit one takes the union of these fibers. This proves
(1) and the first assertion in (2).

For $d\ge2$ choose a class $e$ in the family of
Lemma~\ref{lem:invisible-symbols} and take
\eqn{x=\begin{pmatrix}e&0\\0&0\end{pmatrix}:
 \unitobj_A^m\lra\unitobj_A^n[-d].}
The fiber in \eqref{eq:two-fiber} splits after completion.
Over the field $L$ of the lemma both negative groups vanish.
By \eqref{eq:two-ideal} equivalent fibers give matrices over
$L$ related by $x'=bxa^{-1}$ with $a,b$ invertible over $\QQ$.
In particular
\eqn{\sum_{i,j}\QQ x'_{ij}=\sum_{i,j}\QQ x_{ij}=\QQ e.}
Thus distinct lines $\QQ e$ give inequivalent fibers,
including for $m=n=1$.
There are at most $|\CC|$ objects up to equivalence in
$\operatorname{thick}(\unitobj_A)$, by finite constructions
and retracts. Indeed all homotopy groups of $R$ have this
cardinal bound, using also the Bass sequence, and the
bound on maps persists under finite constructions.

Choose three independent classes from the same family.
The fibers in \eqref{eq:three-symbols} give (3) on
isomorphism classes for every $A$. Indeed simultaneous
similarity gives an equivalence over $A$, and conversely
one applies \eqref{eq:two-ideal} over $L$ and compares
coefficients there. By \cite[Theorem~B]{kst18descent},
$R$ is bounded below and $\pi_{-d-1}R=0$ for $d\ge\dim A$.
For regular $A$ this vanishing holds for every $d\ge1$.
In either case Corollary~\ref{cor:matrix-pairs} applies
over $A$ itself.

It remains to check indecomposability for arbitrary $A$.
Over $L$ a single nonzero entry gives an endomorphism ring
with square-zero ideal and quotient $\QQ$ by
\eqref{eq:two-ideal}. For an indecomposable pair use
Corollary~\ref{cor:matrix-pairs} over $L$, with the functor
given by reduction from $K(L)_\QQ$ to $H\QQ$. In both
cases one of the summands in any decomposition vanishes
over $L$. Apply Lemma~\ref{lem:odd-factor} to the augmentation
\eqn{R=K(A)_\QQ\lra K(L)_\QQ\lra H\QQ,\qquad z=[1+a].}
All entries have this factor by Lemma~\ref{lem:invisible-symbols}.
Thus the same summand vanishes over $A$. A decomposition
of the pair gives a decomposition into nonzero objects by
additivity and reduction to $H\QQ$.
This proves the assertions on the algebraizations of \eqref{thm:intro-many-lifts}.}

For regular $A$ and $d=1$ the distinction in (1) is already visible on
$Y=\unitobj\oplus\unitobj[-2]$. With the underlying
lift fixed, the shears from the second summand to the
first give all components, indexed by $Q_A$. For $d=2$
the kernel on $K_2$ distinguishes underlying objects, and
the cokernel on $K_3$ distinguishes identifications.

\subsection{Scalar extension and sharp bounds}

We apply the adjunction of \S\ref{sec:lift-tower} to
extension and restriction of scalars. We retain the notation
$K$, $B_m$ and $\mathcal L_m(X)$ of \S\ref{sec:section-tower}.

\cor{\label{cor:ring-tower}
Let $f:S\ra T$ be a map of connective associative ring spectra
whose cofiber is $d$-connective, $d\ge2$. For
$X\in\Perf_{[0,w]}(T)$, Theorem~\ref{thm:lift-tower} computes
the space of lifts in $\Perf_{[0,w]}(S)$ for scalar extension.
In particular the first obstruction is the boundary
\eq{\label{eq:relative-boundary}
 X\lra X\otm_T I[1],\qquad
 I=\operatorname{fib}(T\otm_S T\ra T)
}
of the multiplication triangle tensored with $X$.
If $f$ induces isomorphisms on $\pi_i$ for $i<d$, put
$H=\pi_0 S=\pi_0 T$, $Q=\operatorname{coker}\pi_d(f)$
and $X_H=X\otm_T H$. For $w\le d+1$ the single class
\eq{\label{eq:primary-lift}
 a_f(X)\in [X_H,X_H\otm_H Q[d+1]]_H
}
obtained from \eqref{eq:relative-boundary} by projection to
$\pi_d I[d]$ vanishes precisely when $X$ lifts.}

\pf{Use the adjunction of extension and restriction on all
right modules, with the usual left complete $t$-structures.
Restriction is exact and preserves connectivity. Extension
preserves connectivity by the tensor product formula and
detects the lowest nonzero homotopy group of a bounded below
module since $\pi_0(f)$ is an isomorphism. We have
the split sequence of left $T$-modules
\eqn{T\xra{t\mpt t\otm 1}T\otm_S T\xra{\mathrm{mult}} T .}
Thus $I\simeq T\otm_S\operatorname{cofib}(f)$ as a left
module. Since $K(X)=X\otm_T I$ this gives
\eqref{eq:counit-fiber}. The filtration by shifted projectives
gives the bound $w$ on maps out of $X$.

Every connective lift $Y$ is perfect. Indeed its reduction to
$H$ is $X_H$. In the filtration argument of
\S\ref{sec:existence}, boundedness below and a finite projective
complex for the reduction suffice, including in the last step
where the remaining cofiber has zero reduction. Conversely
a perfect lift is connective by the lowest degree formula.
Under the additional hypotheses the splitting identifies
$\pi_d I$ with $Q$ up to sign by the map
\eqn{Q\lra\pi_d I,\qquad \bar t\mpt t\otm1-1\otm t.}
Indeed the difference kills the image of $\pi_d S$ and its
projection to $\pi_d(T\otm_S\operatorname{cofib}(f))$ is
$-1\otm\bar t$. The Leibniz rule gives both $H$-actions
since elements of $H$ lift. The fiber of
$X\otm_T I[1]\ra X_H\otm_H Q[d+1]$ is $(d+2)$-connective.
Thus projection detects the vanishing of the boundary when
$w\le d+1$. Apply Theorem~\ref{thm:lift-tower} and adjunction
along $T\ra H$.}

\prop{[A section in width $2d$]\label{prop:one-more}
Suppose in Corollary~\ref{cor:ring-tower} that $\pi_i(f)$
is an isomorphism for $i<d$. For $X\in\Perf_{[0,2d]}(T)$
a section of the counit suffices for a lift.}

\pf{Write $F,G$ for extension and restriction. For a module
$FN$ let $s_N=F\eta_N$ be its canonical section. For a map
$g:FM\ra FN$ put
\eqn{D(g)=FG(g)s_M-s_Ng\in[FM,K(FN)]_T,}
using the splitting. Suppose $N$ is connective and $M$ has
a filtration by shifted projectives ending in degree $2d-1$.
We claim that $D(g)=0$ exactly when $g$ lifts to a map
$M\ra N$. Put $C=\operatorname{cofib}(f)$ and
$Z=\operatorname{cofib}(\eta_N)=N\otm_S C$, with quotient
$q:GFN\ra Z$. The projection $Fq$ identifies $K(FN)$ with
$FZ$. Under adjunction $D(g)$ corresponds to
\eqn{M\xra{\eta_M}GFM\xra{Gg}GFN\xra{q} Z
 \xra{\eta_Z}GFZ .}
The composite up to $Z$ is the obstruction to lifting $g$.

The map $[M,Z]_S\ra[M,GFZ]_S$ is injective. Indeed the
fiber of $\eta_Z$ is $(Z\otm_S C)[-1]$, at least
$(2d-1)$-connective. Its map to $Z$ is zero on $\pi_{2d-1}$
since
\eqn{\pi_{2d}(Z\otm_S T)\lra
 \pi_{2d}(Z\otm_S C)=\pi_d Z\otm_{\pi_0 S}\pi_d C}
is onto. The right side is generated by products and
$\pi_d T\ra\pi_d C$ is onto by the hypothesis on
$\pi_{d-1}$. Every map from $M$ to this fiber factors
through the last shifted projective, which proves injectivity.

Cut a filtration of $X$ after degree $d$, giving a triangle
\eqn{H[-1]\xra{g}U\xra{j}X\lra H .}
Both $U$ and $H$ lift, by Theorem~\ref{thm:lift-tower}
in width at most $d$ after shifting. Fix lifts, with
$U=FN$ and $H[-1]=FM$. Write $p:U\ra P_d[d]$ for the
projection to the last term and $P_0\ra U$ for the bottom
inclusion, choosing the filtration of $U$ from its lift.
For a section $s$ on $X$, put $k=sj-FG(j)s_N:U\ra KX$,
using the splitting given by $s$. Since $jg=0$, we have
\eqn{k g=-FG(j)s_Ng=K(j)D(g)}
in the homotopy category, with $KX$ identified with a summand
of $FGX$. Applying $K$ to the triangle gives
\eqn{K H[-1]\lra KU\xra{K(j)}KX\lra KH .}
Since $KH$ is $(2d+1)$-connective, $[U,KH]=0$ and
$[H[-1],KH[-1]]=0$. Thus $k$ lifts to $KU$, and
$K(j)$ is injective on maps out of $H[-1]$. The lift
factors through $p$ since $KU$ is $d$-connective. For the
resulting $h:P_d[d]\ra KU$ we obtain
\eqn{K(j)h p=k,\qquad D(g)=hpg.}

Choose $v:P_d[d]\ra U$ through $P_0$ with $D(v)=-h$.
Indeed the formula above for $D$ on maps into $P_0$
is induced in degree $d$ by $\pi_d T\ra\pi_d C$ on free
summands. Moreover $\pi_d K(P_0)\ra\pi_d KU$ is onto by
the filtration. Projectivity and naturality along the lifted
bottom inclusion give the assertion. The map $pg$ lifts
since its source ends in degree $2d-1$ and the cofiber of
the unit on the lift of $P_d[d]$ is $2d$-connective.
Thus $D(vpg)=D(v)pg$. Since $pv=0$, the endomorphism
$1+vp$ has inverse $1-vp$ and
\eqn{D\bigl((1+vp)g\bigr)=D(g)+D(v)pg=hpg-hpg=0.}
By the claim the new attaching map lifts, and the cofiber
of its lift lifts $X$.}

\eg{[Sharpness of the bound for a section]\label{eg:section-sharp}
For each $d\ge2$ we give a commutative rational example in
width $2d$. Take a graded commutative algebra $S$ over $\QQ$
with zero differential and generators $x,y,z,t$ of degree
$d-1$. In length two impose only $xy=zt$ and kill all
monomials of length three. Put $T=S/(z,t)$. The cofiber
of $S\ra T$ is $d$-connective. Take the free graded right
$T$-module on $e_0,e_d,e_{2d}$ with differential
\eqn{\partial e_0=0,\qquad \partial e_d=e_0x,\qquad
 \partial e_{2d}=e_d y.}
It defines a perfect module $X$ since $xy=0$ in $T$.
For $X\oplus T[d]$ the matrices of the differential lift
over $S$ since
\eqn{\begin{pmatrix}x&z\end{pmatrix}
 \begin{pmatrix}y\\-t\end{pmatrix}=xy-zt=0.}
Consequently the counit on $X$ has a section by naturality
and passage to the retract.

If $X$ lifted, its reduction to $\QQ$ would give one cell
in each of the three degrees. The successive attaching
classes in $\pi_{d-1}S$ would have product zero by the
cofiber sequence of the first attachment. They must reduce
to $x,y$ up to nonzero scalars. Indeed an equivalence
identifies the bottom cell up to scalar by connectivity,
and passing to its cofiber identifies the second attachment.
The first attachment is recovered by restricting the boundary
of this cofiber to its bottom cell. After rescaling, the product
would be
\eqn{(x+\lambda z+\mu t)(y+\nu z+\rho t).}
Its coefficients at $zy,ty,xz,xt$ force all four parameters
to vanish, leaving $xy\ne0$. Thus no choice of the first
section makes the second obstruction vanish.}

\prop{[Sharpness at every stage]\label{thm:sharp-stages}
For every $d\ge2$ and $m\ge1$ there is a map of connective
rational associative ring spectra with $d$-connective cofiber
and a perfect module $X$ of width $b_m+1$ such that
\eqn{\mathcal L_m(X)\ne\varnothing,\qquad
 \mathcal L_{m+1}(X)=\varnothing .}
The module has just three cells. For $m=2$ this gives a
coalgebra in the homotopy category in width $3d-1$ which
admits no lift, even after changing the coaction. For odd
$d$ the rings may be taken commutative.}

\pf{Put $t=d-1$, $n=m+1$ and $w=nt+2=b_m+1$. Take
graded algebras with zero differential
\eq{\label{eq:sharp-algebra}
 S=\QQ\langle x,y,z\rangle/(xy-z^n),\qquad
 T=S/(z),\qquad |x|=|z|=t,\quad |y|=(n-1)t .
}
Besides the homological degree use an auxiliary grading
in $\ZZ/n$, giving $z$ weight one and $x,y$ weight zero.
Write $J=(z)$. The cofiber of $S\ra T$ is $J[1]$, which
is $d$-connective.

The words avoiding $xy$ form a basis of $S$. Replacing
$xy$ by $z^n$ decreases the number of letters $x,y$, and
two occurrences cannot overlap. Disjoint replacements
commute, so induction gives a unique reduced word. The
linear reduction kills the defining relation in every
context and is the identity on reduced words. In particular
$J$ has basis the reduced words containing $z$. Splitting
each at its first $z$ gives a free right $S$-basis
\eqn{\{uz:\ u\text{ a word in }x,y\text{ avoiding }xy\}.}
Indeed no reduction occurs across that cut.

In the category with the auxiliary grading, the fiber $I$
of multiplication in \eqref{eq:relative-boundary} is pure
of weight one. To see this, tensor $J\ra S\ra T$ on the
right with $T$. The resulting map $T\ra T\otm_S T$
splits multiplication as a right module map. Hence as
graded right modules
\eqn{I\simeq(J\otm_S T)[1].}
The free basis just found consists of elements of weight
one, and $T$ has weight zero. Thus $K=(-)\otm_T I$
raises the auxiliary weight by one.

Take $X$ free as a graded right $T$-module on $e,u,v$
of degrees $0,d,w$, all of weight zero, with
\eqn{\partial e=0,\qquad \partial u=ex,\qquad \partial v=uy .}
This is a complex since $xy=0$ in $T$. The tower applies
to modules with the auxiliary grading by the same proof
as Corollary~\ref{cor:ring-tower}, or directly by taking
the $t$-structures in each weight and using the lowest
degree tensor formula. At step $j-1$ the source and
target of the obstruction have respective weights $0$ and
$j$ modulo $n$. Thus
\eqn{\Map_{\mathrm{gr}}(X,K^jX[2-j])=0\qquad(1\le j<n).}
It follows that $n-1$ successive choices exist. Forgetting the grading preserves these
choices since direct sum over the weights is exact and
commutes with relative tensor products by the bar construction.

We show that even after forgetting weights no lift exists.
Reduction to $\QQ$ would give one cell in each of degrees
$0,d,w$. As in Example~\ref{eg:section-sharp}, the successive
attaching classes must lift $x,y$ up to scalars and have
zero product. After rescaling these lifts are $x+\lambda z$
and $y+P$, where $P$ is a sum of words of length $n-1$
in $x,z$ containing $z$. In the reduced basis we have
\eqn{(x+\lambda z)(y+P)=z^n+\lambda zy+xP+\lambda zP.}
The coefficient of $zy$ forces $\lambda=0$. Since every
word of $xP$ starts with $x$, the coefficient of $z^n$
is then one, a contradiction. Since $b_{m+1}\ge w$, the next stage
must be empty by Theorem~\ref{thm:lift-tower}.

For odd $d$ use the commutative polynomial algebra with
the same relation. All generators are even. It has basis
the monomials not divisible by $xy$, by division with
leading monomial $xy$. Multiplication by $z$ is injective
on this basis, so $J=zS$ is free on one generator of
weight one. The same coefficient comparison proves
nonexistence of a lift.}

We give examples for the bounds of
Corollary~\ref{cor:coherent-lifts}. For a vertex $v$ of the
$h$-cube $[1]^h$ write $E_v(M)$ for the diagram supported
at $v$ with value $M$. For $u\le v$ we have
\eq{\label{eq:cube-mapping}
 \Map(E_u(M),E_v(N))\simeq
 \Omega^{|v|-|u|}\Map(M,N),
}
where $|v|$ counts the coordinates equal to one. In one
coordinate the pullback computing maps of arrows gives
\eqn{\Map(E_0(M),E_1(N))\simeq
 0\times_{\Map(M,N)}0,\qquad
 \Map(E_i(M),E_i(N))\simeq\Map(M,N).}
Iteration gives \eqref{eq:cube-mapping}. For $u\le v\le z$
composition is suspended composition up to permutation of
loop coordinates. In each changed coordinate exactly one
map contributes a loop, on which the other acts by
precomposition or postcomposition.

\eg{[Sharpness for diagrams]\label{eg:cube-sharp}
Write $0,1$ for the initial and final vertices. First take
$S=\QQ$, $T=\QQ\oplus\QQ[d]$ with square-zero ideal.
For $1\le h\le d+1$ put $w=d+1-h$. Take the fiber of
\eqn{E_0(T[w])\lra E_1(T)[1]}
corresponding by \eqref{eq:cube-mapping} to the generator
of $\pi_d T$. This diagram has no lift. A lift would be
supported at the same vertices and have values $\QQ[w],\QQ$
there. Its boundary would belong to $\pi_d\QQ=0$.
Here the triangle is recovered functorially by including
the diagram supported at the final vertex and taking its
cofiber.

Next use $S,T$ of Example~\ref{eg:section-sharp}. Let
$h=a+b$, $1\le a,b\le d$, and let $v$ have its first $a$
coordinates equal to one and its last $b$ equal to zero.
Over $S$ put
\eqn{L=E_1(S),\qquad M=E_v(S[d-b]),\qquad
 H=E_0(S[2d-h]).}
The commutative diagram
\eqn{\xymatrix{
 &H\ar[d]^{(y,-t)^{\mathrm{tr}}}\ar@{-->}[dl]&\\
 B[1]\ar[r]&M^{\oplus2}[1]\ar[r]^-{(x,z)}&L[2]
}}
has bottom row the shift of the triangle
$L\ra B\ra M^{\oplus2}\xra{(x,z)}L[1]$.
The dashed lift exists by \eqref{eq:cube-mapping} and $xy=zt$.

After extension to $T$ the fiber of this lift
splits off $M_T$, since the second component of the column
and the second entry of the row vanish. The complement
therefore has a section of its counit. Its vertices have
width at most $w=2d-h$. Any lift of the complement would
recover maps
\eqn{H\xra{\widetilde y}M[1]\xra{\widetilde x[1]}L[2],
 \qquad \widetilde x[1]\widetilde y=0.} Indeed one first removes the
final vertex as above, and then $v$, which is final in the
remaining support. This removal is functorial since all
values strictly above $v$ are zero. The three vertex values
lift uniquely up to equivalence by reduction to $\QQ$.
The entries would lift $x,y$ up to scalars, contradicting
Example~\ref{eg:section-sharp}. In particular for $h=2d$
all nonzero vertices are free of rank one without shifts.

For every $m\ge1$ one can likewise take a cube with
$h=(m+1)(d-1)+2$ and all nonzero vertices free of rank
one without shifts. Use \eqref{eq:sharp-algebra} and take
$v$ with $h-d$ coordinates equal to one. Over $T$ put
$L=E_1(T)$, $M=E_v(T)$ and $H=E_0(T)$, all of weight
zero. Take a triangle and a lift
\eqn{L\lra B\lra M\xra{x}L[1],\qquad
 H\lra B[1]\lra M[1],}
where the second composite is $y$. Take the fiber of
$H\ra B[1]$.
The degrees follow from \eqref{eq:cube-mapping}, and the
lift exists in weight zero since $xy=0$. The weight
argument of Proposition~\ref{thm:sharp-stages} applies pointwise
to the iterates of $K$. Since diagrams of graded $T$-modules
decompose by weight, for this cube $X$ we have
\eqn{\Map_{\mathrm{gr}}(X,K^j X[2-j])=0
 \qquad(1\le j\le m).}
Thus the cube reaches stage $m$. Removing vertices as above
would give lifts of $x,y$ with zero product, which is impossible.}

For $S=R$, $T=\widehat R$ over a regular base we can take
$d=2$. Theorem~\ref{thm:lift-tower} gives an existence test
in width $w$ with at most $\max(0,w-2)$ successive sections.
As asserted in the introduction after Theorem~\ref{thm:intro-four},
in width four Proposition~\ref{prop:one-more} shows that
the existence of a section suffices. In particular if
a section exists, one can choose one satisfying
\eqref{eq:coassociative}.
In width three \eqref{eq:primary-lift} belongs to
$\Hom_\QQ(V_3,V_0\otm_\QQ Q_A)$. We check its relation
to Proposition~\ref{thm:width-three}.

More generally suppose $\pi_0 S=\pi_0 T=k$ is a field and
$\pi_1(f)$ is an isomorphism. In this paragraph take $d=2$.
For a perfect $T$-module choose a filtration as above from
the graded homology $V_i$ of $X_k$, with zero differential.
Write $X_{[i,j]}$ for the cofiber of the inclusion of the
stage $i-1$ in the stage $j$. We shall call this a minimal
filtration. A map between two objects induces maps of
their filtrations, with the prescribed maps on the $V_i$.
Indeed suppose we have constructed the middle arrow in
the diagram of triangles
\eqn{\xymatrix{
 X_{\le j-1}\ar[r]\ar@{-->}[d]&X_{\le j}\ar[r]\ar[d]&
 F_j[j]\ar@{-->}[d]\\
 Y_{\le j-1}\ar[r]&Y_{\le j}\ar[r]&F'_j[j],
}}
where $X_{\le j}$ and $Y_{\le j}$ denote filtration stages.
The composite $X_{\le j-1}\ra F'_j[j]$ is null by connectivity.
Choose a lift on the left and take cofibers on the right.
Starting at the top, repeat with these homotopies. On reduction the stage
inclusions identify homology in the indicated degrees.
In particular the equivalence class of each $X_{[i,j]}$
with its graded identifications is independent of the choices.

\prop{\label{prop:all-windows}
In these hypotheses the degree $i+3$ component of
\eqref{eq:primary-lift} is the class of $\beta$ for
$X_{[i,i+3]}[-i]$ in \eqref{eq:block}, up to the suspension
sign. These components are natural in $X$ in all widths.}

\pf{Restriction to the stage $i+3$ followed by passage to the
quotient starting in degree $i$ preserves the two homology
groups in the component in question. By naturality it suffices
to compute on \eqref{eq:block}. For a map $v:P\ra L$ between
extended free terms, split the counits on $P,L$ by their
given lifts. In the decompositions $FG(P)=K(P)\oplus P$
and $FG(L)=K(L)\oplus L$ we have
\eqn{FG(v)=\begin{pmatrix}K(v)&D(v)\\0&v\end{pmatrix},\qquad
 D(v)=FG(v)s_P-s_Lv:P\lra K(L),}
where $s$ denotes the sections. Taking cofibers shows that the boundary on
$\operatorname{cofib}(v)$ is the composite
\eqn{\operatorname{cofib}(v)\lra P[1]\lra K(L)[1]
 \lra K(\operatorname{cofib}(v))[1]}
up to sign, with middle map the shifted upper right entry.
Indeed the cofiber is an extension of the cofibers of the
diagonal maps by the pushout along that entry.
On coefficients the difference is $v\otm1-1\otm v$ up to
sign. Its projection to $Q[2]$ on the matrix in
\eqref{eq:block} gives just the class of $\beta$, by the
calculation in Corollary~\ref{cor:ring-tower}.}

\subsection{Five consecutive weights}\label{sec:five}
Let $f:S\ra T$ be a map of connective associative ring
spectra inducing isomorphisms on $\pi_0,\pi_1$, with
$\pi_0 S=\pi_0 T=\QQ$. In width four the first and
last attaching maps can have a nonzero product before
extension of scalars. There is also a choice of null homotopy
of that product. We describe both conditions.

For $X\in\Perf_{[0,4]}(T)$ take a minimal filtration and put
\eqn{L=F_0\oplus F_1[1],\qquad M=F_2[2],\qquad
 H=F_3[3]\oplus F_4[4],}
where $F_i$ is free with reduction $V_i$. Minimality gives
triangles
\eq{\label{eq:five-triangles}
 M[-1]\xra{A}L\xra{i}U\xra{p}M,\qquad
 H[-1]\xra{g}U\lra X\lra H .
}
Here $A=(a_0,0)^{\mathrm{tr}}$, $B=pg=(0,a_2)$ with
$a_0,a_2$ matrices over $\pi_1 T$. The two pairs split
in their respective subquotients since consecutive
attachments vanish. Use a subscript $S$ for the free
lifts, the unique classes $A_S,B_S$ lifting $A,B$ in
the indicated groups, and the cofiber $U_S$ of $A_S$.
Use the resulting identification $(U_S)_T\simeq U$.

\prop{[The product and its null homotopy]\label{thm:five}
The module $X$ lifts to $S$ if and only if both of the
following conditions hold.
\enmt{
\item The product $A_S[1]B_S$ vanishes. Its only possible
nonzero block is a matrix over $\ker\pi_2(f)$.
\item Choose $g_S^0:H_S[-1]\ra U_S$ over $B_S$ and write
$g-(g_S^0)_T=iD$. The class of $D$ vanishes in
\eq{\label{eq:five-coker}
 \frac{[H[-1],L]_T}
 {\operatorname{im}[H_S[-1],L_S]_S+
 A[H[-1],M[-1]]_T+[M,L]_T B}.
}
}
Here the first condition ensures that $g_S^0$ exists.
Writing $Q_j=\operatorname{coker}\pi_j(f)$, the quotient
is the direct sum of the two matrix spaces over $Q_2$
from $V_3$ to $V_0$ and from $V_4$ to $V_1$, and the group
\eqn{\frac{\operatorname{Mat}_{04}(Q_3)}
 {a_0\operatorname{Mat}_{24}(Q_2)+
   \operatorname{Mat}_{02}(Q_2)a_2}.}
We use target index first and write
$\operatorname{Mat}_{ij}(Q)=\Hom_\QQ(V_j,V_i\otm_\QQ Q)$.}

\pf{Put $D_S=H_S[-1]$. Apply $[D_S,-]_S$ to the first
triangle of \eqref{eq:five-triangles} over $S$. The sequence
\eqn{[D_S,L_S]_S\xra{(i_S)_*}[D_S,U_S]_S
 \xra{(p_S)_*}[D_S,M_S]_S\xra{A_S[1]_*}[D_S,L_S[1]]_S}
is exact. Thus $A_S[1]B_S$ obstructs lifting $B_S$ through
$U_S$. It maps to zero over $T$ since $pg=B$.
Once it vanishes, take $g_S^0$ over $B_S$. Exactness over
$T$ gives $g-(g_S^0)_T=iD$. Changing $g_S^0$
or the factorization through $i$ changes $D$ by the first
or second summand of the denominator of \eqref{eq:five-coker}.
For $y:M\ra L$, since $pi=0$, we have
\eqn{(1+iyp)^{-1}=1-iyp,\qquad (1+iyp)g=g+iyB.}
Thus if the class vanishes we can lift the corrected
attachment and take its cofiber.

Conversely, compare the minimal filtration of a lift, after
extension, with \eqref{eq:five-triangles} as in
Proposition~\ref{prop:all-windows}. The isomorphisms on
$L,M,H$ lift since only $\pi_0,\pi_1$ occur. The squares
for $A,B$ commute over $S$ by injectivity in these degrees.
In particular the first condition holds. Choose the induced
isomorphism of the middle cofibers over $S$ using a homotopy
for the square on $A$. After this identification the given
isomorphism on $U$ satisfies
\eqn{\xymatrix{
 L\ar[r]^-i\ar[d]_{\id}&U\ar[r]^-p\ar[d]^{1+w}&M\ar[d]^{\id}\\
 L\ar[r]^-i&U\ar[r]^-p&M .
}}
Since $wi=0$, write $w=vp$ by exactness. Since $pvp=0$,
$pv$ factors as
\eqn{M\xra{A[1]}L[1]\lra M.}
But $A[1]$ lands in $F_0[1]$ and $[F_0[1],M]=0$.
Thus $pv=0$, so $v=iy$. This gives precisely the third
summand.
Finally, reading the four blocks gives the displayed
description since the degree one block lifts and
multiplication by $a_0,a_2$ descends to the cokernels.}

For a regular base take $f:R\ra\widehat R$ in
Proposition~\ref{thm:five}. By \eqref{eq:unit-formal} this
decides algebraization in the thick subcategory of the unit.
The two $Q_2$ components agree up to sign with
Proposition~\ref{prop:all-windows}, by restricting to the
first four terms or quotienting by the first term in
\eqref{eq:five-triangles}. Theorem~\ref{thm:four} identifies
$Q_2,Q_3$ by absolute forms. When $V_2=0$ it also gives
the criterion in the whole category. For general $V_2$ it
remains to decide whether an arbitrary algebraization
forces the product and the remaining degree three class
to vanish.

\cor{\label{cor:completion-failure}
For arbitrary $A$ as in \S\ref{sec:existence}, let $M\in\cG_A$
and suppose $H_A(M)$ is nonzero at the
generic point of some arc as in \S\ref{sec:prescribed}.
On every full stable subcategory of $\cG_A$ containing $M$,
the functor $c$ fails to be full on homotopy categories.}

\pf{Apply Theorem~\ref{thm:higher-large} to $M^\vee\otm M$
and the identity of $M$. Its image on the given arc is the
identity of the realized object. For each $p\ge2$ the cokernel
on maps from $M[p]$ to $M$ in the homotopy category has
dimension $|\CC|$.}

\subsection{Lifting group actions}\label{sec:group-lifts}
We return to the adjunction of \S\ref{sec:lift-tower}, with
$d\ge2$. Let $\Gamma$ be a discrete group. We consider coherent actions,
that is, objects of $\Fun(B\Gamma,\mathcal D)$. We write $UX$
for the underlying object of $X$. For $X,Y$ with actions we have
\eq{\label{eq:action-maps}
 \Map_{\Fun(B\Gamma,\mathcal D)}(X,Y)
 \simeq \Map_{\mathcal D}(UX,UY)^{h\Gamma},
}
where $\Gamma$ acts by conjugation. Indeed the spectrum of
maps between two sections of the constant family over $B\Gamma$
is the limit of the local system of maps between their values.
In degree $r$ the cosimplicial spectrum computing this limit
is $\prod_{\Gamma^r}\Map_{\mathcal D}(UX,UY)$.

\prop{[Cohomological dimension]\label{prop:group-lifts}
Assume the hypotheses on the adjunction in
Theorem~\ref{thm:lift-tower} and suppose that the mapping
spectra in $\mathcal D$ are rational. Let
$c=\operatorname{cd}_{\QQ}\Gamma<\infty$. Suppose
$UX\in\mathcal D_{\ge0}$ and $[UX,Z]=0$ for
$Z\in\mathcal D_{\ge w+1}$. Then the conclusions of
Corollary~\ref{cor:coherent-lifts} hold for $X$ with $h=c$.
In particular, putting $b_m=d+m(d-1)$, every point of the
equivariant tower at stage $m$ extends to a lift if $b_m\ge w+c$.
For $b_m>w+c+j$ the projection to this stage induces an
equivalence on $j$-truncations.}

\pf{For $UY\in\mathcal D_{\ge b}$ set $M=\Map_{\mathcal D}(UX,UY)$.
Then $M$ is $(b-w)$-connective. Apply homotopy fixed points
to its Postnikov tower. The layer in degree $t$ has groups
\eqn{\pi_{t-s}\bigl((H\pi_t M[t])^{h\Gamma}\bigr)
       =H^s(\Gamma,\pi_t M),}
as follows by taking the group cochains in
\eqref{eq:action-maps}. They vanish unless $0\le s\le c$.
The tower thus starts at zero below $b-w$ and its successive
fibers are $(t-c)$-connective. Homotopy fixed points commute
with limits and in each degree the homotopy groups stabilize.
Hence $M^{h\Gamma}$ is $(b-w-c)$-connective. Apply
Theorem~\ref{thm:lift-tower} and Corollary~\ref{cor:coassociative}
to the pointwise adjunction as in the proof of
Corollary~\ref{cor:coherent-lifts}.}

\eg{[Sharpness for free abelian groups]\label{eg:torus-lifts}
Let $1\le c\le d+1$, $\Gamma=\ZZ^c$ and $w=d+1-c$.
The torus is a $c$-dimensional model for $B\Gamma$ and
$H^c(\Gamma,\QQ)=\QQ$, so $\operatorname{cd}_{\QQ}\Gamma=c$.
Take the split square-zero extension $T=\QQ\oplus\QQ[d]$
and the unit map $\QQ\ra T$. Give $T$ the trivial action.
In the category of $T$-modules with $\Gamma$-action take
\eqn{X\xra{p}T[w]\xra{\alpha}T[1],\qquad
 0\ne\alpha\in H^c(\Gamma,\QQ)\subset\pi_{w-1}(T^{h\Gamma})}
to be a fiber sequence, using the summand $\QQ[d]$.
Forgetting the action kills $\alpha$, so $UX\simeq T\oplus T[w]$.
Reduction along $T\ra\QQ$ also kills $\alpha$, even equivariantly.
Suppose $e:Y\otm_\QQ T\simeq X$ were an equivariant lift.
Identify $Y$ with $X_\QQ$ by the reduction of $e$, so that
the resulting equivalence $X_\QQ\otm_\QQ T\simeq X$ reduces
to the identity. Given a section $s$ of $p_\QQ$, consider
\eqn{T[w]\xra{s\otm 1}X_\QQ\otm_\QQ T\xra{\sim}X\xra{p} T[w].}
The composite reduces to the identity, hence is an equivalence
by detection on perfect $T$-modules. Thus $p$ would split equivariantly, contrary to
$\alpha\ne0$.}

\eg{[Finite coefficients]\label{eg:modular-lifts}
Let $k$ be a finite field, $T=k\oplus k[d]$ with square-zero
second summand, and $\Gamma$ a finite group. For scalar
extension along $k\ra T$, let $X$ be a connective $T$-module
with action such that $UX$ is perfect. Then $X$ lifts with
its action if every stage $\mathcal L_m(X)$ is nonempty, even when
$\operatorname{char} k$ divides $|\Gamma|$.

Indeed restriction to $k$ preserves perfect modules, hence
so does $K$ on underlying perfect modules. For every $m$ put
\eqn{N=\Map_T(UX,K^{m+1}UX[-m]),\qquad
 C^r=\prod_{\Gamma^r}\Omega^\infty N.}
Since $N$ is perfect over $k$, the space $\Omega^\infty N$
is an $n$-type for some $n\ge0$, with finite homotopy groups
and finitely many components. By \eqref{eq:action-maps} we
compute its homotopy fixed points by $C^\bullet$. As in
\cite[\S8.1, before Lemma~8.2]{lv26stackct}, we have
\eqn{(\Omega^\infty N)^{h\Gamma}\simeq
 \operatorname{Tot}_{n+1} C^\bullet.}
Indeed for every $n$-type $Z$ and $r>n+1$ restriction gives
an equivalence
$\operatorname{map}(\Delta^r,Z)\ra\operatorname{map}(\partial\Delta^r,Z)$.
Apply this to $C^r$ and its matching object. Each of the remaining steps
uses only finite homotopy limits, which preserve finiteness
of components and homotopy groups. Thus both finiteness
conditions of Corollary~\ref{cor:finite-lifts} hold in the
category of diagrams. Apply Theorem~\ref{thm:lift-tower}
to the pointwise adjunction on all modules. The underlying
lift is perfect by Corollary~\ref{cor:ring-tower}.}

For a finite group $\Gamma$ and a rational spectrum $M$ with
action, averaging makes the invariants functor exact. The
Postnikov argument above gives, for $M$ bounded below,
\eq{\label{eq:averaging}
 \pi_i(M^{h\Gamma})\xra{\ \sim\ }(\pi_i M)^\Gamma .
}
In particular, an invariant homotopy class of maps between
perfect modules over a connective rational ring spectrum
with actions on the modules gives a map in the homotopy
category of equivariant modules.

\prop{[Finite group actions]\label{prop:finite-actions}
Let $f:S\ra T$ be a map of connective rational associative
ring spectra inducing isomorphisms on $\pi_i$ for $i<d$,
where $d\ge2$. Let $\Gamma$ be finite and let
$X\in\Fun(B\Gamma,\Perf_{[a,b]}(T))$ with $b-a\le2d$.
Then $X$ lifts to $\Fun(B\Gamma,\Perf_{[a,b]}(S))$
if and only if $UX$ lifts to $\Perf_{[a,b]}(S)$.}

\pf{Shift to $a=0$. Write $F,G$ for scalar extension and
restriction. If $UX$ lifts, the counit $FG(UX)\ra UX$
has a section $s$. Since the counit is equivariant, the class
\eqn{|\Gamma|^{-1}\sum_{\gamma\in\Gamma}
        FG(\gamma)s\gamma^{-1}\in[UX,FG(UX)]_T}
is an invariant section in the homotopy category. By
\eqref{eq:action-maps} and \eqref{eq:averaging} it defines
a section in the equivariant homotopy category. Indeed
postcomposition with the counit gives a commutative square
\eqn{\xymatrix{
 [X,FGX]_{T,\Gamma}\ar[r]\ar[d]_{\sim}&[X,X]_{T,\Gamma}\ar[d]^{\sim}\\
 [UX,FG(UX)]_T^\Gamma\ar[r]&[UX,UX]_T^\Gamma .
}}
We use surjectivity on the left and injectivity on the right. Both mapping spectra are bounded
below since $UX$ is perfect and both targets are connective.

For $E=S,T$ put $E[\Gamma]=E\otm_\QQ\QQ[\Gamma]$. We have
\eqn{\Fun(B\Gamma,\MMod_E)\simeq\MMod_{E[\Gamma]},}
using inversion to pass to right actions. Indeed evaluation
at the unique object is conservative and preserves colimits.
Its left adjoint takes the sum over $\Gamma$, and the monad
is tensoring with $E[\Gamma]$ over $E$, with multiplication
given by the group law. Apply \cite[Theorem~4.7.3.5]{ha}.
Restriction along $f[\Gamma]$ acts pointwise, hence so does
its left adjoint.

We check the interval condition. Restriction from $E[\Gamma]$
to $E$ preserves it by the filtration by shifted projectives,
since $E[\Gamma]$ is finite free over $E$. Conversely, an
object $Z$ with $UZ\in\Perf_{[0,b]}(E)$ is a retract of
the object induced from $UZ$. Indeed the underlying
counit has a section given by the identity summand, and
averaging as above gives an equivariant splitting
\eqn{Z\lra UZ\otm_E E[\Gamma]\xra{\varepsilon} Z,\qquad
 \varepsilon s=\id_Z,}
where $s$ denotes the first map. Induction preserves the
interval by scalar extension. The
interval is closed under retracts. To see this, reduce to
$\pi_0(E[\Gamma])$ and represent the retract by a bounded
complex $C$ of finite projectives. Its identity is homotopic
to a map $e$ factoring through a complex in $[0,b]$. Write
$\id-e=\partial h+h\partial$. At a top degree $r>b$ and
a bottom degree $s<0$, respectively, this gives
\eqn{h_{r-1}\partial_r=\id_{C_r},\qquad
 \partial_{s+1}h_s=\id_{C_s}.}
Cancel these contractible summands successively.

Now $f[\Gamma]$ is a finite direct sum of copies of $f$ on
underlying spectra. Proposition~\ref{prop:one-more} applied
to $f[\Gamma]$ gives the required lift. The converse follows
by forgetting the action.}

Proposition~\ref{prop:finite-actions} leaves the underlying
lift unspecified. Its conclusion fails in width $2d+2$.
Indeed in Example~\ref{eg:section-sharp} replace $d$ by $d+1$,
so that $\pi_i(f)$ is an isomorphism for $i<d$.
Let the group of order two act on the sum by
\eqn{\gamma=\begin{pmatrix}1&0\\0&-1\end{pmatrix}
 \quad\text{on}\quad X\oplus T[d+1],\qquad
 \im\bigl((1+\gamma)/2\bigr)\simeq X.}
The sum lifts after forgetting the action. On an equivariant
lift the same idempotent would split off a lift of $X$,
contradicting the example. The case of width $2d+1$ remains open.

\cor{[Equivariant algebraization]\label{cor:equivariant-motives}
Suppose $A$ as in \S\ref{sec:existence} is regular, $\Gamma$
is finite and $X\in\Fun(B\Gamma,\widehat{\cG}_A)$.
Suppose $(UX)_0$ belongs to $\operatorname{thick}(\unitobj_\CC)$.
Use weights relative to $\unitobj_\CC$ and allow a common shift.
\enmt{
\item If the weights lie in $[0,4]$, then $X$ comes from
$\Fun(B\Gamma,\operatorname{thick}_{\cG_A}(\unitobj_A))$
if and only if $UX$ comes from
$\operatorname{thick}_{\cG_A}(\unitobj_A)$.
\item If the weights lie in $\{0,1,q+2,q+3\}$ for $q\ge0$,
then $X$ comes from
$\Fun(B\Gamma,\operatorname{thick}_{\cG_A}(\unitobj_A))$
if and only if $UX$ comes from $\cG_A$.
}}

\pf{Use \eqref{eq:unit-formal} and apply $\Fun(B\Gamma,-)$.
The weight interval is read off after reduction to $\QQ$,
which is unchanged by restriction to the closed fiber.
Since $R\ra\widehat R$ induces isomorphisms on $\pi_0,\pi_1$,
Proposition~\ref{prop:finite-actions} with $d=2$ proves (1).

For (2) regard $X$ as a perfect $\widehat R[\Gamma]$-module.
By semisimplicity we have
\eqn{X\otm_{\widehat R[\Gamma]}\QQ[\Gamma]
 \simeq\bigoplus_{i\in\{0,1,q+2,q+3\}} V_i[i],}
where $V_i$ are the homology modules. Lift this filtration
as in \S\ref{sec:closed-filtration}, taking
$F_i=\widehat R\otm_\QQ V_i$ with the given action on $V_i$.
Within each pair the attachment vanishes, since it vanishes
on reduction and is a degree zero map of projectives before
shifting. This gives \eqref{eq:two-pairs} equivariantly.
After forgetting the action it is a minimal presentation.

Suppose $UX$ comes from $\cG_A$. By Theorem~\ref{thm:four},
every entry of positive degree in this presentation lifts
to $R$. The only possible degree zero entry is $\beta_{12}$
for $q=0$, which vanishes by minimality. Thus the matrix lifts
to a map between the corresponding sums of shifts of
$R\otm_\QQ V_i$. Write $b$ for its class and $\beta$
for the given matrix. Since $\beta$ is invariant,
\eqn{\bar b=\frac1{|\Gamma|}\sum_{\gamma\in\Gamma}
          \gamma b\gamma^{-1},\qquad
 \bar b\otm_R\widehat R=\frac1{|\Gamma|}\sum_{\gamma\in\Gamma}
          \gamma\beta\gamma^{-1}=\beta .}
By \eqref{eq:averaging} this gives an equivariant map
extending to the prescribed one up to equivariant homotopy. Its cofiber gives the assertion.
The converse follows by forgetting the action.}

\section{Obstructions to algebraization of formal motives}\label{sec:noneffective}
We retain the hypotheses of \S\ref{sec:existence}.
A cofiber of a map which does not lift might still be the
completion of another geometric motive. We first give
counterexamples to algebraization for $\dim A>0$.
In \S\ref{sec:four} we give a necessary and sufficient
condition over a regular base for two pairs of consecutive
weights at arbitrary distance.

\subsection{Minimal presentations and nonalgebraizable extensions}
For the counterexamples suppose $\dim A>0$.

\thm{\label{thm:noneffective}
For every $p\ge2$ there are $|\CC|$ pairwise inequivalent
objects $X\in\widehat{\cG}_A$ with
\eqn{X_0\simeq\unitobj_\CC\oplus\unitobj_\CC[p+1]}
such that each $X_j$ is the restriction of the cofiber of
some $\unitobj_A[p]\ra\unitobj_A$, but no $M\in\cG_A$ satisfies
$M_{A_j}\simeq X_j$ for arbitrarily large $j$.
One can also find $|\CC|$ pairwise inequivalent systems
with no such $M$ and with closed fiber
$U_\CC((E\times_\QQ E)_\CC)$ for any elliptic curve $E/\QQ$.}

Use the arc $A\ra D=\CC[[s]]$, $u\mpt s^d$ of
\S\ref{sec:prescribed}, with $D_N=D/(s^{N+1})$. Fix a
countable algebraically closed subfield $k\subset\CC$ and
put $B=k[[s]]$. For $T=D,D_N$ write
\eqn{\Lambda_T=\bigoplus_{i\ge0}\Omega^i_{T/B}[i]}
with wedge product and zero differential. The normalized
map on absolute Hochschild chains induces a natural morphism
of rational differential graded algebras
\eqn{B_T=\HHom(T/\QQ)\lra\Lambda_T.}
Indeed take the ordinary cyclic bar construction over the
field $\QQ$, normalize with the shuffle multiplication,
and use the formula in Example~\ref{eg:unbounded-nil} followed
by the projection to relative forms. The Hochschild boundary
maps to zero and the factorials give multiplicativity.
Equivalently one can use the corresponding associative
rational ring spectra. We forget circle actions in forming
\eqn{\mathcal L_T(M)=D_T(M)\otm_{B_T}\Lambda_T.}
These are perfect modules and by \eqref{eq:base} extension
from $\Lambda_D$ to $\Lambda_{D_N}$ gives
$\mathcal L_{D_N}(M_{D_N})$.

We use a finite free graded module with a differential lowering
total degree by one. Its matrix has components of form degree
$i\ge0$, with coefficients in $\Omega^i_{T/B}$. Call such a
presentation minimal if the differential becomes zero after
extension to the residue field by the augmentation.

\lemm{\label{lem:matrix-order}
Let $L$ be perfect over $\Lambda_D$. Suppose that for arbitrarily
large $N$ its extension to $\Lambda_{D_N}$ has a minimal
presentation in which the differential has only form degree
$p>0$. For these $N$ all the entries in such a presentation
are in the $D_N$-span of the reductions of finitely many fixed
elements of $\Omega^p_{D/B}$. In particular the contraction
ranks of their coefficients of $s^N$ are $O(N+1)$ for $p\ge2$,
uniformly in the presentations.}

\pf{First any perfect $\Lambda_T$-module admits a minimal
presentation. Its residue complex is bounded with finite
dimensional homology. For such a module $P$, let $a$ be
the lowest degree of the residue homology. The complex
$P_T=P\otm_{\Lambda_T}T$ is perfect over the local ring $T$.
Its lowest homology is finite and detected on the residue
field. By connectivity
\eqn{\pi_a P\simeq\pi_a P_T\twoheadrightarrow
 \pi_a(P_T\otm_T\CC)\simeq\CC^{r_a}.}
Lift a basis and form the triangle
\eqn{\Lambda_T[a]^{\oplus r_a}\lra P\lra P'.}
After reduction to $\CC$ this removes precisely the homology
in degree $a$. Iterate and use detection of zero as in
Lemma~\ref{lem:pair-lift}. Reconstructing by cones gives the
asserted presentation. Indeed the differential of a generator
in degree $i$ involves only generators in degrees strictly
less than $i$ since the coefficients have nonnegative degrees.

These are finite semifree modules, so derived maps between
them are represented by chain maps. This follows by filtering
the source by generator degree and mapping into acyclic
modules. The number of generators in each degree is the
dimension of the residue homology there, proving minimality.

Fix a minimal presentation over $\Lambda_D$ with differential
$\partial$. Its reduction to $\Lambda_{D_N}$ remains minimal.
An equivalence to the given presentation is represented by a
chain map $U$ which is invertible after reduction to $\CC$.
Thus its form degree zero part $U_0$ is invertible over $D_N$
in each generator degree. Write $\delta$ for the differential
of the given presentation and $\bar\partial$ for the reduction
of $\partial$. In form degrees $0\le r<p$ the chain map
identity reads
\eqn{U_0\bar\partial_r+\sum_{a=1}^r U_a\bar\partial_{r-a}=0.}
Induction gives $\bar\partial_r=0$ for $r<p$. In degree $p$
we obtain
\eqn{\delta_p=U_0(\partial_p\bmod s^{N+1})U_0^{-1},}
where reduction of forms means pullback to $D_N$. This proves
the assertion on the span.

Write the fixed entries as sums of a total of $h$ terms
$b_0\,db_1\wedge\cdots\wedge db_p$. As in
Theorem~\ref{thm:higher-large}, all their coefficients through
order $N$ lie in the exterior power of one space of dimension
at most $hp(N+1)$. Multiplication by arbitrary elements of
$D_N$ preserves this property. This proves the rank bound.}

\pf{[Proof of the first assertion of Theorem~\ref{thm:noneffective}]
For the unit take $z_{\lambda,j}$ as in the proof of
Theorem~\ref{thm:higher-large} with $\alpha_j=1$. By the
Milnor sequence choose
\eqn{\beta_\lambda\in\pi_p\widehat R,\qquad
 \beta_{\lambda,j}:=\beta_\lambda|_{A_j}=z_{\lambda,j}.}
Put $X_\lambda=\operatorname{cofib}(\unitobj[p]
\xra{\beta_\lambda}\unitobj)$. The closed map is zero.
For each fixed $j$ the finite sum of products of units
defining $z_{\lambda,j}$ is already defined over $A$. It gives
$\beta_\lambda^{(j)}\in\pi_pR$ restricting to $\beta_{\lambda,j}$.
Its cofiber algebraizes $X_\lambda|_{A_j}$. The choice of
$\beta_\lambda^{(j)}$ depends on $j$.

For $N\le d(j+1)-1$ base change the $j$th term to $D_N$
and apply $\mathcal L_{D_N}$. Its minimal presentation has
two generators and differential given up to sign by
\eqn{\theta_{\lambda,N}=
 \sum_{n=1}^j\sum_{i=1}^{n^2}
 \bigwedge_{l=1}^p d\log(1+b_{\lambda nil}s^{dn})
 \in D_N\otm_\CC\Omega^p_{\CC/k}.}
Take $N=dpn$ and $j$ sufficiently large. Project the coefficient
of $s^N$ to the block of basis differentials indexed by
$\lambda,n$. By Theorem~\ref{thm:higher-large} its contraction
rank is $pn^2$. If a single $M\in\cG_A$ gave the terms at
arbitrarily large $j$, it would give the terms over every
$D_N$. Lemma~\ref{lem:matrix-order} applied to $\mathcal L_D(M_D)$
would give
\eqn{pn^2\le C(dpn+1)\quad\text{for every }n\ge1,}
a contradiction. For distinct indices $\lambda,\mu$ an
equivalence at order $N$ would identify the two differential
matrices by degree zero base changes, as in the lemma. All
coefficients of the second matrix have zero projection onto
the indicated block of the first. This proves pairwise
inequivalence.}

In particular the length bound of Theorem~\ref{thm:low-width}
for the unit is sharp even if one allows algebraizations by
arbitrary objects of $\cG_A$. In the example with $p=2$ the
closed motive has weights $0,3$ relative to the unit.

We next use a negative homotopy group of the mapping spectrum
to keep both terms of an extension in weight zero on the
closed fiber.

\prop{\label{prop:pure-extension}
Let $M,N\in\cG_\QQ$, $P=M^\vee\otm N$ and suppose there
is a nonzero
\eqn{v\in\pi_{-r}H_\QQ(P),\qquad r\ge3,\qquad
       \mathsf B v=0,}
where $\mathsf B$ denotes the Connes operator. There are
$|\CC|$ pairwise inequivalent formal objects with closed
fiber $(M\oplus N)_\CC$ fitting into triangles
\eqn{\underline N\lra X\lra\underline M\lra\underline N[1]}
such that no object of $\cG_A$ agrees with $X$ at arbitrarily
large orders. Here underlines denote scalar extension from
$\QQ$ at all levels.}

\pf{Put $J_j=\operatorname{fib}(B_{A_j}\ra B_\CC)$.
For $a\in\mathfrak m A_j=\pi_0J_j$, take $v\otm a$ in
$\pi_{-r}(H_\QQ(P)\otm_\QQ J_j)$ and pass to circle orbits.
By \eqref{eq:good}, \eqref{eq:base} and the map from relative
to absolute $K$-theory this gives a class
\eqn{\xi_j(a)\in\pi_{1-r} K_{A_j}(\underline P_j)}
vanishing over $\CC$. Its absolute Hochschild image is
\eq{\label{eq:norm-connes}
 h_{A_j/\QQ}(\xi_j(a))=c\,v\otm da,\qquad c\in\QQ^\times,
}
where $c$ is independent of $j,a$.

Indeed the composite for a rational circle module $W$
\eqn{W[1]\lra W_{hS^1}[1]\xra{\mathrm{Nm}}
 W^{hS^1}\lra W}
acts on homology by a scalar multiple of $\mathsf B$.
To see this, a class of degree zero is represented by an
equivariant map from the free circle module
$C_*(S^1,\QQ)$. In degree one of that module the fundamental
class, acting on the generator, spans the group. Naturality
and suspension give the assertion in all degrees up to the
suspension sign.

To see that the scalar is nonzero, take $B'=\QQ[\epsilon]/(\epsilon^2)$.
The relative class of $1+\epsilon$ has Dennis trace
\eqn{(1+\epsilon)^{-1}d(1+\epsilon)=d\epsilon\ne0
 \quad\text{in }\Omega^1_{B'/\QQ},}
since $\epsilon\,d\epsilon=0$. In degree zero the map from
the relative Hochschild module to its orbits is an isomorphism.
Use Lemma~\ref{lem:relHC} for this split pair. On the tensor
product the fundamental class acts by the graded Leibniz
rule. Since $\mathsf Bv=0$ we obtain
\eqn{\mathsf B(v\otm a)=\mathsf Bv\otm a+
 (-1)^r v\otm\mathsf Ba=(-1)^r v\otm\mathsf Ba.}
The image of $\mathsf Ba$ in $\HHom_1(A_j/\QQ)$ is $da$,
giving \eqref{eq:norm-connes}.

Let $p=r-1$ and choose disjoint elements $b_{\lambda nil}$
of a transcendence basis of $\CC/k$ with the same indices
as before. In degree $-1$ take
\eqn{f_{\lambda,j}=\sum_{n=1}^j\sum_{i=1}^{n^2}
 \xi_j(b_{\lambda ni1}u^n)
       \prod_{l=2}^p[b_{\lambda nil}]
 \in\pi_{-1} K_{A_j}(\underline P_j).}
The construction is natural in $j$ and the new terms restrict
to zero. By duality and the Milnor sequence we have a surjection
\eqn{[\underline M,\underline N[1]]_{\widehat{\cG}_A}
 \twoheadrightarrow\lim_j\pi_{-1}K_{A_j}(\underline P_j).}
Choose a preimage $f_\lambda$ of $(f_{\lambda,j})_j$ and take
$X_\lambda=\operatorname{fib}(f_\lambda)$.

After extension to $D_m$ along the arc, $m\le d(j+1)-1$,
the two constant terms have realizations
\eqn{\mathcal L_{D_m}(\underline M)\simeq
  H_\QQ(M)\otm_\QQ\Lambda_{D_m},\qquad
 \mathcal L_{D_m}(\underline N)\simeq
  H_\QQ(N)\otm_\QQ\Lambda_{D_m}.}
Choose homogeneous bases on homology over $\QQ$. By
\eqref{eq:norm-connes} and compatibility with products the
only differential of the fiber is the off-diagonal matrix
of $v$ up to signs, multiplied by
\eqn{c\sum_{n=1}^j s^{dn}\sum_{i=1}^{n^2}
 db_{\lambda ni1}\wedge
       \bigwedge_{l=2}^p d\log b_{\lambda nil}.}
Indeed $ds=0$ over $B$, and by duality this differential
represents the shifted map. The presentation is minimal of
pure form degree $p$. Fix a nonzero matrix entry of $v$.
At $m=dn$ the logarithmic factors only rescale disjoint
basis wedges, so the contraction rank of its coefficient
at $s^{dn}$ is $pn^2$. As in Theorem~\ref{thm:noneffective},
an algebraization would give
\eqn{pn^2\le C(dn+1)\qquad(n\ge1)}
by Lemma~\ref{lem:matrix-order}, a contradiction. Projection
onto the same block annihilates every entry for each other
index, proving pairwise inequivalence.}

\pf{[Proof of the last assertion of Theorem~\ref{thm:noneffective}]
The origin of $E$ gives a splitting
$U_\QQ(E)=\unitobj_\QQ\oplus V$ by pullback along the
structure map and the section. Thus we can take
\eqn{M=V,\qquad N=\unitobj_\QQ\oplus V\oplus(V\otm V),
 \qquad M\oplus N=U_\QQ(E\times_\QQ E).}
The groups $\pi_1 H_\QQ(V)$ and $\pi_{-1} H_\QQ(V)$
are one-dimensional, given respectively by regular one-forms
and $H^1(E,\sO_E)$. Choose a nonzero element of
\eqn{\Hom_\QQ\bigl(H^0(E,\Omega^1_{E/\QQ}),
  H^1(E,\sO_E)^{\otimes2}\bigr)
 \hra\pi_{-3}H_\QQ(M^\vee\otm N),}
using the summand $V\otm V$ of $N$. The Connes operator on the Hochschild
homology of $E$ is zero by the Hochschild--Kostant--Rosenberg
description and Hodge to de Rham degeneration. It remains
zero on summands, duals and tensor products by the Leibniz
rule. Apply Proposition~\ref{prop:pure-extension}. Together
with Theorem~\ref{thm:low-width} for the unit and the first
assertion with $p=2$, this proves the three-shift assertion
and the counterexamples in Theorem~\ref{thm:intro-effectivity}.}

\subsection{Two pairs of consecutive weights}\label{sec:four}
We now assume $A$ regular, allowing $\dim A=0$. Thus
$A=\CC[[t_1,\ldots,t_d]]$ after choosing parameters.
We retain $R,\widehat R,Q_A$ and $o(X)$ from
Proposition~\ref{thm:width-three}. Write
\eqn{\Omega_T^i=\Omega^i_{T/\QQ},\qquad
 \widehat\Omega_A^i=\lim_j\Omega_{A_j}^i,\qquad
 L_A^i=\operatorname{im}(\Omega_A^i\ra\widehat\Omega_A^i).}
Use a subscript $+$ for the kernel of evaluation at the origin
and write $Z^i$ for closed forms. In particular the elements
of $L_A^1$ are finite sums $f\,dg$ with $f,g\in A$, viewed
in continuous forms. The adjective continuous refers throughout
to the maximal ideal topology, with absolute differentials.

For $p\ge1$ put $Q_{A,p}=\operatorname{coker}(\pi_p R\ra
\pi_p\widehat R)$, so that $Q_{A,2}=Q_A$. Let $X$ correspond
to a perfect $\widehat R$-module by \eqref{eq:unit-formal}.
We use $V_i$ and the subquotients of a minimal filtration
as in Proposition~\ref{prop:all-windows}, writing $X$ also
for the module. We allow a common shift of all indices.

Fix $q\ge0$ and suppose $V_i=0$ for $2\le i\le q+1$,
an empty condition for $q=0$. The two successive terms
in each of the pairs $\{0,1\}$ and $\{q+2,q+3\}$ split
in the corresponding subquotient, by minimality.
Taking $F_i$ free with reduction $V_i$, write
\eq{\label{eq:two-pairs}
 \bigoplus_{j=q+2}^{q+3} F_j[j-1]
 \xra{\ (\beta_{ij})\ }
 F_0\oplus F_1[1]\lra X_{[0,q+3]} .
}
The entries belong to $\pi_{j-i-1}\widehat R$ and
$\beta_{12}=0$ when $q=0$.

\thm{[Algebraization for two pairs of weights]\label{thm:four}
For every $p\ge1$ the projected Dennis trace less its value
at the origin induces an isomorphism
\eq{\label{eq:two-quotient}
 Q_{A,p}\simeq Z^p(\widehat\Omega_A^\bullet)_+/d(L_A^{p-1})_+ .
}
In the above notation, if $X$ comes from $\cG_A$, then
each entry of $\beta_{ij}$ with $p=j-i-1\ge1$ vanishes
in $Q_{A,p}$. This holds for every such subquotient,
without any restriction on weights outside $[0,q+3]$.

If all the weights lie in $\{0,1,q+2,q+3\}$, the following
are equivalent.
\enmt{
\item $X$ comes from $\cG_A$.
\item $X$ comes from $\operatorname{thick}_{\cG_A}(\unitobj_A)$.
\item All the indicated classes vanish.
}
In particular, for $q=0$ the condition is $o(X)=0$.
For arbitrary weights every algebraization in $\cG_A$
forces $a_f(X)=0$ for $f:R\ra\widehat R$.}

This gives the criterion of Theorem~\ref{thm:intro-four}.
Indeed $Q_{A,1}=0$ and the assertion on $a_f(X)$ follows
from Proposition~\ref{prop:all-windows} by applying the case
$q=0$ after shifts. The simultaneous vanishing of the classes
in \eqref{eq:two-pairs} is independent of the presentation.
As in \eqref{eq:block}, a map of cofibers lifts to a map
of the triangles since the lower degrees are strictly below
the upper ones. For an equivalence the matrices are related by
\eqn{\begin{pmatrix}u_0&x\\0&u_1\end{pmatrix}\beta
 =\beta'\begin{pmatrix}u_{q+2}&y\\0&u_{q+3}\end{pmatrix}.}
Both triangular matrices are invertible, with off-diagonal
entries in $\pi_1\widehat R$. They and their inverses lift
since $f$ is an isomorphism on $\pi_0,\pi_1$. Thus if one
matrix lifts, all do. When the subquotient is the whole
object, taking the cofiber of a lifted matrix proves sufficiency.
The necessity for an arbitrary algebraization will be proved
using the circle action.

Give $t_i,dt_i$ weight one and the absolute forms of $\CC$
weight zero. On every truncation and on continuous forms
the de Rham complex in positive weights has the contraction
\eq{\label{eq:euler-homotopy}
 h|_w=w^{-1}\iota_{\sum t_i\partial_{t_i}},\qquad w>0.
}
Indeed the Euler derivation preserves the truncating ideal,
and $dh+hd=1$ by the derivation formula on homogeneous forms.
In the limit the weight spaces are those of polynomial forms
in the $t_i,dt_i$ over $\Omega_\CC^\bullet$, with products
over the weights. In each fixed weight the relations from
truncation eventually disappear.

\lemm{\label{lem:two-detection}
For $p\ge1$ the projected Dennis trace identifies
$\ker(\pi_p\widehat R\ra K_p(\CC)_\QQ)$ with
$Z^p(\widehat\Omega_A^\bullet)_+$.}

\pf{By \eqref{eq:good} the relative group in degree $p$
at order $j$ is $\HCyc_{p-1}(A_j/\QQ)_+$. Put
$P=\CC[t_1,\ldots,t_d]$. For every $s\ge0$ the ordinary
cyclic complex of $A_j$ in degree $s$ has weights at most
$(s+1)j$, since it is a sum of Hochschild chain groups
in degrees $s,s-2,\ldots$. In all these weights the entire
mixed complex of $A_m$ agrees with that of $P$ as soon as
$m\ge(s+1)j$. Suppressing the ground field $\QQ$, we obtain
\eqn{\operatorname{im}\bigl(\HCyc_s(A_m)\ra\HCyc_s(A_j)\bigr)
 =\operatorname{im}\bigl(\HCyc_s(P)\ra\HCyc_s(A_j)\bigr).}
This proves the Mittag--Leffler condition. In particular for
$s=p$ the constant splitting gives $\lim_j^1 K_{p+1}(A_j)_\QQ=0$.
In each weight the complexes stabilize, and at each order
only finitely many weights occur in a given degree. Hence
\eqn{\ker(\pi_p\widehat R\ra K_p(\CC)_\QQ)
 \simeq\prod_{w>0}\HCyc_{p-1}(P/\QQ)_w .}

The normalized Hochschild projection to forms on $P$ is a
quasi-isomorphism by smooth approximation over $\QQ$ and
the Hochschild--Kostant--Rosenberg theorem. It carries the
Connes operator to $d$, by the cyclic sum on Hochschild
chains. In the ordinary cyclic complex of forms all summands
after the first have zero homology in positive weights by
\eqref{eq:euler-homotopy}. For $w>0$ we obtain
\eqn{\HCyc_{p-1}(P/\QQ)_w
 \simeq(\Omega_P^{p-1}/d\Omega_P^{p-2})_w
 \xra{\ d\ }Z^p(\Omega_P^\bullet)_w,}
with negative forms zero. The last map is an isomorphism by
the same contraction. Since the first summand comes from
Hochschild homology, \eqref{eq:norm-connes} identifies $d$,
up to a nonzero rational factor, with the suspended norm
followed by forgetting the action.
Taking the product proves the assertion. In degree two this
recovers the map from $(\Omega^1_{A_j}/dA_j)_+$ given at
each order by the Connes operator.}

\lemm{\label{lem:finite-primitive}
For $p\ge1$ a closed form in $\Omega_A^p$ maps, after
subtraction of its constant restriction, to $d(L_A^{p-1})_+$.
The latter group is precisely the image under the projected
trace of the relative part of $K_p(A)_\QQ$.}

\pf{We describe a factorization which we shall also use for
matrices of forms. Since $\QQ\ra A$ is regular, Popescu's
theorem \cite[07GC]{sp} writes $A$ as a filtered colimit of
smooth $\QQ$-algebras. Absolute forms and their differentials
commute with this colimit. Thus finitely many forms and
identities between them descend to such an algebra $S$.
After localization at a neighborhood of the image of the
closed point, choose \'etale coordinates $x_1,\ldots,x_m$
on $S$. Write $c_i$ for their residues. There is a
factorization
\eq{\label{eq:smooth-coordinates}
 S\lra V=\CC[[y_1,\ldots,y_m]]\lra A,\qquad
 x_i\mpt c_i+y_i,\qquad y_i\mpt x_i(A)-c_i ,
}
where $x_i(A)$ denotes the image in $A$. The first map
is the unique formal \'etale lift of the residue map with
the indicated coordinates. Uniqueness at every order gives
the prescribed composite. The map on continuous absolute
forms from $V$ to $A$ is defined by substitution.

Descend the form together with its closedness. Write $\omega$
for its image on $V$ and $h$ for \eqref{eq:euler-homotopy}
in the $y_i$. Then
\eqn{\omega-\omega(0)=d\,h(\omega-\omega(0)).}
The form $\omega$ is a finite sum of power series multiplying
wedges of $dc_i+dy_i$. The primitive is therefore a finite
sum of multiples of wedges of $dc_i,dy_i$ and vanishes at
the origin. Pull back to $A$. This uses closedness before
completion.

The absolute trace of a $K_p$-class projects to a closed
algebraic form since it lifts to homotopy fixed points.
Conversely, expand each factor of a form in $(L_A^{p-1})_+$
as a constant plus a term vanishing at the origin. For a
constant coefficient $c$ and a differentiated term $g_+$
vanishing at the origin, use
\eqn{c\,dg_+\wedge\eta=d(cg_+\eta)-g_+\,dc\wedge\eta
 \qquad(d\eta=0).}
Thus modulo exact forms we obtain a sum of terms
$f\,dg_1\wedge\cdots\wedge dg_{p-1}$ with $f\in\mathfrak m$.
Choose $r_i\in\QQ$ such that $v_i=g_i+r_i$ are units and put
$v=\prod_i v_i$. In continuous forms we have
\eq{\label{eq:finite-symbol}
 df\wedge dg_1\wedge\cdots\wedge dg_{p-1}
 =d\log(\exp(fv))\wedge d\log v_1\wedge\cdots\wedge d\log v_{p-1}.
}
The right hand side is the projected trace of the product
of the unit classes by Example~\ref{eg:unbounded-nil}.
The exponential converges and the product restricts to zero
over $\CC$. For $p=1$ take $v=1$.}

Lemmas~\ref{lem:two-detection} and~\ref{lem:finite-primitive}
prove \eqref{eq:two-quotient}, since the constant classes
lift along the coefficient field.

\subsection{The circle action and constant restriction}
Put
$F_T=\bigoplus_{p\ge0}\Omega_T^p[p]$ with zero differential
and mixed operator $d$, and define $\widehat F_A$ similarly
using continuous forms. A mixed operator has homological
degree one, has square zero and anticommutes with the chain
differential. On a module over $F_T$ it satisfies the graded
Leibniz rule over $d$.

We recall why mixed complexes give the symmetric monoidal
model of rational complexes with circle action used here.
The rational chain algebra of the circle with its diagonal
is equivalent as a Hopf algebra to $\QQ[\epsilon]/(\epsilon^2)$
with primitive generator of degree one. Indeed on finite
powers of the circle the augmented rational cochain algebras
are free commutative algebras on their first cohomology in
cohomological degree one. For $T=(S^1)^a$, a choice of
representatives gives an equivalence
\eqn{\bigwedge\nolimits_\QQ^\bullet H^1(T,\QQ)
      \xra{\sim} C^*(T,\QQ)}
by the exterior algebra calculation. For a second torus $T'$
the higher homotopy groups of the augmented mapping space
are
\eqn{\Hom_\QQ(H^1(T,\QQ),\widetilde H^{1-i}(T',\QQ))=0
 \qquad(i>0),}
by freeness. Thus the equivalences inducing the identity on
first cohomology are coherent for products and group operations.
Dualize using the K\"unneth isomorphisms
and perfection over $\QQ$. An action is a module over the
chain algebra, by the free action adjunction whose monad
is tensoring with this algebra. The diagonal gives the
Leibniz rule on tensor products.

In particular there is a natural equivariant algebra map
\eq{\label{eq:mixed-forms}
 B_T=S^1\otm T\lra F_T
}
adjoint to the inclusion of $T$ in degree zero. The cyclic
bar construction computes the tensor with $S^1$ in commutative
rational algebras. Choose the generator acting on $a$ by
the Hochschild class of $1\otm a$. Then
\eqn{a\mpt a,\qquad [1\otm a]\mpt da,\qquad
 a_0\prod_{i=1}^p[1\otm a_i]\mpt
 a_0\,da_1\wedge\cdots\wedge da_p.}
For $P$, $\CC$ and $A$ this is the normalized projection on
homology by smooth approximation and the Hochschild--Kostant--Rosenberg
isomorphism. Stabilization in each weight on $P$ therefore
identifies the resulting trace with that of
Lemma~\ref{lem:two-detection}, without any hypothesis on
generation of $K_p(\CC)_\QQ$ by symbols.

We apply \eqref{eq:mixed-forms} to $D_T$ by equivariant scalar
extension. Over $\widehat F_A$, restriction to the $F_{A_j}$
is fully faithful on equivariant modules perfect underneath.
Indeed $\widehat F_A\simeq\lim_j F_{A_j}$ since the maps
of forms are surjective. For $V,W$ put
$N=V^\vee\otm_{\widehat F_A}W$. Since $N$ is perfect
underneath, tensoring with $N$ commutes with limits. Hence
\aln{N^{hS^1}
 &\simeq \bigl(N\otm_{\widehat F_A}\lim_j F_{A_j}\bigr)^{hS^1}\\
 &\simeq\lim_j (N\otm_{\widehat F_A}F_{A_j})^{hS^1}.}
Here the last step uses that homotopy fixed points preserve
limits. In particular every compatible formal map
between shifts of free modules comes from a map over
$\widehat F_A$, and cofibers of these maps give models of
the corresponding formal cofibers.

\lemm{\label{lem:mixed-minimal}
Let $F$ be $F_A$ or $\widehat F_A$ and let $C$ be an
equivariant $F$-module perfect underneath. Let $(P,\partial)$
be a minimal finite free presentation of the underlying
module as in the proof of Lemma~\ref{lem:matrix-order}.
There is a differential on $P[[u]]$, $|u|=-2$, of the form
\eq{\label{eq:mixed-transfer}
 D=\partial+u\nabla+\sum_{n\ge2}u^n T_n,\qquad D^2=0 ,
}
where $\nabla$ satisfies the graded Leibniz rule over $d$ and
the $T_n$ are graded $F$-linear. This construction commutes
with extension to continuous forms for a chosen presentation.
Equivalences give degree zero $F[[u]]$-linear chain maps
between the resulting complexes inducing equivalences modulo
$u$. For a map between finite sums of shifts of $F$, the
fixed points of its cofiber are represented by the ordinary
cone of a representative over $(F[[u]],ud)$. This cone need
not be minimal.}

\pf{Strict mixed modules are dg
modules over the algebra generated by $F$ and $\epsilon$
with
\eqn{\epsilon^2=0,\qquad
 \epsilon a=da+(-1)^{|a|}a\epsilon.}
Indeed the free module functor for the two actions has
underlying monad $F\otm_\QQ\QQ[\epsilon]/(\epsilon^2)
\otm_\QQ(-)$ with multiplication given by this relation.
Use a semifree resolution over this algebra. It is semifree
over $F$ since the algebra is free on $1,\epsilon$ as a left
$F$-module. Denote the resulting mixed module by
$(C,\partial_C,B)$.

For two such modules the complex of equivariant maps is
computed by
\eqn{\bigl(\Hom_F(C,C')[[u]],\
 (\partial_{C'}+uB')(-)-(-1)^{|\,\cdot\,|}(-)(\partial_C+uB)\bigr).}
Indeed the internal mapping complex over $F$ has mixed
operator the graded commutator. Take fixed points using the
free resolution of the trivial exterior algebra module
with generators $z_n$ and diagonal $\Delta$ given by
\eqn{|z_n|=2n,\qquad \partial z_n=-\epsilon z_{n-1},\qquad
 \Delta z_n=\sum_{i+j=n}z_i\otm z_j\quad(n\ge0,\ z_{-1}=0).}
Thus composition is multiplication of the series. The same computation works
for modules semifree after forgetting $B$. In particular
$(C[[u]],\partial_C+uB)$ computes maps out of the unit as a
module over $(F[[u]],ud)$. This functor is exact, which
gives the cone assertion with the indicated representative.

Take $F$-linear homotopy inverses $i:P\ra C$, $p:C\ra P$.
They exist by semifreeness. The composite $pi$ is invertible
as a graded map since modulo the augmentation to $\CC$ it is
the identity, and the matrix is triangular in generator
degree with invertible diagonal blocks. Adjust $p$ to get
$pi=1$. On the contractible complement take a contracting
homotopy $h$ with
\eqn{\partial_C h+h\partial_C=1-ip,\qquad
 hi=ph=h^2=0.}
Indeed one can replace a contraction $h'$ there by
$h'\partial_C h'$. Put $b=uB$ and
\eqn{i'=(1+hb)^{-1}i,\qquad p'=p(1+bh)^{-1},\qquad
 D=\partial+p b(1+hb)^{-1}i.}
The inverses are geometric series in the $u$-adic topology.
The maps $i',p'$ are linear over $F[[u]]$. In expanding
the Leibniz rule any derivative of a scalar in a nonconstant
term is multiplied by $hi,ph$ or $h^2$. The same argument
for $D$ leaves just the derivative in $upBi$, proving
\eqref{eq:mixed-transfer} as to the coefficients.

Write $e=(\partial_C+b)i'-i'D$ and
$e'=p'(\partial_C+b)-Dp'$. Substituting $i'=i-hbi'$,
$p'=p-p'bh$ and using $\partial_C b=-b\partial_C$,
$b^2=0$ and $pbi'=p'bi$, we get
\eqn{e=-hb e,\qquad e'=-e'bh.}
Thus $e=e'=0$ by $u$-adic completeness. The side conditions
on $h$ give $p'i'=1$, whence $D^2=p'(\partial_C+b)^2i'=0$.
For a representative $f$ of a morphism from $C$ to $C_1$
we obtain
\eqn{(P[[u]],D)\xra{i'}(C[[u]],\partial_C+b)
 \xra{f}(C_1[[u]],\partial_{C_1}+b_1)
 \xra{p'_1}(P_1[[u]],D_1).}
Modulo $u$ this represents the underlying map. Extension of
scalars preserves the contraction identities and extends
$B$ by the Leibniz rule, proving compatibility.}

We use the following elementary consequence of flatness on a
formal disk $V=\CC[[y_1,\ldots,y_m]]$. All forms in this
paragraph are continuous and absolute.

\lemm{\label{lem:flat-disk}
Let $\nabla=d+J$ be a flat connection on a finite free
module. There is a unique change of frame equal to the
identity at the origin taking $\nabla$ to $d+J(0)$,
where evaluation sends $y_i,dy_i$ to zero. Thus horizontal
maps between two such modules are uniquely determined by
their values at the origin, and every horizontal map there
extends. For a covariantly closed form vanishing at the
origin there is a covariant primitive vanishing there.
If the connection matrices and the given form use only
$dy_i$ and differentials of elements of a finitely generated
subfield $k\subset\CC$ over $\QQ$, with coefficients in
$k[[y_1,\ldots,y_m]]$, so do the change of frame and the
primitive.}

\pf{For the Euler field $E$ solve $E(P)=-\iota_E(J)P$ with
$P(0)=1$. In weight $w>0$ this reads
\eqn{P_w=-\frac1w\sum_{a=1}^w(\iota_E J)_a P_{w-a}.}
Thus the solution exists and is unique. In the resulting
frame $J'=P^{-1}(dP+JP)$ satisfies $\iota_E J'=0$.
Flatness gives
\eqn{\mathcal L_E J'=\iota_E dJ'=-\iota_E(J'\wedge J')=0,}
so only weight zero occurs and $J'=J(0)$.
A horizontal matrix for constant connections has constant
coefficients by the equations in the $y$-directions. Finally
\eqref{eq:euler-homotopy} anticommutes with multiplication by
constant one-forms, so the same homotopy works with the
constant connection. All operations preserve the indicated
field of coefficients.}

\pf{[Proof of Theorem~\ref{thm:four}]
Suppose $X=c(M)$ with $M\in\cG_A$. We prove necessity.
Put $V_\bullet=\bigoplus_i V_i$, with the indicated generator
degrees. A block with target $i$ and source $j$ lowers the
generator degree by $j-i$, possibly negative.

Apply \eqref{eq:mixed-forms} to the minimal filtration
of $X$. By full faithfulness we can form its successive
cofibers over $\widehat F_A$. Taking maps out of the
equivariant unit gives a finite iterated cone with terms
\eqn{V_i\otm_\QQ E[i],\qquad E=(\widehat F_A[[u]],ud).}
We choose its differential $D'$ so that every entry of
$D'-ud$ lowers degree by at least two. Indeed, write
$X_{\le a}$ for the stage through degree $a$ over $\widehat R$.
By minimality the composite to $F_{j-1}[j-1]$ is zero.
Choose a lift
\eqn{\xymatrix{
 &F_j[j-1]\ar[d]\ar@{-->}[dl]&\\
 X_{\le j-2}\ar[r]&X_{\le j-1}\ar[r]&F_{j-1}[j-1] .
}}
Apply the exact functor and represent the lift by a chain
map from the shifted free module to the earlier stage.
Taking its cone after inclusion in the stage $j-1$ gives
the required property.

On the subquotient $[0,q+3]$ the factorization for $j=1$
splits the lower pair after quotienting by $X_{\le-1}$.
Both upper attachments factor through this pair, the last
by the factorization for $j=q+3$. Thus this subquotient
is the cone of the realization of \eqref{eq:two-pairs}.
If $\Psi_{ij}$ denotes the corresponding matrix entry, then
\eqn{\Psi_{ij}\bmod u=\pm\operatorname{tr}(\beta_{ij}).}
Here $\operatorname{tr}$ denotes the projected trace. The
coefficient is independent of a chain representative since
the differential of $E$ is $ud$. Absorb suspension signs in
the notation. For $q=0$ we obtain
\eq{\label{eq:canonical-mixed}
 N_{02}=\operatorname{tr}(a),\qquad
 N_{13}=\operatorname{tr}(b),\qquad
 \Theta_{03}=\operatorname{tr}(\beta)
}
in the notation of \eqref{eq:block}. On this subquotient
we can choose pure forms for the three entries. In degree one use units
and the coordinate on $\QQ[z,z^{-1}]$, and for the constant
part of degree two use Matsumoto's theorem. After subtraction
of the constant class the higher coefficients $\omega_n$ are
closed forms exact at the origin, hence exact by
\eqref{eq:euler-homotopy}. Choose $d\eta_n=\omega_n$. Then
\eqn{\sum_{n\ge1}u^n\omega_n
    =(ud)\left(\sum_{n\ge1}u^{n-1}\eta_n\right).}
Thus a single boundary removes them all. In general we keep
all powers of $u$.

Next take the presentation $D$ over $F_A[[u]]$ given by
Lemma~\ref{lem:mixed-minimal} for $M$. After extension to
continuous forms the two equivariant objects are equivalent
by full faithfulness. Thus their complexes of fixed points
$C',C$ with differentials $D',D$ are equivalent over $E$.
Since $C'$ is finite semifree, a chain map represents this
equivalence. It gives a commutative diagram of triangles
\eqn{\xymatrix{
 C'[-2]\ar[r]^-u\ar[d]_{\sim}&C'\ar[r]\ar[d]_{\sim}&
 C'/u\ar[d]^{\sim}\\
 C[-2]\ar[r]^-u&C\ar[r]&C/u .
}}
Indeed multiplication by $u$ is injective on graded modules.
The reductions are therefore equivalent. Both are minimal
finite semifree modules, since modulo $u$ the entries of
$D'$ lower generator degree and have positive form degree.
Reducing further to $\CC$ gives
\eqn{\pi_i((C/u)\otm_{\widehat F_A}\CC)
 \simeq\pi_i((C'/u)\otm_{\widehat F_A}\CC)
 \simeq V_i\otm_\QQ\CC.}
Modulo $u$ the chain map is triangular in generator degree,
with invertible diagonal blocks by this calculation and
Nakayama's lemma. Its $u$-adic inverse is a chain isomorphism
$U$ with $UD=D'U$.

For a coefficient of $u^n$ of form degree $r$ the change
in generator degree (target minus source) is
\eq{\label{eq:degree-change}
 2n-r-1\quad\text{in }D,D',\qquad 2n-r\quad\text{in }U .
}
Only finitely many $n$ occur in each form degree. The term
of form degree zero of $D'$ vanishes. Taking form degree
zero in $UD=D'U$ shows that the same holds for $D$,
including terms of positive $u$-degree, since the form
degree zero part of $U$ is invertible and $A=\lim_j A_j$.
We may therefore put $u=1$ separately in each form degree
and retain the parity grading. We use the
graded product on forms tensored with endomorphisms,
placing forms on the left. Write
\eqn{D=d+J+\sum_{r\ge2}D_r,\qquad D'=d+\sum_{r\ge1}\Phi_r,
 \qquad \Phi_1=N,\quad\Phi_2=\Theta ,}
with indices denoting form degree, and write $U=\sum U_r$.
The entries of $\Phi_r$ lower degree by at least two and
at most $r+1$. Those of $N,\Theta$ lower it by exactly two
and three, respectively. Both $d+J$ and $d+N$ are flat,
the former over algebraic forms, the latter over continuous
forms, by the square-zero identities. The entries of $N$
lie in $L_A^1$, being projected traces of the attachments
two degrees apart, hence rational linear combinations of
$d\log$ of units. For $g=U_0$ we have
\eq{\label{eq:transport-two}
 (d+N)g=g(d+J),\qquad
 d_{d+N}(U_1g^{-1})=gD_2g^{-1}-\Theta .
}
Here $d_{d+N}$ is the exterior covariant derivative.
Neither $g$ nor $g^{-1}$ lowers degree, by
\eqref{eq:degree-change} and triangularity.

Put $l=q+2$ and $D^c=d+\sum_{r\ge1}\Phi_r(0)$, using
the constant inclusion of absolute forms on $\CC$. We
shall construct an even matrix $W=\sum_{s=0}^{l-1} W_s$
with $W_0$ invertible such that
\eq{\label{eq:chart-primitive}
 D^c W=WD\ \text{through form degree }l,\qquad
 W_s(0)=U_s(0),\qquad (W_s)_{ij}\in L_A^s .
}
We use only algebraic identities for $D$ on the source.
In particular we need no algebraic flatness of $d+N$.

Descend $J,D_2,\ldots,D_l$ and the equations $D^2=0$
through degree $l+1$ to a smooth algebra as in
\eqref{eq:smooth-coordinates}. There are no terms of degree
zero, so no further coefficients enter. Keep the zero blocks
in these matrices. On the disk $V$ of that factorization
use the operator on matrices
\eqn{\delta(T)=D^c T-(-1)^{|T|}TD.}
It raises form degree by at least one, its first term is
the flat covariant derivative for the two connections
$d+J,d+N(0)$, and its square vanishes through degree $l+1$.
Extend $U_0(0)$ horizontally by Lemma~\ref{lem:flat-disk}.
Write $\delta_1$ for the covariant derivative. If
$W_0,\ldots,W_{s-1}$ solve the equation through degree $s$,
put
\eqn{W^{(s)}=\sum_{a<s}W_a+U_s(0),\qquad
 E_{s+1}=\bigl(\delta W^{(s)}\bigr)_{s+1}.}
By $UD=D'U$ we have $E_{s+1}(0)=0$. Moreover
\eqn{\delta_1 E_{s+1}=\bigl(\delta^2 W^{(s)}\bigr)_{s+2}=0
 \quad(1\le s\le l-1).}
Choose $P_s$ by the same lemma with $\delta_1P_s=E_{s+1}$
and $P_s(0)=0$. Then $W_s=U_s(0)-P_s$ gives the desired
solution through degree $s+1$ on $V$.

The residue map to $\CC$ and the finitely many constant
matrices of forms used here are defined over a finitely
generated subfield $k$ of $\CC$ over $\QQ$. The \'etale lift
in \eqref{eq:smooth-coordinates} factors through $k[[y_1,\ldots,y_m]]$.
By Lemma~\ref{lem:flat-disk} the matrices use only the
$dy_i$ and a finite basis of $\Omega^1_{k/\QQ}$, with
coefficients in this power series ring. Substitution therefore
gives \eqref{eq:chart-primitive}. In what follows we call
forms in $L_A^s$ finite. These spaces are closed under
products and $d$.

Write $C=W^{-1}$ and $Z=UC$, both through degree $l-1$.
The entries of $C_s$ are finite since $C_0$ is a matrix
of functions. We have
\eq{\label{eq:constant-comparison}
 D'Z=ZD^c\ \text{through degree }l,\qquad
 Z(0)=1,\qquad Q:=Z_0=gC_0 .
}
By uniqueness in Lemma~\ref{lem:flat-disk}, $Q$ is the
horizontal frame from $d+N(0)$ to $d+N$ equal to $1$
at the origin. Its Euler recursion shows that $Q-1$ and
$Q^{-1}-1$ lower degree by positive even integers. Indeed
writing $Q_{(w)}$ for its component of Euler weight $w$,
we have
\eqn{Q_{(0)}=1,\qquad
 w Q_{(w)}=-\sum_{a=1}^w(\iota_E N)_{(a)}Q_{(w-a)}\quad(w>0).}
Here $E$ denotes the Euler field, and $N$ lowers generator
degree by two.

To prove finiteness of $U_1$, write $\nabla$ for
the induced connection from $d+N(0)$ to $d+N$. By
\eqref{eq:constant-comparison},
\eqn{d_\nabla Z_1=Q\Theta(0)-\Theta Q .}
Write $\mathcal B_{\ge a}$ for matrices lowering generator
degree by at least $a$. The odd part of $\mathcal B_{\ge3}$
is preserved by the connection and both Euler frames.
Modulo this subspace the image of $Z_1$ is covariantly
closed and vanishes at the origin. By Lemma~\ref{lem:flat-disk}
it has a primitive in the quotient. Use the constant block
splitting to lift the primitive to an odd matrix of functions
$P$ with
\eqn{P(0)=0,\qquad Z_1-d_\nabla P\in\mathcal B_{\ge3}.}
Since $N$ is finite, so is $d_\nabla P$. Hence the blocks of
$Z_1$ lowering degree by at most one are finite. Now
\eqn{U_1 g^{-1}=Q W_1 g^{-1}+Z_1 Q^{-1}.}
On the right all blocks lowering degree by at most one
are finite, since $Q^{-1}$ cannot raise degree. On the
left these are the only possible blocks by
\eqref{eq:degree-change}. Thus $U_1$ and then $Z_1$ are
finite. Replace $Z$ in the comparison by
\eqn{\widetilde Z=Z-D'P-PD^c.}
It still satisfies \eqref{eq:constant-comparison}, and
$\widetilde Z_1$ is finite and lowers degree by at least
three.

We finish by considering the blocks $i\in\{0,1\}$,
$j\in\{q+2,q+3\}$. Put $r=j-i-1$. For $r=1$ the desired
assertion follows from $Q_{A,1}=0$. For $r\ge2$ we claim
\eq{\label{eq:finite-entry}
 (Z_{r-1})_{ij}\in L_A^{r-1}.
}
This was just proved for $r=2$. For $r>2$ write
\eqn{(Z_{r-1})_{ij}
 =\sum_{s=0}^{r-1}\sum_b (U_s)_{ib}(C_{r-1-s})_{bj}.}
The terms with $s=0,1$ are finite. Put
$L=\bigoplus_{a\le1}V_a$ and $H=\bigoplus_{a\ge q+2}V_a$.
For $s\ge2$, $U_s$ lowers degree by at most $s$, so in
each nonzero term
\eqn{b\le i+s\le i+r-1=j-2\le q+1.}
As $V_a=0$ for $2\le a\le q+1$, we have $b\le1$.

Suppose first $q\ge2$. Write $H^\epsilon$ for the summand
of $H$ in degrees congruent to $\epsilon$ modulo two. We claim
\eqn{C_t(H)\subset H\quad(t<q-1),\qquad
 C_{q-1}(H^{q+3})\subset H,}
with coefficients in forms understood.
Write $\operatorname{pr}_L$ for projection along $H$. By
\eqref{eq:degree-change}, for $B=D,D^c$ we have
\eqn{\operatorname{pr}_L B_t|_H=0\quad(t<q),\qquad
 \operatorname{pr}_L B_q|_H=(B_q)_{1,q+2}}
with the block extended by zero. Both connections preserve
$H$ and generator parity, and the prescribed $U_t(0)$
preserve $H$ for $t\le q-1$.
In the construction of $W$ the horizontal extension and
the successive primitives therefore preserve $H$ through
degree $q-2$. Indeed the subspace of maps preserving $H$
is stable under the two connection actions, hence also
under the Euler frames and contraction. We obtain
\eqn{\operatorname{pr}_L E_q|_H
 =\operatorname{pr}_L\bigl(\Phi_q(0)W_0-W_0D_q\bigr)|_H.}
On this block the induced connections are those on $H$
and the quotient $L$. They preserve parity, so the
primitive on the block has input of parity $q+2$ only.
The same assertions for $C$ follow by induction from
\eqn{C_0=W_0^{-1},\qquad
 C_t=-C_0\sum_{a=1}^t W_a C_{t-a}\quad(t>0).}
Now $r-1-s\le q-1$, with equality possible only
for $i=0$, $j=q+3$, $s=2$. The parity assertion excludes
this last contribution as well.

For $q=1$ only $i=0$, $j=4$, $s=2$ remains. We have
$U_2 C_0=U_2 g^{-1} Q$. Since $V_2=0$, the recursion for
$Q$ gives $Q|_{V_4}=1$ as $N$ lowers degree by exactly
two. The other factor lowers degree by at most two. This
proves \eqref{eq:finite-entry} in all cases.

In form degree $r$ and block $(i,j)$ the equation for
$\widetilde Z$ gives
\eq{\label{eq:trace-primitive}
 d(\widetilde Z_{r-1})_{ij}
   =(\Phi_r(0)-\Phi_r)_{ij}.
}
Indeed in degree $r$ the equation reads
\eqn{d\widetilde Z_{r-1}
 =\sum_{s=1}^r \bigl(\widetilde Z_{r-s}\Phi_s(0)
                   -\Phi_s\widetilde Z_{r-s}\bigr).}
Here we use the graded product. A factor $\Phi_s$ with
target $i$ must have source in $H$, and one with source $j$
must have target in $L$, since each lowers degree by at least
two. In the first case its source is at most $i+s+1\le j$,
in the second its target is at least $j-s-1\ge i$. Thus
on any contributing block the decrease $a$ of the remaining
factor satisfies
\eqn{r-s=(j-i)-(s+1)\le a\le1.}
For $s<r$ this forces $s=r-1$ and $a=1$, whereas
$\widetilde Z_1$ lowers degree by at least three. For $s=r$
only the diagonal identity of $Q$ can occur. This proves
\eqref{eq:trace-primitive}.

Finally $(\Phi_r)_{ij}$ lowers degree by $r+1$, so only
$u^0$ contributes. It is the projected trace of $\beta_{ij}$.
We argue by increasing $r$. For $r=2$ we already know
that $\widetilde Z_1$ is finite, including the term $dP$.
For $r>2$ we have
\eqn{\widetilde Z_{r-1}=Z_{r-1}-\Phi_{r-1}P-P\Phi_{r-1}(0).}
For a contributing $\Phi_{r-1}$ or $\Phi_{r-1}(0)$ with
source $j$ or target $i$ the degree decrease lies in
\eqn{[j-i-1,(r-1)+1]=\{r\}.}
Indeed its other endpoint lies in the opposite pair by the
same bounds. These entries are finite by induction, starting
with $N$. By \eqref{eq:finite-entry} the primitive in
\eqref{eq:trace-primitive} is finite and vanishes at the origin.
Equation~\eqref{eq:two-quotient} proves the assertion and the
finiteness needed for the next degree.
For four consecutive weights we recover
Theorem~\ref{thm:intro-four} since $d(f\,dg)=df\wedge dg$.}

\cor{\label{cor:cube-motive}
Let $p\ge2$. A map $\beta:\unitobj[p]\ra\unitobj$ in
$\widehat{\cG}_A$ determines a coherent $(p+1)$-cube with
the unit at the two opposite endpoints and zero elsewhere.
Over regular $A$ this cube comes from $\cG_A$ if and only
if $\beta$ vanishes in $Q_{A,p}$.

Over any $A$ of positive dimension as in
\S\ref{sec:existence}, there are $|\CC|$ inequivalent
such cubes for which every proper face and every finite
order algebraize, but no single cube over $A$ gives the
restrictions at arbitrarily large orders.}

\pf{By \eqref{eq:cube-mapping}, $\beta$ gives a boundary
$E_0(\unitobj)\ra E_1(\unitobj)[1]$. Take its fiber.
Write $\operatorname{tc}$ for the total cofiber. If $X$
is the fiber, applying $\operatorname{tc}$ gives the triangle
\eqn{\operatorname{tc}X\lra\unitobj[p+1]\xra{\pm\beta[1]}
 \unitobj[1],\qquad
 \operatorname{tc}X\simeq\operatorname{cofib}(\beta).}
Indeed in one coordinate the cofiber functor induces
\eqn{\Map((M\ra0),(0\ra N))\simeq\Omega\Map(M,N)
 \simeq\Map(M[1],N).}
The first equivalence is the edge pullback. The second
sends a homotopy from zero to zero to the corresponding
map out of the suspension. Iteration gives the indicated
map $\pm\beta[1]$.

Thus algebraization implies that of the cofiber, which
over regular $A$ forces the vanishing by
Theorem~\ref{thm:four}, taking weights $0,p+1$.
Conversely a lift of $\beta$ gives a lift of the cube.

For the last assertion use the maps defining the
$X_\lambda$ in the proof of Theorem~\ref{thm:noneffective}.
For each $j$ take the cube over $A$ defined by
$\beta_\lambda^{(j)}$ to lift the cube at order $j$.
Every proper face
contains at most one of the two vertices, and its diagram
is the extension by zero of the unit or the zero diagram.
If $Y_\lambda$ denotes the resulting cube, then
\eqn{\operatorname{tc}Y_\lambda\simeq X_\lambda,\qquad
 (\operatorname{tc}Y_\lambda)_j\simeq\operatorname{tc}((Y_\lambda)_j)}
since restriction is exact. This proves both inequivalence
and the assertion about arbitrarily large orders.}

\eg{Let $A=\CC[[t]]$\label{eg:sparse} and let $0<e_1<e_2<\cdots$ be arbitrary
integers. Choose distinct elements $x_i,y_i$ of a transcendence
basis of $\CC/\QQ$. In $\pi_2\widehat R$ take
\eqn{z=\sum_{i\ge1}[\exp(x_i t^{e_i})]\,[y_i].}
The sum is finite at each order and defines a unique class
by Lemma~\ref{lem:two-detection} and its proof. Its cofiber
as a map $\unitobj[2]\ra\unitobj$ does not algebraize.
Indeed after setting $dt=0$ the projected trace is
\eqn{\sum_{i\ge1} t^{e_i}\,dx_i\wedge d\log y_i.}
Each nonzero coefficient has contraction rank two. But
evaluating on pairs of coefficientwise derivations gives
the infinite matrix
\eqn{\bigl(\operatorname{tr}(z)(\partial_{x_i},\partial_{y_j})\bigr)_{i,j}
 =\operatorname{diag}(t^{e_i}/y_i)_i.}
Over $\CC((t))$ this has nonzero minors of arbitrarily
large size, whereas each $df\wedge dg$ gives a matrix
of rank at most two. Thus the trace does not
belong to $d(L_A^1)_+$, proving the assertion by
Theorem~\ref{thm:four}. The same argument applies to any
entry of $\beta$ equal to $z$, independently of $a,b$.
Each finite restriction of the two-cell example algebraizes
by truncating the sum.}

\subsection{Perfect diagrams over a field}
\label{sec:motivic-diagrams}

Fix a field $\kappa$ of arbitrary characteristic and a nonempty
small $\infty$-category $J$. We use homological grading and
identify $H\kappa$-modules with complexes over $\kappa$
by \cite[Theorem~7.1.2.13]{ha}. Write
$\cV_J=\Fun(J,\MMod_{H\kappa})$ and use $[\, ,\, ]_J$ for
morphisms in its homotopy category. By a representation we
mean a functor from $hJ$ to finite dimensional $\kappa$-vector
spaces. There is no uniform bound on the dimensions. Put
\eq{\label{eq:finite-rep-dimension}
 c_{\mathrm{fd},\kappa}(J)=\sup\{r\ge0:[U,V[r]]_J\ne0
                   \text{ for some representations }U,V\}.
}
For each vertex $i$ fix integers $0\le a_i\le w_i$. Say
that $U$ is supported in degree $b$ for these intervals if
$U_i=0$ whenever $b\notin[a_i,w_i]$. Put
\eq{\label{eq:finite-rep-width}
 c_{\mathrm{fd},\kappa}(J;a,w)=\sup\{r+b-e:[U,V[r]]_J\ne0\},
}
where $r,b,e\ge0$ and $U,V$ are supported in degrees $b,e$,
respectively. We take $\sup\varnothing=-\infty$. For the
constant interval $[0,w]$ this gives $w+c_{\mathrm{fd},\kappa}(J)$.

\lemm{\label{lem:finite-rep-detection}
Let $P,Q\in\cV_J$ be pointwise perfect and $W$ an arbitrary
$\kappa$-vector space. A nonzero map $P\ra Q\otm_\kappa W[t]$
in the homotopy category remains nonzero on some finite
simplicial subset of $J$. If $P_i,Q_i$ have homology in
$[a_i,w_i]$, then
\eqn{[P,Q\otm_\kappa W[t]]_J=0\qquad(t>c_{\mathrm{fd},\kappa}(J;a,w)).}}

\pf{For a finite simplicial subset $L$ put
$D_L=\Map_{\cV_L}(P|_L,Q|_L)$ with the same notation for
diagrams on simplicial sets. This is a perfect complex
over $\kappa$, and the mapping complex with target $Q|_L\otm_\kappa W$
is $D_L\otm_\kappa W$. Indeed the calculation by spines and
simplex attachments in the proof of
Corollary~\ref{cor:coherent-lifts} uses only finite limits
for $L$, and the assertions hold at the vertices for each
pair of values. Restriction gives
\aln{\Map_{\cV_J}(P,Q\otm_\kappa W)
 &\simeq\lim_L (D_L\otm_\kappa W)\\
 &\simeq\dHom_\kappa\bigl(\colim_L D_L^\vee,W\bigr).}
For the first equivalence, the union of the finite subsets
is a homotopy colimit. Indeed, ordered by the number of
nondegenerate simplices, their diagram has monomorphisms
as latching maps, hence is Reedy cofibrant in the categorical
model structure. Taking $\pi_{-t}$ gives
\eqn{[P,Q\otm_\kappa W[t]]_J\simeq
 \Hom_\kappa\bigl(\colim_L\pi_t D_L^\vee,W\bigr).}
This proves detection. It also gives vanishing for arbitrary
$W$ whenever the group vanishes for $W=\kappa$.

It therefore suffices to take $W=\kappa$. If $f:P\ra Q[t]$
is detected on $L$, take $N$ so large that $Q[t]|_L$ is
concentrated in degrees $\le N$. The composite
\eqn{P\lra\tau_{\le N}P\xra{\tau_{\le N}f}
              \tau_{\le N}(Q[t])}
is still nonzero on $L$. Both truncations are bounded, by
the assumed lower bounds. Filtering them by homology gives
some $b,e$ with
\eqn{[\pi_bP,(\pi_eQ)[t+e-b]]_J\ne0.}
Here $r=t+e-b\ge0$ by the $t$-structure, and the two
representations are supported in degrees $b,e$. Hence
$t\le c_{\mathrm{fd},\kappa}(J;a,w)$.}

\prop{\label{prop:finite-rep-lifts}
Let $S\ra T$ be a map of connective associative
$H\kappa$-algebras with $\pi_0 S=\pi_0 T=\kappa$ and $d$-connective
cofiber, $d\ge2$. Let $X$ be a $J$-diagram of $T$-modules
with $X_i\in\Perf_{[a_i,w_i]}(T)$. Every point of
$\mathcal L_m(X)$ extends to a lift by a diagram with
values in the corresponding intervals over $S$ if
\eqn{c_{\mathrm{fd},\kappa}(J;a,w)\le d+m(d-1).}}

\pf{Put $P=X\otm_T\kappa$ and $I=\operatorname{fib}(T\otm_S T\ra T)$.
By Theorem~\ref{thm:lift-tower} and
Corollary~\ref{cor:ring-tower} the obstruction at step $j\ge m$
belongs to the group of maps of diagrams
\eqn{[X,X\otm_T B_j],\qquad B_j=I^{\otm_T(j+1)}[1-j].}
As a $T$-bimodule $B_j$ is $(d+j(d-1)+1)$-connective.
Its Postnikov layers are $W[t]$ with both actions through
$\kappa$. Hence
\eqn{[X,X\otm_T W[t]]=[P,P\otm_\kappa W[t]]_J=0}
by Lemma~\ref{lem:finite-rep-detection}. The same holds
with $t$ replaced by $t-1$ once $t$ is sufficiently large.
Thus the groups of maps to the finite truncations tensored
with $X$ vanish, and the corresponding $\pi_1$ stabilize.
Tensoring with $X$ preserves this limit pointwise by
perfection. The Milnor sequence gives $[X,X\otm_T B_j]=0$.
Successive choices give a connective lift, which has the
required intervals by reduction to $\kappa$ as in the proof
of Corollary~\ref{cor:ring-tower}.}

We describe the finite construction used to detect
nonalgebraizability. For a representation $U$, a finite
simplicial subset $L$ of $J$ and a $\kappa$-linear stable
$\infty$-category $\cD$, define $T_{U,L}:\Fun(L,\cD)\ra\cD$
by
\eq{\label{eq:finite-weighted-limit}
 \Map_{\cD}(M,T_{U,L}Z)\simeq
 \Map_{\Fun(L,\cD)}(U|_L\otm_\kappa M,Z).
}
This functor exists and commutes with exact $\kappa$-linear functors of
$\kappa$-linear stable categories. Indeed the finite limit formula
in Lemma~\ref{lem:finite-rep-detection} expresses the right
hand side by terms
\eqn{\Map_{\cD}(U_i\otm_\kappa M,Z_j)
 \simeq\Map_{\cD}(M,U_i^\vee\otm_\kappa Z_j).}
Taking the same finite limits of the representing objects
gives \eqref{eq:finite-weighted-limit}. In particular,
naturally in a pointwise perfect $V\in\cV_L$ and $N\in\cD$,
\eq{\label{eq:finite-weighted-pair}
 T_{U,L}(V\otm_\kappa N)
 \simeq \Map_{\cV_L}(U|_L,V)\otm_\kappa N .
}

Let $u:I\ra J$ be a functor of small $\infty$-categories.
For $P,Q\in\cV_J$ put
\eqn{D_u(P,Q)=\operatorname{fib}\bigl(
 \Map_{\cV_J}(P,Q)\lra\Map_{\cV_I}(u^*P,u^*Q)\bigr).}
With the supports of \eqref{eq:finite-rep-width} put
\eq{\label{eq:relative-finite-width}
 c_{\mathrm{fd},\kappa}(u;a,w)
 =\sup\{r+b-e:\pi_{-r}D_u(U,V)\ne0\}.
}
Here $r,b,e\ge0$ and $U,V$ are representations supported
in degrees $b,e$, respectively. For $I=\varnothing$ we recover
\eqref{eq:finite-rep-width}.

\lemm{\label{lem:relative-finite-width}
Let $P,Q$ be pointwise perfect with homology at $i$ in
$[a_i,w_i]$, and let $W$ be a $\kappa$-vector space. Each
nonzero class in $\pi_{-t}D_u(P,Q\otm_\kappa W)$ is detected
on a pair of finite simplicial subsets $L'\subset I$, $L\subset J$
with $u(L')\subset L$. In particular this group vanishes for
$t>c_{\mathrm{fd},\kappa}(u;a,w)$.}

\pf{For such a pair write $v:L'\ra L$ for the restriction
and omit restrictions from the arguments of $D_v$. The pairs
are filtered by inclusion and their projections to the two
systems of finite subsets are cofinal, since the image of a
finite simplicial set is finite. By the proof of
Lemma~\ref{lem:finite-rep-detection}, $D_v(P,Q)$ is perfect
and $D_v(P,Q\otm_\kappa W)\simeq D_v(P,Q)\otm_\kappa W$.
Taking fibers in the two limit formulas there gives
\eqn{\pi_{-t}D_u(P,Q\otm_\kappa W)
 \simeq\Hom_\kappa\bigl(\colim_v\pi_t(D_v(P,Q)^\vee),W\bigr).}
This proves detection and reduces vanishing to $W=\kappa$.
For a class detected on $v$ take $N$ so large that $Q[t]|_L$
is concentrated in degrees $\le N$. Truncation gives a class in
\eqn{\pi_0D_u(\tau_{\le N}P,\tau_{\le N}(Q[t]))}
still nonzero after restriction and precomposition with
$P\ra\tau_{\le N}P$. Both truncations are bounded. Filtering
by homology and using exactness in both variables gives
\eqn{\pi_{-r}D_u(\pi_bP,\pi_eQ)\ne0,\qquad r=t+e-b}
for some $b,e$. We have $r\ge0$ since the two mapping
complexes between representations are coconnective. Thus
$t\le c_{\mathrm{fd},\kappa}(u;a,w)$.}

\prop{\label{prop:relative-finite-lifts}
Under the hypotheses of Proposition~\ref{prop:finite-rep-lifts}
fix a lift $\lambda$ of $u^*X$ in the corresponding intervals.
Put $C=c_{\mathrm{fd},\kappa}(u;a,w)$ and $b_m=d+m(d-1)$.
Every point of $\mathcal L_m(X;\lambda)$ extends over
$\lambda$ if $C\le b_m$. For $j\ge0$ we have
\eqn{\tau_{\le j}\mathcal L(X;\lambda)
 \xra{\sim}\tau_{\le j}\mathcal L_m(X;\lambda)
 \qquad(C+j<b_m).}}

\pf{We may assume $C<+\infty$. Put
\eqn{P=X\otm_T\kappa,\qquad
 H=\operatorname{fib}(T\otm_S T\ra T),\qquad
 B_l=H^{\otm_T(l+1)}[1-l].}
Write $D_u^T$ for the restriction fiber on diagrams of right
$T$-modules. By the proof of Theorem~\ref{thm:relative-lifts},
the obstruction at step $l$ is a point of
\eqn{\Omega^\infty D_u^T(X,X\otm_T B_l),}
and the choices form the space of paths from this point to zero.
The Postnikov layers of $B_l$ have the form $W[t]$ with
$t\ge b_l+1$ and both actions through $\kappa$. By adjunction
and Lemma~\ref{lem:relative-finite-width},
\eqn{\pi_i D_u^T(X,X\otm_T W[t])
 \simeq\pi_{i-t}D_u(P,P\otm_\kappa W)=0\qquad(i<t-C).}
The same bound with $t=b_l+1$ holds for $B_l$. Indeed
tensoring with $X$ preserves the Postnikov limit pointwise,
and in each fixed degree the groups for the truncations
stabilize by the displayed vanishing. For $C\le b_l$
the obstruction vanishes. Choosing one extension identifies
the space of choices with
\eqn{\Omega^\infty\bigl(D_u^T(X,X\otm_T B_l)[-1]\bigr),
 \qquad \pi_i=0\quad(0\le i<b_l-C).}
Pass to the limit as in Theorem~\ref{thm:relative-lifts}.
The intervals follow by reduction to $\kappa$ as in
Corollary~\ref{cor:ring-tower}.}

We shall also use the following finite limit. Fix a finite pair
$v:L'\ra L$ as in Lemma~\ref{lem:relative-finite-width}, a
representation $U$, $P,Q\in\cD$ and a diagram $Z$ with a map
$s:v^*U\otm_\kappa P\ra v^*(Z|_L)$. We omit restriction to $L$
in $U,V$. Define $\mathcal T_v(Z,s)$ by the cartesian square
\eq{\label{eq:relative-weighted-test}
\xymatrix@C=2em{
 \mathcal T_v(Z,s)\ar[r]\ar[d]&T_{U,L}(Z|_L)\ar[d]\\
 T_{v^*U,L'}(v^*U\otm_\kappa P)\ar[r]^-{T_{v^*U,L'}(s)}
 &T_{v^*U,L'}(v^*(Z|_L)).
 }}
The right arrow is restriction in \eqref{eq:finite-weighted-limit}.
In particular $\mathcal T_v$ commutes with exact
$\kappa$-linear functors, also when $s$ is given as part of a
marking.

\lemm{[Detection with a prescribed splitting]\label{lem:marked-detection}
Let $\widetilde\alpha=(\alpha,\eta)\in\pi_{-r}D_u(U,V)$,
where $\eta$ is a null homotopy of $u^*\alpha$, and let
$\beta:P[r]\ra Q$ in $\cD$. Put
\eqn{Z=\operatorname{fib}\bigl(U\otm_\kappa P
       \xra{\alpha\otm\beta} V\otm_\kappa Q\bigr).}
Take $s$ given by $\eta\otm\beta$ on $L'$ and put
$E=\Map_{\cV_L}(U,U)$. Then
\eq{\label{eq:relative-weighted-fiber}
 \mathcal T_v(Z,s)\simeq
 \operatorname{fib}\bigl(E\otm_\kappa P
 \xra{(\widetilde\alpha|_v)_*\otm\beta}
 D_v(U,V)\otm_\kappa Q\bigr).
}
The map $E\ra D_v(U,V)[r]$ sends $\id$ to
$\widetilde\alpha|_v$.}

\pf{Given a square from $f:A\ra B$ to $f':A'\ra B'$
and a null homotopy of $f'$, the corresponding section
$A'\ra\operatorname{fib}(f')$ gives
\eqn{\operatorname{fib}(f)
 \times_{\operatorname{fib}(f')}A'
 \simeq\operatorname{fib}\bigl(A\lra
                   \operatorname{fib}(B\ra B')\bigr).}
Both sides prescribe a null homotopy of $f$ compatible with
the given one after restriction. Apply this to the square of
weighted limits of $\alpha\otm\beta$ over $L$ and $L'$.
By \eqref{eq:finite-weighted-pair} the induced map to the
fiber is the tensor product of $\beta$ with
\eqn{E\lra D_v(U,V)[r],\qquad a\mpt(\alpha a,\eta a).}
Its value on $\id$ includes the specified homotopy even
if $\alpha=0$ in the homotopy category.}

\thm{[Optimal bounds for scalar extension]\label{thm:scalar-optimal}
Fix $u:I\ra J$, intervals as in \eqref{eq:relative-finite-width},
and integers $d\ge2$, $m\ge0$. Put
$C=c_{\mathrm{fd},\kappa}(u;a,w)$ and $b_m=d+m(d-1)$.
Allow all maps and diagrams of Proposition~\ref{prop:finite-rep-lifts}
and prescribed connective lifts $\lambda$ on $I$.
\enmt{
\item Every point of $\mathcal L_m(X;\lambda)$ extends to a lift
for all such data if and only if $C\le b_m$. When $C>b_m$
one can have $\mathcal L_m(X;\lambda)\ne\varnothing$
and $\mathcal L(X;\lambda)=\varnothing$.
\item For $j\ge0$ the projection
$\mathcal L(X;\lambda)\ra\mathcal L_m(X;\lambda)$ induces an
equivalence on $j$-truncations for all such data if and only
if $C+j<b_m$.}
For $I=\varnothing$ these are the two criteria with
$C=c_{\mathrm{fd},\kappa}(J;a,w)$.}

\pf{Sufficiency follows from Proposition~\ref{prop:relative-finite-lifts}.
The prescribed lift automatically has the required intervals by
reduction to $\kappa$.

Suppose $C>b_m$. Put $n=m+1$, $t=d-1$ and choose a witness
$0\ne\widetilde\alpha=(\alpha,\eta)\in\pi_{-r}D_u(U,V)$
in \eqref{eq:relative-finite-width} with
\eqn{p=r+b-e-1\ge nt+1.}
We use differential graded associative algebras as models
for associative $H\kappa$-algebras
\cite[Proposition~7.1.4.6]{ha}. For a differential graded
$\kappa$-algebra $D$, a finite semifree right $D$-module $M$
and a differential graded module $N$, localization induces
\eq{\label{eq:semifree-comparison}
 H_i\Hom_D^\bullet(M,N)\xra{\sim}
       [M[i],N]_{\operatorname{RMod}_D(\MMod_{H\kappa})}.
}
Here $\Hom_D^\bullet$ is the complex of graded module maps
with the commutator differential, in homological degrees.
For $M=D$ both sides are $H_iN$ by
\cite[Theorem~7.1.2.13]{ha}. For a step $M'\subset M$ of
the semifree filtration put $P=M/M'$. The graded splitting
gives an exact sequence of complexes
\eqn{0\lra\Hom_D^\bullet(P,N)\lra\Hom_D^\bullet(M,N)
 \lra\Hom_D^\bullet(M',N)\lra0.}
Localization takes the cone of $M'\ra M$ to its cofiber.
Comparing the two exact sequences in homology proves
\eqref{eq:semifree-comparison} by induction.

Thus successive attachments of shifted free modules are
represented by cones of chain maps. An equivalence between
such models is represented by a chain homotopy equivalence,
by applying \eqref{eq:semifree-comparison} also to the inverse
and both composites. Extension of scalars on these models
is ordinary tensor product, by the same filtration.

For $N\ge1$ take the free associative graded
algebra $S$ over $\kappa$ on $x$ of degree $p$ and $z_{ia}$
for $1\le i\le N$, $1\le a\le n$. Give it the differential
\eqn{\partial z_{ia}=0,\quad
 \partial x=\sum_{i=1}^N z_{i1}\cdots z_{in},\qquad
 |z_{ia}|=\begin{cases}
 t&a<n,\\
 p-1-(n-1)t&a=n .
 \end{cases}}
Let $T=S/(z_{ia})=\kappa\langle x\rangle$. The kernel is
$t$-connective, so the cofiber is $d$-connective. Write
$U_T=U\otm_\kappa T$ and similarly for $V$. Define $X$ by
\eqn{X\lra U_T[b]\xra{\alpha\otm x}V_T[e+1],}
using $x$ as a map $T[p]\ra T$ of right modules. Reduction
to $\kappa$ gives the sum $U[b]\oplus V[e]$, so the intervals
are as prescribed. On $I$ take the split lift
$u^*(U_S[b]\oplus V_S[e])$, marked by the splitting of
$u^*X$ given by $\eta\otm x$.

As in Proposition~\ref{thm:sharp-stages}, give $x$ weight
zero and each $z_{ia}$ weight one modulo $n$. The kernel
of $S\ra T$ is semifree as a right $S$-module on
$x^kz_{ia}$, $k\ge0$. Indeed split a word at its first
$z_{ia}$. The differential of a basis element is a sum
of right multiples of basis elements with smaller $k$.
For $D=\ker(S\ra T)$ the split multiplication gives
\eqn{H=\operatorname{fib}(T\otm_S T\ra T)
       \simeq(D\otm_S T)[1]\quad\text{as graded right modules}.}
Since all the basis elements have weight one, $H$ is pure
of weight one. Give $X$ weight zero. For $1\le l\le m$
the weights of $X$ and $K^l X$ differ modulo $n$, so
\eqn{\Map_{\rm gr}(X,K^lX)=0.}
The same holds on $I$. The given lift and its marking
are graded, so the graded relative stage $m$ is contractible.
Forgetting weights preserves both scalar functors and the
fibers defining the stages. Thus
$\mathcal L_m(X;\lambda)\ne\varnothing$.

Choose a finite pair $v:L'\ra L$ detecting $\widetilde\alpha$
by Lemma~\ref{lem:relative-finite-width}. Use
Lemma~\ref{lem:marked-detection} with $P=T[b]$, $Q=T[e+1]$
and $\beta=x$. Then $\mathcal T_v(X,s)$ is the fiber of
\eqn{E\otm_\kappa T[b]\xra{(\widetilde\alpha|_v)_*\otm x}
 D_v(U,V)\otm_\kappa T[e+1].}
The coefficient map is nonzero on the identity. Splitting
the two complexes over $\kappa$ by homology and taking bases
adapted to this map gives a finite graded free presentation
with differential entries $0,\pm x$, at least one nonzero.
Write $h$ for the number of generators. It is independent
of $N$. Take $N>(n-1)h$.

If $Y$ lifted $X$ over $\lambda$, the first summand of the
prescribed lift would give a map $s_S$ over $L'$. By
\eqref{eq:relative-weighted-test},
\eqn{\mathcal T_v(Y,s_S)\otm_S T\simeq\mathcal T_v(X,s),\qquad
 \dim_\kappa\pi_*\bigl(\mathcal T_v(Y,s_S)\otm_S\kappa\bigr)=h.}
The left hand module before scalar extension is perfect
since $Y$ is pointwise perfect and the construction is finite.
Apply the filtration of \S\ref{sec:closed-filtration} to a
basis of the reduction. Representing each attachment by a
chain map from a shifted free module gives, up to shift, a
semifree model on $h$ generators. Its differential vanishes
modulo the augmentation by the dimension equality.

Write $\partial v_q=\sum_l v_l D_{lq}$ in this model,
and $D'$ for the given matrix over $T$. By \eqref{eq:semifree-comparison}
the equivalence over $T$ is represented by a chain equivalence
with matrix $U$ and $U_0=U\bmod(x)$ invertible.
Since the differential on $T$ is zero, reduction modulo
$(x^2)$ gives
\eqn{U_0(D\bmod(z_{ia}))\equiv D' U_0\pmod{x^2}.}
Thus some $D_{lq}$ has nonzero coefficient of $x$. In
\eqn{0=(-1)^{|v_l|}\partial D_{lq}
            +\sum_{\nu=1}^h D_{l\nu}D_{\nu q}}
compare the coefficients of the words
\eqn{z_{i_1,1}z_{i_2,2}\cdots z_{i_n,n}}
of length $n$. Differentiating a word contributes only
for the single letter $x$. In each product
of two entries both words have positive length. Thus, after
division by a nonzero scalar and absorption of signs,
\eq{\label{eq:word-rank}
 \mathbf{1}_{i_1=\cdots=i_n}
 =\sum_{k=1}^{n-1}\sum_{\nu=1}^h
 f_{k\nu}(i_1,\ldots,i_k)\,g_{k\nu}(i_{k+1},\ldots,i_n).
}
Here $k$ is the cut between the words and $\nu$ the
intermediate generator.

Contract the indices $i_1,\ldots,i_{n-1}$ successively.
At step $k$ choose $v^{(k)}\in\kappa^N$ annihilating the
at most $h$ remaining linear forms from $f_{k\nu}$. In echelon
form take all free coordinates equal to one, so at most $h$
coordinates vanish. The right hand side of \eqref{eq:word-rank}
becomes zero, whereas the left hand side becomes
\eqn{\left(\prod_{k=1}^{n-1}v^{(k)}_i\right)_{1\le i\le N}}
with at least $N-(n-1)h>0$ nonzero coordinates. For $n=1$
the right hand side is already empty. This proves (1).

For (2) suppose $C+j\ge b_m$. Choose a witness as above
with $p=r+b-e+j-1\ge nt$. This time take
\eqn{S=\kappa\langle z_1,\ldots,z_n\rangle\lra T=\kappa,\qquad
 |z_a|=t\ (a<n),\quad |z_n|=p-(n-1)t,}
with zero differential and the augmentation. Give each letter
weight one modulo $2n+1$. The kernel is free as a right
module on the letters, so $H$ has weight one. Give
$X=U[b]\oplus V[e]$ weights $n,0$, respectively.
Prescribe the split lift with its identity marking on $I$. For
$1\le l\le m$ the weights $n+l,l$ of $K^lX$ are disjoint
from those of $X$. Hence the space of the first $m$ choices
in the graded category is contractible, on $J$ and on $I$,
hence also for the relative problem.

Write $P=U_S[b]$, $Q=V_S[e]$ with the same generator
weights. The map
\eqn{f=\alpha\otm(z_1\cdots z_n):P[j-1]\lra Q}
preserves weights and reduces to zero. Together with the null
homotopy $\eta\otm(z_1\cdots z_n)$ on $I$ it defines a class
$\widetilde f$ in $\pi_{j-1}D_u^S(P,Q)$, with constant zero
reduction as a relative class. It remains nonzero after
forgetting weights. Indeed, restriction to the generators
and projection onto the indicated word on both $J$ and $I$
recover $\widetilde\alpha$.

If $j=0$, the split lift and the fiber of $f[1]:P\ra Q[1]$
with the prescribed splitting given by $\widetilde f[1]$
give the same relative component at stage $m$. An equivalence
over the markings after forgetting weights would give
\eqn{P\lra P\oplus Q\xra{\sim}\operatorname{fib}(f[1])
                      \lra P}
reducing to the identity, with a specified homotopy to the
identity on $I$. This composite is an equivalence by detection
on perfect modules. Write $a$ for this composite, $g$ for
its lift to the fiber and $s$ for the prescribed section.
The marking gives a path $u^*g\simeq s$ over
$\gamma:u^*a\simeq\id$. The composite
\eqn{u^*g\simeq s\xra{(s\gamma)^{-1}}s\,u^*a}
lies over $\gamma$ followed by its inverse. Contracting this
path gives a homotopy over $u^*a$. Thus
$a^*\widetilde f[1]=0$ in the relative group, contradicting
$\widetilde f\ne0$.

If $j\ge1$, use the split lift. Consider the triangular
automorphisms of $P\oplus Q$
\eqn{g\mpt\begin{pmatrix}1&0\\g&1\end{pmatrix}.}
The chosen zero reduction of $\widetilde f$ gives a class
in degree $j-1$ of these automorphisms over the identity of
$X$ and the identity on $I$, with the given compatibility
on $I$ after reduction. Thus we obtain a class in $\pi_j$ of the
relative lift space. After forgetting weights the composite
\eqn{\Omega\mathcal L(X;\lambda)\lra
 \Omega^\infty D_u^S(P,Q),\qquad
 a\mpt \operatorname{pr}_Q a|_P}
uses the marking to give the null homotopy on $I$ and
recovers $\widetilde f$ in degree $j-1$. The class maps to
zero at stage $m$ since it comes from the graded relative
lift space. This proves (2).}

\cor{[Commutative scalar extension]\label{cor:scalar-commutative}
Both assertions of Theorem~\ref{thm:scalar-optimal} hold if
we restrict to commutative $H\kappa$-algebras. In fact it
suffices to allow surjections $S'\ra T'$ of finite dimensional
augmented commutative differential graded $\kappa$-algebras
with augmentation ideals satisfying
\eqn{\m_{S'}^{m+2}=0,\qquad \m_{T'}^2=0.}}

\pf{We first compare the towers for a commutative square of
exact functors between stable $\infty$-categories
\eqn{\xymatrix{
 \cC\ar[r]^-F\ar[d]_A & \cD\ar[d]^B\\
 \cC'\ar[r]_-{F'} & \cD'
 }\qquad BF\simeq F'A,\qquad F\dashv G,\quad F'\dashv G'.}
We have maps of towers
\eq{\label{eq:tower-scalar-change}
 \mathcal L_i^F(X)\lra\mathcal L_i^{F'}(BX)
}
compatible with the map on marked lifts induced by $A$.
Indeed let $\theta:AG\ra G'B$ be adjoint to
$F'AG\simeq BFG\xra{B\varepsilon}B$. Take
$a_0=\theta_X:AY_0\ra Y'_0$. Given $a_i:AY_i\ra Y'_i$
with $p'_iF'a_i\simeq Bp_i$, send a section $s$ of $p_i$
to $F'a_i\ci Bs$. For the induced map $b_i:B(B_i)\ra B'_i$
of fibers the corresponding retractions satisfy
$r'_i F'a_i\simeq b_i B(r_i)$, by the two splittings.
Taking adjoints gives the commutative square
\eqn{\xymatrix@C=42pt{
 AY_i\ar[r]^-{A(r_i^\sharp)}\ar[d]_{a_i}
   & AG B_i\ar[d]^{G'(b_i)\ci\theta_{B_i}}\\
 Y'_i\ar[r]_-{(r'_i)^\sharp} & G'B'_i .
 }}
Taking fibers gives $a_{i+1}$ by \eqref{eq:lift-step}.
These constructions commute with passage to families.
For a marked lift $(Y,\beta)$ the cone $e_i:Y\ra Y_i$
gives the cone $a_i\ci A(e_i)$ over $B\beta$. This proves
compatibility by Lemma~\ref{lem:marked-tower}. For a square
induced pointwise on diagrams the construction commutes with
$u^*$. Taking fibers over the markings gives the same comparison
for the relative towers.

The sufficient bounds follow from Theorem~\ref{thm:scalar-optimal}.
For necessity we use quotients of its two examples. Write
$S\ra T$ for the associative map and $S'\ra T'$ for its
quotient. For $A=-\otm_S S'$ and $B=-\otm_T T'$ the
commutativity on diagrams follows from
\eqn{(M\otm_S S')\otm_{S'}T'\simeq M\otm_S T'
 \simeq (M\otm_S T)\otm_T T'.}
Reduction to $\kappa$ is unchanged. Over a field tensor products of complexes
preserve quasi-isomorphisms in each variable. Symmetric
monoidal localization thus sends our commutative differential
graded algebras to commutative $H\kappa$-algebras
\cite[Proposition~4.1.7.4 and Theorem~7.1.2.13]{ha}.

Suppose $C>b_m$. Keep $n=m+1$, $t=d-1$, $\alpha$, $p$,
$N$ and the generators of the first example. In $S'$ impose
graded commutativity and the relations
\eqn{x^2=xz_{ia}=z_{ia}z_{ja}=0\qquad(1\le i,j\le N,\ 1\le a\le n).}
They are preserved by the differential, since every monomial
of $\partial x$ contains one factor from each column. Besides
$1,x$ a basis consists of
\eqn{z_{i_1a_1}\cdots z_{i_la_l},\qquad
 1\le a_1<\cdots<a_l\le n,\quad 1\le l\le n.}
In particular odd generators square to zero also in
characteristic two. Put $T'=S'/(z_{ia})=\kappa\oplus\kappa x$.
The augmentation ideals have the asserted powers zero and
the kernel is $t$-connective. By \eqref{eq:tower-scalar-change}
the diagram
\eqn{X'=BX=\operatorname{fib}\bigl(
 U_{T'}[b]\xra{\alpha\otm x}V_{T'}[e+1]\bigr)}
has a point at relative stage $m$ over the induced split
lift marked by $\eta\otm x$. Here we use the weight calculation
over $S\ra T$ before passing to the quotient.

Choose $v$ detecting $\widetilde\alpha$ as in
Lemma~\ref{lem:relative-finite-width}. By
Lemma~\ref{lem:marked-detection},
$\mathcal T_v(X',s)$ is obtained from the presentation in the
proof of Theorem~\ref{thm:scalar-optimal} by tensoring with
$T'$. With $h$ generators, independent of $N$, its
differential matrix is
\eqn{xD_0,\qquad 0\ne D_0\in M_h(\kappa),\qquad
 (D_0)_{ij}\in\{0,1,-1\}.}
Take $N>h(2^n-2)$. A relative lift of $X'$ would give a perfect
$S'$-module lifting this presentation. As in that proof,
the filtration of \S\ref{sec:closed-filtration} gives a
semifree model with generators $v_1,\ldots,v_h$ and
\eqn{\partial v_q=\sum_l v_l D_{lq},\qquad D_{lq}\in\m_{S'}.}
Some $D_{lq}$ has nonzero coefficient of $x$. Indeed by
\eqref{eq:semifree-comparison} an equivalence over $T'$ is
represented by a chain homotopy equivalence. Its reduction is
invertible modulo $(x)$, and $x^2=0$, so its constant
matrix intertwines the two matrices of coefficients of $x$.

For these $l,q$ we have
\eqn{0=(-1)^{|v_l|}\partial D_{lq}
            +\sum_{\nu=1}^h D_{l\nu}D_{\nu q}.}
The first term is a nonzero multiple of
$\sum_i z_{i1}\cdots z_{in}$. Retain only the coefficients
of basis monomials involving all $n$ columns. In each product
the columns of the first factor form a nonempty proper subset
$E$ of $\{1,\ldots,n\}$ and those of the second form $E^c$.
The sign of reordering depends only on $E$, since the degrees
are constant in each column. On each subset of columns use
the linear identification
\eqn{z_{i_1a_1}\cdots z_{i_la_l}
 \mpt y_{i_1a_1}\cdots y_{i_la_l},\qquad a_1<\cdots<a_l,}
with monomials in ordinary commuting variables. Absorbing
the signs and the nonzero scalar in the coefficients gives
\eqn{\Phi=\sum_{i=1}^N\prod_{a=1}^n y_{ia}
 =\sum_{\nu=1}^h\ \sum_{\varnothing\ne E\subsetneq\{1,\ldots,n\}}
 f_{\nu E}(y_E)g_{\nu E}(y_{E^c}),}
where $y_E=(y_{ia})_{a\in E,\,1\le i\le N}$ and both factors
vanish at the origin. For $n=1$ the right hand side is zero.
For $n\ge2$ the common zero locus of all the factors over
$\ol\kappa$ has codimension at most $2h(2^n-2)$ by Krull's
height theorem \cite[0BBZ]{sp}. It is contained in the zero locus of
\eqn{\frac{\partial\Phi}{\partial y_{ia}}=\prod_{c\ne a}y_{ic}
             \qquad(1\le i\le N,\ 1\le a\le n).}
The latter is the union of the coordinate subspaces given
by setting two coordinates in each row equal to zero. It
has codimension $2N$, a contradiction.

Finally suppose $C+j\ge b_m$. In the second example impose
graded commutativity and $z_a^2=0$ for $1\le a\le n$,
and take $T'=T=\kappa$. Again the kernel is $t$-connective
and $\m_{S'}^{n+1}=0$. Put $P'=AP$, $Q'=AQ$.
The map
\eqn{f'=Af=\alpha\otm(z_1\cdots z_n):P'[j-1]\lra Q'}
with its specified null homotopy on $I$ gives a nonzero
relative class $\widetilde f'$. Projection on the generators
to the coefficient of $z_1\cdots z_n$, a basis monomial also
for $n=1$, recovers $\widetilde\alpha$.
By \eqref{eq:tower-scalar-change} the equality of components
at stage $m$ for $j=0$ and the vanishing of the class there
for $j\ge1$ pass to the quotient. For $j=0$ an equivalence
of the two marked lifts would give a composite
\eqn{P'\lra P'\oplus Q'\xra{\sim}\operatorname{fib}(f'[1])
       \lra P'}
reducing to the identity and homotopic to the identity on
$I$ by the marking. This is an equivalence by
\S\ref{sec:closed-filtration}, but precomposition kills
$\widetilde f'[1]$ by the prescribed splitting, a contradiction.
For $j\ge1$ projection to the off-diagonal entry with its
null homotopy on $I$ still gives $\widetilde f'$. Thus the
class in $\pi_j$ of the relative lift space is nonzero.
This proves Theorem~\ref{thm:intro-commutative}(2).}

\subsection{Algebraization of diagrams of formal motives}
\label{sec:systems-criterion}
Take $\kappa=\QQ$ and write $c_{\mathrm{fd}}$ for
$c_{\mathrm{fd},\QQ}$. The finite weighted limits above
commute with base change on our rational stable categories.

\thm{[The bound for diagrams of formal motives]\label{thm:local-systems}
Let $A$ be as in \S\ref{sec:existence}, with $\dim A>0$.
Consider all diagrams $X:J\ra\widehat{\cG}_A$ with
$X_i\in\Perf_{[a_i,w_i]}(\widehat R)$ under
\eqref{eq:unit-formal}. The following are equivalent.
\enmt{
\item Every such $X$ comes from a diagram in
$\operatorname{thick}_{\cG_A}(\unitobj_A)$.
\item Every such $X$ comes from a diagram in $\cG_A$.
\item $c_{\mathrm{fd}}(J;a,w)\le2$.
}
If the inequality fails, there are $|\CC|$ pairwise inequivalent
such diagrams, each algebraizable at every fixed order, for
which no diagram over $A$ gives the restrictions at arbitrarily
large orders. For any witness $0\ne\alpha\in[U,V[r]]_J$ with
$r+b-e>2$ in \eqref{eq:finite-rep-width}, the examples may
be chosen to split as
\eqn{(U\otm_\QQ\unitobj[b])\oplus(V\otm_\QQ\unitobj[e])}
on every restriction killing $\alpha$.}

\pf{Take $S=\tau_{\ge0}R$, $T=\widehat R$. Finite projectives
over $A$ are free. By the calculation for the unit in the
proof of Proposition~\ref{prop:degree-one},
\eqn{\pi_0 S\xra{\sim}\pi_0 T=\QQ,\qquad
 \pi_1 S\xra{\sim}\pi_1 T\simeq A^\times\otm_\ZZ\QQ.}
Thus the cofiber is $2$-connective even for singular $A$.
Apply Proposition~\ref{prop:finite-rep-lifts} with $m=0$ and
extend scalars from $S$ to $R$. By \eqref{eq:unit-formal}
we obtain (1) from (3), and (1) implies (2).

To compare with Theorem~\ref{thm:intro-systems}(1), write
$X_{i,0}$ for the closed fiber of $X_i$. Under the two
equivalences with perfect modules, restriction to the closed
fiber is extension of scalars along $T\ra K(\CC)_\QQ$.
Indeed restriction on maps out of the unit induces
\eqn{\Map(\unitobj,X_i)\otm_T K(\CC)_\QQ\lra
           \Map(\unitobj_\CC,X_{i,0}).}
It is an equivalence on the unit, hence on its thick closure
by exactness. Thus, writing the objects also for their
corresponding modules, we have
\eqn{X_i\otm_T\QQ\simeq X_{i,0}\otm_{K(\CC)_\QQ}\QQ.}
The filtration of \S\ref{sec:closed-filtration} identifies
the allowed shifts on the closed fiber with the interval
condition on this complex.

For the converse fix the witness in the statement. Put
$p=r+b-e-1\ge2$. Take the maps
$\beta_\lambda:\unitobj[p]\ra\unitobj$ in the proof of
Theorem~\ref{thm:noneffective}. Define $X_\lambda$ by the
fiber sequence
\eq{\label{eq:finite-rep-fiber}
 X_\lambda\lra U\otm_\QQ\unitobj[b]
 \xra{\alpha\otm\beta_\lambda}
 V\otm_\QQ\unitobj[e+1],
}
where we use $r+b=p+e+1$. At each vertex the middle and
desuspended last terms have the required intervals, and
so does their extension. The splitting assertion follows
from the formula. At each fixed order $j$ use
$\beta_\lambda^{(j)}$ in place of $\beta_\lambda$ to obtain
an algebraization of the restricted diagram.

By Lemma~\ref{lem:finite-rep-detection} choose $L$ finite
with $\alpha|_L\ne0$. Put
\eqn{E=\Map_{\cV_L}(U|_L,U|_L),\qquad
 E'=\Map_{\cV_L}(U|_L,V|_L).}
By \eqref{eq:finite-weighted-pair}, applying $T_{U,L}$ to
the restriction of \eqref{eq:finite-rep-fiber} gives the
fiber of
\eqn{E\otm_\QQ\unitobj[b]\xra{\alpha_*\otm\beta_\lambda}
 E'\otm_\QQ\unitobj[e+1],\qquad
 \alpha_*:E\lra E'[r].}
The image of the identity under $\alpha_*$ is nonzero.
Over $\QQ$ we may decompose this map into identities and
zero maps between shifts of $\QQ$, by taking bases of
homology adapted to its kernel and image. Thus the fiber
is a finite sum of shifts of the unit and of
$\operatorname{cofib}(\beta_\lambda)$, with at least one
summand of the latter type.

Suppose $Y$ over $A$ agreed with $X_\lambda$ at arbitrarily
large orders. Since $T_{U,L}$ commutes with restriction, at
these orders we have
\eqn{T_{U,L}(Y|_L)_{A_j}\simeq T_{U,L}(X_\lambda|_L)_{A_j}.}
For $N=dpn$ choose such $j$ with $N\le d(j+1)-1$ and extend
to $D_N$. A minimal presentation of the sum has only entries
$0,\pm\theta_{\lambda,N}$ as in Theorem~\ref{thm:noneffective},
with at least one nonzero block. The projected coefficient of
$s^N$ in this block has contraction rank $pn^2$. Applying
Lemma~\ref{lem:matrix-order} to the whole sum gives
\eqn{pn^2\le C(dpn+1)\qquad(n\ge1),}
a contradiction. For $\mu\ne\lambda$ projection onto the
differentials indexed by $\lambda,n$ kills every entry for
$\mu$. The degree $p$ conjugacy formula of the lemma preserves
this vanishing, proving inequivalence. For constant intervals
we obtain Theorem~\ref{thm:intro-systems}(1).}

\eg{Take $J$ to be the $\infty$-groupoid of a space $B$ with
$H^r(B,\QQ)\ne0$ for some $r\ge3$. Take $U=V=\QQ$ and
$b=e=0$. The examples of Theorem~\ref{thm:local-systems}
are local systems with fiber $\unitobj^{\oplus2}$, constant
on every pullback on which the chosen cohomology class
vanishes. In particular for $B=(S^1)^r$ we obtain coherent
$\ZZ^r$-actions trivial on every coordinate subtorus of
smaller dimension.}

\eg{\label{eg:fd-gap}
There is a connected countable CW complex $B$ with
\eqn{c_{\mathrm{fd}}(B)=1,\qquad c_{H\QQ}(B)=\infty.}
Start with a circle with generator $t$ and wedge on spheres
$e_{h,j}$ of dimension $h$ for $h\ge3$, $j\ge1$. Choose a
sequence $p_j\in\ZZ[t]$ in which every nonzero polynomial
occurs infinitely often and zero does not occur. For each
$h,j$ attach an $(h+1)$-cell by the class
\eqn{e_{h,j}-p_j(t)e_{h,j+1}}
in the homotopy group of the wedge, using the action of
the fundamental group. The cellular cochains of a rational
local system $(M,T)$, with $t$ acting by $T$, consist of
the circle cochains and the complexes in degrees $h,h+1$
\eqn{\prod_{j\ge1}M\lra\prod_{j\ge1}M,\qquad
 (v_j)_j\mpt (v_j-p_j(T)v_{j+1})_j.}
Indeed the lifts of each attaching map to the universal
cover have these coefficients on the lifted spheres.

For finite dimensional $M$, infinitely many $p_j(T)$ vanish
by the characteristic polynomial after clearing denominators.
Given $(w_j)_j$, let $k\ge j$ be the first such index. The
unique solution of $v_j-p_j(T)v_{j+1}=w_j$ for all $j$ is
\eqn{v_j=\sum_{l=j}^k
     \left(\prod_{a=j}^{l-1}p_a(T)\right)w_l.}
Apply this to the local system of maps between two
representations. Its cohomology in degree $r$ is $[U,V[r]]_B$
by taking sections. The circle contributes a nonzero class
in degree one for constant coefficients.

For $M=\QQ(t)$ with $T$ multiplication by $t$ take
\eqn{v_1=1,\qquad v_{j+1}=v_j/p_j(t).}
This gives a nonzero class in each degree $h\ge3$.
Take maps from the constant $\QQ$ to this local system in
Theorem~\ref{thm:connectivity-dimension}.}

Let $J$ be a finite poset. Denote by $E_i(M)$ the diagram
supported at $i$ with value $M$. For $i<j$ put
\eqn{K_{ij}=C_*\bigl(N[i,j],
 N(i,j]\cup N[i,j)\,;\,\QQ\bigr).}
Here $N$ denotes the nerve. Removing the two endpoints
of a chain gives the augmented chain complex of $(i,j)$
shifted by two, up to the sign of the differential. Thus
$H_rK_{ij}=\widetilde H_{r-2}(N(i,j),\QQ)$, with
$\widetilde H_{-1}(\varnothing,\QQ)=\QQ$.

\prop{[Intervals]\label{thm:interval}
For a nonempty finite poset $J$ we have
\eqn{c_{\mathrm{fd}}(J)=c_{H\QQ}(J)=
 \max\bigl(\{0\}\cup\{r:H_rK_{ij}\ne0\text{ for some }i<j\}\bigr).}
More generally,
\eqn{c_{\mathrm{fd}}(J;a,w)=
 \max\bigl(\{w_i-a_i:i\in J\}\cup
 \{w_i-a_j+r:i<j,\ H_rK_{ij}\ne0\}\bigr).}
Suppose $A$ is regular. On $[i,j]$ let $X$ be a diagram of
formal motives supported at the two endpoints with values
identified with the unit. Its boundary determines linear maps
\eqn{\beta_r:H_rK_{ij}\lra\pi_{r-1}\widehat R.}
Then $X$ comes from a diagram in $\cG_A$ if and only if
all composites
\eqn{H_rK_{ij}\xra{\beta_r}\pi_{r-1}\widehat R
                      \lra Q_{A,r-1}\qquad(r\ge3)}
vanish. One may then take a lift with the same support
and the unit at both endpoints.}

\pf{On the interval define the exact functor
\eqn{tZ=\operatorname{cofib}\bigl(\colim_{[i,j)} Z\lra Z_j\bigr).}
The cofiber of the left Kan extension from $[i,j)$ to $Z$
is $E_j(tZ)$. Hence $t$ is left adjoint to $E_j$. Moreover,
\eqn{tE_i(M)\simeq K_{ij}\otm_\QQ M,\qquad tE_j(M)\simeq M.}
Indeed the simplicial replacement computing the colimit on
$[i,j]$ has one copy of $M$ for each chain starting at $i$,
and quotienting by the replacement for $[i,j)$ retains just
the chains ending at $j$. This gives
\eq{\label{eq:interval-mapping}
 \Map(E_i(M),E_j(N))\simeq\Map(K_{ij}\otm_\QQ M,N).
}
Extension by zero from the interval is fully faithful, being
right Kan extension to $J_{\ge i}$ followed by left Kan
extension to $J$. For $i=j$ the mapping spectrum is
$\Map(M,N)$, and for $i\not\le j$ it is zero by left Kan
extension from $J_{\ge i}$.

Over $\QQ$, every representation of $J$ has a finite
filtration by representations supported at single vertices,
by removing maximal vertices. Applying \eqref{eq:interval-mapping}
gives the formula for $c_{\mathrm{fd}}$. With intervals, the
factors of $U,V$ at $i,j$ retain their supports, so
$b-e\le w_i-a_j$. Taking these single vertex representations
with $b=w_i$, $e=a_j$ gives equality for every contributing
pair. To compute
$c_{H\QQ}$, filter any bimodule in the same way on
$J^{\op}\times J$. A factor supported at $(i,j)$ with
value $W$ has the form
\eqn{(u,v)\mpt\Hom_\QQ(E_i(\QQ)_u,E_j(W)_v).}
Its degree $r$ cohomology in \eqref{eq:connectivity-dimension}
is $[E_i(\QQ),E_j(W)[r]]_J$ by the adjunction in the proof
of Theorem~\ref{thm:connectivity-dimension}. The same formula
\eqref{eq:interval-mapping} applies for arbitrary $W$.
This gives the asserted equality.

Now take the boundary of
\eqn{E_j(\unitobj)\lra X\lra E_i(\unitobj)
                  \xra{\partial}E_j(\unitobj)[1].}
By \eqref{eq:interval-mapping} it corresponds to
$\beta:K_{ij}\otm_\QQ\unitobj\ra\unitobj[1]$.
Since $K_{ij}$ splits over $\QQ$ as a finite sum of its
shifted homology groups, the components $\beta_r$ determine
its homotopy class. If the indicated composites vanish, all
components lift, including $r=1,2$ by the isomorphisms on
$\pi_0,\pi_1$. Forming the fiber of the lifted boundary
gives an algebraization.

Conversely take $z:\QQ[r]\ra K_{ij}$ representing a homology
class. For an arbitrary diagram $Z$ form the cartesian square
\eqn{\xymatrix{
 t_zZ\ar[r]\ar[d]&tZ\ar[d]\\
 Z_i[r]\ar[r]^-{z\otm\id}&K_{ij}\otm_\QQ Z_i ,
 }}
where the right arrow is induced by $Z\ra E_i(Z_i)$.
This construction commutes with completion. Applying $t$
to the triangle defining $\partial$ gives
\eqn{t_zX\simeq
 \operatorname{fib}(\unitobj[r]\xra{\beta_r(z)[1]}\unitobj[1])
 \simeq\operatorname{cofib}(\beta_r(z)).}
Any algebraization of $X$ therefore algebraizes this
cofiber, even if its other vertices are nonzero before
completion. Theorem~\ref{thm:four} for weights $0,r$ gives
the required vanishing when $r\ge3$.}

\subsection{Algebraization with a prescribed restriction}
\label{sec:relative-systems}
Take $\kappa=\QQ$ and put $S=\tau_{\ge0}R$, $T=\widehat R$.
We write $c_{\mathrm{fd}}$ as before. Fix $B:I\ra\Perf(S)$.
A marking of $X:J\ra\Perf(T)$ is an equivalence
$\ell:B_T\xra{\sim}u^*X$, where $B_T=B\otm_S T$.
Equivalences of marked diagrams are taken over this fixed $B$,
including the homotopy identifying the markings. Write
$B_R=B\otm_S R$ as a diagram in $\cG_A$. By an algebraization
of $(X,\ell)$ we mean a diagram $Y:J\ra\cG_A$ with equivalences
$h:B_R\xra{\sim}u^*Y$, $g:cY\xra{\sim}X$ and a triangle with a specified homotopy
\eqn{\xymatrix{
 B_T\ar[rr]^-{c h}\ar[dr]_{\ell}&&u^*cY\ar[dl]^{u^*g}\\
 &u^*X .
 }}
We use \eqref{eq:unit-formal} and the canonical identification
$cB_R\simeq B_T$. At order $j$ we require this triangle after
restriction to $A_j$.

\thm{[Algebraization with a prescribed restriction]
\label{thm:relative-systems}
Let $A$ be as in \S\ref{sec:existence}, with $\dim A>0$.
Consider all $B,X,\ell$ as above with
$X_i\in\Perf_{[a_i,w_i]}(T)$. The following are equivalent.
\enmt{
\item Every $(X,\ell)$ lifts to $\Perf(S)$ with the prescribed
restriction $B$ and with the same intervals.
\item Every $(X,\ell)$ admits an algebraization in $\cG_A$.
\item $c_{\mathrm{fd}}(u;a,w)\le2$.
}
If the inequality fails, one can fix a split $B$ and find
$|\CC|$ pairwise inequivalent marked diagrams, each algebraizable
at every fixed order, for which no single $(Y,h)$ gives the
marked restrictions at arbitrarily large orders. If a witness
in \eqref{eq:relative-finite-width} with $r+b-e>2$ maps to zero
in $[U,V[r]]_J$, one can take the same split $X$ throughout.}

\pf{The cofiber of $S\ra T$ is $2$-connective by the proof
of Theorem~\ref{thm:local-systems}. For $i\in I$ we have
\eqn{B_i\otm_S\QQ\simeq X_{u(i)}\otm_T\QQ,}
so $B_i$ has the interval assigned to $u(i)$. Apply
Proposition~\ref{prop:relative-finite-lifts} with $m=0$ to
obtain (1) from (3). Extending scalars to $R$ gives (2).

Suppose $C=c_{\mathrm{fd}}(u;a,w)>2$. Take
\eqn{0\ne\widetilde\alpha=(\alpha,\eta)\in\pi_{-r}D_u(U,V),
 \qquad p=r+b-e-1\ge2,}
where $\eta$ is a null homotopy of $u^*\alpha$. For a
representation $U$ write $U_S=U\otm_\QQ S$ and similarly
for $T$. Take the maps $\beta_\lambda$ of the proof of
Theorem~\ref{thm:noneffective} and put
\aln{B&=u^*(U_S[b]\oplus V_S[e]),\\
 X_\lambda&=\operatorname{fib}\bigl(
 U_T[b]\xra{\alpha\otm\beta_\lambda} V_T[e+1]\bigr).}
The homotopy $\eta\otm\beta_\lambda$ gives a splitting
$\ell_\lambda:B_T\xra{\sim}u^*X_\lambda$. The intervals are
preserved under extensions. At order $j$ take
$\beta^{(j)}_\lambda\in\pi_p R$ as above. Tensoring a
homotopy $\beta^{(j)}_\lambda|_{A_j}\simeq\beta_{\lambda,j}$
with $(\alpha,\eta)$ gives both the comparison of fibers and
the compatibility
\eqn{\eta\otm\bigl(\beta^{(j)}_\lambda|_{A_j}\bigr)
       \simeq\eta\otm\beta_{\lambda,j}}
of the splittings over $I$. If $\alpha$ is null, a null
homotopy on $J$ identifies all the underlying diagrams
with $U_T[b]\oplus V_T[e]$.

Choose $v:L'\ra L$ detecting $\widetilde\alpha$ by
Lemma~\ref{lem:relative-finite-width}. In
\eqref{eq:relative-weighted-test} use $\kappa=\QQ$,
$P=\unitobj[b]$, $Q=\unitobj[e+1]$. For $Y$ take $s$ induced
by $h$ on the first summand, and for $X_\lambda$ use
$\ell_\lambda$. This construction commutes with completion
and with restriction to each order, also for arbitrary $Y$
in $\cG_A$. Lemma~\ref{lem:marked-detection} gives
\eqn{\mathcal T_v(X_\lambda,s)\simeq
 \operatorname{fib}\bigl(E\otm_\QQ\unitobj[b]
 \xra{(\widetilde\alpha|_v)_*\otm\beta_\lambda}
 D_v(U,V)\otm_\QQ\unitobj[e+1]\bigr).}
The coefficient map sends $\id$ to the nonzero class
$\widetilde\alpha|_v$.

Splitting the coefficient map in \eqref{eq:relative-weighted-fiber}
on homology gives finite families of integers $c_i,d_j$ with
\eqn{\mathcal T_v(X_\lambda,s)\simeq
 \bigoplus_i\unitobj[c_i]\oplus
 \bigoplus_j\operatorname{cofib}(\beta_\lambda)[d_j],}
where the second family is nonempty. A fixed $(Y,h)$ agreeing
at arbitrarily large orders would give a single object
$\mathcal T_v(Y,s)$ agreeing there with this entire sum.
At $N=dpn$ a nonzero block has projected contraction rank
$pn^2$ as in Theorem~\ref{thm:local-systems}, contradicting
the bound $O(N+1)$ of Lemma~\ref{lem:matrix-order}. The
projection kills all blocks for $\mu\ne\lambda$. The degree
$p$ conjugacy formula of the lemma therefore distinguishes
the sums and hence the marked diagrams. This proves
Theorem~\ref{thm:intro-marked}(2).}

\prop{[Marked lifts on a rationally acyclic space]\label{thm:acyclic-marked}
Let $F:\cC\ra\cD$ be an exact functor between rational
stable $\infty$-categories. Fix $Z\in\cC$ and put
\eqn{E=\End_{\cC}(Z),\qquad E'=\End_{\cD}(FZ),\qquad
 L=\operatorname{fib}(E\ra E').}
Suppose the kernel of $\pi_0 E\ra\pi_0 E'$ is nilpotent
and this homomorphism reflects units. Let $u:I\ra J$ be
a map of spaces with $i_0\in I$, $J$ connected and
$\widetilde H_*(J,\QQ)=0$. On $J$ take the constant diagram
$FZ$, and on $I$ the constant lift $Z$ with marking
$\ell:I\ra\operatorname{Aut}(FZ)$. Put
\eq{\label{eq:normalized-mark}
 a(i)=\ell(i_0)^{-1}\ell(i)-1,\qquad
 a_r:\widetilde H_r(I,\QQ)\lra\pi_r E'\quad(r\ge0),
}
where $a_r$ is induced by the pointed map $a:I\ra\Omega^\infty E'$.
Here $\operatorname{Aut}$ denotes the space of equivalences.
There is a marked lift if and only if every composite
\eqn{\widetilde H_r(I,\QQ)\xra{a_r}\pi_r E'
           \lra\operatorname{coker}(\pi_r E\ra\pi_r E')}
vanishes. After choosing one lift, the space of marked lifts
is equivalent to
\eqn{\Omega^\infty\Map_{\mathrm{Sp}}
              (\Sigma^\infty(I,i_0),L),}
where the suspension spectrum is reduced.}

\pf{Write $x=u(i_0)$. For a local system $W$ of rational
spectra on $J$ with trivial monodromy on homotopy groups,
evaluation gives
\eq{\label{eq:acyclic-evaluation}
 \lim_J W\xra{\sim}W_x .
}
Indeed each homotopy layer is constant and the assertion on
that layer follows from rational acyclicity. Apply this first
to the finite intervals $\tau_{\le b}\tau_{\ge l}W$ and then
pass to the Postnikov limit in $b$. For degree $l$ it suffices
to use $\tau_{\ge l}W$, since limits preserve the upper
bound $l-1$ on the remaining term.

A lift consists of $Y:J\ra\cC$, equivalences
$h:Z\simeq u^*Y$, $k:FY\simeq FZ$, and a homotopy
$(u^*k)Fh\simeq\ell$. Identify $Y_x$ with $Z$ by $h_{i_0}$.
The monodromy of $Y$ has image in $1+N$, where
$N=\ker(\pi_0 E\ra\pi_0 E')$, since $FY$ is constant up to
equivalence. We have
\eqn{(1+N^b)/(1+N^{b+1})\simeq (N^b/N^{b+1},+)
                  \qquad(b\ge1).}
Every homomorphism from $\pi_1(J,x)$ to a rational vector
space vanishes. By nilpotence the monodromy is trivial.
Apply \eqref{eq:acyclic-evaluation} to $\Map_{\cC}(Z,Y)$.
The equivalence $h_{i_0}$ extends to an equivalence of
the constant diagram $Z$ with $Y$, with contractible space
of choices. Indeed evaluation is an equivalence on mapping
spaces and $J$ is connected.

In this trivialization $h$ is a pointed map to
$\operatorname{Aut}(Z)$ and $k$ is determined by $k_x$, by
\eqref{eq:acyclic-evaluation}. For any group space $G$ the
equivalence
\eqn{\operatorname{map}(I,G)\simeq
 G\times\operatorname{map}_*((I,i_0),(G,1)),\quad
 f\mpt(f(i_0),f(i_0)^{-1}f)}
separates the condition on $k_x$ from the pointed condition.
Taking the homotopy fiber over $\ell$ fixes $k_x$ up to
contractible choice. Since $\pi_0 E\ra\pi_0 E'$ reflects
units, translation by $-1$ now identifies the lift space with
\eqn{\operatorname{fib}_a\left(
 \operatorname{map}_*(I,\Omega^\infty E)\lra
 \operatorname{map}_*(I,\Omega^\infty E')\right).}
Indeed on every component of $I$ a preimage of an invertible
element is invertible. This proves the assertion about the
space. For a rational spectrum $V$ we have
\eqn{[\Sigma^\infty(I,i_0),V]=
 \prod_{r\ge0}\Hom_\QQ(\widetilde H_r(I,\QQ),\pi_rV)}
by \cite[Theorem~7.1.2.13]{ha} and splitting complexes over
$\QQ$. The criterion follows by lifting the linear maps. This also
proves the criterion \eqref{thm:intro-acyclic}.}

\cor{[All markings of a split diagram]\label{cor:acyclic-units}
Let $A$ be as in \S\ref{sec:existence}, and take $u,I,J$
as in Proposition~\ref{thm:acyclic-marked}. Put
$Z=\bigoplus_{\alpha=1}^s\unitobj_A[b_\alpha]$ and let
$\ell$ be any marking of the constant diagram $cZ$ by $Z$ on $I$.
It algebraizes in $\cG_A$ if and only if, for every
$r\ge0$ and every matrix entry $(\beta,\alpha)$ with
$p=r+b_\alpha-b_\beta\ge2$, we have
\eq{\label{eq:mark-matrix}
 \widetilde H_r(I,\QQ)\xra{(a_r)_{\beta\alpha}}
 \pi_p\widehat R\lra Q_{A,p}\quad\text{zero}.
}
Here $a_r$ is given by \eqref{eq:normalized-mark} and we use
$Q_{A,p}=\operatorname{coker}(\pi_pR\ra\pi_p\widehat R)$
also for singular $A$.}

\pf{Apply Proposition~\ref{thm:acyclic-marked} to $F=c$. Let
$m_b$ be the multiplicity of the shift $b$. Since $\widehat R$
is connective, $\pi_0\End(cZ)$ is block triangular. As
$\pi_0 R\simeq\pi_0\widehat R=\QQ$, the composite
\eqn{\pi_0\End(Z)\lra\pi_0\End(cZ)
       \xra{\operatorname{diag}}\prod_b M_{m_b}(\QQ)}
is the diagonal block map, in particular a ring homomorphism.
Its kernel has $s$-th power zero. Indeed a composable string
of $s$ off-diagonal blocks visits some shift twice. The
intervening product is diagonal and vanishes after completion,
hence vanishes. Thus completion reflects units and has
nilpotent kernel.

The $(\beta,\alpha)$ entry in degree $r$ is the map
$\pi_p R\ra\pi_p\widehat R$. It is surjective for $p\le1$
by connectivity of the target and the proof of
Theorem~\ref{thm:local-systems}. This gives \eqref{eq:mark-matrix}.}

\cor{[A prescribed identification on the boundary]
\label{cor:boundary-systems}
Let $A$ be as in Theorem~\ref{thm:relative-systems}.
Let $M$ be a compact connected oriented smooth $n$-manifold
with nonempty boundary, $n\ge1$. Take a finite smooth triangulation
of the pair and regard $u:\partial M\ra M$ as a map of
$\infty$-groupoids. For the constant interval $[0,w]$ the
bound in Theorem~\ref{thm:relative-systems} is
\eqn{n+w\le2.}
When it fails the examples can all have the same constant
underlying diagram $\unitobj[w]\oplus\unitobj$.

Suppose further that $M$ is a rational
homology ball and $p=n+w-1\ge2$. Take the constant diagrams
$X=T[w]\oplus T$ and $B=S[w]\oplus S$ with marking
\eqn{\ell_\theta=\begin{pmatrix}1&0\\\theta&1\end{pmatrix},
 \qquad
 \theta\in H^{n-1}(\partial M,\QQ)\otm_\QQ\pi_p T.}
Then $(X,\ell_\theta)$ admits an algebraization in $\cG_A$
if and only if
\eq{\label{eq:boundary-shear}
 \delta\theta=0\quad\text{in}\quad
 H^n(M,\partial M;\QQ)\otm_\QQ Q_{A,p},
}
where $\delta$ is the connecting homomorphism followed by
projection on the second factor.}

\pf{Taking sections of the local system of maps gives
\eqn{\pi_{-r}D_u(U,V)
 \simeq H^r(M,\partial M;U^\vee\otm_\QQ V).}
The relative cellular cochains vanish above $n$. The oriented
dual cells of simplices off the boundary identify relative
cochains in degree $i$ with chains in degree $n-i$ of the
dual complex, a deformation retract of the interior. Thus
$H^n(M,\partial M;\QQ)\simeq\QQ$ by the fundamental class.
In the exact sequence
\eqn{0\lra H_n(M,\QQ)\lra H_n(M,\partial M;\QQ)
 \xra{\partial}H_{n-1}(\partial M,\QQ)}
the relative fundamental class maps to the sum of the oriented
fundamental classes of the boundary components. Hence
$H^n(M,\QQ)=0$. Taking $U=V=\QQ$, $b=w$, $e=0$ attains
the bound with a witness vanishing absolutely. Apply
Theorem~\ref{thm:relative-systems}.

For a rational homology ball the connecting map induces
$\widetilde H^{n-1}(\partial M,\QQ)\simeq H^n(M,\partial M;\QQ)$.
Normalizing the marking subtracts its value at the base
point. For $n=1$ this removes the constant part of a function
on the two endpoints. In all dimensions \eqref{eq:mark-matrix}
therefore reduces to \eqref{eq:boundary-shear}.

For regular $A$ we give also a detection by a single object.
The two complexes in
\eqref{eq:relative-weighted-fiber} for the constant
representation are
\eqn{C^*(M;\QQ)\simeq\QQ,\qquad
 C^*(M,\partial M;\QQ)\simeq\QQ[-n].}
We can use the finite triangulation for $v$ since the maps
between constant diagrams compute simplicial cochains there.
In fact the off-diagonal entry on the boundary belongs to
\eqn{\pi_0\bigl(C^*(\partial M;\QQ)\otm_\QQ T[-w]\bigr)
 \simeq\bigoplus_i H^i(\partial M;\QQ)\otm_\QQ\pi_{w+i}T.}
Write $\partial\theta$ for the connecting class before
projection, viewed in $\pi_p T$ by the orientation.
Apply the pullback in the proof of
Lemma~\ref{lem:marked-detection} to the section $(1,\theta)$.
Writing $C_M,C_{\partial M},C_{M,\partial M}$ for the rational
cochain complexes, we obtain the fiber of
\eqn{C_M\otm_\QQ T[w]\xra{u^*}C_{\partial M}\otm_\QQ T[w]
 \xra{\theta\cdot}C_{\partial M}\otm_\QQ T
 \xra{\delta} C_{M,\partial M}\otm_\QQ T[1].}
The middle arrow is multiplication by the boundary class.
Evaluating at $1$ gives $\pm\partial\theta$, also for $n=1$.
Thus
\eqn{\mathcal T_v(X,s)\simeq
 \operatorname{fib}\bigl(\unitobj[w]
 \xra{\ \pm\partial\theta\ }\unitobj[1-n]\bigr)
 \simeq\operatorname{cofib}(\partial\theta)[-n].}
An algebraization gives an algebraization of this object.
After shifting, its two weights are $0,p+1$. Applying
Theorem~\ref{thm:four} with $q=p-2$ proves necessity.

Conversely suppose \eqref{eq:boundary-shear} holds over any
$A$. Put $H^i_D(W)=H^i(D,\QQ)\otm_\QQ W$ for a space or
pair $D$. Consider the exact rows
\eqn{\xymatrix@C=12pt{
 H^{n-1}_M(\pi_p R)\ar[r]\ar[d]&
 H^{n-1}_{\partial M}(\pi_p R)\ar[r]^-\partial\ar[d]&
 H^n_{(M,\partial M)}(\pi_p R)\ar[r]\ar[d]&0\\
 H^{n-1}_M(\pi_p T)\ar[r]^-{u^*}&
 H^{n-1}_{\partial M}(\pi_p T)\ar[r]^-\partial&
 H^n_{(M,\partial M)}(\pi_p T)\ar[r]&0 .
}}
Lift $\partial\theta$ to the top row, then to a boundary
class $\theta_A$ there. Thus $\theta-\bar\theta_A=u^*\gamma$
for some $\gamma\in H^{n-1}_M(\pi_p T)$. On the constant
diagram $\unitobj_A[w]\oplus\unitobj_A$ take
$h=\ell_{\theta_A}$ and $g=\ell_\gamma$. The equality
\eqn{(u^*g)c h=\ell_{u^*\gamma+\bar\theta_A}=\ell_\theta}
in the homotopy category supplies the required homotopy.}

\subsection{Diagrams with constant geometric vertices}\label{sec:curve-diagrams}

Keep $A$ as in \S\ref{sec:existence} with $\dim A>0$.
Write $\widehat P=c\underline P$ for the constant system
attached to a motive over $\QQ$ or $\CC$. We first give a
lower bound depending on the degrees of Hochschild homology.
In particular the constant two in Theorem~\ref{thm:relative-systems}
does not give the same range for all geometric generators.

\prop{[Two geometric terms]\label{prop:geometric-witness}
Let $M,N\in\cG_\QQ$ and suppose
\eqn{0\ne z\in\pi_{-s}H_\QQ(M^\vee\otm N),\qquad
 \mathsf Bz=0.}
Take a witness $0\ne\widetilde\alpha=(\alpha,\eta)
\in\pi_{-r}D_u(U,V)$ in \eqref{eq:relative-finite-width},
with $U,V$ supported in degrees $b,e$. If
\eq{\label{eq:geometric-bound}
 r+b-e+s>2,}
there are $|\CC|$ pairwise inequivalent marked diagrams
fitting into triangles
\eqn{V\otm_\QQ\widehat N[e]\lra X\lra
 U\otm_\QQ\widehat M[b]\lra V\otm_\QQ\widehat N[e+1].}
The marking is a splitting over $I$, with the two terms
lifted constantly. The triangles split on the closed fiber
compatibly with the marking. No single marked diagram in
$\cG_A$ realizes the restrictions of any one of them at
arbitrarily large orders, even after forgetting the
filtration. If $r>0$ the triangles split at each vertex.}

\pf{We use the construction in Proposition~\ref{prop:pure-extension}
in degree $q=r+b-e-1$ instead of degree $-1$. Put
$p=q+s\ge2$. Applied to $z$, the orbit construction
\eqref{eq:norm-connes} gives, for $a\in\mathfrak m A_j$,
\eqn{\xi_j(a)\in\pi_{1-s}K_{A_j}((M^\vee\otm N)_{A_j}),
 \qquad h_{A_j/\QQ}(\xi_j(a))=c'\,z\otm da}
with $c'\in\QQ^\times$. The calculation uses only
$\mathsf Bz=0$ and the degree of $z$ for the sign. With
the arc and independent coefficients of that proposition
take a Milnor lift $\beta_\lambda:\widehat M[q]\ra\widehat N$
of the compatible classes
\eqn{\sum_{n=1}^j\sum_{i=1}^{n^2}
 \xi_j(b_{\lambda ni1}u_0^n)\prod_{l=2}^p[b_{\lambda nil}],
 \qquad u_0\in\mathfrak m,\quad u_0\mpt s_0^d.}
Here $s_0$ denotes the parameter of the arc, to distinguish
it from the index $s$. The degree is $1-s+p-1=q$.
Since $q+e+1=b+r$, we have
\eqn{\beta_\lambda[e+1]:\widehat M[b+r]\lra\widehat N[e+1].}
Let $X_\lambda$ be the fiber of the composite
\eqn{U\otm_\QQ\widehat M[b]\xra{\alpha\otm1}
 V\otm_\QQ\widehat M[b+r]\xra{1\otm\beta_\lambda[e+1]}
 V\otm_\QQ\widehat N[e+1].}
Use $\eta$ to split it over $I$. The closed restriction
of $\beta_\lambda$ is null, and when $r>0$ every vertex
restriction of $\alpha$ is null. These null homotopies give
the stated splittings.

Take a finite pair $v:L'\ra L$ detecting $\widetilde\alpha$
by Lemma~\ref{lem:relative-finite-width}. Let $s_\lambda$
be the section over $L'$ and $E=\Map_{\cV_L}(U,U)$.
Lemma~\ref{lem:marked-detection} gives
\eqn{\mathcal T_v(X_\lambda,s_\lambda)\simeq
 \operatorname{fib}\bigl(E\otm_\QQ\widehat M[b]
 \xra{(\widetilde\alpha|_v)_*\otm\beta_\lambda[e+1]}
 D_v(U,V)\otm_\QQ\widehat N[e+1]\bigr).}
The map $E\ra D_v(U,V)[r]$ sends the identity to the
nonzero restricted witness. Splitting on homology gives a
finite sum of shifts of $\widehat M,\widehat N$ and
$\operatorname{cofib}(\beta_\lambda)$, with at least one
cofiber. On the arc the first two have free realizations
over $\Lambda_{D_m}$ with zero differential. The differential
of the sum has pure form degree $p$. For a nonzero entry
of $z$, project the coefficient of $s_0^{dn}$ at order $m=dn$
to the block $\lambda,n$. Up to a nonzero scalar we obtain
\eqn{\sum_{i=1}^{n^2} db_{\lambda ni1}\wedge
                  \bigwedge_{l=2}^p d\log b_{\lambda nil}.}
Its contraction rank is $pn^2$. For each $n$ take one of
the asserted orders $j\ge n$, so $m=dn\le d(j+1)-1$.
Agreement would give a fixed algebraic object after applying
$\mathcal T_v$ and hence, by Lemma~\ref{lem:matrix-order},
\eqn{pn^2\le C(dn+1)}
with $C$ independent of $n$, a contradiction. The
degree $p$ conjugacy formula there distinguishes the
different $\lambda$, since the projection kills all
entries belonging to another index. The finite construction
uses only the diagram and the first summand of the specified
splitting over $I$.}

\cor{\label{cor:hochschild-width}
Let $P$ be a summand of the motive of a smooth projective
variety over $\QQ$ with $H_\QQ(P)\ne0$. Write $h$ for
the difference between the highest and lowest degrees
of its Hochschild homology. Suppose every marked diagram
which is an extension of two terms as in
Proposition~\ref{prop:geometric-witness}, with $M=N=P$
and shifts allowed to coincide, algebraizes with the
prescribed splitting. Then
\eqn{c_{\mathrm{fd}}(u;a,w)+h\le2.}}

\pf{Take $M=N=P$ and a nonzero map from the highest group
to the lowest. The Connes operator vanishes by Hodge to
de Rham degeneration, also on the dual and tensor product.
Apply Proposition~\ref{prop:geometric-witness} with $s=h$.}

We first obtain an exact bound for extensions with specified
end terms. For pointwise perfect rational diagrams $P,Q$
whose homology at $i$ lies in $[a_i,w_i]$, consider
\eq{\label{eq:framed-extension}
 Q\otm_\QQ\widehat N\lra X\lra P\otm_\QQ\widehat M
 \lra Q\otm_\QQ\widehat N[1]
}
with a splitting over $I$. We fix the end terms over $A$
using $\underline N,\underline M$ and require the splitting
to lift.

\thm{[Extensions by curve motives]\label{thm:curve-extensions}
Suppose $M,N$ are summands of motives of smooth projective
varieties over $\QQ$. Assume that $L=M^\vee\otm N$ satisfies
\eqn{\pi_iH_\QQ(L)=0\quad(i<-1),\qquad
       \pi_{-1}H_\QQ(L)\ne0.}
Assume also that there are smooth projective connected
complex curves $C_i$ and maps $U_\CC(C_i)\ra L_\CC$
inducing a surjection
\eqn{\bigoplus_i H^1(C_i,\sO_{C_i})\twoheadrightarrow
                         \pi_{-1}H_\CC(L_\CC).}
Every triangle \eqref{eq:framed-extension}
algebraizes with its splitting if and only if
\eqn{c_{\mathrm{fd}}(u;a,w)\le1.}
This holds in particular for $M=\unitobj_\QQ$ and $N=U_\QQ(C)$
for a smooth projective geometrically connected curve $C/\QQ$
of positive genus. Beyond the bound the counterexamples
persist without the filtration as marked diagrams in $\cG_A$.}

\pf{Put $T=K^\wedge(\underline L)$. The closed spectrum
is connective, being a summand of the $K$-theory of a
smooth projective complex variety. Theorem~\ref{thm:rigidity}
gives connective transition fibers. Hence
\eqn{\pi_0K_{A_j}(\underline L_j)
 \twoheadrightarrow\pi_0K_{A_{j-1}}(\underline L_{j-1}),
 \qquad\pi_{-1}T\simeq\lim\nolimits_j^1
     \pi_0K_{A_j}(\underline L_j)=0.}
Thus $T$ is connective. Retain finitely many curves giving
the surjection in the hypothesis and extend their maps
constantly to $A$. Then
\eqn{\bigoplus_i U_A((C_i)_A)\lra\underline L}
satisfies \eqref{eq:cover}. Every closed class lifts
constantly, so Corollary~\ref{cor:curves} gives a surjection
$\pi_0K_A(\underline L)\ra\pi_0T$.
Thus
\eqn{F=\operatorname{cofib}\bigl(\tau_{\ge0}K_A(\underline L)
                         \ra T\bigr)}
is $1$-connective. By duality at each pair of vertices and
\eqref{eq:relative-mapping}, the connecting map together with
its null homotopy on $I$ gives a class in the middle group of
the exact sequence
\aln{\pi_0D_u\bigl(P,Q\otm_\QQ
     (\tau_{\ge0}K_A(\underline L))[1]\bigr)
 &\lra\pi_0D_u(P,Q\otm_\QQ T[1])\\
 &\lra\pi_0D_u(P,Q\otm_\QQ F[1]).}
If $c_{\mathrm{fd}}(u;a,w)\le1$, the last group vanishes.
Indeed each layer of $F[1]$ has degree $t\ge2$, so apply
Lemma~\ref{lem:relative-finite-width}. The groups in degree
one stabilize by the same estimate for $t-1>1$, and $Q$
is pointwise perfect. Lift the class, compose with the
connective cover map and take the fiber over $A$. This lifts
the extension and the splitting.

Conversely take $s=1$ in Proposition~\ref{prop:geometric-witness},
using degeneration as in Corollary~\ref{cor:hochschild-width}.
For a curve the identity supplies the required map. This proves
(1) of Theorem~\ref{thm:intro-curves} for the constant intervals.}

We now allow all arrows between the vertices. Let $\mathcal A$
be the full subcategory of $\cG_\CC$ of summands $P$ of
finite sums of motives of smooth projective complex varieties
such that
\eqn{\pi_i H_\CC(P)=0\qquad (|i|>1).}
The condition is on $P$ alone. This includes all summands
of sums of curve motives, without restriction on the genera.
For $X:J\ra\widehat{\cG}_A$
write $X_0$ for its closed diagram. Fix $B:I\ra\cG_\CC$
and an equivalence $\ell:\widehat B\xra{\sim}u^*X$.

\thm{[Constant geometric vertices]\label{thm:constant-curves}
Fix $u$ and vary $B,X,\ell$, requiring each $X_i$ to be
equivalent to the constant lift of an object of $\mathcal A$.
The following conditions are equivalent.
\enmt{
\item Every such $X$ admits an equivalence
$\phi:\widehat{X_0}\xra{\sim} X$ reducing to the identity,
with $(u^*\phi)\widehat{\ell_0}\simeq\ell$ compatibly
with the closed identification.
\item Every such $X$ algebraizes over $\underline B$ with
the marking $\ell$ in $\cG_A$.
\item $c_{\mathrm{fd}}(u)\le0$.
}
If (3) fails, one may use only finite sums of the constant
motive of a single fixed smooth projective geometrically
connected curve over $\QQ$ of positive genus. The same is
true with its degree one Chow summand if the curve has a
rational point.}

\pf{Condition (1) implies (2) by taking $\underline{X_0}$.
If (3) fails choose $r>0$ and a witness in
\eqref{eq:relative-finite-width} with $b=e=0$.
For the indicated curve motive, or its degree one part,
the extreme degrees are $1$ and $-1$. Take $M=N$ equal to
this motive and $s=2$ in Proposition~\ref{prop:geometric-witness}.
All vertices split. Thus (2) implies (3).

Assume (3). We give the argument for lifting the closed
identity. Put $Y=\widehat{X_0}$ and fix the map on $I$
to be $\ell\widehat{\ell_0}^{-1}$, with its closed
identification. For $j\ge1$ the bimodule of relative maps is
\aln{F_j(i,l)&=\operatorname{fib}\bigl(
 \Map_{A_j}(Y_{i,j},X_{l,j})\ra
 \Map_{A_{j-1}}(Y_{i,j-1},X_{l,j-1})\bigr),\\
 \Gamma_u(F_j)&=\Map_{\cM}(Q_u,F_j),}
where $\Map_{A_j}$ denotes maps in $\cG_{A_j}$, and
$\cM,Q_u$ are as in \S\ref{sec:relative-diagrams} for
$E=H\QQ$. We claim that evaluation induces an injection
\eq{\label{eq:curve-inject}
 \pi_{-1}\Gamma_u(F_j)\hra\prod_i\pi_{-1}F_j(i,i).
}

First let $U,V$ be finite dimensional rational representations
of $hJ$ and $W$ any rational vector space. For the discrete
bimodule $D(i,l)=\Hom_\QQ(U_i,V_l)\otm_\QQ W$ we have
\eqn{\Gamma_u(HD)=D_u(U,V\otm_\QQ W).}
It is connective by Lemma~\ref{lem:relative-finite-width}.
Since the mapping spectrum on $I$ is coconnective, we have
\eqn{\pi_0\Gamma_u(HD)\hra[U,V\otm_\QQ W]_J
 \hra\prod_i\Hom_\QQ(U_i,V_i\otm_\QQ W).}
The second injection holds since a natural transformation
between discrete diagrams is determined by its components.
Both conclusions hold for direct summands.

For a diagram in $\mathcal A$, each graded piece of its
closed Hochschild homology is a direct summand of the
complexification of a pointwise finite rational representation.
Indeed, use total Betti cohomology with the correspondence
action of Lemma~\ref{lem:unit0}. Under the
Hochschild--Kostant--Rosenberg isomorphism the action of
a kernel $P$ from $Z$ to $Z'$ is
\eqn{x\mpt (p_2)_*\bigl(\chern(P)\,p_1^*(x\Todd(T_Z))\bigr)}
by \cite[Theorem~2 and proof of Proposition~1]{ramadoss10mukai}.
Under comparison normalize $H^q(Z,\Omega^p)$ by the Tate
factor $(2\pi\sqrt{-1})^{-p}$, so that the algebraic Chern
classes correspond to the Betti classes. The component of
codimension $l$ acts by
\eqn{H^q(Z,\Omega^p)\lra
 H^{q+l-\dim Z}(Z',\Omega^{p+l-\dim Z}).}
Thus projection to any given $p-q$ commutes with all kernels,
including matrices and their idempotent summands. For the
resulting rational representations $U,V$, each graded Hom
tensored with a complex vector space $W$ is therefore a
direct summand of a finite sum of bimodules of the form
$\Hom_\QQ(U_i,V_l)\otm_\QQ W$, with $W$ viewed over $\QQ$.

Put $J_j=\operatorname{fib}(B_{A_j}\ra B_{A_{j-1}})$.
By \eqref{eq:good},
\eqn{F_j(i,l)\simeq
 \bigl(D_{A_j}(Y_{i,j})^\vee\otm_{B_{A_j}}D_{A_j}(X_{l,j})
                    \otm_{B_{A_j}}J_j\bigr)_{hS^1}[1].}
Filter the connective equivariant module $J_j$ by Postnikov
truncations, and filter each $\pi_tJ_j$ by powers of the
maximal ideal. The latter filtration is finite. Its factors
are vector spaces $W$ over $\CC$ with trivial circle action
in degree $t$. Indeed the heart of the equivariant module
category is the category of $\pi_0 B_{A_j}$-modules since
the circle is connected. After tensoring, the terms before
orbits and the final shift are
\eqn{H_\CC(Y_{i,0})^\vee\otm_\CC H_\CC(X_{l,0})
                           \otm_\CC W[t].}
Filter the first two factors together by equivariant
Postnikov truncations in degrees $a=-2,\ldots,2$.
On a discrete layer the circle acts trivially, so taking
orbits and shifting gives copies of the graded Hom
tensored with $W$ in degrees
\eqn{a+t+1+2h,\qquad h\ge0.}
This sum is also a product by increasing connectivity. By
the calculation for $HD$ the lower bounds persist after
$\Gamma_u$. The Postnikov tower converges before applying
$\Gamma_u$, since tensoring with the perfect factors and
taking orbits preserve increasing connectivity of the fibers.
Now $\Gamma_u$ preserves limits, and the terms with index
$t$ are at least $(t-1)$-connective after applying it.

Only $t=h=0$, $a=-2$ can contribute to degree $-1$. Put
\eqn{D_0(i,l)=\Hom_\CC\bigl(\pi_1H_\CC(Y_{i,0}),
   \pi_{-1}H_\CC(X_{l,0})\bigr)
       \otm_\CC(\mathfrak m^j/\mathfrak m^{j+1}).}
Since $\pi_1 B_{A_j}=\Omega^1_{A_j/\QQ}$ surjects onto
$\pi_1 B_{A_{j-1}}$, we have
\eqn{\pi_0 J_j=\ker(A_j\ra A_{j-1})=\mathfrak m^j/\mathfrak m^{j+1}.}
Projection first to $\pi_0J_j$, then to the bottom Hom and
degree zero of the circle orbits, gives $F_j\ra HD_0[-1]$
with connective fiber after $\Gamma_u$.
Thus in the commutative square
\eqn{\xymatrix{
 \pi_{-1}\Gamma_u(F_j)\ar[r]\ar@{^(->}[d]&
 \prod_i\pi_{-1} F_j(i,i)\ar[d]\\
 \pi_0\Gamma_u(HD_0)\ar@{^(->}[r]&
 \prod_i D_0(i,i)
}}
the bottom map is injective by the discrete calculation.
This proves \eqref{eq:curve-inject}.

We next show that every previous map lifts at each vertex.
Let $P\in\cG_\CC$ with $\pi_iH_\CC(P)=0$ for $i<-2$,
and write $P_j$ for its constant lift over $A_j$. Put
\eqn{I_j=\mathfrak m^j/\mathfrak m^{j+1},\qquad
 \mathfrak n_j=\mathfrak m/\mathfrak m^{j+1},\qquad
 R_j=K_{A_j}(P_j,\mathfrak n_j).}
We have a fiber sequence
\eqn{K_{A_j}(P_j,I_j)\lra R_j\lra R_{j-1}.}
By \eqref{eq:base} and \eqref{eq:bottom} with $a=-2$,
the first map in degree $-1$ is
\eqn{I_j\otm_\CC\pi_{-2}H_\CC(P)\hra
 \mathfrak n_j\otm_\CC\pi_{-2}H_\CC(P).}
Indeed the lowest degree tensor formula and passage to
circle orbits in the proof of Theorem~\ref{thm:rigidity}
are natural for $I_j\subset\mathfrak n_j$. Thus
$\pi_0R_j\ra\pi_0R_{j-1}$ is onto. Splitting off $K_\CC(P)$
by scalar extension gives
\eqn{\pi_0K_{A_j}(P_j)\twoheadrightarrow
        \pi_0K_{A_{j-1}}(P_{j-1}).}
At each vertex choose an equivalence $Y_i\simeq X_i$
reducing to the identity, by correcting any one by a
constant automorphism. Take $P=X_{i,0}^\vee\otm X_{i,0}$.
Its Hochschild homology is supported in $[-2,2]$, so
the surjection just proved applies to the maps at $i$.

Write $\lambda_j$ for the restriction of
$\ell\widehat{\ell_0}^{-1}$ to order $j$. Put
\eqn{\mathcal E_j=\operatorname{fib}_{\lambda_j}\bigl(
 \operatorname{Eq}_J(Y_j,X_j)\lra
 \operatorname{Eq}_I(u^*Y_j,u^*X_j)\bigr).}
To lift a point of $\mathcal E_{j-1}$, including its
specified path on $I$, consider the square of mapping spectra
\eqn{\xymatrix{
 \Map_J(Y_j,X_j)\ar[r]\ar[d]&
 \Map_I(u^*Y_j,u^*X_j)\ar[d]\\
 \Map_J(Y_{j-1},X_{j-1})\ar[r]&
 \Map_I(u^*Y_{j-1},u^*X_{j-1}).
 }}
Write $G_j$ for the pullback of the lower and right maps.
By \eqref{eq:relative-mapping} the total fiber is $\Gamma_u(F_j)$.
We have an exact sequence
\eqn{\pi_0\Map_J(Y_j,X_j)\lra\pi_0G_j
 \xra{\partial}\pi_{-1}\Gamma_u(F_j).}
The boundary evaluated at $i$ is the obstruction to lifting
the previous map there, hence zero. By \eqref{eq:curve-inject}
the boundary vanishes. Every lift is an equivalence by
Corollary~\ref{cor:conservative} at each vertex. Thus
$\mathcal E_j\ra\mathcal E_{j-1}$ is surjective on components.
Starting with the identity and its given path at level zero,
choose compatible points. Diagram categories, cores and fibers
commute with limits, so a point of $\lim_j\mathcal E_j$ gives
(1). This proves the second assertion of Theorem~\ref{thm:intro-curves}.}

\eg{\label{eg:curve-arrow}
Take $I=\varnothing$, $J=[1]$. The nonsplit exact sequence
of representations
\eqn{0\lra(0\ra\QQ)\lra(\QQ\xra{\id}\QQ)
           \lra(\QQ\ra0)\lra0}
gives a witness with $r=1$. Applying
Proposition~\ref{prop:geometric-witness} to a fixed smooth
projective geometrically connected curve $C/\QQ$ of positive
genus gives arrows between two copies of its constant motive,
zero on the closed fiber. Put $Z=C\times_\QQ C$. At any
order $j$ the arrow is a class $f_j\in K_0(Z_{A_j})_\QQ$.
Clearing denominators and killing torsion on restriction gives
\eqn{\xi_j\in K_0(Z_{A_j}),\qquad
 \xi_j\otm1=n f_j\quad(n>0),\qquad
 \xi_j|_{Z_\CC}=0.}
Thus $\det\xi_j$ is trivial on the closed fiber. It lifts
successively by Lemma~\ref{lem:lift-pic} and hence over $A$
by Grothendieck existence \cite[088E]{sp}. Lift $\xi_j$
over $A$ by Proposition~\ref{thm:jetdet} and divide by $n$.
This gives an algebraic arrow at order $j$. No single
algebraic arrow, even with different algebraic endpoints,
agrees at arbitrarily large orders.}

\raggedbottom
\bibliographystyle{amsalpha}
\bibliography{unibib}
\end{document}